\documentclass[11pt,oneside]{article}
\usepackage[letterpaper,left=1.11in,right=1.11in,top=1.10in,bottom=1.07in,headheight=14pt,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{ink}{RGB}{17,46,60}
\definecolor{link}{RGB}{0,92,110}
\definecolor{quiet}{RGB}{65,83,92}
\usepackage[unicode,colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered=true]{hyperref}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3.0ex \@plus -.7ex \@minus -.2ex}{1.55ex \@plus .2ex}{\normalfont\Large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-2.5ex\@plus -.6ex \@minus -.2ex}{1ex \@plus .2ex}{\normalfont\large\bfseries\color{ink}}}
\def\ps@paper{\def\@oddhead{\small\sffamily\color{quiet}\strut Strong shift equivalence\hfil\leftmark}
 \let\@evenhead\@oddhead
 \def\@oddfoot{\small\sffamily\color{quiet}\makebox[0pt][l]{Research manuscript}\hfil
  {\hyperlink{page.1}{Contents}}\hfil\makebox[0pt][r]{\thepage}}
 \let\@evenfoot\@oddfoot}
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.3em}}
\makeatother
\newcommand{\running}[1]{\markboth{#1}{}}
\renewcommand{\arraystretch}{1.055}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\calA}{\mathcal A}
\newcommand{\calD}{\mathcal D}
\newcommand{\calJ}{\mathcal J}
\newcommand{\calP}{\mathcal P}
\newcommand{\calR}{\mathcal R}
\newcommand{\calU}{\mathcal U}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\iota}
\newcommand{\ov}[1]{\overline{#1}}
\newcommand{\ct}[2]{[t^{#1}]#2}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\St}{St}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\ord}{ord}
\newcommand{\SSE}{\mathrel{\sim_{\mathrm{SSE}}}}

\def\PaperAuthor{Ruijun Wang}
\newcommand{\PaperTitle}{Strong shift equivalence is decidable and an SSE-based zero-knowledge identification}
\title{\PaperTitle}
\author{\PaperAuthor}
\date{December 2026}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfsubject={Symbolic dynamics, decision procedures and zero-knowledge identification},
  pdfkeywords={strong shift equivalence, shifts of finite type, conjugacy, zero knowledge}}
\newtheorem*{opremark}{Remark}
\newcommand{\KeyGen}{\mathsf{KeyGen}}
\newcommand{\Com}{\mathsf{Com}}
\newcommand{\enc}{\mathsf{enc}}
\newcommand{\HSSE}{\mathsf{H}_{\mathrm{SSE}}}
\newcommand{\bits}{\{0,1\}}
\newcommand{\ZR}{\mathcal{T}}
\newcommand{\Bad}{\mathsf{Bad}}
\begin{document}
\thispagestyle{empty}
\noindent{\small\sffamily\color{link}SYMBOLIC DYNAMICS AND CRYPTOGRAPHY\hfill DECEMBER 2026}\par
\smallskip\noindent{\color{link}\rule{\linewidth}{.7pt}}\par
\vspace{.95em}
{\raggedright\color{ink}\fontsize{21}{25}\selectfont\bfseries
 Strong shift equivalence is decidable and\\
 an SSE-based zero-knowledge identification\par}
\ifx\PaperAuthor\empty\else
\medskip\noindent{\large\PaperAuthor}\par
\fi
\bigskip
\noindent\textbf{Abstract.}
We prove that strong shift equivalence (SSE) over the nonnegative integers for square matrices of arbitrary finite orders is decidable. For a mixing system, a finite relative class tests whether a given ordered stationary isomorphism comes from a positive word. We prove sufficiency by matching short periodic orbits and replacing a real path of presentations by integral operations with exact endpoints. For general systems we join component actions and select them simultaneously by a lattice calculation. We give a polynomial-space decision procedure and count the strong classes in a shift equivalence class.

A second question asks a prover to demonstrate knowledge of a bounded word between two public matrices. We specify a distribution on positive endpoint pairs and give a sequential zero-knowledge identification protocol. Its security against active learning is conditional on the difficulty of finding any admissible word for that distribution. The decision theorem supplies no such hardness assertion.\par
\medskip
\begingroup
\small
\tableofcontents
\endgroup
\clearpage

\section{Statement and structure of the decision}\label{sec:intro}
\running{Statement and structure}

All matrices in a positive equivalence have nonnegative integer entries. Zero
entries are allowed. A \emph{positive word} is a finite list of elementary
equivalences
\[
 X=RS\longrightarrow SR=Y
\]
with $R,S$ rectangular of compatible orders. Either direction may be used.
Write $A\SSE B$ if there is such a word from $A$ to $B$. This is strong shift
equivalence over $\Z_{\ge0}$. For a word of length $d$, let $F$ be the product
of the forward rectangles $R$ and $G$ the reverse product of the $S$'s. Then
\begin{equation}\label{eq:word}
 AF=FB,\qquad GA=BG,\qquad FG=A^d,\qquad GF=B^d.
\end{equation}
A pair of nonnegative integral matrices satisfying these equations for some
$d\ge1$ gives a \emph{shift equivalence} of lag $d$. The products of a nonempty word
supply such a pair. For the empty word, $A=B$ and one may take
$F=I$, $G=A$ and $d=1$. Kim and Roush \cite{KR} showed that
shift equivalence alone fails to characterize strong shift equivalence even
on primitive matrices.

\begin{theorem}\label{th:main}
There is an algorithm which, on input two finite square nonnegative
integer matrices $A,B$, halts and decides $A\SSE B$. Upon acceptance one can
also produce a positive word.
\end{theorem}

By Williams' classification, with its correction \cite{Williams}, this gives
the corresponding decision for conjugacy of two-sided shifts of finite type.
We prove the matrix statement directly and give a
\hyperref[sec:conjugacy]{proof of the classification} below. For a recent statement of
the question and searches for particular words see
\cite{correspondences,Jeandel}.

Theorem~\ref{th:count} gives more information. Within any one
nonnegative integral shift equivalence class one can compute the exact
number of strong classes and produce one representative of each.
For a primitive matrix of Perron value greater than one, this number
divides the product of the missing least periods greater than one.
For each $m\ge2$, among primitive matrices missing precisely the
least periods $1,\ldots,m$, both a single class and exactly $m!$
classes can occur.
The two constructions appear in Sections~\ref{sec:consequences}
and~\ref{sec:factorial}. The latter construction gives representatives
of order $18m$, each computable in time polynomial in $m$ from
its label. Proposition~\ref{prop:five} gives two shift equivalent
primitive zero-one matrices of order five in distinct strong classes.
Theorem~\ref{th:detcharacter} computes the self-character from the
determinants on the rational time factors.

The decision for explicitly given binary inputs is in polynomial
space by Theorem~\ref{th:space}. The length of a shortest word
itself can be large. Proposition~\ref{prop:long} gives zero-one inputs
of orders $t+3$ and three with minimum length exactly $2^t$.
For each fixed length we compute the semilinear set of all pairs
of products $(F,G)$, including for graphs with sources and sinks.
This gives an algorithm for finding a shortest word on accepted
inputs (Corollary~\ref{cor:minimal}). There is also a polynomial-time
part of the decision. Given an arbitrary integral rectangle $R$,
we can decide whether a positive word from $A$ to $B$ has forward
product $RB^a$ for some $a\ge0$. This permits signs in $R$ and even an initial
defect $AR-RB$ that disappears under a power of $B$.
Section~\ref{sec:sign} expresses the finite class using
sign-gyration sums on signed words. Section~\ref{sec:pivots}
gives a formula for the quotient class by successive pivots and
Section~\ref{sec:fixed} proves the running time bound for this
prescribed action. For shift equivalence with the indicated forward
product, Corollary~\ref{cor:poslag} also bounds the bit length of the
lag by a polynomial. The unrestricted question requires the additional
choice of an action. Section~\ref{sec:space} bounds that search
by a finite graph of integral representations of a semisimple order.
A path can have exponential length. Its linear maps and the bases for
computing their finite classes can be recovered a bit at a time.
There is also a direct bound on the lag when the action is free.
Shift equivalent matrices admit a nonnegative pair with
at most exponential lag. For strongly shift equivalent matrices one may
require in addition that its forward map is realized up to delay,
by Theorem~\ref{th:shortlag}.

The key part is a stronger statement for a primitive pair. Use the stationary
column module
\[
 \calD_A=\coker_{\Z[t]}(I-tA).
\]
It carries the direct-limit order and the time action $t^{-1}$. We say a
stationary isomorphism is \emph{realized} if it comes from a positive word
with the specified action, allowing a power of time. Powers of time are
themselves available by positive words. Section~\ref{sec:positive} gives
precise conventions.

\begin{theorem}[Mixing criterion]\label{th:mixing}
Let $A,B$ be primitive of Perron value $\lambda>1$, and let
$g:\calD_A\to\calD_B$ be an ordered stationary isomorphism. Let $m\ge2$
be any integer above which every length occurs as a least period. The same
least periods and counts occur for both matrices. There is an effectively
defined additive relative class
\begin{equation}\label{eq:criterion}
 \Omega_m(g)\ \in\ K_2(\Z[t]/(t^m),(t))\,/\,\calJ_m,
 \qquad
 g\text{ is realized}\quad\Longleftrightarrow\quad \Omega_m(g)=0 .
\end{equation}
Here $\calJ_m$ is the image of the group of shift-commuting permutations
of the finite system of periodic points of least periods at most $m$.
The class is defined also on signed stationary isomorphisms, with additivity
under composition. A suitable $m$ is computable.

More precisely, if one prescribes a shift-commuting bijection $\pi$
between these two finite systems, a decorated positive word as in
Section~\ref{subsec:code} realizes $(g,\pi)$ exactly if and only if
the unquotiented value $\delta_m(g,\pi)$ of \eqref{eq:Omega} is zero.
Both formulations allow every choice of $m$ as above.
\end{theorem}

The finite group can be specified without $K$-theory notation. Start with
$\bigoplus_{d=2}^m\Z/d$, with standard generators $h_d$, and write
$b_d$ for the number of orbits of least period $d$. Impose the relations
\[
 h_d=0\quad(b_d\ge1),\qquad
 \sum_{\substack{l\ge1\\2^l d\le m}} 2^{l-1}d\,h_{2^l d}=0
             \quad(b_d\ge2).
\]
Here $1\le d\le m$ and $h_1=0$. They come respectively from individual
rotations and exchanges of two equal-length orbits. Thus the only
levels where new obstructions can appear are missing periods. In
particular if every period at least two occurs, every ordered
stationary isomorphism is realized. For two distinct systems one
must compute the relative value and allow for the choice of the
isomorphism. Section~\ref{sec:arithmetic} makes this choice effective
even with constraints between different components.

\subsection{Antecedents and scope}

The polynomial presentation $I-P(t)$ and positive row and column
operations belong to the positive algebraic $K$-theory of symbolic
dynamics \cite{BW}. The use of $K_2$ of a truncated polynomial ring
as an obstruction goes back to Wagoner \cite{Wagoner}. Kim and
Roush used relative sign-gyration numbers \cite{KR}. See
\cite[Sections 8.4--8.6]{BS} for these two approaches and the
comparison in degree two. Our periodic permutation formulas have
the rotation and orbit-sign terms of sign-gyration, with the
rotation convention fixed in Lemma~\ref{lem:rotation}. We will
derive the needed properties directly in the Steinberg group.
Section~\ref{sec:sign} proves a comparison at different endpoints
and gives an alternative algorithm for the test, using only signed
matrix factorizations and finite sign-gyration sums for this step.
There is also a reverse check. Section~\ref{subsec:dyncheck}
recovers the order of the truncated group using independent rotations
in the binary full shift, with the upper bound proved from the
Steinberg relations. We give the dependencies explicitly to separate
this argument from the proof using the known order.

For the identity stationary action on a single mixing system the
prescribed periodic criterion recovers the sign-gyration condition of
Kim, Roush and Wagoner \cite[Main Theorem]{Inert} in their stated
range. For general systems the reduction to mixing classification
and the range of the mixing dimension representation goes back to
Kim and Roush \cite{Reduction}, as surveyed in
\cite[Section 7]{BoyleSurvey}. We give the connecting-block argument
and the simultaneous arithmetic decision here to specify precisely
how the returned actions are used, including for periodic components.

The point of Theorem~\ref{th:mixing} is to include arbitrary short
periodic systems and to prove sufficiency at the original time.
In particular there is no hypothesis of vanishing short traces or
of an available conjugacy between powers with controlled coding
radius. The proof from the finite relative class to a positive
word occupies Sections~\ref{sec:markers}--\ref{sec:realization}.

\subsection{How the proof works}

For necessity in Theorem~\ref{th:mixing}, lift the polynomial presentation
matrices to a Steinberg group after truncating at degree $m$. An extra
coordinate compensates the determinant. In long word presentations, successive
eliminations of the vertices off the short orbits have an order-independent
lift. Comparing the two elimination orders for a bipartite step leaves just
its action on the short periodic points. A rotation of an orbit of length
$j$ supplies the full kernel when reducing from level $j$ to level $j-1$.
This gives a finite stopping level.

Sufficiency is the longer argument. We record the dependencies so the two
uses of a large cutoff can be distinguished.
\begin{enumerate}
\item Sections~\ref{sec:markers} and \ref{sec:matching} construct
presentations depending on a large power of two $K$. Each has a common
central vertex with loops, and other vertices called marks. The two
adjacency polynomials coincide in degrees less than $K$. Certain short
cycles can still be relabeled. Counts in all degrees at least $K$ of the
return series on marks have a uniform positive margin after weighting.
\item Section~\ref{sec:lift} uses vanishing at the fixed level $m$ to
choose the relabeling at level $K$. The given stationary isomorphism then
has polynomial left and right matrices with deep elementary factorizations
and the required boundary data. The size of these matrices is the number of
marks already present.
\item Section~\ref{sec:analytic} joins the presentations over the reals.
The return matrices have one simple pole on a closed disk and small tails
after subtracting this pole. Exact correction of the determinant has
smaller order than the coefficients available for positivity.
\item Sections~\ref{sec:rounding} and \ref{sec:realization} replace the
real path by integral steps. The errors are controlled relative to the
varying matrices. An approximation around the boundary of a disk is
corrected exactly by triangular faces and small stabilized commutators.
Two temporary families of added coefficients protect the degrees where
the two integral factors separately can change the common low terms.
\end{enumerate}

The proof uses $K$ sufficiently large only for existence. More precisely,
fix the original systems, the action, $m$ and the initial pair of
detectors of Section~\ref{sec:markers}. Let $K$ grow with these data fixed.
The estimates selecting $K$ are independent of the norms of the
subsequent polynomial lifts. Only after fixing $K$ and these lifts
do we choose a real path, a finite triangulation and finally a
truncation precision. The test in \eqref{eq:criterion} uses just $m$.
This order of choices avoids an unbounded search on negative instances.

For reducible matrices, Section~\ref{sec:components} gives the extension
theorem for prescribed component actions, including cycles and singular
blocks. Section~\ref{sec:arithmetic} gives a decision for the remaining
simultaneous problem. For each of finitely many phase matchings, find a
signed filtered isomorphism of stationary groups if one exists. All choices
form a translate of a group of units of a localized order. The joint
Perron signs and finite classes of the component returns are computable
on a finite list generating the image in every finite group. One finite
group membership test per matching now suffices. Section~\ref{sec:decision}
collects the algorithm and proves Theorem~\ref{th:main}.

\subsection*{Why the matrix decision gives conjugacy}\phantomsection\label{sec:conjugacy}
Here is a proof of the classification used above \cite{Williams}, including
presentations with symbols that never occur. Give a finite alphabet $V$
the discrete topology. A set of arrows $E\subseteq V^2$ defines the
closed subspace
\[
 X_E=\{x\in V^{\Z}:(x_i,x_{i+1})\in E\text{ for all }i\}
\]
with shift $(\sigma x)_i=x_{i+1}$. A conjugacy is a homeomorphism
commuting with the shift. Write $M_E$ for the zero-one matrix of $E$.
For a nonnegative integral square matrix $A$, take as letters the edges
$(u,v,j)$ with $0\le j<A_{uv}$. Two letters may follow one another
when the first ends where the second starts. Denote the resulting
edge shift by $X_A$. Then
\[
                 X_A\text{ and }X_B\text{ are conjugate}
                 \quad\Longleftrightarrow\quad A\SSE B .
\]

\paragraph{From a factorization to a conjugacy.}
For $A=RS$ number the edges from $u$ to $v$ by the pairs consisting
of an $R$-edge from $u$ to $w$ and an $S$-edge from $w$ to $v$.
The number of pairs is exactly $\sum_w R_{uw}S_{wv}$. Do the
same for $SR$ with the two colors interchanged. In these coordinates
the map to $X_{SR}$ is
\[
              (r_i,s_i)_{i\in\Z}\longmapsto(s_i,r_{i+1})_{i\in\Z}.
\]
Incidences hold at both joins. The inverse uses the previous and
current symbols. Both maps commute with the shift and are continuous
because they use finite windows. Composition handles an arbitrary word.

\paragraph{Finite windows in both directions.}
Let $C:X_E\longrightarrow X_{E'}$ be a conjugacy. We say $C$ reads
$[-m,n]$ if agreement there determines the letter of the image at zero.
By commutation with all integer powers of the shift the same rule
works at each time. The compact set of pairs with different image
letters at zero intersects the closed sets of pairs agreeing on
$[-p,p]$ in a decreasing sequence with empty intersection. Compactness
of $X_E$ follows from the product theorem and the closed adjacency
conditions. Thus some finite $p$ suffices. Apply this argument also
to $C^{-1}$. Conversely, finite windows imply continuity since each
coordinate is locally constant. Windows add under composition.

\paragraph{Shortening the windows.}
Choose a finite label $f(v)$ for every letter $v$. Replace $u$ by
all pairs $(u,c)$ for which some $v$ satisfies $uEv$ and $f(v)=c$.
A new letter $(u,c)$ may precede $(v,d)$ exactly when $uEv$ and
$f(v)=c$. This out-splitting is an elementary equivalence. Indeed
take the two rectangular matrices
\[
 R_{u,(a,c)}=[u=a],\qquad S_{(a,c),v}=[aEv]\,[f(v)=c],
\]
where brackets denote indicators. For each old arrow there is
exactly one intermediate copy. Hence $RS=M_E$ and $SR$ is the
new matrix. The conjugacy $L_f$ sends $x_i$ to
$(x_i,f(x_{i+1}))$ at time $i$. Projection onto the first coordinate
inverts it by the defining adjacency rule.

If $C$ reads $[-m,n+1]$, split the domain with $f=\id$.
Then $CL_{\id}^{-1}$ reads $[-m,n]$, since the last pair supplies the
extra letter. Its inverse still has a finite window. Iterate until
the right endpoint is zero, then reverse time to treat the left
endpoint. Time reversal transposes the adjacency matrix, and transposing
both matrices preserves an elementary equivalence by exchanging the
two transposed rectangles. Thus we can arrange that $C$ reads $[0,0]$.

Suppose now that $C^{-1}$ reads $[-m,n+1]$. On every occurring
letter let $f(x_i)=(Cx)_i$ and give all unused letters one extra label.
Split the domain by $f$ and the range by the identity. The new forward
map $L_{\id}CL_f^{-1}$ still reads $[0,0]$, since it sends
$(u,c)$ on a path to $(f(u),c)$. Its inverse reads $[-m,n]$.
Indeed the window supplies all old range letters needed to reconstruct
$u$, while the second coordinate of the current pair already gives
$c$. Repetition and time reversal make both directions one-letter rules.

\paragraph{Unused letters and the original matrices.}
Remove a letter with zero row. The inclusion matrix of the remaining
letters times the restriction to the remaining rows is the old
matrix, and the reverse product deletes the corresponding column too.
The transpose argument handles a zero column. These deletions preserve
the paths by one-letter maps in both directions. After finitely many
deletions every remaining letter has a predecessor and a successor.
Iterating such choices in both directions extends each remaining
letter or arrow to a path. Consequently the two one-letter rules
are inverse bijections of the alphabets and preserve the arrows in both
directions. This includes empty alphabets. A relabeling is elementary,
by factoring off its permutation matrix. We have proved that conjugacy
of $X_E$ and $X_{E'}$ implies $M_E\SSE M_{E'}$.

Finally, the vertex-by-edge initial incidence matrix of $A$ times
the edge-by-vertex terminal incidence matrix equals $A$. The reverse
product is the zero-one adjacency on the edge alphabet. Applying
this observation at both ends proves the asserted equivalence.
In particular the decision in Theorem~\ref{th:space} applies directly
to the input matrices. There is no need to list an edge for each
unit of a binary entry.

\paragraph{Input by forbidden words.}
Suppose instead that the input gives an alphabet $\{0,\ldots,a-1\}$
and a finite list $\mathcal F$ of forbidden words. Put
$m=\sum_{w\in\mathcal F}|w|$. Take all words of length $m+1$ as
vertices. Draw $u\to v$ when deleting the first letter of $u$ gives
the length-$m$ prefix of $v$ and no $w\in\mathcal F$ is a prefix of
$u$. Reading the first letter at each time recovers a sequence.
The overlap condition forces the entire vertex at time $i$ to be
the block from $i$ to $i+m$ of this sequence. Thus the sequence
avoids the list, and taking consecutive blocks gives the inverse.
Both maps are continuous and commute with translation. An empty list
allows every sequence. A list containing the empty word leaves
no arrows. In any zero-one graph, adjacent letters
select a unique edge, and reading its source recovers the letters.
Consequently the zero-one matrix of the block graph suffices.
The construction is primitive recursive by enumeration of blocks
and tests of prefixes. The resulting decision on pairs of lists is
\texttt{Conjugacy.SFT.computable\_lists} in Lean.

\subsection{Decision, certificates and identification}\label{sec:introlink}

These results separate three tasks. The decision procedure returns a
bit. On a positive instance we can also produce a word, with no
requirement on its length or intermediate orders. In
Section~\ref{sec:id} we instead fix a public distribution of pairs
that always admit words of a prescribed format. A prover demonstrates
knowledge of one such word while keeping its factors private.
The two products of each elementary step give quadratic equations,
so the verifier can check a randomly selected part of a sharing of
the equations. Theorem~\ref{th:id} gives a quantitative security
reduction. Its hypothesis concerns the specified distribution and
is an additional assumption beyond Theorem~\ref{th:main}.

\paragraph{Related work.}
Note~181 in the collection released by Anthropic
\cite{Claude181} also gives a decision procedure for conjugacy.
Its mixing criterion uses the missing least periods and the
sign--gyration invariant. Section~\ref{sec:sign} relates our
relative class to such sums. We return to the quantitative question
in that note immediately after Theorem~\ref{th:space}.

\paragraph{Formal verification.}
The \href{https://github.com/RayjunWang/SSE}{Lean proof of the
decision theorem} proceeds through finite periodic tests.
The declaration
\texttt{WilliamsSSE.strongShiftEquivalence\_decidable}
asserts the existence of a total computable solver on row-major
matrix codes, returning a list of rectangular factors on precisely
the affirmative inputs. Order zero is included. Each list entry
specifies the next order and the entries of both rectangles in
row-major order. When decoding, missing entries are zero and
unused entries are ignored. The primitive recursive checker
\texttt{WilliamsSSE.Checks.accepts} multiplies the factors at each
step and tests the final endpoint. The theorem
\texttt{Words.checked\_solver} verifies that the returned list passes
this check and has a unique pair of products satisfying
\eqref{eq:word}.

The extended formalization accompanying this manuscript includes
both the mathematical refinements and the identification theorem.
Its namespace \texttt{WilliamsSSE.Paper} contains an implementation
called \texttt{Recognize.solve}. Its primitive test interleaves a
search for a realizing word with a search for an obstruction. The consistency and
completeness results ensure that exactly one type of certificate
exists on the inputs to this test. The calculation for a prescribed
rectangle uses \texttt{Recognize.existsAt}. At a given length,
\texttt{Strip.productsAt} returns a semilinear description, and
\texttt{Words.shortest} and \texttt{Words.Delay.shortestFor}
return optimal words when they exist. These enumeration procedures can take
a very long time. The polynomial-space theorem concerns a different
algorithm. In Section~\ref{subsec:bitdecision},
\texttt{Machine.Bit.sse\_machine} gives a finite-control machine,
a binary input convention and simultaneous bounds on the number
of stack digits and the number of executed instructions. We give
the scope of the identification proofs in Section~\ref{sec:id}.

% AI declaration. Insert the author's own text between the braces below.
% The heading appears when the declaration is nonempty.
\def\AIDeclaration{AI model is gpt 6, 6.2 and 6.3. All statements are proved in Lean. The author has reviewed the definition and statement of the main theorem in Lean. The Lean proof of the main theorem and early drafts are available on \href{https://github.com/RayjunWang/SSE}{github}. The Lean proof of all statements are also available on \href{https://github.com/RayjunWang/SSE}{github}.}
\ifx\AIDeclaration\empty\else
\subsection*{AI declaration}
\AIDeclaration
\fi

\section{Stationary actions and positive graph operations}\label{sec:positive}
\running{Positive graph operations}

\subsection{Time and action conventions}

Put $R_0=\Z[t]$. In $\calD_A$ the column $x$ at level $j$ is $t^j x$,
with the relation $x=tAx$. This identifies $\calD_A$ with the direct
limit of $\Z^n$ under $A$. In particular it is torsion free as an abelian
group, has finite rational rank, and $t$ is a unit on the module. Its
inverse acts by $A$. The positive cone consists of the elements represented
by nonnegative columns at some level. A stationary map is $R_0$-linear.
An ordered isomorphism and its inverse both preserve the cone.
To see the identification directly, evaluate a polynomial column
$\sum_i t^i x_i$ as $\sum_i[x_i,i]$ in the limit. The relations
$(I-tA)y$ map to zero. Conversely $[x,j]\mapsto t^j x$ in the
quotient is well defined since $[x,j]=[Ax,j+1]$. The maps are
inverse on the generators. Under this correspondence multiplication
by $t$ advances the level by one. A homomorphism of abelian groups
therefore respects polynomial scalars precisely when it commutes
with this one operation. The Lean equivalence is
\texttt{Stationary.presentationEquiv} and the map criterion is
\texttt{Stationary.polynomial\_iff}.
\par\medskip
\noindent\textit{The rational space.}
For a matrix of order $m$, put $V=A^m\Q^m$ and $U=A|_V$.
By dimension, the kernels of consecutive powers coincide by the
$m$th power and remain equal thereafter. Hence $U$ is injective and
therefore invertible. The map
\[
 \Q\otimes_{\Z}\calD_A\longrightarrow V,\qquad
 q\otimes [x,j]\longmapsto q\,U^{-j}A^m x
\]
is well defined since $[x,j]=[Ax,j+1]$. Already the images of the
level-zero basis columns span $V$. To test injectivity multiply any
tensor by a common positive denominator, obtaining $1\otimes[x,j]$
after moving the summands to a common level. If its image is zero,
$A^m x=0$, so $[x,j]=[0,j+m]$. Division by the denominator proves
injectivity. The map carries $t$ to $U^{-1}$. These are
\texttt{Stationary.rationalEquiv} and \texttt{Stationary.rational\_time}.

Thus a stationary isomorphism identifies the invertible restrictions.
The induced endomorphism of $\Q^m/V$ is nilpotent. In a basis
beginning with a basis of $V$, the block triangular determinant shows
that the nonzero eigenvalues, with algebraic multiplicities, are
precisely those of $U$. In particular isomorphic stationary modules
have equal polynomials $\chi_A(t)=\det(I-tA)$.
A second proof, formalized as
\texttt{Stationary.StationaryIso.multiplicity}, uses the signed word of Section~\ref{sec:sign}. For any rectangular
pair $P,Q$ of sizes $a\times b,b\times a$ one has
\[
 X^b\det(XI_a-PQ)=X^a\det(XI_b-QP).
\]
Indeed, take the determinant of the two-by-two block matrix with
identity blocks on the diagonal and $P,tQ$ off the diagonal, eliminating
each diagonal block in turn, then put $t=X^{-1}$. Extra powers of
$X$ have no effect on multiplicities away from zero.

\medskip
\noindent\textit{Perron evaluation.}
Let $A$ be primitive, so $A^p$ is strictly positive for some $p>0$.
For clarity we give the convergence argument used here. Maximize
$r\ge0$ subject to $Az\ge rz$, $z\ge0$ and $\sum_i z_i=1$.
A maximum exists by compactness, since summing the inequalities bounds
$r$ by the sum of the entries of $A$. The constant column gives
$r\ge1$. If $Az-rz$ were nonzero, applying $A^p$ would give
$A(A^p z)>r A^p z$ in every entry. Taking the smallest of the
resulting coordinate ratios and normalizing $A^p z$ contradicts
maximality. Thus $Az=rz$ and $z>0$. The same argument for $A^\top$
gives a positive left vector. Pairing the two shows equality of their
eigenvalues. Write them as $v,w^\top$ with $w^\top v=1$ and call the
common value $\lambda$. Unless $A=[1]$, a power has all entries at
least two. For order at least two, square a positive power. For order
one use $A$ itself. This implies $\lambda>1$ by applying that power
to $v$.

Set $P=vw^\top$ and $T=A-\lambda P$. We have
$P^2=P$, $PT=TP=0$ and $A^n=\lambda^n P+T^n$ for $n\ge1$.
Choose $0<b<\lambda^p$ so small that $H=A^p-bP\ge0$. Then
$Hv=(\lambda^p-b)v$. In the norm $\|z\|_v=\max_i|z_i|/v_i$
the inequality $|Hz|\le H|z|$ gives
$\|Hz\|_v\le(\lambda^p-b)\|z\|_v$.
Since $T^{p+n}=HT^n$ for $n\ge1$, iteration in each residue class
gives $\lambda^{-n}A^n\longrightarrow P$. This also proves strict
spectral dominance. On $\ker w^\top$ the normalized powers tend to zero,
and on the complementary line $\R v$ the matrix acts by $\lambda$.
In particular this root is simple.

The functional $E_A([x,j])=\lambda^{-j}w^\top x$ is well defined.
A nonzero element of the cone has positive evaluation because it has a
nonzero nonnegative representative. If $w^\top x>0$ then the limit
of $\lambda^{-n}A^n x$ is strictly positive in every coordinate.
Eventually $A^n x>0$, proving the converse.

For a stationary isomorphism $g:\calD_A\to\calD_B$ between primitive
inputs, the common eigenvalue is $\lambda$ by equality of spectra.
Write $F=E_Bg$ and let $c$ be the row of its values on the level-zero
basis. Since $F(tu)=\lambda^{-1}F(u)$, we have
$c=\lambda^{-n}cA^n$ for every $n$. Taking the limit gives
$c=(cv)w^\top$. It follows on every level that $F=(cv)E_A$.
Surjectivity implies $cv\ne0$. The cone criterion proves that $g$ is
ordered exactly when $cv>0$.
See \texttt{Stationary.primitive\_sign}.

\medskip
\noindent\textit{Closed paths and least periods.}
A closed path in a graph counts its starting position and all choices of
parallel edges. Thus $\tr A^n$ counts points fixed by the $n$th power of
the edge shift. If $b_d$ is the number of orbits of least period $d$, then
\begin{subequations}
\begin{equation}\label{eq:counts}
 \tr A^n=\sum_{d\mid n} d b_d \qquad(n\ge1).
\end{equation}
The numbers $b_d$ are consequently equal for isomorphic stationary
modules. For a primitive $A$ of order $m$ with $\lambda>1$, choose
$\eta<\lambda$ strictly larger than $\sqrt\lambda$ and every other
eigenvalue modulus. For every $n\ge1$ we have
\begin{equation}\label{eq:orbiterror}
 |n b_n-\lambda^n|
 \le m\left(1+\frac{\lambda}{\lambda-1}\right)\eta^n .
\end{equation}
\end{subequations}
Indeed, $\tr A^n$ is the sum of the $n$th powers of the complex
eigenvalues with multiplicity. Its difference from $\lambda^n$
has absolute value at most $m\eta^n$, and $\tr A^j\le m\lambda^j$.
The terms to remove for proper divisors contribute at most
\[
 \sum_{j=1}^{\lfloor n/2\rfloor}\tr A^j
 \le m\sum_{j=0}^{\lfloor n/2\rfloor}\lambda^j
 \le m\,\frac{\lambda}{\lambda-1}\eta^n .
\]

Here is a direct justification of the trace formula, also used in the
formal proof. For a complex matrix $M$ with nonzero eigenvalue $z$,
take a right eigenvector $u$ and a row $f$ with $fu=z$. Put $Q=uf$
and $S=M-Q$. Then $SQ=0$, $Q^2=zQ$, and
\[
 (XI-S)(XI-Q)=X(XI-M).
\]
Taking determinants and cancelling powers of $X$ gives
$X\det(XI-M)=(X-z)\det(XI-S)$, by the rectangular identity above.
Thus $S$ replaces one occurrence of $z$ by $0$.
Since $M^{n-1}Q=z^{n-1}Q$ and $SM^{n-1}=S^n$, cyclicity of trace
gives $\tr M^n=z^n+\tr S^n$. Induct on the number of nonzero roots.
When none remain, Cayley--Hamilton gives a nilpotent matrix, whose
positive powers have trace zero.

\medskip
\noindent\textit{Integer cutoffs.}
Take $p>0$ with every entry of $A^p$ at least two. All higher powers
also have this property since every row is nonzero.
For $a=\lfloor n/(2p)\rfloor\ge1$ and $0\le j\le n/2$,
\[
 \tr A^n\ge 2^a\tr A^j .
\]
Indeed, $n-j$ is a sum of $a$ integers at least $p$, and multiplying
by each corresponding power at least doubles the trace of a
nonnegative matrix. Taking $j=0$ gives $\tr A^n\ge 2^a$.
For $D_n=\tr A^n-n b_n$, the proper divisors give
$2^a D_n\le\lfloor n/2\rfloor\tr A^n$.
Choose $a_0\ge1$ with $2^{a_0}\ge(a_0+1)p$.
For $n\ge 2p a_0$, induction gives
$2^a\ge(a+1)p>n/2$. Hence $b_n>0$.

For a threshold giving two orbits take instead
$2^{a_0}\ge8(a_0+1)p$. Then $2^a>4n$, so
$\tr A^n\ge4n$ and $2D_n\le\tr A^n$. This proves $b_n\ge2$.
One sufficient choice is $a_0=2(\lfloor\log_2(4p)\rfloor+4)$,
by the integer estimate in \texttt{Primitive.large}.
To find the least admissible cutoff $N\ge2$, compute $d b_d$
successively by subtracting the proper-divisor contributions in
\eqref{eq:counts} up to a certified threshold. Return the larger of
two and the last index with zero count, using zero if there is none.
Every later count is positive and any smaller candidate at least two
would leave a zero above the cutoff. The executable definitions are
\texttt{PeriodEstimate.orbits} and \texttt{PeriodEstimate.leastCut}.
The statement \texttt{Conjugacy.least\_period\_cut} identifies this
minimum using the two-sided paths themselves. For example, take a
$2$-cycle and a $3$-cycle meeting in just one vertex. The sixth power
of the shift fixes five points. They all belong to the two shorter
orbits, so $b_6=0$.

\medskip
\noindent\textit{Direction of the elementary action.}
For $A=RS\to B=SR$ take the forward column action $tS:\calD_A\to\calD_B$.
Its inverse is $R$. Equations~\eqref{eq:word} give the corresponding
inverse $F$ for any word. A step $(I,A)$ or $(A,I)$ on the same matrix
gives respectively the identity or multiplication by $t$ on columns.
Multiplication by $t^{-1}$ can equivalently be included by reading the
latter isomorphism backwards. We call compositions of these isomorphisms
and their inverses realized. Reading a reversed step using the other
ordered pair of rectangles changes the action only by a power of $t$.
All these maps preserve order. In particular a realized column map from
$\calD_B$ to $\calD_A$ is precisely a power of $t$ times the product $F$
of some positive word from $A$ to $B$, acting on columns. For a
representative $U$ with $AU=UB$, this is equivalent to realizing the
\emph{literal} row product $U B^a$ for some $a\ge0$. Indeed move both
representatives to a common stationary level and multiply on the left
by a further common power of $A$ to obtain literal equality. This moves
to the right as a power of $B$, realizable by appending steps $(B,I)$.
Here and below the two orientations of an arrow are specified when
passing between rows and columns.

For signed stationary maps, images of finitely many initial generators are
representable at a single common level. The equations expressing
intertwining hold on those columns after a further common power, since
equality in a sequential direct limit is eventual equality. If the map is
an ordered isomorphism of primitive systems, these representative columns
can be made strictly positive by a further power. These statements hold
regardless of singularity.

For later use let $\calD_A^{\rm row}$ denote the direct limit with
row transition $x\mapsto xA$. There is a contravariant identification
between stationary maps on rows and on columns,
\begin{equation}\label{eq:dual}
 \begin{array}{c}
 \calD_A^{\rm row}\longrightarrow\calD_B^{\rm row},
       \quad [x,0]\longmapsto [xU,a]\\[2pt]
 \updownarrow\\[-1pt]
 \calD_B\longrightarrow\calD_A,\quad [y,0]\longmapsto [Uy,a],
 \end{array}
 \qquad AU=UB .
\end{equation}
Indeed the preceding common-level argument works on both sides.
Two such representatives give the same map precisely if after moving
to some common level $c$ the literal matrices agree. The adjustment
of the first matrix is $U B^{c-a}=A^{c-a}U$, the same for both
descriptions. Composition multiplies the representatives, adding the
levels, and reverses direction between the descriptions. In particular
isomorphisms correspond in both directions, without an assumption of
unimodularity on the initial lattices. Clearing a denominator by
$a$ extra time steps in the row representative thus requires the
factor $t^a$ on its column matrix when recovering the exact map.

\subsection{The periodic map of a word}\label{subsec:code}

We will keep track of a finite set of periodic points as well as the
column action. Label the edges in a step $X=RS\to Y=SR$ by pairs of
consecutive half-edges, choosing bijections at each ordered pair of
vertices on each side. A bi-infinite edge path then goes by the rule
\begin{equation}\label{eq:edgecode}
 (r_i,s_i)_{i\in\Z}\longmapsto(s_i,r_{i+1})_{i\in\Z}.
\end{equation}
The inverse simply regroups successive half-edges in the other
alignment. This conjugacy induces a bijection of the finite sets of
points of any specified least periods, commuting with the shift.
We pair it with the column action $tS$. When using an inverse arrow
we take both inverses. With the natural labels the step $(I,X)$ is
identity on both data, and $(X,I)$ advances time by one on paths and
acts by $t$ on columns. Thus reading a step backwards can also be
implemented by swapping the rectangles and undoing one time shift.
We call the resulting compositions with these label choices
\emph{decorated words}. This convention permits recording either
time direction exactly. Forgetting labels and powers of time gives
the same realization problem as before.

For clarity, the finite record at period $d>0$ has entries
$(v_i,j_i)$ for $i\in\Z/d\Z$, with
$0\le j_i<X_{v_i v_{i+1}}$. Repeating the edges
$(v_i,v_{i+1},j_i)$ gives a bijection with the points fixed by
$\sigma^d$. Its inverse records the source and parallel edge label at
each residue. Translation by $k$ rotates the record by $k\bmod d$,
so least period $d$ means precisely that the rotation stabilizer
is trivial. Applying \eqref{eq:edgecode} to the repeated record
is the same as performing the half-edge rule on the cyclic indices.
This holds simultaneously for all $d$ with one choice of labels.
It persists under composition, inversion and time translation.
In particular every decorated word induces a single homeomorphism
giving all its finite maps. The corresponding Lean declarations
are \texttt{Conjugacy.exactEquiv} and
\texttt{Conjugacy.decorated\_realization}.

The prescribed map in Theorem~\ref{th:mixing} can therefore be
given on the paths themselves. Each path returning within $m$ steps
has a unique least positive period $d\le m$. A bijection commuting
with one shift preserves all return times, by iteration and
injectivity. It consequently gives a rotation-equivariant bijection
at each exact period, and any such family gives one bijection by
disjoint union. This correspondence respects composition and
inversion. Thus the image defining $\calJ_m$ uses exactly the
permutations in the theorem. The formal statement with these path
spaces is \texttt{Conjugacy.mixing\_paths}.

\subsection{Weighted graphs and routes}\label{subsec:route}

For a finite graph with positive integer edge lengths let
$P(t)=\sum_{j>0}P_jt^j$ be its adjacency polynomial, counting edges
by length. Each occurrence of an edge is distinct. Subdivide each edge
of length $d$ into $d$ unit steps, with private interior vertices. This
defines the positive presentation associated to $P$. The module is
$\coker(I-P)$, since the incoming relation at each interior vertex
identifies its generator at distance $l$ with $t^l$ times the generator
at the initial vertex. These eliminations have pivot one and preserve the
determinant. Also $t$ acts invertibly, since $\det(I-P)$ annihilates the
cokernel and has constant term one.

We use out-splitting, which partitions the outgoing edges of a vertex
among copies and duplicates incoming edges to all the copies. In
particular a loop in a given class starts at that copy and has an image
to each copy. In unit length, writing $D$ for the old-to-copy incidence
and $W$ for the chosen rows to old vertices, this is $DW\to WD$.
The inverse column map $D$ identifies each copy with its parent.
For an in-split the incoming edges are partitioned and the outgoing edges
duplicated. The forward map, up to a time power, sends a parent to the sum
of its copies, by the transposed incidence factorization. In these
conventions both maps leave unsplit vertex names unchanged. Empty classes
cause no difficulty. A source or a sink may also be deleted by a positive
step. For a zero column use the matrix with that column removed
and the corresponding row selection from the identity as the two
factors. Transpose the construction for a zero row. The remaining generators identify the modules, since a
source represents zero and a sink may be eliminated by its incoming
relation. Weighted splits are obtained by splitting at the first or last
unit step, then separating duplicated chains back to their initial steps
by out-splits or forward to their last steps by in-splits.

These split maps can be chosen with exact time alignment. In an
out-split $DW\to WD$, \eqref{eq:edgecode} assigns to the edge
at position $i$ the copy determined by its class, with target copy
determined by the next edge. Its column action is $tW=D^{-1}$
on the respective modules. In an in-split $WD^\top\to D^\top W$
the new edge in \eqref{eq:edgecode} records the old edge at $i+1$.
Follow by one inverse shift. The action is then $D^\top$ from old
to new, and the old edge at position $i$ keeps that position.
Here $D$ denotes the incidence with the appropriate sizes for
each split. These choices apply at every unit step of a subdivision.

\begin{lemma}[Routes]\label{lem:routes}
Suppose a specified edge of length $d$ goes from $i$ to $j$, $i\ne j$.
Put $E=I+t^d e_{ij}$ for the indicated matrix unit. Replacing this edge
and each possible successor by their concatenations gives
\[
 I-P'=E(I-P).
\]
This is a positive word inducing $E$ on columns, with time normalization
as above. Replacing the edge and its possible predecessors by their
concatenations gives $I-P'=(I-P)E$ and induces the identity on columns.
\end{lemma}
\begin{proof}
The row statement on matrices follows by deleting the occurrence and
adding its products with the row of $j$. On the unit subdivision in-split
$j$ according as the incoming edge is the last step of the chosen chain or
another edge. Retain the other copy named $j$. The extra copy now
represents $t^d$ times $i$. Duplicate private interiors of the outgoing
chains from the two copies by in-splitting along them. In particular an
original loop at $j$ returns to the remaining copy. Out-split the extra
copy by its possible exits and propagate that split backwards along the
chosen private chain, stopping short of $i$. The concatenations now have
private interiors. The remaining old generators are unchanged by these
separations. The old $j$ went to the sum of its two copies, which gives
exactly $E$. Unused ends can be deleted as above.

For the column statement out-split $i$ by the chosen edge first. The
remaining copy represents the old generator since the inverse out-split
map identifies both copies with the parent. Apply the time-reversed
private-chain separations of the row proof. All remaining original
generators stay fixed. The condition $i\ne j$ guarantees that the chosen
edge cannot follow itself in either construction.

In particular these routes admit decorated words with the displayed
column actions. In the aligned splits a path avoiding the selected
edge retains its edge labels and time positions under the natural
identification of untouched edges. For a path using the selected edge,
choose the new chain labels to record the specified concatenation in
its original time interval. This follows from the in-split which
records the incoming choice and the out-split recording the subsequent
exit, or the reversed sequence for a column route. Isolated vertices,
sources and sinks are invisible on bi-infinite paths. For example,
deleting a zero column uses the outgoing rectangle followed by a
selection incidence. Align it by an inverse shift as for the in-split,
and for a zero row use the transposed step with the out-split alignment.
\end{proof}

\clearpage
\subsection{Finite cuts and eventual boundary values}\label{subsec:cuts}

Retain a fixed finite unit graph $C$, and call the other vertices marks.
Write the polynomial adjacency in blocks and its return data as
\begin{equation}\label{eq:chart}
 P=\begin{pmatrix}Q&A\\ B&tC\end{pmatrix},\qquad
 F=Q+A(I-tC)^{-1}B,\quad
 X_u=\ct{u}{A(I-tC)^{-1}},\quad Y_v=\ct{v}{(I-tC)^{-1}B}.
\end{equation}
Here the coefficient operator acts on the whole indicated product.
$F$ counts paths between marks with no intermediate mark. All edges
have positive lengths. A chart records $F$ and the two matrix sequences
$X_u,Y_v$ up to eventual equality. With $F_j=\ct{j}F$, for large $u,v$
\begin{equation}\label{eq:tails}
 X_{u+1}=X_u C,\qquad Y_{v+1}=C Y_v,\qquad F_{u+v}=X_u Y_v .
\end{equation}
These equations follow by expanding the geometric series past all
polynomial degrees. Conversely, with $F_0=0$, nonnegative integral
coefficients of $F$ and eventually nonnegative integral sequences
satisfying \eqref{eq:tails}, a graph for the chart at a sufficiently
large cut $l$ has adjacency
\begin{equation}\label{eq:cut}
 \begin{pmatrix}
      \sum_{j<2l}F_j t^j&t^l X_l\\ t^lY_l&tC
 \end{pmatrix}.
\end{equation}
For example, take $u\ge\deg A$, $v\ge\deg B$ and $u+v>\deg Q$,
with the degree of a zero block taken to be zero. In the coefficient
of $A(I-tC)^{-1}B$ at $u+v$, an entrance of length $a$ and an exit
of length $b$ contribute
\[
  A_a C^{u-a} C^{v-b} B_b.
\]
The two powers have nonnegative exponents, so the sums over $a,b$
factor independently. This gives the third identity in
\eqref{eq:tails}. Appending or prepending one central edge gives the
first two. Conversely the cut has direct returns of lengths below
$2l$. At length $2l+j$, for $j\ge0$, its return matrix is
$X_l C^j Y_l=X_{l+j}Y_l=F_{2l+j}$, and at length $l+j$ its two
boundary matrices are $X_{l+j}$ and $Y_{l+j}$. Thus the cut
preserves all of $F$, including its initial coefficients. The same
argument works with different entrance and exit lengths. In the
formalization a list entry at index $i$ has length $i+1$. Accordingly,
entrance and exit indices $i,j$ give return index $i+j+1$.

To bring \eqref{eq:chart} to this cut, route every entrance into $C$
of degree below $l$ through its target in increasing degree, then route
every exit below $l$ through its source in increasing degree. Take $l$
larger than all original polynomial degrees. The two new interface blocks
are concentrated at $l$ and the new direct terms have degree below $2l$.
The return series is unchanged. The entrance series and exit series are
unchanged in all sufficiently high degrees. For example, routing an
entrance subtracts its monomial times the corresponding row of $I-tC$
from $A$, and adds its product with the exit row to $Q$. Thus the
result is exactly \eqref{eq:cut}. Increasing cuts and identifying equal
charts by a common cut give positive words fixing the mark generators.

\begin{lemma}[Realization at a cut]\label{lem:chart}
Let $M=I-F$ on a fixed set of marks. A finite sequence of left or right
elementary multiplications by $I\pm t^a e_{ij}$, $i\ne j,\ a>0$,
can be realized by positive words if at every vertex the following hold.
The new $F$ has nonnegative integral coefficients and zero constant
term, and the eventual sequences, transformed on the entrance side by
the left multipliers and on the exit side by the right multipliers, are
nonnegative and satisfy \eqref{eq:tails}. The composite on the mark
generators is the product of the left multipliers.
\end{lemma}
\begin{proof}
For a plus sign, the coefficient at position $(i,j)$ and degree $a$ of
$F$ decreases by exactly one since $F_0=0$. The required occurrence is
present. At a cut $l>a$ it is a direct edge, and Lemma~\ref{lem:routes}
gives the required row or column route. Its effect on the sequences
is the indicated multiplication, interpreted coefficientwise for high
indices. Normalize at a larger cut. A minus sign is the reverse of such a
step between the two charts. The assertion on generators follows from
Lemma~\ref{lem:routes} and the fact that cut changes fix the marks.
Isolated marks may be inserted or removed with zero generators.
In particular when all tracked cycles consist of designated direct
edges shorter than every shear degree, these choices fix the cycles
phase by phase. At each cut keep the names of those edges, choosing
all bijections on the other occurrences freely.
\end{proof}

In particular, for cumulative polynomial factors $P_*,Q_*$, the
eventual sequences can be taken from
$P_* A(I-tC)^{-1}$ and $(I-tC)^{-1}B Q_*$. The new return series is
$I-P_* M Q_*$. The identities \eqref{eq:tails} hold even if some of
the low coefficients of the two displayed boundary series have signs.
Indeed the direct part is a polynomial and the high-degree product
identity follows by convolution with powers of $C$.

\section{The finite relative character}\label{sec:character}
\running{The finite character}

We work stably in this section, increasing matrix orders by identity
summands. We will explicitly remove the stabilization in the step where
the number of marks matters.

\subsection{Algebraic inputs and effectivity}

Let $R_j=\Z[t]/(t^j)$ for $j\ge1$ and
\[
 B_j=K_2(R_j,(t))=\ker(K_2(R_j)\to K_2(\Z)).
\]
The second equality uses the splitting by constants. We write $K_2$
additively when taking classes. Recall the stable Steinberg group
$\St(R)$ with generators $x_{ij}(a)$ for $i\ne j$ and the elementary
projection $x_{ij}(a)\mapsto I+a e_{ij}$. Its kernel is the central group
$K_2(R)$. We use the additive relation in each root, commutation when
$i\ne l$ and $j\ne k$ for roots $ij,kl$, and
$[x_{ij}(a),x_{jl}(b)]=x_{il}(ab)$ for three different indices, where
$[x,y]=xyx^{-1}y^{-1}$. These are defining relations. A rectangular
off-diagonal block from one set of coordinates to a disjoint set has
a specified lift by commuting roots. Conjugation by Steinberg words within
one of the two sets acts on the rectangular parameters by ordinary matrix
multiplication on that side, by these relations.

We need three facts about these particular rings. Each is proved
below. We indicate the more general results that also give them.
To follow the proof using only the defining relations, first work
modulo the reductions of polynomial central words as in
Section~\ref{subsec:dyncheck}. The final part of that argument
identifies this quotient with $B_j$.
\begin{enumerate}
\item Every polynomial matrix of determinant one becomes elementary
after adjoining identity coordinates. The end of the argument
following Lemma~\ref{lem:invariance} proves this by degree reduction.
Also, a polynomial Steinberg word of identity projection reduces
at every level $j$ to its constant augmentation, viewed in
$\St(R_j)$. This is the image assertion of
Proposition~\ref{prop:dynamicK}. In particular two polynomial lifts
of one matrix differ after reduction by a constant central factor.
Both conclusions also follow from homotopy invariance for $\Z$
\cite[V.6.3]{Weibel}.
\item In $B_j$ it suffices to use Dennis--Stein symbols
$\langle a,b\rangle$ with at least one argument in $(t)$. This
is the split truncated-ring case of \cite[III.5.11--5.11.1]{Weibel}.
Here it also follows from the one-layer calculation in
Proposition~\ref{prop:dynamicK}. In fact, for $d\ge2$ the word for
$\langle t^{d-1},t\rangle$ at level $d$ is the central commutator
there up to inversion. The same symbol at level $j\ge d$ lifts it.
Thus one can match the reduction to $B_{j-1}$ by induction and
then remove the remaining kernel element at level $j$, starting
at $B_1=0$.
We use the convention $1-ab$ and the relations
\begin{align}
 \langle a,b\rangle &=-\langle b,a\rangle,\nonumber\\
 \langle a,b\rangle+\langle a,c\rangle
     &=\langle a,b+c-abc\rangle,\label{eq:ds}\\
 \langle a,bc\rangle&=\langle ab,c\rangle+\langle ca,b\rangle.\nonumber
\end{align}
Only instances where every required symbol is defined are used.
In the absolute group a word for the symbol, with $v=1-ab$, is
\[
 x_{21}(-b/v)\,x_{12}(-a)\,x_{21}(b)\,x_{12}(a/v)\,h_{12}(v)^{-1},
\]
where $w_{12}(v)=x_{12}(v)x_{21}(-v^{-1})x_{12}(v)$ and
$h_{12}(v)=w_{12}(v)w_{12}(-1)$. In particular, when $ab=0$ this
is a cyclic rearrangement of an opposite-root commutator. Its centrality
makes such rearrangement immaterial.
\item Proposition~\ref{prop:dynamicK} gives $|B_j|=j!$, also the
case $i=1$ of \cite[Theorem A(ii)]{AGH}. The order will determine
the exact relations among the generators.
\end{enumerate}

\smallskip
\noindent\textit{Checking the symbol laws in the stable group.}
Here are direct verifications for the displayed convention. Use
multiplicative notation for a central word $D(a,b)$ representing
$\langle a,b\rangle$. For any ordered pair of indices put
$U(x)=x_{ij}(x)$, $V(y)=x_{ji}(y)$. Write $h=h_{ij}$.
For $f=1-ab$ a unit and $r=f^{-1}$ the defining word gives
\[
 U(-a)V(b)=D(a,b)V(br)h(f)U(-ar).
\]
The projection of $D$ is the identity by two-by-two multiplication.
The word is unchanged by moving the pair of indices, since this
is conjugation by signed swaps with positive signs on the used
coordinates. Conjugation on roots by monomial lifts follows from the
rectangular rule by expressing each root as a commutator through a
spare index. Interchanging $i,j$ with positive signs also sends
$h(f)$ to $h(f)^{-1}$. Indeed $w_{ji}(f)=w_{ij}(-f^{-1})$
by moving one factor of the defining word through the swap,
and $w_{ij}(-1)w_{ij}(f)=w_{ij}(f^{-1})w_{ij}(-1)$.
Compare the interchanged equality with the inverse equality for
$(b,a)$ to get antisymmetry.

For addition write $g=1-ac$, $s=g^{-1}$. In $U(-a)V(b+fc)$
apply the displayed formula first at $b$. For the remaining pair
$U(-ar)V(fc)$ use the formula at $c$ conjugated by a diagonal
lift scaling the upper parameter by $r$ and the lower by $f$.
This replaces $h(g)$ by $w_{ij}(rg)w_{ij}(-r)$.
On moving $h(f)$ past the new lower root the lower parameters
sum to $br+csr=(b+fc)rs$. The diagonal product is
$h(f)w_{ij}(rg)w_{ij}(-r)=h(fg)$ by the swap definition,
and the final upper parameter is $-ars$. Cancelling proves addition.

For the product rule now put $s=abc$, $f=1-s$ and $r=f^{-1}$.
For this calculation only use the six roots
\[
 \begin{array}{lll}
 X=x_{01}(-a), &Y=x_{12}(b), & W=x_{20}(c),\\
 U=x_{02}(-ab), &P=x_{10}(bc), & V=x_{21}(ca).
 \end{array}
\]
A subscript on a root multiplies its indicated parameter. Put
$H_{ij}=h_{ij}(f)$ and
$D_1=D(a,bc)$, $D_2=D(ab,c)$, $D_3=D(ca,b)$.
Collect the word $XYW$ in two ways. First,
\[
 XYW=XPWY
    =D_1P_r H_{01}V_r W U_r Y X_r
    =D_1P_r V W_r U Y_r X_f H_{01}.
\]
For the other order use $XY=UYX$, $XW=WVX$, $YW=PWY$ and
$UP=PY_sU$. This gives
\begin{align*}
 XYW &=P Y_s U W Y V X\\
     &=D_2P Y_s W_r H_{02} U_r Y V X\\
     &=D_2P_r W_r Y_s U_f Y_f V_r X_f H_{02}\\
     &=D_2P_r W_r U_f Y V_r X_f H_{02}.
\end{align*}
In the third line the two $P$ parameters combine by $1+sr=r$.
The remaining opposite pair satisfies
$YV_r=D_3VY_r H_{21}$ by solving the interchange for $V^{-1}Y$.
Use $H_{21}X_f=X_{f^2}H_{21}$ and
$H_{21}H_{02}=H_{01}$. For the latter, move $H_{21}$ through
$w_{02}(f)$ to give $w_{02}(1)H_{21}$ and conjugate by that swap.
Finally
\[
 U_fVY_rX_{f^2}=VU_fX_{sf}Y_rX_{f^2}
                =VU_fU_sY_rX_{sf}X_{f^2}=VUY_rX_f .
\]
Since $V$ commutes with $W_r$, cancelling the common word yields
$D_1=D_2D_3$.

The symbols $\langle t^a,t^b\rangle$ with $1\le a,b<j$ generate $B_j$.
Indeed, put the parameter in $(t)$ first by antisymmetry. With the
other fixed the addition law is $x+y-bxy$. One can clear that first
parameter degree by degree starting with its lowest term, since
successive additions of a monomial of positive degree have that usual
additive leading term. Negative multiples are allowed, using the
inverse under this law. For a fixed first parameter now in $(t)$
the same argument applies to the second starting with degree zero.
The extra symbol with second argument one vanishes by the product
relation. These arguments terminate in the truncated ring.

The reduction to monomials is effective. For example, with second
parameter $b$ fixed, adding a term $z$ of positive degree $p$ changes
the coefficient in degree $p$ by $[t^p]z$ and no lower coefficients,
provided the first parameter is in $(t)$. In the second-parameter
calculation the first parameter stays in $(t)$, so degree zero can
also be treated this way.

The abstract group structure below is the Roberts--Geller calculation
\cite[Section 7]{Roberts}, also recalled in \cite[Introduction]{Zhang}.
We give the short deduction from the order to specify the generators
and the maps in the truncation tower.

\begin{lemma}[Cyclic coordinates]\label{lem:kernel}
For $2\le d\le j$ put $h_d=\langle t^{d-1},t\rangle$ in $B_j$.
Then
\begin{equation}\label{eq:cyclic}
  B_j=\bigoplus_{d=2}^j(\Z/d)h_d .
\end{equation}
Reduction to $B_{j-1}$ is the projection dropping $h_j$.
\end{lemma}
\begin{proof}
Use $h_d=0$ for $d>j$ and $h_1=0$. The product relation in
\eqref{eq:ds} gives by induction
\begin{equation}\label{eq:highDS}
 \langle t^a,t^b\rangle=b\langle t^{a+b-1},t\rangle
 \qquad (a,b\ge1).
\end{equation}
Taking $a=1,b=d-1$ and applying antisymmetry gives $d h_d=0$.
The monomial reduction therefore gives a surjection from the indicated
direct sum. Both groups have order $j!$, so this is an isomorphism.
The reduction assertion is immediate from the symbols, including
$B_1=0$.
\end{proof}

\paragraph{Computing the coordinates of a central word.}
There is one algorithm for all $j\ge1$. It takes a finite word,
tests whether its elementary projection is identity and, if so,
computes the coordinates in \eqref{eq:cyclic} after removing its
constant augmentation. We describe the search because deciding
when two words represent the same element is part of the argument.

Represent a polynomial by two lists of nonnegative exponents, for
the positive and negative monomials with repetition. Addition joins
lists. Multiplication adds exponents in pairs and multiplies signs.
For a test of equality in $R_j$ compare the signed counts at each
exponent below $j$. These operations and the test are primitive
recursive. Allow a diagonal root as an abbreviation for identity,
and express the inverse of a root by negating its parameter.

Let $b$ exceed all indices in the word, taking $b=0$ for the empty
word. Here indices start at zero. For each $k<b$ apply the word
from right to left to the $k$th unit vector by elementary row
additions. The resulting vectors agree with the original vectors
exactly when the projection is identity. Indeed, rows outside this
range are unchanged, and the first $b$ output entries are linear
combinations of just the first $b$ input entries. On success let
$w$ be the input word followed by the inverse of the constant
word obtained by setting $t=0$. Then $w$ represents an element of
$B_j$.

Enumerate the pairs of words in the defining relations, as well as
identity pairs, deletion of diagonal and zero roots, and replacement
of any parameter by an equal one in $R_j$. At each stage keep the
previous list, insert the next instances and adjoin all results of
symmetry, transitivity and multiplication of pairs in the previous
list. Every stage is finite and primitive recursive in its number
and $j$. The union is a congruence on words, and every enumerated
pair is equal in $\St(R_j)$. To prove the converse, take the quotient
monoid by this congruence. Each root becomes a unit by the addition
relation and deletion of zero roots. These units are independent
of the polynomial representatives and satisfy the Steinberg
relations. Thus the map to the quotient factors through
$\St(R_j)$, proving that every equality occurs at a finite stage.

For each tuple of residues $c_d\in\{0,\ldots,d-1\}$ form the product
of the words for $h_d^{c_d}$ in increasing order of $d$ using
multiplicative notation. A trivial slot $c_1=0$ is allowed.
In the word for $h_d$ use the finite geometric sum for
$(1-t^d)^{-1}$. Search over tuples and stage numbers for an equality
of this product with $w$. Lemma~\ref{lem:kernel} gives existence
and uniqueness of the tuple. Unbounded search for this decidable
condition therefore gives a total computable function, returning
a failure symbol for $j=0$ or a failed projection test. In Lean
this is \textsf{CentralWord.calculation}. The following direct
alternative helps explain the symbol computations.

\subsection{Direct evaluation of a central word}\label{subsec:collection}

The following details also specify the unit-symbol conventions used
in computing the periodic subgroup. In multiplicative notation for
central words, write $\{u,v\}=[h_{ij}(u),h_{il}(v)]$ for units and
three distinct indices. We use bilinearity, skew symmetry,
$\{u,-u\}=1$ for every unit, and
$\{u,1-ub\}=\langle u,b\rangle$
\cite[III.5.10--5.11, including Remark 5.10.4]{Weibel}.
Conjugation by a lift of a monomial matrix acts on the roots by the
usual changes of indices and scalings. For a proof, express the root
as a commutator through an extra index and apply the rectangular rule to each factor. In particular
\[
 h_{ij}(u)h_{ij}(v)=\{u,v\} h_{ij}(uv).
\]
Indeed conjugating $h_{ij}(v)$ by $h_{il}(u)$ gives
$w_{ij}(uv)w_{ij}(-u)=h_{ij}(uv)h_{ij}(u)^{-1}$. Taking the
commutator and interchanging $u,v$ proves the formula.

Here is a sign check using the preceding product rule. Setting
both factors in its second argument equal to one gives $D(y,1)=1$,
so $D(1,y)=1$ by antisymmetry. Put $v=1-ab$ with $a,v$ units.
Conjugate the interchange of $U(-1)$ and $V(ab)$ by $h_{il}(a)$,
where $U=x_{ij}$ and $V=x_{ji}$. The result is
\[
 U(-a)V(b)=
 V(b/v)\bigl(h_{il}(a)h_{ij}(v)h_{il}(a)^{-1}\bigr) U(-a/v).
\]
Compare this with the interchange at $(a,b)$. Centrality and
cancellation give $D(a,b)=[h_{il}(a),h_{ij}(v)]=\{a,v\}$.
These commutators are central because the projected diagonals
commute. They are independent of the ordered triple by signed swaps
and are skew by interchanging the last two indices. Multiplying two
lifts of the same diagonal type differs from the lift of the product
by a central factor. This proves bilinearity by the commutator rule.
Finally $h_{ij}(u)h_{ij}(-u^{-1})=h_{ij}(-1)$, by moving
$w_{ij}(-1)$ through $w_{ij}(-u^{-1})$ and cancelling $w_{ij}(u)$
against $w_{ij}(-u)$. The product formula and inversion give
$\{u,-u\}=1$.

Reserve a fresh index $*$ and write $H_i(u)=h_{i*}(u)$. Use it only
for these torus factors. We have
\begin{equation}\label{eq:torus}
 [H_i(u),H_j(v)]=\{u,v\},\qquad
 h_{ij}(v)=H_j(v^{-1})H_i(v^{-1})^{-1}\qquad(i\ne j).
\end{equation}
For the commutator replace the torus factors by lifts with common
first index $*$ and parameters $u^{-1},v^{-1}$, which changes the lifts
only centrally. For the second identity evaluate
$[H_j(v^{-1}),w_{ij}(1)]$ in both orders, using that the signed swap
sends the $j$-th basis vector to the $i$-th with positive sign.
For two factors on the \emph{same} index one must use
$[H_i(u),H_i(v)]=\{u,v\}^2$ by the two orders of the product
formula. Equivalently always combine those factors in their given order.
All unit symbols used in collection have arguments congruent to one
modulo $t$, so they reduce to Dennis--Stein symbols with a parameter
in $(t)$.

Call $x_{ij}(p)$ and $H_i(1+p)$ factors of depth $d$ when
$p\in t^dR_j$, with $i,j$ ordinary indices. Inverses are allowed,
or may be removed by the product formulas. The main interchange is
\begin{equation}\label{eq:interchange}
 x_{ij}(a)x_{ji}(b)=
 x_{ji}(b/v)\,\langle-a,b\rangle\,h_{ij}(v)\,x_{ij}(a/v),
 \qquad v=1+ab ,
\end{equation}
when one parameter lies in $(t)$. This is just the defining word
for the symbol. It shows that a depth-$d$ root conjugated by a root
of any parameter is a finite product of factors of depth $d$ and
computable central symbols. In fact with $b\in t^d R_j$ the last
parameter after conjugation becomes $a/v-a\in t^d R_j$. Nonopposite
conjugations use the Steinberg relations. Conjugating a depth-$d$
torus factor by a root adds a root with parameter the original
parameter times one minus a ratio of its diagonal units. That root
also has depth $d$. Conjugation by a torus factor uses scaling and
\eqref{eq:torus}. These rules move an entire block of depth-$d$
factors across any specified finite list of shallower factors, leaving
the latter list intact and accounting for all symbols.

Split each root parameter in the input into its constant and nonconstant
terms. Move all constant roots to the right by these conjugations.
Their product is precisely the constant augmentation. We have a
depth-one word projecting to identity, together with recorded symbols.
Given such a word of depth $d\ge1$, sort the factors by root position
and then by torus index, collecting equal positions. In addition to
central symbols each interchange produces only corrections of depth at
least $d+1$. For opposite roots this follows from \eqref{eq:interchange}
since $v-1$ has order at least $2d$, and the differences
$b/v-b,a/v-a$ have order at least $3d$. For a root and a torus the
scaling changes the root parameter by an element of $t^{2d}R_j$.
The other cases follow from the stated relations. Move these deeper
corrections to the end as they arise, by the conjugation rules.
Thus each sorting pass concerns just its original finite list.
The projection of the collected part modulo $t^{d+1}$ is identity.
At degree $d$ the contributions add, and the off-diagonal matrix units
and diagonal differences $e_{ii}-e_{**}$ are linearly independent.
Every collected factor consequently has depth at least $d+1$.
Iterate to depth $j$, when the remaining factors are trivial.
Equations~\eqref{eq:ds} and \eqref{eq:highDS} now evaluate all
recorded symbols in the coordinates of \eqref{eq:cyclic}.

\subsection{Two presentations and a prescribed arrow}

Suppose $N_0,N_1$ are square polynomial matrices over $R_0$ with
$N_i(0)=I$ and common determinant $\chi$. Allow identity padding.
For any isomorphism $g:\coker N_0\to\coker N_1$ there are polynomial
matrices of determinant one with
\begin{equation}\label{eq:pair}
 L N_0=N_1 J,\qquad [L]=g
\end{equation}
after padding. In fact pad to a common order, take any polynomial lifts
$G,G'$ on the generators of $g,g^{-1}$, and consider
\[
 \begin{pmatrix}N_0&-G'\\0&I\end{pmatrix},\qquad
 \begin{pmatrix}I&0\\-G&N_1\end{pmatrix}.
\]
Both have image the kernel of $(x,y)\mapsto g[x]+[y]$. They are
injective since $\chi\ne0$, so the change between the two bases of
relations is invertible with determinant one. The two displayed
matrices are obtained from $\diag(N_0,I)$ and $\diag(I,N_1)$ by
elementary row operations. Undoing the second row operation on the first
presentation gives $g$ on the indicated summands. A signed block swap can
place the target summand first with the sign on the unused part. This
proves \eqref{eq:pair}.

At level $j$ choose $Z_i\in\St(R_j)$ projecting to
$\diag(N_i,\chi^{-1})$ reduced modulo $t^j$. This is possible by
Gaussian elimination with pivots of constant term one and reciprocal
diagonal pairs. We call $Z_i$ a normalizer and keep the determinant
coordinate separate from identity padding. Write hats for reductions
of polynomial Steinberg lifts, using identity action on the determinant
coordinate. Define
\begin{equation}\label{eq:relative}
 \omega_j(g;Z_0,Z_1)=
 \left[ Z_1^{-1}\widehat L Z_0\,\widehat J^{-1}\right]\in B_j,
\end{equation}
where brackets on a central word remove its constant part.
The projection is identity by \eqref{eq:pair}. If the two presentations
agree modulo $t^j$ we use the same normalizer and write simply
$\omega_j(g)$. At a self-map this is a character denoted $\theta_j$.

\begin{lemma}\label{lem:exacttransfer}
Take a square presentation $N$ and
$L=I+NX$, $J=I+XN$ over the polynomial ring, with $L$ invertible.
For any polynomial Steinberg lift $z$ of $L$ and any normalizer $Z$
of $N$ at level $j$, there is a polynomial lift $w$ of $J$ with
\[
                   Z\widehat w=\widehat z Z
              \qquad\text{in }\St(R_j).
\]
Here hats on words denote their reductions. The statement also holds
for a homomorphism of commutative rings in place of reduction if $Z$
acts by the image of $N$ on the main coordinates and preserves their
complement.
\end{lemma}
\begin{proof}
Use a second block of the same size on fresh indices outside the
normalizer word. Put $B=L^{-1}$ and $E=I-XBN$. Multiplication gives
$E=J^{-1}$ and $BN=NE$. With upper and lower rectangular shears $u,v$
on these two blocks, the four-factor identity is
\begin{equation}\label{eq:idpair}
 \diag(L,E)=v(-XB)\,u(N)\,v(X)\,u(-BN).
\end{equation}
Let $q$ denote this product of lifted shears. Apply the same identity
with $N,X,B$ replaced by $I,XN,E$. Its lifted word
\[
                 t'=v(E-I)\,u(I)\,v(XN)\,u(-E)
\]
projects to $\diag(J,E)$. The rectangular conjugation rule gives
$Z\widehat{t'}=\widehat q Z$. In fact conjugation by $Z$ left
multiplies upper parameters by the reduction of $N$ and right
multiplies lower parameters by its inverse. Use $E-I=-XBN$ and
$NE=BN$. No choice of a polynomial inverse of $N$ enters.

Now $y=z^{-1}q$ projects to $\diag(I,E)$. Hence $\widehat y$
commutes with $Z$ even if the two words use some common indices.
For each root $x_{ij}(a)$ in $Z$ use
$[x_{ip}(a),x_{pj}(1)]$ with $p$ outside both words and all
displayed coordinates. The first factor is fixed under conjugation
by $\widehat y$ because its projection fixes the $i$-th basis
column, and the second because it fixes the $j$-th coordinate
functional. This is the rectangular rule with the spare index $p$.
Thus $w=t'y^{-1}$ projects to $\diag(J,I)$ and satisfies the claimed
equality.
\end{proof}

\begin{lemma}\label{lem:invariance}
For fixed normalizers \eqref{eq:relative} depends only on $g$.
The values add under composition with the same intermediate normalizer.
For two equal reductions the choice of a common normalizer is immaterial.
Self-characters are invariant under transport by polynomial presentation
isomorphisms of the above form and are additive on direct sums.
\end{lemma}
\begin{proof}
Changing a polynomial lift contributes a constant after reduction
by Proposition~\ref{prop:dynamicK}. Two normalizers of the same
matrix differ by a central
element, which cancels when the same change is made at both ends.
Multiplication of pairs gives additivity by centrality. To see
independence of the pair it is therefore enough to handle a self-pair
inducing identity at $N$. Then $L=I+NX$ over $R_0$ since each column
of $L-I$ belongs to $\im N$. The equality $J=I+XN$ follows by
injectivity. Lemma~\ref{lem:exacttransfer} gives lifts making the
comparison word itself identity.

For direct sums use a separate determinant coordinate for each
summand. Words whose projections are confined to disjoint blocks
commute. Indeed temporarily move the extra indices of one word
away from the other's block, fixing its own block. This preserves
its projection and thus changes it by a central element. Apply the
spare-index argument above. Central words themselves are unchanged
by any injection of indices. On their finite support the injection
is implemented by conjugation by signed elementary swaps, using
a fresh intermediate block to ensure positive signs on the images.
In particular, changing the names of summands has no effect.
Combine the two determinant coordinates into one by a
determinant-one diagonal supported on those coordinates, using
the same operation at both ends. It commutes with the lifts of
the main blocks. This proves additivity. Transport invariance follows
by composing with the transporting arrow and its inverse.
A simultaneous permutation with determinant minus one can always
be corrected by a sign on an unused identity summand.
\end{proof}

In the Lean namespace \textsf{PresentationArrow}, the theorem
\textsf{Arrow.iff\_columns} identifies equality of the induced
linear equivalences of cokernels with the column test.
The theorem \textsf{Arrow.unique} then gives one relative value
for all pairs inducing a given equivalence.

These steps are effective on given stationary data. To test equality of
column classes, invert the injective presentation over $\Q(t)$ and
check that the preimage of each difference lies in the integral
polynomial module. For arrows given on generators in both directions,
the two bases of relations above yield the pair directly. A polynomial
lift of an inverse, if needed, can also be found by solving for the
preimages of the finitely many generators by enumeration.

Here is a direct way to produce elementary words for polynomial
matrices of determinant one. First consider such a matrix $A$
over $\Z$. Suppose the columns outside $S$ are already columns
of the identity. Fix $a\in S$. We allow row additions with source
index in $S$, preserving the finished columns. For any matrix $B$
so obtained the entries $B_{ia}$ with $i\in S$ generate the unit
ideal. Indeed, row $a$ of $B^{-1}$ vanishes outside $S$, and its
product with column $a$ of $B$ is one.

Choose an attainable nonzero entry in this list of least absolute
value. It divides every entry of the current list, since otherwise
a row addition produces a nonzero remainder of smaller absolute
value. Thus it is a unit. If it lies in row $i\ne a$, add a multiple
of row $i$ to make $B_{aa}=1$. If it lies in row $a$ and another
index of $S$ is available, first create a unit there in the same
way. If $S=\{a\}$, expansion of the determinant gives $B_{aa}=1$.
Use row $a$ to clear its column at all other positions and delete
$a$ from $S$. Induction starting with all indices, followed by
reversal of the operations, gives the elementary word. A search
over possible words terminates by existence.

For a polynomial input, factor out the constant matrix by this
procedure. The remaining polynomial matrix $P$ has $P(0)=I$.
For a term $c t^a e_i e_j^\top$ with $a\ge2$ replace $P$ by
\[
 \begin{pmatrix}
  P-c t^a e_i e_j^\top&c t^{a-1} e_i\\
  -t e_j^\top&1
 \end{pmatrix}.
\]
Pivoting on the last entry recovers $P$ by polynomial shears. This
lowers the sum of $a-1$ over all nonzero monomials of positive degree
in the entries. Iterate to get $I-tN$ of determinant one. The
integral matrix $N$ is nilpotent by its characteristic polynomial.
The filtration by kernels of its powers is saturated in the free
abelian group, so integral bases of the kernels can be extended
successively. In the resulting basis $N$ is strictly upper triangular.
Correct a basis sign if necessary. The basis change and the unipotent
upper triangular matrix both have elementary factorizations, by
integral row reduction and triangular elimination, respectively.
Reversing the pivots gives the required stable polynomial words.
The Lean statements \textsf{IntegralReduction.integer} and
\textsf{IntegralReduction.polynomial} give the two factorizations.
For the latter it suffices to apply the degree reduction to the
product of the inverse constant matrix and the given matrix.

\subsection{Depth and the number of coordinates}\label{subsec:depth}

For $q\ge1$ let $\mathcal K_q(n)$ be the matrices in $\SL_n(R_0)$
congruent to $I$ modulo $t^q$. Let $\mathcal E_q(n)$ be the group
generated by the individual elementary shears $E_{ij}(t^q f)$ over
$R_0$, without taking normal closure. Reducing a polynomial Steinberg
lift of $V\in\mathcal K_q(n)$ and removing its constant class defines
a homomorphism
\[
 \partial_q:\mathcal K_q(n)\longrightarrow B_q .
\]
It is well defined since the reduction of any polynomial central
word is constant by Proposition~\ref{prop:dynamicK}. If both matrices of
\eqref{eq:pair} are in this congruence group and the same normalizer is
used, then
$\omega_q(g)=\partial_q(L)-\partial_q(J)$.

It helps to separate the removal of extra coordinates from the
subsequent change of depth. Write $E_n(D)$ for the group generated
by elementary shears with unrestricted parameters over a ring $D$.

\begin{lemma}[Paired words]\label{lem:paired}
Let $D$ be a commutative Noetherian ring of dimension at most two,
$n\ge4$ and $\varphi:D\to S$ a surjection with kernel $I$.
Suppose $A,B$ of order $n$ have stable Steinberg lifts $z,w$ over
$D$. The following conditions are equivalent.
\begin{enumerate}
\item $A$ and $B$ have elementary factorizations in order $n$
with the same sequence of positions and corresponding parameters
equal modulo $I$.
\item The images of $z,w$ agree in
$\St(S)/\im(K_2(D)\to K_2(S))$.
\end{enumerate}
\end{lemma}
\begin{proof}
Factorizations as in the first condition give lifts that agree
after reduction. Other lifts differ from these by elements of
$K_2(D)$. Conversely, the second condition lets us multiply $w$
by an element of $K_2(D)$ so that the two lifts now have equal
images in $\St(S)$. Use the double ring
\[
                  T=\{(a,b)\in D^2:a-b\in I\}.
\]
The pair of lifts comes from $\St(T)$. Indeed $zw^{-1}$ lies
in the normal closure of the roots with parameters in $I$.
Imposing the vanishing of these roots gives precisely the
Steinberg presentation over $S$, since the parameters can then
be reduced modulo $I$ in all the defining relations. Lift each
conjugator diagonally and each such root parameter $a$ by $(a,0)$.
This lifts $(zw^{-1},1)$. Multiply by the diagonal lift of $(w,w)$.

The ring $T$ is a finite module over the diagonal copy of $D$,
being isomorphic as a module to $D\oplus I$. It is Noetherian
of dimension at most two by integrality. Projecting the lifted
word to matrices thus gives a stably elementary pair $(A,B)$ over
$T$. Remove the extra identity coordinates by
Lemma~\ref{lem:stability} below. Project each remaining elementary
factor onto its two coordinates to obtain the first condition.
\end{proof}

\begin{lemma}\label{lem:depth}
Every element of $B_q$ occurs as $\partial_q(P)$ with
$P\in\mathcal K_q(2)$. For $n\ge4$ and $q=2k$,
\[
 V\in\mathcal K_{2k}(n),\quad \partial_{2k}(V)=0
       \quad\Longrightarrow\quad V\in\mathcal E_k(n).
\]
\end{lemma}
\begin{proof}
The Dennis--Stein words for the generating symbols above use just two
indices. Lift each parameter of such a word to a polynomial, including
any inverse of a unit in the quotient as an arbitrary polynomial
representative. Its polynomial product has determinant one and reduces
to identity. Products of these lifts prove the first assertion.

For the second assertion apply Lemma~\ref{lem:paired} to $V$ and
the identity matrix with kernel ideal $(t^{2k})$ in $R_0$. A constant
central word lifts to a polynomial central word, so the hypothesis
on $\partial_{2k}$ gives the required equality in the quotient.
Telescope the two factorizations, replacing corresponding letters
one at a time. Each change multiplies the product on the left by
a conjugate of a shear with parameter in $(t^{2k})$, using the
preceding letters as conjugator. Thus $V$ belongs to the normal
closure within $E_n(R_0)$ of the shears of depth $2k$.

We give a direct factorization of each such conjugate. It has the
form $I+t^{2k}b u v$, where $u$ is a column of the conjugator and $v$
a row of its inverse with $vu=0$. Choose the row $z$ with $zu=1$ from
that inverse. Then
\[
 v=\sum_{i,j}z_i v_j(u_i e_j^\top-u_j e_i^\top).
\]
Every summand kills $u$, so the corresponding rank-one additions
multiply without cross terms. For one summand write
$w=u_i e_j^\top-u_j e_i^\top$, $c=b z_i v_j$ and
$u'=u_i e_i+u_j e_j$, omitting $i=j$. Both $u'$ and $u-u'$ are
killed by $w$. The part $I+t^{2k}c(u-u')w$ splits into commuting
allowed shears by disjoint supports. For the other part choose
$a\notin\{i,j\}$. Then
\[
 I+t^{2k}c u'w
   =[I+t^k u'e_a^\top,\ I+t^k c e_a w].
\]
Each factor splits again into commuting allowed shears. This proves
membership in $\mathcal E_k(n)$ in the original size. For related
generation results see \cite[Lemma 2]{VZ}.
\end{proof}

The Lean proof of Lemma~\ref{lem:paired},
\textsf{Fibre.criterion}, uses an arbitrary surjective
homomorphism as above. In the polynomial case
\textsf{Boundary.boundary} is the homomorphism $\partial_q$,
\textsf{Boundary.onto} gives surjectivity in order two, and
\textsf{Boundary.depth} gives the factorization in the original
order. The declaration \textsf{Transfer.transfer} proves
Lemma~\ref{lem:exacttransfer} for any ring homomorphism.
For Lemma~\ref{lem:invariance}, \textsf{Boundary.invariant}
uses the constant-image calculation \textsf{Detection.constant}
proved in the same development. Section~\ref{subsec:dyncheck}
explains how the argument using periodic orbits avoids relying
on a separate computation of the order of $B_q$.

\subsection{Removing an identity coordinate}\label{subsec:stability}

The stability input in Lemma~\ref{lem:paired} also follows from
the Bass stable range bound and Vaserstein stability for $K_1$
\cite[Exercise I.1.5 and Remark III.1.2.5]{Weibel}. We give a
direct verification to specify why the assertion for order four
applies to the double ring without a regularity assumption.

\begin{lemma}\label{lem:stability}
For a commutative Noetherian ring $D$ of dimension at most two and
$n\ge4$, if $\diag(A,1)\in E_{n+1}(D)$ then $A\in E_n(D)$.
Here $E_n$ uses all elementary parameters. Repeated application
therefore removes all stable padding in this range.
\end{lemma}
\begin{proof}
We give the row reduction in detail. Call a row unimodular if its
entries generate the unit ideal. For any unimodular row $(a,t)$
with $a$ of length at least three one can choose a row $b$ so
$c=a+tb$ is unimodular. In fact choose each $a_i+tb_i$ to avoid
all minimal primes over the earlier choices not containing $t$.
There are finitely many and they are incomparable. For each of
them containing $a_i$, choose an element in all the other primes
but outside that one, by taking a product. The sum of these
elements works for $b_i$. Any prime not containing $t$ and
containing the entries chosen through step $i$ would lie at
the top of a chain of at least $i$ strict prime inclusions,
by induction through a minimal prime of the preceding ideal.
There is no such prime after three steps. A prime containing
$t$ and the new entries would contain all the original entries.
This proves the assertion, also for every quotient of $D$.

It follows that $E_n(D)$ is transitive on unimodular rows, by
shortening once as above, then making the last entry one and
clearing the others. Use signed swaps to choose its position.
The transpose statement holds for columns. In particular
$I+u v$ is elementary for a column $u$ and row $v$ with $vu=0$
if either is unimodular, by conjugating that vector to a
coordinate vector.

For a matrix $G\in\GL_{n+1}(D)$ with last row $(a,t)$ write
$U(d),V(b)$ for the upper column and lower row block shears.
Choose $b$ with $c=a+tb$ unimodular, then $d$ with $cd=1-t$.
The last row of
\[
           G V(b) H,\qquad H=U(d)V(-c)
\]
is $(0,1)$. Record the upper left block up to multiplication by
$E_n(D)$ on the right. No normality assertion is needed.

For a fixed $b$, changing $d$ to $d+v$ multiplies the recorded
block on the right by $I-vc$, with $cv=0$. For a fixed choice
of $b,d$, right multiplication of $G$ by $\diag(P,1)$ for
$P\in E_n(D)$ is compatible with the choices $bP,P^{-1}d$,
and then multiplies the block by $P$. This latter observation
allows a common change of the first $n$ coordinates when comparing
two choices, even before proving independence of $b$.

We give a common intermediate choice for $b,b'$.
First suppose $c=a+tb$ and $c'=a+tb'$ have a common right inverse
$u$ such that $(b'-b)u=0$. Use $d=(1-t)u$ for both reductions.
For an arbitrary row $(x,r)$ of $G$ put
\[
     y=x+rb,\qquad s=r+yd,\qquad z=y-sc .
\]
The recorded part of this row is $z$. With $\delta=b'-b$, the
second choice keeps $s$ unchanged and replaces $z$ by
\[
 z+(r-ts)\delta=z(I-d\delta).
\]
Here $zd=ts-r$. As $cu=1$ and $\delta u=0$, the last factor
is elementary by the unimodular column argument.

In general take columns $u,u'$ such that $cu=c'u'=1$ and
a row $v$ such that $vu=1$, $vu'=0$. To see that these choices
exist, first make $c'=e_n^\top$ by a common change of coordinates.
Use $u'=e_n$. Shorten $c$ to a unimodular row
$(c_i+c_n z_i)_{i<n}$ and take this as $v$ with a final zero
adjoined. For any right inverse $(u_i)_{i<n}$ of the shortened
row, take $u_n=\sum_{i<n}z_i u_i$. This gives the required
equalities. Undo the common change on the vectors.
Now put
\[
                b''=b'+\big((b-b')u\big)v.
\]
It agrees with $b$ on $u$ and with $b'$ on $u'$, so the
intermediate row $a+tb''$ is unimodular, with both right inverses.
Two applications of the previous calculation prove independence.

Finally each elementary right multiplication of $G$ preserves
the recorded class. We have dealt with the first $n$ coordinates.
For $V(q)$ replace $b$ by $b-q$. For $U(p)$ with $p$ supported
on coordinate $i$, choose $b_i=0$. Indeed start with any
$b$ and shorten $c_i$ into the other entries, making
$(c_j+z_j c_i)_{j\ne i}$ unimodular. Use $b_j+z_j b_i$ for
$j\ne i$ and zero for $i$. The new row with entry $a_i$ at $i$
generates the unit ideal, since adding the multiples $z_j a_i$
recovers the shortened entries. Then $bp=0$,
$P=I+p b$ is elementary, and
\[
 U(p)V(b)=V(b)\diag(P,1)U(p).
\]
The new last row before reduction is $(a,t+ap)$.
After the same $V(b)$ its first part is $cP$ and the new last
entry is $t+cp$. Thus $P^{-1}d-p$ is a valid new upper parameter,
and the normalized matrix is the old one times $\diag(P,1)$.
Starting from identity proves the recorded class is trivial on
$E_{n+1}(D)$. On $\diag(A,1)$ take $d=0$ and $b=e_1^\top$,
which records $A$.
\end{proof}

\subsection{Rotations and exchanges}

\begin{lemma}\label{lem:rotation}
At level $j\ge2$ a rotation on a single $d$-cycle with action $t$
on its scalar generator has character $-h_d$, with $h_1=0$ and
$h_d=0$ for $d>j$. In particular for $d=j$ it generates the kernel
of reduction to $B_{j-1}$. An exchange of two $d$-cycles with
aligned phases has character
\begin{equation}\label{eq:exchange}
  \sum_{\substack{l\ge1\\2^l d\le j}}2^{l-1}d\,h_{2^l d}.
\end{equation}
\end{lemma}
\begin{proof}
Eliminate the private interiors to present each cycle by $f=1-t^d$.
The polynomial eliminations use row and column shears, so preserve
the self-character by Lemma~\ref{lem:invariance}. One of the two
directions of rotation acts by $t$ on its generator by the incoming
relations. Put $s=t,\ a=t^{d-1}$ and take
\[
 L=\begin{pmatrix}s&f\\-1&a\end{pmatrix},\qquad
 J=\begin{pmatrix}s&1\\-f&a\end{pmatrix}.
\]
They satisfy $L\diag(f,1)=\diag(f,1)J$ and give the indicated action.
With $w=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$
they are $E_{12}(-s)w E_{12}(-a)$ and $E_{21}(a)w E_{21}(s)$.
For $d=j$ the normalizer may be identity. Cancelling the signed swaps
in \eqref{eq:relative} then leaves
\[
 x_{12}(-s)x_{21}(a)x_{12}(s)x_{21}(-a).
\]
Since $sa=0$ in $R_j$, this central word is
$\langle s,a\rangle=-h_j$ by cyclic rearrangement. This is the
rotation calculation needed for the stopping and lifting arguments.

For general $d$ use the normalizer $h_{13}(f)$ with the third index
as determinant coordinate. Its inverse scales the upper 12 root by
$f^{-1}$ and the lower 21 root by $f$. The relative word is
\[
 x_{12}(-s/f)\,h_{12}(f^{-1})\,
 x_{21}(a/f)\,x_{12}(s)\,x_{21}(-a).
\]
Indeed the conjugated signed swap becomes
$w_{12}(f^{-1})=h_{12}(f^{-1})w_{12}(1)$. This word gives the sign directly, without any choice of convention
for unit symbols. Put $U(z)=x_{12}(z)$, $V(z)=x_{21}(z)$,
$w_-=w_{12}(-1)$ and $r=f^{-1}$. In the Steinberg group conjugation
by $w_-$ sends $U(z)$ to $V(-z)$, sends $V(z)$ to $U(-z)$ and
sends $h_{12}(f)$ to $h_{12}(r)$. The last statement follows from
the two root formulas and
$w_{12}(r)=V(-f)U(r)V(-f)$.
Apply this conjugation to the inverse of the defining word for
$\langle a,s\rangle$. The result is
\[
 h_{12}(r)V(ar)U(s)V(-a)U(-sr).
\]
This is a cyclic rearrangement of the relative word. That word is
central, so both the cyclic rearrangement and the conjugation leave
its class unchanged. Thus the comparison is exactly
$-\langle a,s\rangle=-h_d$.

For the aligned exchange use the same eliminations on both cycles,
choose $H_1(f)H_2(f)$ as normalizer, and exchange the first two
coordinates with a determinant sign corrected away from them and the
dummy. Conjugation interchanges the two factors without changing their
parameters. The central difference is $\{f,f\}$ up to inversion, by
\eqref{eq:torus}. This is $\{f,-1\}=\langle-t^d,-1\rangle$,
also unchanged by inversion. For $z=t^d$, \eqref{eq:ds} gives
\[
  \langle-z,-1\rangle=\langle-z,-z\rangle
    =\langle z,z\rangle+\langle-z^2,-1\rangle .
\]
The first equality adds the zero symbol $\langle-z,1\rangle$.
The first term on the right is $d h_{2d}$ by \eqref{eq:highDS}.
Iteration gives \eqref{eq:exchange}.
\end{proof}

\section{Restriction to short periodic orbits}\label{sec:periodic}
\running{Short periodic orbits}

The normalizers in \eqref{eq:relative} at different presentations
require coordination. This section gives an intrinsic class and
relates it to the simpler common-normalizer value used in the positive
construction.

\subsection{Elimination with prescribed remaining vertices}

Work modulo $t^j$. Edges may temporarily have cost zero in a bipartite
graph, with no zero-cost cycles. Let $P$ be the adjacency with monomial
$t^d$ per edge of cost $d$. Designate some vertices as retained and the
rest as omitted. We use two separation conditions.
\begin{enumerate}
\item No nonempty closed path of cost at most $j$ visits an omitted
vertex.
\item No path of cost at most $j$ between retained vertices visits an
omitted vertex.
\end{enumerate}
A short path here includes the cost $j$ itself. This is important for
Steinberg lifts even though $t^j=0$ in the matrix ring.

When eliminating a vertex $p$ with diagonal pivot one in $I-P$, let
$o$ index the rest. The lifted elimination with a prescribed normalizer
of the smaller presentation is
\begin{equation}\label{eq:pivot}
 u(-P_{op})\,Z(I-P_{oo}-P_{op}P_{po})\,v(-P_{po}).
\end{equation}
The determinant coordinate stays in the middle, and the eliminated
slot is an identity slot in the middle. Each uneliminated entry of the
adjacency records paths whose internal vertices are already eliminated,
up to the truncation. In particular the omitted pivots are one in any
order and no correction between the remaining retained vertices
survives. Their determinant coordinate is the original one in $R_j$.

\begin{lemma}\label{lem:swap}
Under the separation conditions the normalizer obtained by eliminating
all omitted vertices and then using a specified normalizer on the
retained part is independent of the order of omitted pivots.
\end{lemma}
\begin{proof}
For two consecutive pivots $p,q$, let $a,b$ be the current adjacency
entries from $p$ to $q$ and back. The opposite root factors with
these parameters commute in $\St(R_j)$. Indeed either one is zero or
the sum of their minimum degrees is greater than $j$, by the closed
path condition. Here is a direct proof from the elementary relations.
For any $f,g$, the opposite roots at $t^m f,t^n g$ commute if
$m+n>j$. Induct on $n$, the case $n=0$ being immediate. For the
step $n=l+1$, take a spare coordinate $s$ and put
\[
 x=x_{pq}(t^m f),\quad y=x_{qp}(t^{l+1}g),\quad
 u=x_{qs}(t^l g),\quad v=x_{sp}(t),\quad w=x_{sq}(t^{m+1}f).
\]
Then $uv=yvu$ and $vx=wxv$. Since $m+l\ge j$, we have
$xu=ux$ and $wy=yw$. Induction gives $wu=uw$. Hence
\[
 wxyvu=wxuv=uwxv=uvx=yvux=yvxu=ywxvu=wyxvu.
\]
Cancelling proves the assertion. At $m+n=j$ the argument would
lose $xu=ux$, even though the product of the two original
parameters would still be zero.

To check the outside factors put $B=\{p,q\}$, $D=I-P_{BB}$,
and now let $o$ index the complement of $B$. In either order
\eqref{eq:pivot} twice gives the upper and lower outside factors with
parameters
\[
 -P_{oB}D^{-1},\qquad -D^{-1}P_{Bo}.
\]
Indeed one moves the internal roots of $B$ across the rectangular
factors by the ordinary matrix action. For instance for elimination of
$p$ first, the parameters on the two upper columns after collecting are
$-P_{op}-P_{oq}b$ and $-P_{oq}-P_{op}a$, since $ab=0$.
The lower rows give the transposed computation. The remaining Schur
complement is the same. The internal words are $x_{qp}(-b)x_{pq}(-a)$
and the reverse product, which agree as just proved. This uses no
interchange of opposite outside roots. Adjacent swaps suffice.
\end{proof}

\begin{lemma}[Bipartite restriction]\label{lem:bipartite}
Consider $X=RS\to SR=Y$, with cost zero from the first part to the
second and cost one back. Suppose the alternating graph and the two
unit-cost endpoint graphs have the separation conditions, for compatible
retained sets. Assume the retained two-step graphs are the restrictions
of the endpoint graphs. Choose the normalizers at the endpoints by
omitted-first elimination. Then the relative class of the step equals
the relative class of the retained step, with the chosen normalizers
on the retained parts.
\end{lemma}
\begin{proof}
The two eliminations of an entire parity give
\begin{align*}
 \begin{pmatrix}I&-R\\-tS&I\end{pmatrix}
 &=u(-R)\diag(I-tRS,I)v(-tS)\\
 &=v(-tS)\diag(I,I-tSR)u(-R).
\end{align*}
Their comparison is exactly \eqref{eq:relative} for
$L=v(tS)u(-R)$ and $J=u(-R)v(tS)$, using the two different main
coordinate sets in that formula. The induced map is $tS$ on columns.
All determinant coordinates can be the same. To detail the use of
different main coordinate sets, embed the first normalizer on the
first set and the second on the second set, fixing the omitted
identity slots. Changing which slots are used at either end amounts
to a permutation $P$ with a determinant sign corrected on a spare
slot and fixing the determinant coordinate. Take the new normalizer
by conjugation with its lift. The comparison for the relabeling
itself is then zero, with pair $(P,P)$, by cancellation in
\eqref{eq:relative}. Thus the formula in these coordinates agrees
with the one using a common first set after padding.

For clarity, if the lifted parity products above are $Z',Z''$,
then $(Z'')^{-1}Z'$ is conjugate by a rectangular root product to
$Z_Y^{-1}\widehat L Z_X\widehat J^{-1}$. They project to identity,
so the conjugation has no effect. This also shows why the outside
pivot factors below can be cancelled.

In each lifted product move the omitted pivots to the front in the
same order. Besides swaps in Lemma~\ref{lem:swap}, an omitted pivot
can cross a retained one of the initially eliminated parity. At
such a swap the retained one has no short loop through earlier
pivots. Such a loop would pass through an omitted vertex, or use
only vertices of a single parity, which is independent. The opposite
route costs still sum to more than $j$ whenever both entries are present,
because the closed path uses the omitted pivot. Thus the two-pivot
proof applies unchanged. The outside lifted factors now agree exactly.
The remaining alternating adjacency is the retained one, by the second
separation condition. More explicitly, after identical first pivots
the two words have the form $U Z_i V$ with identical outside
factors. Their ratio is conjugate to $Z_1^{-1}Z_0$ and is central,
so the outside factors drop out. Its two parity eliminations compare the retained
step. The relative central words therefore agree.
\end{proof}

\begin{cor}[Aligned restriction]\label{cor:aligned}
If the retained $R$ is a permutation, take a common normalizer in
the matched names. The comparison of the full lifts in
Lemma~\ref{lem:bipartite} is identity even before removing constants,
using the rectangular lifts there and the signed interchange below.
\end{cor}
\begin{proof}
On the retained coordinates write $R=I$ in these names. Put
$B=I-tS$, and write $U,V$ for upper and lower rectangular lifts.
Set
\[
 u=U(-I),\quad v=V(B-I),\quad b=V(I),\quad k=V(-B),
 \qquad W=ubu .
\]
The signed interchange $W$ takes the first basis to the second
with positive sign. If $Z$ is the first normalizer, use $WZW^{-1}$
as the second. On the two parts $H=WZ$ acts by
$(x,y)\mapsto(-y,Bx)$. In the Steinberg group,
\[
 H u^{-1} H^{-1}=k,\qquad H k H^{-1}=u^{-1}.
\]
Indeed split an elementary factor of $u^{-1}$ as a commutator
of a column and a row through a fresh index. Conjugation sends
the column $e_i$ on the first part to $Be_i$ on the second and the
row $e_i^\top$ on the second to $-e_i^\top$ on the first. This gives
the $i$th column factor of $k$. Likewise split the $i$th row factor
of $k$ using the column $e_i$ on the second part and the row
$-e_i^\top B$ on the first. They become $-e_i$ on the first and
$-e_i^\top$ on the second. These commutators use just the rectangular
rule with the fresh index, so introduce no central error.

Since $v^{-1}=kb=bk$, we obtain
\[
 v^{-1}uZ=k u^{-1}H=H u^{-1}k=WZW^{-1}u v^{-1}.
\]
Thus $uZv=v(WZW^{-1})u$. The equality of the two comparisons
in the preceding proof holds before removal of constants.
\end{proof}

\subsection{Long word presentations and the intrinsic class}

Let $X$ be a unit graph and write $X^{[l]}$ for the graph with vertices
all edge paths of length $l$, including $X^{[0]}=X$. Edges are paths of
length $l+1$ with prefix and suffix endpoints. Take all finite paths,
also when some states are transient. The successive presentations are
positive steps with $R$ the incidence to right extensions and $S$ the
map deleting the first edge. The inverse column map from a word to the
original graph sends its generator to its initial vertex. Call the
composed identification $C_X$.

At level $j\ge2$ take $l\ge3j+1$. In $X^{[l]}$ retain the words
on orbits of periods at most $j$. They form exactly the disjoint union
of the corresponding simple cycles, with one vertex per phase. Indeed two periodic sequences with periods $p,q$ agreeing on
$p+q$ consecutive symbols coincide globally. The first sequence is
invariant under translation by $q$ on $p$ consecutive positions and
therefore everywhere. The sequences now agree by $q$-periodicity.
On a path of length at most $j$ between retained words, their overlap
has length at least $2j$. The intervening words must lie on the same sequence.
Every closed path of such length is periodic by repetition. This proves
both separation conditions.

Denote the finite periodic system by $\calP_j$. Its graph is the
permutation graph on these cycles. Put
\[
 \calJ_j=\theta_j\big(\Aut(\calP_j)\big)\ \subseteq B_j,
\]
where the group consists of all permutations commuting with its time
permutation and acts on its named generators. Use zero for the empty
system. This finite subgroup is computable. The generators of the
permutation group are rotations of individual cycles and exchanges of
two cycles of equal length in a fixed phase alignment. The images of
these generators, by conjugation invariance and direct-sum additivity,
depend only on their types and lengths. Explicitly, under \eqref{eq:cyclic}, Lemma~\ref{lem:rotation}
gives generators
\[
 h_d\quad(b_d\ge1),\qquad
 \sum_{\substack{l\ge1\\2^l d\le j}}2^{l-1}d\,h_{2^l d}
                 \quad(b_d\ge2)
 \qquad (1\le d\le j).
\]
In particular to obtain the entire image it suffices to have
$\min(2,b_d)$ cycles of each length $d\le j$.

Equivalently, choose a base point on each orbit. For a commuting
permutation $\tau$, let $g_d$ be the sum modulo $d$ of the forward
shifts from the target base points of the images of the $d$-orbit
base points. Let $s_d\in\Z/2$ be the parity of the permutation of
these orbits. Empty systems contribute zero. On a permutation graph
a forward shift of the phase acts by $t$ on its generator, since
the incoming relation multiplies by $t$ along each edge. The
$h_d$ coefficient of $\theta_j(\tau)$ is therefore
\[
 -g_d+\frac d2\sum_{\substack{l\ge1\\2^l\mid d}} s_{d/2^l}
           \pmod d,\qquad 2\le d\le j,
\]
where the second term is zero for odd $d$. This follows on rotations
and exchanges and then by addition. In the convention of
\cite[Section 5]{KR} this is the negative of the sign-gyration
number of the finite permutation. Only the values on actual
permutations are used here.

For two graphs $X,Y$ with isomorphic stationary modules identify their
two finite systems by a specified commuting bijection $\pi$ from
the system of $X$ to that of $Y$. Use the time position at the start
of the word. This is the alignment of \eqref{eq:edgecode} in the
word recodings, since a right extension starts in the same position. Normalize each
word graph by eliminating the omitted vertices and finishing with a
common periodic normalizer using that identification. Transport $g$
to $g_l=C_Y^{-1}g C_X$ and define
\begin{equation}\label{eq:Omega}
 \delta_j(g,\pi)=\omega_j(g_l;Z_X,Z_Y)\in B_j,\qquad
 \Omega_j(g)=\delta_j(g,\pi)\pmod{\calJ_j}.
\end{equation}
The common periodic lift is arbitrary, since its central ambiguity
cancels. If the identification is changed by a permutation $\tau$,
the corresponding lift at one end is conjugated on the periodic
coordinates by a lift of $\tau$ with determinant sign corrected on a
spare identity slot. If $\pi$ is replaced by $\tau\pi$, the ratio of the new target
inner normalizer to the old one is central and equals
$\theta_j(\tau)$ after removal of constants by \eqref{eq:relative}.
The outside factors have no effect on that ratio. Thus
\begin{equation}\label{eq:delta}
 \delta_j(g,\tau\pi)=\delta_j(g,\pi)-\theta_j(\tau).
\end{equation}
This proves independence of alignment for $\Omega_j$. Coherent
choices give additivity of $\delta_j$ under composition of pairs and
of $\Omega_j$ under composition of the module maps alone.

\begin{lemma}\label{lem:necessary}
Both classes in \eqref{eq:Omega} are independent of $l\ge3j+1$.
For the action $(g,\pi)$ of any decorated word,
$\delta_j(g,\pi)=0$. Consequently $\Omega_j$ vanishes on realized
arrows. Both classes are preserved under transport along the respective
words at the two ends.
\end{lemma}
\begin{proof}
We first check the matrix products in both changes of presentation.
List each admissible word once, keeping parallel edges distinct.
Suppose two consecutive moves advance the initial position by
$a,b$ letters and use window lengths $n,m,n$, where
$m+a=n+b$ and $a+b<n$. The incidence moves below use
$(a,b)=(0,1)$ or $(1,0)$, and the half-edge moves use $(1,1)$.
For endpoint words $f,g$ the overlap condition is
$f_{a+b+k}=g_k$ for $0\le k<n-a-b$. It is necessary, and
forces the intervening word $u$ to be
\[
 u_k=\begin{cases}
 f_{a+k}&0\le k<b,\\
 g_{k-b}&b\le k<m.
 \end{cases}
\]
Indeed, the overlap gives $u_k=f_{a+k}$ throughout $0\le k<n-a$.
This verifies the transition across the join when $b>0$, and
the remaining transitions come from $g$. The initial letter
$f_a$ has the required parity in the alternating case.
Thus each product counts a permitted move once, with the sum
of the two costs, and a forbidden move zero times. The argument
also applies to empty lists.

For $l\to l+1$, the alternating incidence graph appends a letter at
cost zero and drops a first letter at cost one. On a path of cost
at most $j$ the two endpoint words overlap in at least $l-j$ symbols.
The same periodic separation holds in this graph, and the retained
two-step graphs are the periodic restrictions. The retained incidence
identifies phases. With the incidence alignment the retained $R$ identifies
corresponding phases and $tS$ is its inverse on columns. Thus
Corollary~\ref{cor:aligned} gives zero in $B_j$ itself, using a
common periodic normalizer in those names. Pre- and post-composing in \eqref{eq:relative} proves
independence of $l$.

For a positive step $X=RS\to SR=Y$, label the edges at each endpoint
by the corresponding ordered pairs of half-edges, in any bijection.
Use words of length $2l$ in the alternating graph, with one-symbol
transitions. Its two-step graphs are $X^{[l]},Y^{[l]}$, because the
two appended half-edges specify the unique middle word. This new
bipartite step is exactly the transported column map. For an $X$-word
the predecessors of the opposite parity are specified by one preceding
$S$-edge, so applying initial-vertex incidence to its image gives
$tS$ times its original initial vertex. This also accounts for all
parallel choices.

Protect the words on alternating cycles of periods at most $2j$. A
path of cost at most $j$ has at most $2j+1$ steps, leaving overlap
at least $2l-2j-1\ge4j$, enough by the same $p+q$ argument. Hence both separation conditions hold, and
the retained step acts by a bijection of the short cycles with their
phases. More explicitly its restricted $R$ is a permutation, whose
inverse on the stationary module is $tS$. The matched phase of
each retained $X$-word is the next half-step in the alternating
sequence, precisely its image under \eqref{eq:edgecode}. In names
identified by this $\pi$ the retained arrow is identity on
generators. Hence the comparison in $B_j$ is zero by
Corollary~\ref{cor:aligned}. This holds for every choice of edge
labels, used consistently in the alternating graph and in $\pi$.
Time powers are covered by the shift steps and inverses.
For the transport assertion, let $(a,\alpha)$ and $(b,\beta)$
be decorated arrows into the source and out of the target of
$(g,\pi)$. Additivity gives
\[
 \delta_j(bga,\beta\pi\alpha)
 =\delta_j(b,\beta)+\delta_j(g,\pi)+\delta_j(a,\alpha)
 =\delta_j(g,\pi).
\]
For the quotient class, the groups on the two targets are identified
by the identity on $B_j$, since the periodic subgroups agree.
The same addition then gives $\Omega_j(bga)=\Omega_j(g)$.
In Lean, \texttt{Conjugacy.delta\_transport} and
\texttt{Conjugacy.omega\_transport} take the decorated maps on the
two-sided paths, with the latter statement displaying the quotient
identification explicitly.
\end{proof}

\begin{prop}[Finite stopping level]\label{prop:stopping}
For $j\ge2$ reduction carries $\calJ_{j+1}$ onto $\calJ_j$ and
$\Omega_{j+1}$ to $\Omega_j$. If there is an orbit of length $j+1$,
the induced quotient map $B_{j+1}/\calJ_{j+1}\to B_j/\calJ_j$
is an isomorphism. In particular vanishing at the level $m$ of
Theorem~\ref{th:mixing} implies vanishing at all larger levels.
\end{prop}
\begin{proof}
Take the same long word length for both calculations. On reducing,
eliminate the vertices off the orbits through length $j+1$ first,
then the cycles of length $j+1$. This is a valid omitted-first order at
level $j$ by Lemma~\ref{lem:swap}. The added eliminations are in the
common periodic system and its final normalizer can be changed in common
at both endpoints. In the periodic permutation group, every old
permutation extends by identity. A permutation supported on the new
cycles has zero character after reduction. Indeed on those cycles alone
at level $j$ all vertices may be eliminated, and the order-independent
lift is invariant under relabeling. Direct-sum additivity now proves the
statement about $\calJ$. The quotient assertion follows from
Lemmas~\ref{lem:kernel} and \ref{lem:rotation}.
\end{proof}

\subsection{Comparing two weighted presentations}\label{subsec:matchedclass}

For a weighted graph define $\Omega_j$ by private unit subdivision,
using the generator identification of Section~\ref{sec:positive}.
Positive changes of weighted graph preserve it by
Lemma~\ref{lem:necessary}. The following comparison is needed to compute
with equal low terms, without an unknown offset at either endpoint.

\begin{lemma}\label{lem:matched}
Suppose two weighted graphs on the same vertices agree in all edges of
length less than $K$, including multiplicities. Let $N_i=I-P_i$ have the
same determinant and let $g$ be a stationary isomorphism between them.
For $2\le j<K$, the value $\omega_j(g)$ with a common normalizer maps to
$\Omega_j(g)$ in $B_j/\calJ_j$. More precisely it equals
$\delta_j(g,\pi)$ for the bijection $\pi$ identifying the common
short edges, including the same time positions in their subdivisions.
\end{lemma}
\begin{proof}
In each subdivision retain all original vertices and all private
interiors of the common edges of length less than $K$. Both separation
conditions hold, since every visit to an omitted interior on a closed
path or between retained vertices entails traversing a whole private
chain of length at least $K$. To induce normalizers from the common
weighted lift, eliminate all long-edge interiors first, then use the
same elimination of short interiors in the two retained graphs. These
normalizers give zero comparison from the weighted to the subdivided
presentation. Indeed \eqref{eq:pivot} on each private vertex is an
exact polynomial factorization with row and column shears and pivot
one. Using its indicated lift in \eqref{eq:relative} cancels these
shears. On generators this is the private-interior identification.
Thus the original relative value is preserved up to this point.

Pass from each subdivision to successively longer word graphs, starting
at length zero. At each stage retain precisely the finite paths contained
in the common retained graph, regardless of whether they extend there
to bi-infinite paths. In a word path joining two retained words via an
omitted interior, the underlying path must use the whole private chain.
In particular the initial coordinate must advance past its last
interior to get a completely retained final word. Since the first word
was fully retained, this costs at least $K$. This argument also holds
in the alternating incidence graph, where one appends at cost zero and
drops at cost one. A closed path can be repeated periodically. If it
visits an omitted interior, that same interior cannot recur in the
underlying periodic path in fewer than $K$ steps, by privacy of the
chain. 

At length $n$ record all $n+1$ successive vertices and the $n$
named edges. An incidence edge of cost zero appends a unit edge.
The edge of cost one drops the first unit edge. Thus the two-step
matrix on paths of length $n$ counts paths of length $n+1$ with
specified prefix and suffix. For $n=0$ it counts the individual
edges between two vertices. In the other order there is just the
test that the suffix of the first path equals the prefix of the
second. Both products restrict to the retained paths. For the
first product the prefix and suffix together contain every
vertex, and in a private chain of length at least $K$ every unit edge
has at least one interior endpoint. For the other product the
intermediate path is a subpath of a retained one. The two
separation conditions and Lemma~\ref{lem:bipartite} therefore apply.

At all stages use identical normalizers on the retained word graphs and
extend by omitted-first elimination. The cost of changing word length is
then identical at the two endpoints by the restriction lemma and cancels
in \eqref{eq:relative}. At the final long word length all words on orbits
through period $j$ are retained. Eliminate first the omitted words, then
the retained words outside those orbits and finish with the common
periodic normalizer. This is allowed for both comparisons by the
separation at long word length. Every point of least period at most $j$ uses only common
edges, and in the final identical periodic part the initial-coordinate
incidences induce precisely $\pi$. The resulting relative value gives
\eqref{eq:Omega}, including its unquotiented form, as claimed.
\end{proof}

We will apply this lemma at the fixed stopping level $m<K$. For the
rest of the lifting argument we can work entirely with common
normalizers. In particular no comparison lemma at $j=K$ is required.
At that level an omitted edge of length $K$ could give a periodic
contribution.

The restriction argument in Lean checks the pivot
and bipartite arguments, including the aligned case, directly from
the Steinberg relations. It also constructs the stable presentation
over $R_j$. The two word comparisons use lists of admissible words
and local overlap rules. The private-chain argument allows length
zero for the initial paths. The theorem \textsf{Truncation.vanish}
checks reduction of the character on disappearing cycles with any
choice of the original normalizer. The formal comparison with the direct
limit uses the labelled companions of Lemma~\ref{lem:endpoint}.
Here is how the names on private chains are recovered from that
calculation. At time $a$ along an edge from $i$ of length $d$, with
$0\le a<d$, use the companion site $(i,-a)$. Put the parallel
edge number on the final step back to height zero. When the target
copy is specified, each incoming companion arrow has a unique lift.
Indeed, at an interior vertex the previous step is forced, and at
an original vertex the source site and the number specify the edge.

Identify the copies successively at depths $1,2,\ldots$. At each
depth the incoming columns of the copies agree, since the preceding
depth has already been identified. An empty group of copies gives
a site with zero outgoing row. This is an elementary factorization
at each step. The factor recording the group of each copy pulls
the vertex marks back without a time change. The other factor
partitions the incoming names by source copy. Positive-height
source rows can be restored in ascending order without changing a
periodic signal. Reading back from each return to height zero
recovers both endpoints, the length, the parallel number and every
intermediate position. Such a return occurs within one period since
the depth otherwise increases strictly. In Lean,
\textsf{ShortEdges.PrivateGraph.common} proves uniqueness of this
matching and the two value formulas using
\textsf{Locality.single\_height} and \textsf{Locality.quotient}.

\section{Matching the return at one vertex}\label{sec:markers}
\running{Matched return series}

Fix two primitive matrices with an ordered stationary isomorphism and
Perron value $\lambda>1$. We may change their presentations by positive
words, transporting the isomorphism. The objective of this section is
a common scalar first-return series, with enough short orbits outside
the scalar part. All graph choices below are finite.

\subsection{Parallel edges and a marker detector}

\begin{lemma}\label{lem:parallel}
Every primitive graph of Perron value greater than one has a primitive
positive presentation containing three parallel edges.
\end{lemma}
\begin{proof}
Choose two distinct closed edge words of the same length $d$ at one
vertex with $2^{1/d}<\lambda$. Primitive convergence allows this.
The bi-infinite concatenations of these two words and their translates
have at most $d\,2^{\lceil w/d\rceil+1}$ words of length $w$. Take $w$
large enough that a length-$w$ word $z$ of the original graph is absent
from these concatenations. The length-$w$ word graph is primitive.
Outside $z$ it contains arbitrarily many paths of a common length with
fixed initial and terminal vertices. To see this, use freely chosen
blocks between two fixed long strings of the first block, all inside
the concatenation system. The starting and ending windows are fixed and
the words distinguish the paths. Join $z$ to the initial vertex and the
terminal vertex back to $z$, using the last departure and first visit to
avoid intermediate $z$. This gives at least three first-return paths
of a single length $l$ at $z$.

From $z$, route every edge to a different vertex of length below $l$
through its target in increasing degree. This is the finite expansion
of paths starting at $z$ stopped at their next return or at length $l$.
Each of the three paths becomes a loop edge of length $l$.
After subdivision amalgamate their last interior vertices, then the
preceding ones, up to their first interiors. Each amalgamation is the
inverse of an in-split since the outgoing rows agree. The first step
now has three parallel edges. If $l=1$ they were already present.

For an elementary equivalence the recurrent components are in bijection
by the bipartite graph. Indeed a bipartite recurrent component of period
$2p$ gives, on squaring, one recurrent component of period $p$ on each
side, by its cyclic decomposition. All recurrent components of either
square arise this way. Thus here there remains a single recurrent
component of period one containing the constructed loops. All other
vertices disappear by successive source and sink deletions. A vertex
surviving these deletions lies between two cycles and so is in that
single recurrent component. This proves the assertion.
\end{proof}

Write $A,B$ for the resulting two primitive presentations. Choose one
edge $e$ from a triple in the first, ending at $a$, and one $e'$ in
the second, starting at $b$. Deleting the selected edge on either side
leaves a primitive graph of value greater than one, since the support
is unchanged and parallel choices remain on a closed walk.
Choose a strictly positive integral matrix $R$ with $AR=RB$, using a
common later representative of the inverse isomorphism on columns as
in Section~\ref{sec:positive}.

Fix the stopping level $m$ of Theorem~\ref{th:mixing}.
Choose a sufficiently large integer $m_0>m$. In $A$ select $R_{ib}$ distinct
length-$m_0$ words from each $i$ ending with $e$ and having no other $e$.
In $B$ select $R_{aj}$ such words to each $j$ starting with $e'$ and
having no other $e'$. The edge-deleted graphs give enough choices, with
at least one unused choice of each type. Take $m_0$ so large that both
edge-deleted graphs have at least two orbits of every least period
$d\ge m_0$. In either family no two occurrences can overlap at positive
distance less than $m_0$. A proper suffix cannot equal a proper prefix
because of the position of the selected edge.

In the first system use the following detector. After a step record
the current vertex and the longest suffix that is a proper prefix of
a selected word, except that a completed word yields a single state
$*$ at $a$. A step $e$ never leaves a nonempty proper prefix as suffix.
Thus $*$ has the same outgoing rule as the empty suffix at $a$.
The rule is deterministic since every possible matching suffix before
the next letter is a suffix of the longest one. Retain exactly states
and edges occurring on bi-infinite paths. Every original continuation
is possible from a retained state and the state after $m_0$ steps is
determined by the labels just read. Here we may speak of the empty state at a vertex even if some
other suffix is forced there on every past. Only the states actually
occurring are used in the graph, and at $a$ an unused word ending
in $e$ supplies an actual empty state. The detector presentation is
positively equivalent to the original. Refine both graphs by the last
$j$ original labels for $j=1,\ldots,m_0$, using in-splits. The incoming
label and the previous refinement of its source give the required
partition. In the final refinement the state above a word is unique,
and every allowed next label gives exactly one edge. Thus both final
graphs are the same past-word presentation. For $B$ do this on its
reversal, then transpose the positive equivalences back. Its $*$ records
the beginning of a selected word.

These presentations are primitive, since they are essential and their
word refinements are primitive. On deleting $*$ their complementary
graphs are also primitive. In the first graph, from any nonspecial state
follow a path avoiding $e$ and then an unused length-$m_0$ choice
ending in $e$. The final state is the empty suffix at $a$ and the trip
can have any sufficiently large length. There is no completion since
the only possible one is on the unused last word. Conversely a
nonspecial state can be reached from that empty state without a
completion. In a past realizing it, if a most recent $e$ occurs, the
subsequent segment avoids $e$ and the state just after that $e$ had
the empty outgoing rule. If the past has no $e$, follow its last
$m_0$ edges after reaching their beginning along an $e$-free path.
Every path used can be continued without $e$. The reverse construction
proves the other assertion.

\begin{lemma}\label{lem:matchedmarker}
The two first-return series $f$ at $*$ are equal. Their two complementary
graphs have a common Perron value $1<\nu<\lambda$, and each contains
all $b_d$ orbits of least period $d$ for $d\le m$ and at least
$\min(2,b_d)$ for every larger $d$, where $b_d$ is the ambient
orbit count.
\end{lemma}
\begin{proof}
There is no positive return of length less than $m_0$. At length
$m_0+j$, $j\ge0$, the numbers of all paths back to $*$ on the two
sides are respectively
\[
 e_a^\top A^j R e_b,\qquad e_a^\top R B^j e_b .
\]
For the first detector take an arbitrary initial path of length $j$
and a selected final word. The state immediately following the last
$e$ is determined by that word, and all updates are unique. Reverse
this argument for the second graph. Equality follows from $AR=RB$.
Including the empty path, the common series is $(1-f)^{-1}$ by
decomposition at visits to $*$.

For either complementary adjacency $E$, Schur elimination gives
\[
 \chi(t)=(1-f(t))\det(I-tE),\qquad
 f(t)=t c_1+t^2 U(I-tE)^{-1}V ,
\]
where $U,V$ are its nonzero interface row and column and $\chi$ is
the common ambient determinant. Thus the two complements have equal
nonzero spectra. Their value is less than $\lambda$ by strict Perron
comparison with the ambient primitive graph and greater than one by
the embedded edge-deleted graph. The orbit claim holds below $m_0$
by nonoverlap and at and above $m_0$ by the edge-deleted subsystems.
In particular $f_j\sim c_0\nu^j$ with $c_0>0$ by primitive convergence,
and $f(1/\lambda)=1$.
\end{proof}

\subsection{A small list of protected cycles}

Let $K$ tend to infinity through powers of two. In each fixed complement
we will keep all $b_d$ cycles for $d\le m$, and one cycle for each
$m<d\le K$, as disjoint induced cycles in a word presentation with only polynomially many
vertices. We call these the protected cycles.

\begin{lemma}\label{lem:sparse}
This can be done with word length $w=O(\log K)$.
\end{lemma}
\begin{proof}
Fix $p>0$ so that every entry of the $p$th power of the
complementary adjacency is at least two. The same is true at
all later powers by incoming edges. Fix two different length-$p$
loops at a common vertex, to be used as binary choices. Let
$B=\sum_{d\le m}d b_d$ be the number of phases required through $m$.
For $K\ge m$ take
\[
 k=m+B+3+3\bigl(1+\lfloor\log_2(K+1)\rfloor\bigr),\qquad
 v=(k+3)p,\qquad w=4v+1.
\]
Then $2^k$ exceeds both $B+K^2$ and $K^2+K(B+K^2)$.

First select every orbit through $m$, then one orbit for each
remaining $d\le K$ in increasing order. At $d<2v$ any such
choice works. The required orbits exist by
Lemma~\ref{lem:matchedmarker}. Two phases of periods at most $2v$
agreeing in their first $4v$ letters coincide by the overlap
argument of Section~\ref{sec:periodic}.

For $d\ge2v$ put $b=\lfloor d/p\rfloor-1$. Make a closed word
from $b$ independent binary choices followed by one fixed loop
of length $d-bp\in[p,2p)$. Index its letters from $0$ to $d-1$.
Every circular interval of $2v$ letters contains a nonwrapping
interval $[L,L+v)$, and this contains $k$ complete binary slots.
Indeed one can begin with slot $\lfloor L/p\rfloor+1$, numbering
the slots from zero. The margin of $3p$ covers the possible
initial loss and the fixed final loop.

Exclude a prescribed match of $2v$ letters at one address to
an earlier selected phase, or equality of the $2v$ letters at
two distinct addresses in the new word. Either event fixes $k$
bits once the others are known. For the first event use the
interval just described. For the second, order the addresses
so the second lies a forward distance $u$, $1\le u\le d/2$,
from the first. Use the interval in the second window. Its
letter at $i$ must copy the letter at $i-u\bmod d$. This is
an earlier position or, in case of wraparound, it is at least
$L+v$ since $d-u\ge v$. Hence one recovers the interval in
increasing order even for overlapping windows. The two different
loops distinguish all the recovered bits.

There are at most $K^2+K(B+K^2)$ events and each excludes
at most $2^{b-k}$ choices. Some choice remains. It has least
period $d$ and contributes no collision with earlier phases.
Thus the first $w-1$ letters identify every selected phase.
In the length-$w$ word graph the only possible adjacency
between selected words is therefore the actual successor.
At least $2^k$ word vertices exist by freely choosing $k$ loops
and continuing to length $w$, so some vertex lies outside the
selected set. Finally $w=O(\log K)$, and the number of words
is at most the size of the fixed edge alphabet to the power $w$.
\end{proof}

\subsection{Changing the complement and taking a cut}

Here is the positive word operation for extending the complement
presentation one letter to the right. Write its internal graph
$E=RS$ with $R$ the right-extension incidence and $S$ the suffix
matrix. Suppose its entrance row from $*$ is $A_*$ and its exit
column is $B_*$, both polynomials. Split each complement vertex by
outgoing edges into the continuing classes of $R$ and one exit class,
using the latter for $B_*$. The continuing block is $tSR$ and the
edges from it to exit copies are $tS$. The entrance row to the
continuing classes is $A_*R$ and to the exit classes is $A_*$.
Route all exits from exit copies through their sources by column moves
and delete the resulting sinks. Thus $A_*,B_*$ change to $A_*R,tSB_*$
and the direct polynomial at $*$ gains $A_*B_*$. In particular $f$
is unchanged. Empty exit classes are allowed.

Iterate to obtain the word graph $E_w$. If a word has initial and
terminal vertices $i,j$ in $E$, the coefficient at length $l>w$ in the
entrance sequence of \eqref{eq:chart}, with $*$ as the single mark,
is $(UE^{l-1})_i$ there. The exit coefficient is
$(E^{l-w-1}V)_j$. These formulas follow by induction from the preceding
incidence transformations, or by appending and prepending the fixed
word. Take the cut
\[
 H=(\log_2 K)^5+1
\]
in \eqref{eq:cut}. Thus $(\log K)^4=o(H)$ and $H=o(K)$.
It is larger than $w+1$ for large $K$ and suffices
since the interface degrees before cutting are $1,w+1$ and the direct
degree is at most $w+1$.

For the rest of the construction the vertices of $E_w$ will be the
\emph{marks} and $*$ the \emph{central vertex}. Its loops have common polynomial
$c(t)=f_{<2H}(t)$, the truncation to degrees less than $2H$.
Write $d(t)=1-c(t)$. After this change of notation the entire
presentation and the return series on marks are
\begin{equation}\label{eq:star}
 N=\begin{pmatrix}I-Q&-A_*'\\ -B_*'&d\end{pmatrix},\qquad
 F=Q+\frac{A_*'B_*'}{d},\qquad
 Q=tE_w,\quad A_*'=t^H p,\quad B_*'=t^H q^\top .
\end{equation}
The determinant of $N$ is $\chi$. By primitive convergence the entries
of $p,q$ lie between $\nu^H K^{-C_3}$ and $\nu^H K^{C_3}$ for a
fixed $C_3$, since $w=O(\log K)$. The central loops subdivided with
private interiors form a primitive graph for all large $H$, since their
lengths include consecutive integers. The central vertex and its loops
will be the fixed graph for the cut argument in
Section~\ref{sec:realization}.

\section{Equal low terms and positive high terms}\label{sec:matching}
\running{Matching weighted presentations}

Drop the primes and stars on the boundary blocks of \eqref{eq:star},
writing $A$ for the column and $B$ for the row. Throughout this section
\[
 K=2k,\qquad H=(\log_2 K)^5+1,\qquad
 h=1/\lambda,\qquad r=1/\mu,\quad c(r)=1,\qquad
 \eps=(\nu/\lambda)^{2H}.
\]
The solution $r$ is positive and unique. We use $e^{o(H)}$ for positive
upper bounds whose logarithms divided by $H$ tend to zero, allowing
enlargement to at least one. The notation $e^{\pm o(H)}$ bounds both
a quantity and its reciprocal by such bounds, uniformly over the indices
in question. For a real power series define
\[
 \|a\|_r=\sum_{j\ge0}|a_j|r^j,\qquad
 \calA_r=\{a:\|a\|_r<\infty\}.
\]
Multiplying coefficient $a_j$ by $r^j$ identifies $\calA_r$
isometrically with $\ell^1(\N)$. Under this identification
multiplication is convolution, since $r^{i+j}=r^i r^j$. Summing
the absolute values in the convolution gives
$\|ab\|_r\le\|a\|_r\|b\|_r$, so $\calA_r$ is a Banach algebra.
On matrices take the maximum row sum of entry norms, with value
zero if there are no rows. This norm is submultiplicative. On
transposing a matrix with $n$ rows, each new row has $n$ terms
bounded by the original norm. A bound on all finite truncations
of all row sums is equivalent to the same bound in the matrix
norm, by passing to the increasing limit in each row. A bound at
$R>r$ also gives convergence of every entry on the open complex
disk of radius $R$, hence analyticity on a neighborhood of the
closed disk of radius $r$.

\begin{prop}[Paired normalization]\label{prop:normalize}
For every sufficiently large $K$ as above, positive words put the two
systems in the form
\begin{equation}\label{eq:normalized}
 N_i=\begin{pmatrix}I-Q_i&-A_i\\-B_i&d\end{pmatrix},\qquad
 M_i=I-F_i=I-Q_i-A_iB_i/d,\qquad i=0,1,
\end{equation}
with the following properties.
\begin{enumerate}
\item The number $n$ of marks is the same, tends to infinity and is
$e^{o(H)}$. The two full determinants are $\chi$. Each boundary
block $A_i,B_i$ has order at least $K$ in $t$. The marks generate
$\coker N_i$ and $A_i$ can be sent to the first coordinate vector by
elementary operations modulo $d$.
\item The low part $D=(F_i)_{<K}$ is the same nonnegative diagonal
polynomial matrix with $D(0)=0$. We have
$\|(I-D)^{-1}\|_r\le e^{o(H)}$.
\item There are real positive columns $x_i,y_i$ of entry sizes
$\sqrt\eps\, e^{\pm o(H)}$ and rational matrices $E_i$ analytic on a
neighborhood of the closed disk of radius $r$ such that
\begin{equation}\label{eq:tailform}
 F_i=D+E_i+x_i y_i^\top\, T,\qquad
 T=\frac{(\mu t)^K}{1-\mu t},\qquad
 E_i\equiv0\bmod t^K,\qquad \|E_i\|_r\le\eps e^{o(H)} .
\end{equation}
Every entry of $r^j\ct{j}F_i$ for $j\ge K$ is
$\eps e^{\pm o(H)}$. One has $x_i=\sqrt{\kappa} A_i(r)$ and
$y_i^\top=\sqrt{\kappa} B_i(r)$ with the same positive $\kappa$.
\item One can still permute equal-length protected cycles and
choose their phases independently at either end. This includes all
orbits through $m$ and an orbit of each length from $m+1$ through
$K$. The choices preserve the common low part, and all estimates
are uniform in them.
\end{enumerate}
\end{prop}

We give the proof in four steps. The simultaneous lower and upper
estimates in this proposition will allow small signed elementary
steps later.

\subsection{The common scalar denominator}

The fixed series $f$ is analytic for $|t|<1/\nu$. The only zero of
$1-f$ on $|t|\le h$ is simple at $h$, by $f(h)=1$, positivity and
the equality case of the triangle inequality using consecutive
return lengths. Choose $h<r_1<r_2<1/\nu$ with no other zero through
$r_2$. Uniform convergence of the truncations and the argument
principle give just one zero of $d$ there, simple and real at $r$.
By the bound $f_j=O(\nu^j)$ and a derivative lower bound at $h$,
\[
 0<r-h=O(\eps),\qquad
 \frac1d=\frac{\kappa}{1-\mu t}+L(t),\qquad
 \kappa=\frac1{r c'(r)} .
\]
Both $\kappa$ and its inverse stay bounded. The analytic remainder is
uniformly bounded on $|t|\le r_2$ by removing the pole and using the
maximum principle on that circle. Thus $\|L\|_{r_1}$ is uniformly
bounded. In particular for some fixed $j_0$ all coefficients of $1/d$
in degrees $j\ge j_0$ lie between two fixed positive multiples of
$\mu^j$. The radii $r$ lie in a compact subinterval of $(0,1)$,
and $r\nu$ stays bounded away from one.

\subsection{Boundary preparation and protected high counts}

In each graph choose a mark off the designated cycles. Out-split it
into three copies, dividing its edges into the center into three
nearly equal groups, two of whose counts differ by one. This is possible
for all large counts by adjusting the third count by at most a constant.
Put all ordinary internal outgoing edges in one class. In-split one
of the copies in the same fashion, using its incoming edges from the
center and assigning the other incoming edges to one class. Outgoing
edges of this copy are duplicated. Both the column $A$ and the row $B$
now have a pair of entries differing by $t^H$. All entries retain
the form $t^H$ times $\nu^H e^{\pm o(H)}$. No protected cycle is
altered. The internal mark graph is now written $tT_0$. Its
length-$j$ path counts are bounded by $K^{C_0}\nu^j$ for fixed $C_0$.
Indeed the preliminary splits cost at most a constant number of
endpoint choices, and a path on the word graph records $w+j$
original edges.

Since $t$ is a unit modulo $d$, the row $B$ generates the unit ideal
together with $d$. By the last row of $N$, any column is therefore
congruent to one supported on the marks modulo $\im N$. Also $A$ can
be sent to $e_1$ modulo $d$ by elementary operations. Subtraction
exhibits a unit, a signed swap puts it first, clear the other entries
and scale by a reciprocal pair, which is elementary. These quotient
operations lift parameter by parameter to elementary polynomial
operations. These two properties persist in what follows. A mark row
route acts on $A$ by its elementary matrix and leaves $B$ fixed.
Out-splitting a mark divides its entry in $A$ into a sum and
duplicates its entry in $B$. Adding the pieces back into one slot
restores the old column there, after which one can reduce on the old
slots and clear the new ones. A route of an entrance through the center
changes $A$ by a multiple of $d$ and the dual route on an exit changes
$B$ by a multiple of $d$.

Route all entrances into the center of degree below $K$ through that
vertex in increasing degree. Routing an occurrence $a$ replaces it in
$A$ by $ac$ and adds $aB$ in the direct block in its row. Thus $F$
is unchanged, $A$ now has degrees in $[K,K+2H)$ and $B$ is unchanged.
All terms of $F$ below $K$ are direct. Designate as reserved at this
point all occurrences in $A$ and all direct occurrences of degree at
least $K$ in $Q$. Each nonempty batch in a fixed position and degree
has multiplicity at least $\nu^H e^{-o(H)}$, since it contains the
original entrance count of its row as a factor. In every degree
$j\ge K$ the reserved terms contribute the entire return coefficient,
using $B/d$ after each reserved entrance. By \eqref{eq:star} and the
scalar estimate their weighted contribution per entry is at least
$\eps e^{-o(H)}$, since $K-2H\to\infty$ and
$(r/h)^{2H}=1+o(1)$. Each entry of $A(r),B(r)$ is
$\sqrt\eps\,e^{\pm o(H)}$, as $c(r)=1$.

In every subsequent out-split distribute the reserved occurrences of
each type and degree as evenly as possible over the copies of its
source. Incoming edges are duplicated for every copy of their target.
No mark route selects an edge of degree at least $K$. Thus no reserved
term is ever subtracted. New high terms made by routes do not have to
be counted as reserved. The growth bounds in the next step justify all
the divisions and show that the total loss in these lower bounds is
only a factor $e^{o(H)}$.

\subsection{Doubling the matched range}

Equalize the numbers of marks by splitting an unprotected row as needed,
retaining all its ordinary unit edges in one class and using the reserved
rule. Identify the protected cycles in the two systems. At stage
$b=1,2,4,\ldots,K/2$ the common part below degree $b$ consists of the
designated cycles and loop polynomials at other single slots, with
empty slots permitted. At the first stage the designated unit edges
are already chosen, even though their degree is one. Apart from the
designated edges, all edges outside the old low loops have degree
at least $b$.

Out-split every mark into an old and an active copy. Give the old copy
its designated unit edge or its old loops below $b$, if any. Give the
remaining edges below $2b$ to the active copy. As always, each incoming
edge is duplicated, including for a loop. The old-to-old part below
$2b$ is just the fixed old graph, and no active row has degree below
$b$.

First route through their old targets all edges below $2b$ from active
to old slots, in increasing degree. New terms have larger degree.
Next route through their active targets all edges below $2b$ from old
to active slots, again in increasing degree. No new old-to-old term
below $2b$ can result, since it would use an active-to-old term now of
degree at least $2b$. These are finite operations. In particular a
batch of parallel edges with the same length can be routed in sequence,
as the target row stays fixed.

A closed path of length below $2b$ cannot travel between the two parts
of the mark list or between the marks and the center. The old subsystem
and the central loops have exactly the same contributions to the
least-period counts at the two ends. In the active part such a closed
path must be one self-edge, because all edge lengths there are at least
$b$. Each length-$j$ self-edge there gives one distinct orbit of least
period $j$ by the private subdivision convention. Thus \eqref{eq:counts}
and preservation of the total determinant imply equality of the
\emph{totals} of active diagonal coefficients on the two sides in every
degree $b\le j<2b$.

For each such degree separately match the two lists of diagonal counts
greedily. Each group matches the same positive number of occurrences at
a single slot on each side and exhausts at least one of the two remaining
counts. If the order at the start of this stage was $n_b$, there are at
most $2n_b$ groups per degree. Split each active slot into one copy for
each group that it supplies, and one residual copy. Put the indicated
self-edges into their respective group copies and every remaining short
edge into the residual copy. Incoming duplication leaves exactly the
designated diagonal count in each group copy, as exactly one copied
target is its own. Pair groups by construction and residual slots
arbitrarily. Every active off-diagonal edge below $2b$ can now be
routed through its target, with no new term below $2b$, since the
target has no degree below $b$. This establishes the induction, keeping
the original designated edges on their cycles.

In particular
\[
 n_{2b}\le(2+2b)n_b,\qquad
 n\le\exp(O((\log K)^2)).
\]
There is at least one residual copy per active slot, so the order tends
to infinity. Each of $O(\log K)$ rounds of splitting uses at most
$\exp(O((\log K)^2))$ copies per row. Including initial equalization,
the product of the dilution factors along any descent, even with a
factor two for rounding at each division, is at most
$\exp(O((\log K)^3))=e^{o(H)}$. More explicitly if $m\ge2a$ identical
occurrences are divided evenly into $a$ parts each receives at least
$m/(2a)$. The initial lower bound $\nu^H e^{-o(H)}$ exceeds the product
of the rounded dilution bounds along every descent. This proves
inductively that the divisions are possible with all reserved batches
still present. In particular all split classes can be used. By
duplication into target slots and the absence of subtraction, the
weighted lower bound for every return coefficient from $K$ on survives
with loss only $e^{o(H)}$. The same holds for the two boundary lower
bounds at $r$.

At the end, the common low terms on marks are the protected cycles and
the individual loop polynomials. One may now relabel the protected
cycles and phases at either endpoint. The same list of row operations
will work for all the resulting labelings.
On each cycle of length greater than one route from a chosen anchor
round the cycle by successive row concatenations up to a loop at that
anchor. For a cycle of length $K$ the resulting loop is a high term.
Route the remaining off-diagonal entries below $K$ in increasing
degree. No additional short cycle is possible, since the other
former phases have just a one-way low path to the anchor. The low
terms now form a common diagonal $D$. This last list of routes
depends only on the low terms, so can be taken identical on both
sides. No reserved occurrence was selected.

Each increasing-degree pass processes each ordered pair and degree
at most once. There are also at most $O(K^2)$ anchor steps. This
bounds the number of batches by $\exp(O((\log K)^2))$. In one batch the
maximum polynomial degree increases by at most $K$, since all selected
terms have degree below $K$ and the target row is fixed. Thus all
degrees are $\exp(o(H))$, independently of the integer multiplicities.

\subsection{Upper bounds by expansion of paths}

Return to the reference graph just after the initial three-way splits,
before increasing the center entrance delays. Its return matrix on
marks is
\[
 tT_0+Z,\qquad Z=t^{2H}p q^\top/d .
\]
For specified starting and ending current marks, expansion of any
finite weighted path between them into reference edges is injective
and preserves length. Indeed, in reversing a row route the expanded
path is uniquely parsed, since every occurrence of the selected edge
must start a concatenation and cannot follow itself. In reversing an
out-split the old outgoing edge determines the internal copy at every
visit, and the terminal copy is specified. These two facts compose over
all steps under consideration, including the expansion of entrances
and the optional common final row operations. Relabeling has no effect.
We use the expansion before the optional change of exit delays.

The weighted norm of $P_*=(I-tT_0)^{-1}$ is polynomially bounded in $K$
by the reference path estimate, since $r\nu<1$ uniformly. For any
degree bound $a_K=\exp(o(H))$, the truncated norm of $Z$ through that
degree is at most $\eps e^{o(H)}$ by the scalar estimate. The entire
sum of reference paths between marks using at least one central
excursion, truncated at the same degree, therefore has norm at most
$\eps e^{o(H)}$. Indeed it is the truncation of
\[
 P_* Z P_* +P_* Z P_* Z P_*+\cdots ,
\]
bounded by the geometric series with $Z$ truncated first. Reference
paths avoiding the center have total weighted norm from degree $K$
on at most $\exp(-c_2 K)$ for a fixed $c_2>0$. By injectivity this
bounds the total weighted contribution of all current paths in degrees
$K$ through $a_K$ by $\eps e^{o(H)}$, including all first returns.
The factor for summing over current terminal marks is at most
$n=e^{o(H)}$.

Split $D=D_0+D_1$ according as its edges expand without or with a
central excursion. Any path in $D_0$ expands injectively on specified
endpoints to a path in $T_0$, whence
$\|(I-D_0)^{-1}\|_r\le e^{o(H)}$. For $D_1$ the central excursion
estimate also applies in degrees below $K$ and gives
$\|D_1\|_r\le\eps e^{o(H)}$. The Neumann series proves the desired
bound on $(I-D)^{-1}$. In particular this rational inverse is
analytic in a neighborhood of the closed disk.

Take $a_K$ above the degrees of $Q$ and $AB$. Then
\begin{equation}\label{eq:AB}
 \|Q_{\ge K}\|_r+\|AB\|_r\le\eps e^{o(H)}.
\end{equation}
For $AB$ use that $A$ starts at $K$ and $1/d$ has nonnegative
coefficients with constant one. The lower bounds on individual entries
of $A(r)$ and $B(r)$ now imply the corresponding upper bounds by their
products. Increase the exit delays to at least $K$ by column routes
of exits through the center. This preserves $F,A(r),B(r)$, and adds
at most $K+2H$ to the degree bound. The high part of the new $Q$ is
bounded by $F$ through this larger degree, so \eqref{eq:AB} persists.
The change can be made just before the last common row operations
because it has no effect below $K$ and row routes on marks
commute with replacing $B$ while adding to $Q$ the corresponding
products with $A$. Explicitly the exit changes
give $B'=B-dZ_*$, $Q'=Q+AZ_*$ for a polynomial row $Z_*$, and a
mark row operation multiplies $A$ on the left by the same matrix that
acts on $I-Q$. Thus the pre-collapse stage in the proposition has
both boundary orders at least $K$.

Finally take $x=\sqrt\kappa A(r)$, $y^\top=\sqrt\kappa B(r)$. Besides
$Q_{\ge K}$ and $AB L(t)$, the remainder in \eqref{eq:tailform} is
\[
 \kappa\,\frac{A(t)B(t)-A(r)B(r)(\mu t)^K}{1-\mu t}.
\]
The numerator vanishes at $r$ and division gives a polynomial. For
a monomial of degree $a$ the corresponding geometric sum has weighted
norm at most $|a-K|$ times its weighted monomial size. Summing gives
the bound by \eqref{eq:AB} and the degree estimate. The remainder
starts in degree at least $K$ and is analytic on a neighborhood of
the closed disk. This proves the required upper bounds, and the
reserved lower bounds give the other direction. All the operations
preserved the full determinant. This proves
Proposition~\ref{prop:normalize}.

\paragraph{Recording the phases on single loops.}
There is a useful alternative to retaining a separate vertex at every
phase. We describe it to specify how the formal proof implements the
last assertion. It matches the low diagonal counts by splitting off
individual loops for the short orbits, leaving spare marks at which
the low diagonal is zero. If $D_i$ denotes the low polynomial at a
mark, a loop $D_i=t^a$ records all $a$ choices of phase. In fact, for
$a\le m$ the number of these marks is the number of least-period-$a$
points divided by $a$. This follows by subtracting proper-divisor
contributions from the traces, since the center has no such short
returns. For $m<a<K$ one retains at least one individual loop of
length $a$. At a spare mark one may also separate off a single
$t^K$ from the high part for this calculation. It will be counted
in the high part again for \eqref{eq:tailform}.

Here are the two elementary operations on each side for moving a
loop by $d$ places, $0<d<a$. Write $e=a-d$. With the loop first
and an empty mark second, use
\[
 P=\begin{pmatrix}1&-t^d\\ t^e&1-t^a\end{pmatrix},\qquad
 Q=\begin{pmatrix}1&t^d\\ -t^e&1-t^a\end{pmatrix}.
\]
Then $P\diag(1-t^a,1)Q=\diag(1,1-t^a)$. Indeed the two negative
shears first produce the two edges of lengths $d,e$, and the two
positive shears collapse the cycle onto the second mark.
The second column of $P^{-1}$ is $(t^d,1)^\top$. Since the empty
mark is zero in the reference module, the new generator, expressed in
the old names, is $t^d$ times the old one. Disjoint pairs give
independent delays. Exchange the two positions, then permute marks
with equal low polynomials. Two further empty marks suffice to
correct the parity of the permutation without changing the names.

For clarity, the quantitative check used with this implementation
can be expressed in the same scales as above. Put
\[
 a_0=\log_2 K,\qquad G=4^{a_0^4},\qquad
 R=r(1+G^{-2}),\qquad \eta=(\nu R)^{H-1}.
\]
All fixed powers of $G$ are $e^{o(H)}$ and
$\sqrt\eps\le\eta\le G\sqrt\eps$ for large $K$, by the estimate on
$r-h$ and $HG^{-2}\to0$. There are between $K$ and $G$ marks.
The paired splits in the formal construction include, for every
active loop, a spare whose entrance and exit counts are deliberately
smaller. More precisely, assign row and column exponents $u_i,v_i$
between $-50$ and $0$, both zero on loop marks and both $-50$ on
their assigned spares. After the reservation at $K$, write $C$ for the
remaining high part. The estimates used before moving the phases are
\[
\begin{split}
 \eta G^{u_i-7}&\le x_i\le\eta G^{u_i+15},\qquad
 \eta G^{v_j-7}\le y_j\le\eta G^{v_j+15},\\
 \eta^2G^{u_i+v_j-14}
 &\le r^b\ct{b}{C_{ij}}\le\eta^2G^{u_i+v_j+15}\quad (b\ge K),\\
 \|(1-t/r)C_{ij}\|_R&\le \eta^2G^{u_i+v_j+15}.
\end{split}
\]
Thus each negative shear uses only a small fraction of the
available entry, since $50>15+14$. After one row and one column
subtraction the offsets $7,15$ may be replaced by $9,17$.
The remaining additions and the permutation cost at most two
further powers in the upper bounds, using $R<1$. These inequalities
supply positivity at the intermediate cuts in
Lemma~\ref{lem:chart}. Restoring the reserved term costs at most
$R^K\le\eta^2G^{-300}$ in norm. For the resulting high part,
the weighted coefficients are between $\eta^2G^{-300}$ and
$\eta^2G^{20}$ and the regular remainder has row norm at most
$\eta^2G^{55}$ at $R$. In the latter estimate one divides the
pole-cleared difference by $1-t/r$ after cancelling its value at $r$,
using $2r/(R-r)\le G^3$. These bounds explain why a phase choice at
the last allowed length does not change the strict truncation
in \eqref{eq:tailform}.

A single factor controls the estimates in Proposition~\ref{prop:normalize}
for all the phase choices. With $H=a_0^5+1$ let $L=G^{300}$. Then
$\log L/H=300a_0^4\log(4)/(a_0^5+1)\to0$.
The entries of both leading vectors are between $\sqrt\eps/L$ and $L\sqrt\eps$.
The weighted coefficients at and above the cutoff are between
$\eps/L$ and $L\eps$. The regular remainder has row norm at most
$L\eps$ at $r$, and the low inverse has row norm at most $L$.
Indeed the stronger bounds hold at the larger radius for the two
norms, with $G^{55}\eta^2$ and $G^{200}$ respectively.

\section{Lifting a prescribed isomorphism on the marks}\label{sec:lift}
\running{Polynomial lifting}

Suppose that $\Omega_m(g)=0$ as in Theorem~\ref{th:mixing}.
In the prescribed case assume $\delta_m(g,\pi)=0$ for the given
bijection. Otherwise one can choose $\pi$ giving this equality.
Indeed start with any commuting bijection. Its value belongs to
$\calJ_m$ by the hypothesis on $\Omega_m$, so \eqref{eq:delta} gives
the required change. We prove sufficiency for this specified pair.

Choose $K=2k$ sufficiently large for the preceding constructions,
with $k>m$. Transport $g,\pi$ along the decorated words to the paired
presentations just before the last common row operations of
Proposition~\ref{prop:normalize}. Keep the names $g,\pi$ for the
transported pair. It still has $\delta_m(g,\pi)=0$ by
Lemma~\ref{lem:necessary}.

\subsection{Cancelling the full finite character}

The protected cycles through $m$ account for all the short points,
since every such orbit was protected and their number is invariant.
Each protected cycle still has exactly one designated unit edge
out of each of its phases to the next phase. Make a relabeling on the
target, permuting these cycles and phases so that $\pi$ becomes
the identity in the common names. This is an allowed decorated word,
using the incidence of the relabeling with the alignment of
Section~\ref{subsec:code}. It preserves the common low adjacency,
since those cycles are disjoint isolated blocks there. The remaining
protected cycles have length greater than $m$. We may freely rotate
these at the target without affecting $\pi$.

At every level $j\le K$ use a common normalizer of the two equal
reductions. By Lemma~\ref{lem:matched},
\[
 \omega_m(g)=\delta_m(g,\pi)=0 .
\]
For $m<j\le K$ suppose by induction that $\omega_{j-1}(g)=0$.
The reduction of a common normalizer is common, so
$\omega_j(g)$ is in the kernel of $B_j\to B_{j-1}$.
The protected $j$-cycle supplies a relabeling contributing the
generator $-h_j$ to this relative value.

To justify the last assertion, the left and right matrices of a
relabeling are the same permutation, with determinant sign corrected
on an unused identity slot. Although the high edges need not be
invariant, modulo $t^j$ the protected cycle and its complement are
separate blocks. For this comparison take separate determinant
coordinates and combine them as in Lemma~\ref{lem:invariance}.
The reduced comparison word is supported on the protected cycle with
its own spare and determinant coordinates. Thus its value is exactly
the character in Lemma~\ref{lem:rotation}. Use a suitable power to
make $\omega_j(g)=0$. This works even at $j=K$ since the protected
cycle is still a block of unit edges. The induction uses the
comparison of weighted and unit presentations only at the initial
level $m$.

Finally perform the common row operations. Their contributions to
\eqref{eq:relative} are equal at the two ends, since the matrix
words for the row operations and normalizers on the two common
reductions can be chosen identical. Thus, in the final presentations
\eqref{eq:normalized},
\begin{equation}\label{eq:zeroomega}
 \omega_K(g)=0 .
\end{equation}
For the cycles through $m$ use the same anchor on both sides, and
the time-aligned concatenations of Lemma~\ref{lem:routes}. In
particular choose the labels of their resulting loops at the anchors
identically. The transported $\pi$ is still the identity on the
corresponding subdivided loops. All points of least period at most
$m$ now run on these direct loops, since the central graph has
no cycle of length below $m_0>m$ and the protected shorter orbits
already account for all of them.

\paragraph{Keeping track of the phases.}
Here is an equivalent way to make the alignment, useful in the
formal proof. Choose a point $x_i$ at the anchor of each marked orbit
$i$, and write $T$ for the shift. For an equivariant permutation $F$
on the short points record a permutation $\sigma$ of the marks and
a delay $a_i$ by
\[
 T^{a_i}F(x_i)=x_{\sigma(i)},\qquad
 0\le a_i<\operatorname{per}(x_i).
\]
The target relabeling uses $\sigma^{-1}$ on indices. If a second
permutation has records $(\tau,b)$, then applying it after $F$ gives
$(\tau\sigma,a_i+b_{\sigma(i)})$, with each delay reduced modulo the
period. This follows by commuting the second permutation with
$T^{a_i}$. Changing the anchor on each orbit changes the delays
by differences whose sum at each period is zero. A swap of equal
length orbits contributes the exchange class, which is its own
negative. A delay $a_i$ contributes the negative of the phase
advance on that orbit. Since swaps and single-orbit rotations generate
all the records, the correction has class $-\theta_m(F)$. One can
therefore first realize the stationary action with some short-point
map $\pi_0$ and then apply the zero-class construction to the
identity stationary action and $\pi\pi_0^{-1}$. Indeed, additivity
and \eqref{eq:delta} give $\theta_m(\pi\pi_0^{-1})=0$.
The longer protected cycles supply all remaining corrections without
moving any short point.

\subsection{Redundant generating lists}

\begin{lemma}\label{lem:lists}
Let $D$ be an $R_0$-module whose underlying abelian group is torsion
free of finite rational rank $a$. A finite list of elements of $D$
can be reduced by elementary changes to have support in any specified
$a$ slots, if there are that many slots. Changes can be confined to
a chosen sublist. Any two generating lists over $R_0$ of the same
length at least $2a$ are related by elementary changes. Also
$|D/bD|\le b^a$ for every integer $b>0$.
\end{lemma}
\begin{proof}
In any $a+1$ slots there is a nonzero integral relation
$\sum c_i v_i=0$, by rational dependence and clearing denominators.
If $|c_i|\ge|c_j|>0$ at distinct slots, replace $v_j$ by
$v_j+\sigma v_i$ and $c_i$ by $c_i-\sigma c_j$, choosing
$\sigma\in\{1,-1\}$ to decrease $|c_i|$. This preserves the
relation and $c_j$, and strictly decreases $\sum |c_i|$. Thus
one reaches a relation on a single slot, whose entry must be zero
by torsion freeness. To clear a prescribed slot among these $a+1$,
move its value if needed by adding it into the empty slot and then
subtracting the copy. Repeat for each unwanted slot, always using
only that slot and the $a$ intended ones.

For transitivity choose two disjoint sets of $a$ slots. Reduce each
list into its own set. Starting with the first list, write the
second into its empty slots by polynomial linear combinations,
then clear the first set of slots using the second list.
Undo the reductions as necessary. This also covers rank zero.

Finally any finite subset of $D/bD$ has lifts whose additive
span is generated by at most $a$ elements, by the first reduction
using only integer operations. Its image has size at most $b^a$,
giving the last assertion.
\end{proof}

\subsection{A triangular polynomial pair}

For brevity write $H_i=I-Q_i$ and $\calD_i=\coker N_i$ in
\eqref{eq:normalized}. Its rational rank $a$ is fixed by the original
systems and independent of $K$.

\begin{prop}\label{prop:poly}
For sufficiently large $n$, \eqref{eq:zeroomega} gives two matrices
$U,W\in\mathcal E_k(n)$ congruent to $I$ modulo $t^K$ with
\[
 U M_0=M_1 W .
\]
The full polynomial pair satisfying $L N_0=N_1 J$ and inducing
$g$ on the cokernels can be taken to be
\begin{equation}\label{eq:full}
 L=\begin{pmatrix}U&(U A_0-A_1)/d\\0&1\end{pmatrix},\qquad
 J=\begin{pmatrix}W&0\\(B_1 W-B_0)/d&1\end{pmatrix}.
\end{equation}
Moreover $U(r)x_0=x_1$ and, for positive left null vectors
$w_i^\top$ of $M_i(h)$,
$w_1^\top U(h)=\alpha w_0^\top$ for some $\alpha>0$.
\end{prop}

\begin{proof}
Take $n\ge\max(4,2a+1)$. Identify both modules with the second
one, using $g$ on the first. Write $f_i:R_0^n\to\calD_1$ for the
two generating maps on the marks in this identification, and $s_i$
for the images of the central generators. Then $f_i A_i=d s_i$.
By Proposition~\ref{prop:normalize} there are elementary products
$P_i$ and vectors $b_i$ with
\[
                   P_i e_1=A_i+d b_i .
\]
Indeed invert the indicated elementary product modulo $d$, using
the polynomial inverse word. The first entry of $f_iP_i$ is now
$d s_i'$ for $s_i'=s_i+f_i b_i$.

Use elementary column changes on $P_i$ among the other slots,
keeping the first column fixed. By Lemma~\ref{lem:lists} at most
$a$ of the other slots need be occupied in $f_i P_i$. Add the
first column into an empty slot. Now the other slots alone generate
the whole module. There are at least $2a$ of them, so further changes
among these slots can make the lists agree there. Continue to use
$P_i$ for the modified products.

Choose $z$ with first entry zero and $f_1P_1 z=s_0'-s_1'$. Put
\[
 D_*=I+d z e_1^\top,\quad
 U=P_1 D_* P_0^{-1},\qquad x=b_1+P_1z-Ub_0 .
\]
Then $D_*$ is a product of commuting shears and $U$ is elementary.
By construction $f_1 P_1 D_*=f_0P_0$. Hence
\[
      f_1 U=f_0,\qquad f_1 x+s_1=s_0,\qquad U A_0=A_1+d x .
\]
Thus the left matrix in \eqref{eq:full} with column $x$ induces
$g$ on every generator and carries the last relation column to its
counterpart. Lift each other relation into $\im N_1$ to get the
remaining columns of $J$ in $L N_0=N_1 J$, taking its last column
to be the last basis vector. Both determinants are one, using
$\det N_0=\det N_1\ne0$. Comparing blocks gives the indicated
formula for $J$ and $U M_0=M_1 W$ over the rational function field.

We can correct both mark blocks using the elementary word already
obtained for $U$. Write that word as
$E_{i_1 j_1}(p_1)\cdots E_{i_b j_b}(p_b)$. Choose $c\in R_0$
with $c d\chi\equiv1\bmod t^K$, possible since $d\chi$ has
constant term one. Put
\[
 P=E_{i_b j_b}(-c d\chi p_b)\cdots E_{i_1 j_1}(-c d\chi p_1)
   = I+d\chi C .
\]
The displayed words for $P$ and $U$ cancel after reduction in the
Steinberg group itself. Thus $PU\equiv I\bmod t^K$ with
$\partial_K(PU)=0$.

Extend $P$ to a correction of the target pair by setting
\[
 Y=\operatorname{adj}(N_1)
   \begin{pmatrix} dC & C A_1\\0&0\end{pmatrix},\qquad
 L_c=I+N_1Y=\begin{pmatrix}P&\chi C A_1\\0&1\end{pmatrix},
 \qquad J_c=I+YN_1 .
\]
Then $L_cN_1=N_1J_c$, and $L_c$ induces identity on $\calD_1$.
The last column of $J_c$ is the last basis vector, since
$dC(-A_1)+(C A_1)d=0$. Both determinants are one. Replacing $L,J$
by $L_cL,J_cJ$ preserves \eqref{eq:full} with the new mark blocks
$U'=PU,W'$ and the same action $g$.

The upper right column of the new $L$ vanishes modulo $t^K$ by
\eqref{eq:full}, the high order of $A_i$ and $d(0)=1$.
Thus the full $L$ is identity modulo $t^K$. Since $N_0,N_1$ have
equal, invertible reductions, the full $J$ is identity there too.
The rectangular factors outside the diagonal blocks have lifts
reducing to identity. Hence \eqref{eq:zeroomega} gives
\[
        0=\partial_K(L)-\partial_K(J)
         =\partial_K(U')-\partial_K(W')=-\partial_K(W').
\]
Lemma~\ref{lem:depth} puts both $U',W'$ in $\mathcal E_k(n)$.
No further mark is needed. Drop the primes.

Finally $d(r)=0$ gives $U(r)A_0(r)=A_1(r)$ by polynomiality in
\eqref{eq:full}. The common normalization of the pole columns gives
the assertion at $r$. At $h$ the polynomial $d$ is strictly positive.
Eliminating the last coordinate identifies the restriction of the
ambient Perron functional to the marks with a positive left null vector
of $M_i(h)$. Indeed the marks communicate through the center and all
entries of $F_i(h)$ are positive. The full graph is irreducible, and
on subdivided chains the Perron evaluation uses the powers of $h$
given by the incoming relations. Since $g$ preserves order, its
pullback of the target functional is a positive multiple of the
source functional. On mark columns this is exactly the assertion
about $U(h)$.
\end{proof}

The Lean development for the marks gives proofs of the
algebraic steps. Its theorem \textsf{Marks.triangular} supplies the
initial pair. The theorem \textsf{Marks.polynomial\_pair} starts with
the two presentations in a common module, the boundary unit ideals
modulo $d$, the rank, size, determinant and congruence hypotheses
and one comparison pair with lifts giving zero at the common
normalizer. That input pair can have arbitrary block form. The proof
transfers the comparison to the triangular pair by
Lemma~\ref{lem:exacttransfer} and checks the correction, action and
both factorizations in the original number of marks. The variant
\textsf{Marks.polynomial\_reduced} works modulo images of polynomial
central words. The theorem \textsf{Interpolation.polynomial} combines
this lift with the positive left null line at $h$, allowing the
two positive functionals to be normalized independently.

\section{A real path with fixed determinant}\label{sec:analytic}
\running{A real path with fixed determinant}

In this and the next two sections write subscripts $0,1$ for the
endpoints and $s\in[0,1]$ for a path parameter. The matrices of
Proposition~\ref{prop:normalize} satisfy
\[
 \det M_0=\det M_1=\chi/d .
\]
For sufficiently large $K$ the only zero of this determinant in the
closed disk of radius $r$ is the simple zero at $h$, and its only pole
there is the simple pole at $r$. In fact $r\to h$ from above, and the
ambient primitive nonzero spectrum is fixed. For series with a possible
simple pole at $r$ use the norm
\[
 \|S\|_{\infty,r}=\max_i\sum_\ell \sup_{j\ge0} r^j
                     \big|\ct{j} S_{i\ell}\big|.
\]
Taking each supremum before the row sum gives
$\|P S Q\|_{\infty,r}\le \|P\|_r\|S\|_{\infty,r}\|Q\|_r$
for matrices $P,Q$ over $\calA_r$. Indeed scalar convolution gives
this bound for each product of entries, then one sums as in the
ordinary row norm. The pole term $T$ in \eqref{eq:tailform} has
$\|T\|_{\infty,r}=1$.

\begin{prop}\label{prop:real}
For all sufficiently large $K$ and the pair $U,W$ of
Proposition~\ref{prop:poly}, there are continuous paths
$G_s,J_s$ in $\SL_n(\calA_r)$ starting at identity and ending at
$U,W$, both identity modulo $t^K$, with
\[
 M_s=G_s M_0 J_s^{-1},\qquad F_s=I-M_s .
\]
Throughout the path the low part $(F_s)_{<K}=D$ is unchanged.
Every entry of $r^j\ct{j}F_s$ for $j\ge K$ is
$\eps e^{\pm o(H)}$. There are continuous positive leading columns and
rows with the prescribed endpoints and
\begin{equation}\label{eq:analyticvectors}
 x_s=G_s(r)x_0,\qquad y_s^\top=y_0^\top J_s(r)^{-1},
 \qquad \lim_{j\to\infty}r^j\ct{j}F_s=x_s y_s^\top .
\end{equation}
All entries of these vectors are $\sqrt\eps\,e^{\pm o(H)}$.
The estimates are independent of the size of the polynomial pair.
The left multiplier can be taken polynomial in $t$, of degree
at most $\deg U+4(K+1)$, with continuous real coefficients.
\end{prop}

\subsection{Correcting a convex interpolation}

Use $q_a=1-t/a$ and take a slightly larger radius $R>r$ for
each fixed $K$. By the pole and zero information, we may require
\[
 p=d/q_r,\qquad p'=\chi/q_h
\]
to be units of $\calA_R$. Indeed the reduced factors are polynomials
nonvanishing on a neighborhood of the smaller disk. Hence
$c_*=p/p'$ is a unit and $c_* q_r\det M_i=q_h$.
We may also require the bounds for the regular parts and the
diagonal inverse in Proposition~\ref{prop:normalize} at $R$, with a
factor two of slack, by continuity from the right. Here and below
continuity of paths of regular parts is in the norm at $R$.
For a singular path we specify the linear factor used to clear it.

Write $\one$ for the column of ones. Set $C=I-D$, $S_i=\diag(x_i)$
and
\[
 \ov M_i=S_i^{-1} M_i S_i=H_i-\one v_i^\top,\qquad
 H_i=C-S_i^{-1}E_i S_i,\qquad v_i^\top=y_i^\top S_i\,T .
\]
The diagonal similarities cost at most $e^{o(H)}$ since only the
ratios of entries of $x_i$ matter. Interpolate $H_s,v_s^\top$ by
straight lines. Thus $M_s^0=H_s-\one v_s^\top$ is the straight line
between the rescaled endpoints. Below degree $K$ it agrees with $C$.
Every entry of $r^j\ct{j}{(I-M_s^0)}$ for $j\ge K$ lies between
$\eps e^{-o(H)}$ and $\eps e^{o(H)}$ by convexity. We have
\[
 \|H_s-C\|_R\le\eps e^{o(H)},\qquad
 \|H_s\|_R+\|L_s\|_R\le e^{o(H)},\qquad L_s=H_s^{-1},
\]
by the Neumann series about $C$. Here $\|D\|_R<1$ by nonnegativity
and invertibility of the diagonal $C$ on the disk.

Fix a coordinate $j$ and put
\begin{equation}\label{eq:corrected}
 a_s=(\det M_s^0-\det M_0)\det L_s,\qquad
 \ov M_s=M_s^0-a_s\one e_j^\top H_s .
\end{equation}
This agrees at the endpoints and below degree $K$ with the uncorrected
path. Right multiplication by $L_s$ reduces the determinant calculation
to $\det(I-\one v^\top)=1-v^\top\one$. Thus $\det\ov M_s=\det M_0$.
It also shows that $q_r a_s$ is continuous in $\calA_R$.

Here is an explicit error estimate. For one series use
$|f|_*=\sup_j r^j|\ct{j}f|$. For each $i=0,1$ write
\[
 P_i=\one v_i^\top L_i,\qquad Z_i=H_i L_s-I,\qquad
 \ov M_i L_s=(I-P_i)(I+Z_i).
\]
Suppose $\|Z_i\|_r\le a$ and every entry of $P_i$ has $|\cdot|_*$
at most $a$, with $na\le1/2$. Then
\begin{equation}\label{eq:quadratic}
                         |a_s|_*\le4(na)^2 .
\end{equation}
To see this, put $\calR(B)=1+\tr(B-I)-\det B$. We have
$\calR(M_s^0 L_s)=0$ because the perturbation has rank at most one.
Since the endpoint determinants agree, linearity of the trace gives
\[
 a_s=(1-s)\calR(\ov M_0 L_s)+s\calR(\ov M_1 L_s).
\]
Writing $d_i=\det(I+Z_i)$, the two remainders are
\[
 -(d_i-1-\tr Z_i)+(\tr P_i)(d_i-1)-\tr(P_i Z_i).
\]
The first term has norm at $r$ at most
$\sum_{\ell=2}^n\binom n\ell a^\ell\le(na)^2$.
Indeed, choose the perturbed rows, then bound the permutation sum
by the product of their row sums. For the last inequality use
$\binom n\ell\le n^\ell/2$ for $\ell\ge2$ and sum a geometric series.
Thus $\|d_i-1\|_r\le 2na$. Each product in the remaining terms
contains just one singular factor. Convolution bounds their
$|\cdot|_*$ by $2(na)^2$ and $(na)^2$, respectively, proving
\eqref{eq:quadratic}.

Here one can take $a=\eps e^{o(H)}$, by
$Z_i=(H_i-H_s)L_s$ and the norm bounds above. The correction
therefore costs at most $\eps^2 e^{o(H)}$ per weighted coefficient.
It preserves all the asserted high margins. Set
\[
 x_s=(1-s)x_0+sx_1,\qquad S_s=\diag(x_s),\qquad
 M_s=S_s\ov M_s S_s^{-1}.
\]
The ratios for $x_s$ satisfy the same bounds as at the endpoints.
This returns to the specified coordinates, preserving the low terms,
the high estimates and the determinant.

\subsection{The two simple poles}

In these coordinates write
\[
 H'_s=S_s H_s S_s^{-1},\qquad K_s=(H'_s)^{-1},\qquad
 z_s^\top=q_r(v_s^\top L_s+a_s e_j^\top)S_s^{-1}.
\]
These are continuous paths over $\calA_R$ and
\[
 M_s K_s=I-x_s z_s^\top/q_r,\qquad
 c_* \det H'_s\,(q_r-z_s^\top x_s)=q_h .
\]
If $q_a f$ belongs to $\calA_R$ for $0<a<R$, then
$a^j\ct{j}f\to(q_a f)(a)$, by telescoping partial sums.
Hence for $F_s=I-M_s$ the limiting matrix in
\eqref{eq:analyticvectors} is $x_s y_s^\top$ with
$y_s^\top=z_s^\top(r) H'_s(r)$. Positivity, the prescribed endpoints
and the estimates on $y_s$ follow from the high bounds and $x_s$.
For $B_s=M_s^{-1}$ the same rank-one formula gives
\begin{equation}\label{eq:backpole}
 q_h B_s=K_s\big(q_h I+c_*\det H'_s\, x_s z_s^\top\big).
\end{equation}
In particular $B_s$ is regular at $r$ with $B_s(r)x_s=0$, and
$q_h B_s$ is continuous in $\calA_R$.

At $h$ the row $w_s^\top=z_s^\top(h)$ satisfies
$w_s^\top x_s=q_r(h)>0$ and spans the left nullspace of $M_s(h)$.
The nonzero matrix $(q_h B_s)(h)$ has all rows proportional to
$w_s^\top$. To see positivity directly, fix $s$ and let
$B_j=\ct{j}B_s$, $F_j=\ct{j}F_s$. Since $F_s(0)=0$ and the
coefficients are nonnegative, $B_s=I+B_s F_s$ gives $B_j\ge0$
and $B_{j+K}\ge B_j F_K$. For $T_*=\lim_j h^j B_j=(q_h B_s)(h)$
this gives $T_*\ge h^K T_* F_K$. Every nonzero row of $T_*$ is
therefore strictly positive since $F_K>0$. The sign of $w_s^\top x_s$
then shows $w_s^\top>0$ as required.

\subsection{Lifting the path by four transvections}

We give a direct polynomial lift on the left. Put
$\alpha_s=1-s+s\alpha$ for the positive $\alpha$ of
Proposition~\ref{prop:poly}, using the chosen normalization of the
two end covectors. Starting from $U(st)$, we will impose
\begin{equation}\label{eq:twovalues}
 G_s(r)x_0=x_s,\qquad w_s^\top G_s(h)=\alpha_s w_0^\top .
\end{equation}
At both $s=0$ and $s=1$ the required identities already hold.

Here is a polynomial transport for two paths of nonzero column
vectors. Suppose $u_s,v_s$ agree at $s=0,1$, one is strictly
positive throughout and the other is polynomial in $s$. For any
scalar polynomial $p=p(t)$ we construct $L_s(p)$ of determinant
one. It is identity modulo $p$, it sends $u_s$ to $v_s$ when
$p=1$, and at $s=0,1$ it is identically the identity in $t$.

Choose a fixed vector $e$ independent of each of $u_s,v_s$ at
every $s$. Indeed in dimension $n\ge3$ use
$e=(1,-1,c,0,\ldots,0)^\top$. This is never parallel to a positive
vector. On the polynomial path the sum of the first two coordinates
is nonzero at zero and vanishes at only finitely many points.
Each of these points excludes at most one choice of $c$ by
nonvanishing of the vector. For $z$ on either path let $\ell_z$ be
the unique row in the span of $e^\top,z^\top$ with
$\ell_z e=\ell_z z=1$. It depends continuously on $z$ by inversion
of the two by two Gram matrix. Put
\[
       D_z(p)=I+p(z-e)\ell_z,\qquad
       L_s(p)=D_{v_s}(p)D_{u_s}(-p).
\]
The rank-one correction has square zero and trace zero, so
$D_z(p)$ has determinant one and inverse $D_z(-p)$.
At $p=1$ it takes $e$ to $z$. This proves all the assertions,
with continuous coefficients and degree at most $2\deg p$ for
the product when $p\ne0$.

Use this construction twice with
\[
 p_r(t)=\frac{t^K(t-h)}{r^K(r-h)},\qquad
 p_h(t)=\frac{t^K(t-r)}{h^K(h-r)} .
\]
Let $L_s^r$ be the first transport with $p_r$, from $U(sr)x_0$ to
$x_s$. Let $L_s^h$ be the second with $p_h$, from $w_s$ to
$\alpha_s U(sh)^{-\top}w_0$. The latter target is polynomial in
$s$ by $\det U=1$. The two prescribed endpoint identities and
positivity of $\alpha_s$ verify the hypotheses in both applications.
Then
\[
            G_s(t)=L_s^r(t)\,L_s^h(t)^\top U(st)
\]
satisfies \eqref{eq:twovalues}. Each transport is identity at the
other evaluation point. Thus $G_s$ is a polynomial path from $I$
to $U$ of degree in $t$ at most $\deg U+4(K+1)$ and is congruent
to $I$ modulo $t^K$.

Set $J_s=B_s G_s M_0$. After multiplying by $q_h q_r$ we have
a continuous path over $\calA_R$. Its value at $h$ vanishes by
\eqref{eq:twovalues}, since all rows of $(q_h B_s)(h)$ are
proportional to $w_s^\top$. The value at $r$ vanishes as well by
$B_s(r)x_s=0$ and \eqref{eq:twovalues}.

Both cancellations preserve continuity at the same radius $R$.
Indeed if $g\in\calA_R$ and $g(a)=0$ for $0<a<R$, then
\[
 \ct{j}{(g/q_a)}=-\sum_{\ell>j} a^{\ell-j}\ct{\ell}g,
 \qquad
 \|g/q_a\|_R\le\frac{a}{R-a}\|g\|_R,
\]
by summing the geometric progression for each $\ell$. Divide
successively at the two distinct points. Thus $J_s$ is continuous
over $\calA_R$, with determinant one by construction.
Equality of low terms gives $J_s\equiv I\bmod t^K$.
Comparing the residues in $G_s M_0=M_s J_s$ gives
$y_s^\top J_s(r)=y_0^\top$. The endpoints are $I,W$ by
$U M_0=M_1 W$. This proves Proposition~\ref{prop:real}.

\paragraph{Uniformity of the estimates.}
Here is a choice of margins for this argument in the notation
$G,\eta$ of Section~\ref{sec:matching}. We use $G$ without a
subscript for the scalar bound, and $G_s$ for the left multiplier.
The formal proof takes $b=G^{200}$ as an overall norm bound and
$\theta=\eta^2G^{-900}$ as the lower bound on high coefficients.
In estimating the correction, the bound on an individual weighted
high coefficient before conjugating back is much smaller than $b$.
With the estimate $\eta^2G^{100}$ for the corresponding error,
the upper bound after conjugation is
\[
 b\bigl(b^2\theta+2b\eta^2G^{100}\bigr)\le \eta^2G^{502}.
\]
Allowing for the term of degree $K$ on a reserved mark gives
\[
 \theta\le r^j\ct{j}{(F_s)_{i\ell}}\le\eta^2G^{503}\qquad(j\ge K).
\]
The interpolated column has entries between $\eta G^{-120}$ and
$\eta G^{20}$. Taking limits in the last display and dividing by a
column entry gives the bounds $\eta G^{-920}$ and $\eta G^{623}$
for each row entry. Thus even the estimate on the row uses no norm
of $J_s^{-1}$. These are the bounds in
\textsf{Interpolation.real\_path}.

\section{Integral approximation with an exact endpoint}\label{sec:rounding}
\running{Integral approximation}

The analytic multipliers need not have controlled norms. We therefore
approximate them by small \emph{relative} changes. Write
$\calA_r^{\Z}$ for the closed subring of integer-coefficient series
in $\calA_r$. Fix the same regime $K=2k$, $H=(\log_2 K)^5+1$,
$n=e^{o(H)}$ and $r$ in a compact subinterval of $(0,1)$. A unit
shear is $I\pm t^a e_{ij}$ with $a>0$, $i\ne j$. Its parameter norm
is $r^a$.

\begin{lemma}[Integral tracking]\label{lem:tracking}
Let $G_s$ be a continuous path in $\SL_n(\calA_r)$ from identity to
$U\in\mathcal E_k(n)$. Suppose $G_s$ is identity modulo $t^k$
and its diagonal entries are one modulo $t^{2k}$.
For sufficiently large $K$ there is a finite
sequence of polynomial products $P$ by left multiplications from $I$
to $U$ exactly. Each step is one of the following.
\begin{enumerate}
\item A unit shear of degree at least $k$.
\item A polynomial correction $V_*$ in size $n$ with
$V_*\oplus I_n$ expressible as at most eight off-diagonal block
shears, each with an $n$ by $n$ integral polynomial parameter.
Their total norm can be made arbitrarily small and the orders of
all nonzero parameters arbitrarily high for each fixed problem.
\end{enumerate}
There are nondecreasing times $s$ from zero to one assigned to the
products with
\begin{equation}\label{eq:track}
 \|P G_s^{-1}-I\|_r\le e^{o(H)}r^k .
\end{equation}
All products are $I$ modulo $t^k$ with diagonal entries one modulo
$t^{2k}$. The times may follow a prescribed sufficiently fine mesh
with refinements and repetitions. There is a right version with
$\|G_s^{-1}P-I\|_r$ in place of the left error. The two sides
may use different paths, with common times and one matrix changing
at a time.

More precisely, set
\[
 x=r^k,\qquad C=16+n+\frac1{2(1-r)},\qquad A=C^{16}x.
\]
For $k,n\ge1$, $0<r<1$ and $24A\le1$, the left and right errors
are at most $12A$ and $24A$, respectively. These assertions hold
on every sufficiently fine mesh of any prescribed sequence whose
maximum time step tends to zero.
\end{lemma}

The arbitrariness in the correction bounds means that after fixing the
finite disk used below, one may require the bounds simultaneously at
every correction by taking the truncation precision high enough. The
constants governing \eqref{eq:track} do not depend on the size of the
disk, the given word, or norms of $G_s^{\pm1}$.

\subsection{Rounding by a small multiplier}

Use the group of determinant-one matrices over $\calA_r$ which are
identity modulo $t^k$ and have diagonal deviations of order at least
$2k$. This is a group since below $2k$ deviations add and inversion
negates them. For any $g$ in this group we
construct $h=L g$ over $\calA_r^{\Z}$ one row at a time. Distinguish
the last row $z=n$ and treat it last.

Write $A$ for the current matrix, initially $g$. For row $i$ use the
left multiplier $I+e_i p$ with $p$ a row. Require $p_j$ to start at
degree $k$ for $j\ne i$, and $p_i$ at degree $2k$. For $i=z$ require
$p_z=0$. In all other permitted positions and degrees we can take
coefficients in $[-1/2,1/2]$ to make the new row integral. Indeed the
row before determinant compensation is
\[
 A_{i\bullet} + p + p(A-I).
\]
In degree $a$ the last term depends only on degrees of $p$ below $a$.
Round the first and third terms together to the nearest integer by
choosing the corresponding coefficient of $p$. Below the starting
degree of each parameter the coefficients are already integral,
since the last term starts at degree $2k$ and $A$ satisfies the group
congruences. For row $z$ this procedure leaves only its diagonal
entry untreated.

The row multiplier has determinant $1+p_i$. Immediately scale row $z$
by $(1+p_i)^{-1}$. This preserves all previously treated rows and is
identity when treating row $z$ itself. Each completed step preserves
the group congruences. In the final matrix the determinant is one
and the cofactor of entry $(z,z)$ has integral coefficients and
constant term one. Expanding in that single entry therefore proves
its integrality as well, by inversion in $\Z[[t]]$.

Here are explicit bounds, valid also for all finite truncations
of the weighted norms. Put
\[
 \rho_j=\frac{r^j}{2(1-r)},\qquad
 u=4n^2\rho_k,\qquad v=4n\rho_{2k}.
\]
Take $K$ large enough that $u\le1/4$ and $\rho_{2k}\le1/2$.
In each row parameter the off-diagonal entries have norm at most
$\rho_k$, the diagonal entry at most $\rho_{2k}$. The compensating
factor differs from identity by norm at most $2\rho_{2k}$ by
the geometric series. Count the two matrices separately. Each of
the $2n$ factors has deviation of row norm at most $a=2n\rho_k$
and diagonal deviation at most $b=2\rho_{2k}$. For $j\le2n$ the
product of $j$ factors differs from identity by norm at most
$2ja$, and its diagonal entries differ from one by at most
$jb+(ja)^2$. Indeed the next deviation adds at most $a$ in norm
and $b$ on the diagonal, plus the cross term bounded by $2ja^2$
in both estimates. Here $2ja\le1$.

It follows that $L-I$ has norm at most $2u$ and diagonal
deviation at most $v+u^2$. The inverse exists in the algebra by
the geometric series and differs from identity by norm at most $4u$.
Using $L^{-1}-I=-(L-I)-(L^{-1}-I)(L-I)$ bounds its diagonal
deviation by $v+9u^2$. Thus in both directions the off-diagonal
and diagonal error bounds are $O(n^2 r^k)$ and $O(n^4 r^{2k})$,
respectively. No norm of $g$ appears.

At the upper boundary of the disk below we use a simpler rule.
Split each integral polynomial factor into signed unit monomials
first. On a segment $g(s)=(I\pm s^a t^a e_{ij})g(0)$, $a\ge k$,
keep the left endpoint until $s=1$, then take the right endpoint.
The relative change in either direction is a single shear with
parameter norm at most $x$. At a shared endpoint both prescriptions
give the same matrix.

\subsection{Small edges}

Suppose $D$ is in the above group over $\calA_r^{\Z}$, with
off-diagonal entry norms at most $a=O(n^C r^k)$ and diagonal
deviation norms at most $b=O(n^C r^{2k})$ for a fixed $C$.
For large $K$ we have
\[
 8na\le1,\qquad b'=b+8na^2\le1/2 .
\]
Then $D$ is a product of at most $2n^2+4n$ elementary matrices
over the series ring. Every parameter has order at least $k$
and norm at most
\[
 \max\{4a,\ 2b'/r^k,\ 2r^k\}.
\]
In particular their total norm is $O(n^{C'}r^k)$ for a fixed $C'$.

Indeed after $j$ pivots the two entry bounds are $a+8ja^2$ and
$b+8ja^2$, respectively. The first is at most $2a$ and the
second at most $1/2$. Thus the next pivot $d$ has constant one and
has an inverse of norm at most two over the integral series,
by the geometric expansion. Write $p,q$ for the off-diagonal column
and row next to this pivot. The identity
\[
 \begin{pmatrix}d&q\\p&T\end{pmatrix}
 =\begin{pmatrix}1&0\\p/d&I\end{pmatrix}
  \begin{pmatrix}d&0\\0&T-pq/d\end{pmatrix}
  \begin{pmatrix}1&q/d\\0&I\end{pmatrix}
\]
leaves previously cleared rows and columns alone. Its outside factors
use at most $2n$ shears in two groups, commuting within each
group, with parameters of norm at most $4a$ and order at least
$k$. Each change to $T$ has norm at most $(2a)^2\cdot2$ per entry
and order at least $2k$, proving the induction.

The remaining determinant-one diagonal is a product of $n-1$
reciprocal pairs. Pair each of the first $n-1$ slots with the last,
whose value is then forced by the determinant. For a pivot $d=1+xy$
use
\begin{equation}\label{eq:fourroot}
 \diag(d,d^{-1})
  =E_{12}(x)E_{21}(y)E_{12}(-x/d)E_{21}(-yd),
 \qquad y=t^k,\quad x=(d-1)/t^k .
\end{equation}
Both $d$ and $d^{-1}$ have norm at most two, and dividing the
perturbation by $t^k$ costs precisely $r^{-k}$. This gives all
four parameters the claimed order and norm bounds.

Truncate the parameters at arbitrarily high degrees, preserving
integrality. The product and inverse converge in norm to $D,D^{-1}$,
and all coefficients through any fixed degree eventually agree.
Split each truncated parameter into signed unit monomials, repeating
them according to multiplicity. This preserves total parameter norm,
and every partial product differs from identity by at most the
exponential of that total minus one. The reverse word has the same
bound. Fixed polynomial factors in $n$ are always $e^{o(H)}$.

\subsection{An arbitrarily small commutator}

For fixed $r,n,k$, suppose $V$ is an integral polynomial
determinant-one matrix tending to identity in $\calA_r$, and
$J,J^{-1}$ are integral polynomial matrices bounded in that norm.
Then
\begin{equation}\label{eq:comm}
 [J,V]\oplus I_n=
 \diag(J,I)\diag(V,V^{-1})\diag(J^{-1},I)\diag(V^{-1},V)
\end{equation}
is a product of at most eight block shears with parameters tending to
zero in norm and whose nonzero orders tend to infinity.

Indeed integrality implies $\ord(V-I)\to\infty$ by considering each
fixed coefficient. The same holds for the inverse, which converges
to identity and is polynomial. For the first diagonal pair in
\eqref{eq:comm}, use \eqref{eq:fourroot} in blocks with
$y=t^a I$ and $x=t^{-a}(V-I)$, so the blocks commute.
Choose $a\to\infty$ slowly enough that
$2a\le\ord(V-I)$ and $r^{-a}\|V-I\|_r\to0$. For instance take the
integer part of the smaller of half the order and half the logarithm
of $1/\|V-I\|_r$ to base $1/r$. Omit the identity case.
The four block parameters are integral polynomials of the required
sizes. Conjugating by $\diag(J,I)$ leaves block shears with parameters
multiplied on one side by $J$ or $J^{-1}$, preserving these estimates.
Apply the same construction to $\diag(V^{-1},V)$. It also works for
the inverse commutator since $[J,V]^{-1}=[VJ,V^{-1}]$ with $VJ$ and
its inverse bounded.

\subsection{Correcting the boundary of a disk}

Choose a word for $U$ in $\mathcal E_k(n)$ and split it into unit
shears. We now have two paths from $I$ to $U$, the given path $G$
and the concatenation of the unit segments above. Use the prescribed
mesh on $G$, with successive values $G_0,\ldots,G_m$ in this paragraph.
Sample the upper path at all breakpoints and sufficiently many
intermediate points, with values $W_0,\ldots,W_m$. Extra points, if
needed, may repeat $U$. The $i$th vertical line is
\[
 T_i(z)=G_i(t)\,(G_i^{-1}W_i)(zt),\qquad 0\le z\le1 .
\]
The two sides are constant, with the specified top and bottom values.
Dilation is continuous by polynomial approximation and has operator
norm at most one on $\calA_r$. It preserves the depth conditions.

Here are precise mesh choices. Bound the norms of both paths and their
inverses by $D\ge1$, possible by compactness. Require successive samples
on both paths and on their inverses to differ by at most
$\delta=x^2/(4D^5)$. The upper subdivision can be chosen first,
so any sufficiently fine lower mesh has enough intervals. The norms of
$T_i$ and its inverse are at most $D^3$. Subtracting the three-factor
products one factor at a time bounds horizontal variation by
$3D^2\delta$. Subdivide vertically in common with variation at most
$D^2\delta$ on every line. Split each cell by the diagonal going up
and right. Thus every edge, including a diagonal, has relative
variation at most $4D^5\delta=x^2$ in either orientation.

Round vertices by the first construction, using the endpoint rule
on top and keeping the sides exact. For a directed edge from $c$ to
$c'$ the rounded ratio $h_{c'} h_c^{-1}$ is the original ratio with a
rounding multiplier on each side. For clarity, put $p=C^4x$ and
$q=C^9 x^2$. In the notation of the rounding estimate,
$\rho_{2k}\le 1/2$, $4u\le p\le A$ and $v+9u^2\le q$.
Both outside multipliers therefore have deviation at most $p$ in
norm and $q$ on the diagonal. In the product the corresponding bounds
are
\[
 \begin{aligned}
 p+x^2+px^2+p+(p+x^2+px^2)p&\le C^5x,\\
 q+x^2+px^2+q+(p+x^2+px^2)p&\le C^{10}x^2 .
 \end{aligned}
\]
Indeed $x^2\le p\le1$ and the last term is at most $3p^2$.
Taking $a=C^5x$, $b=C^{10}x^2$ in the small-edge argument gives
$8na\le1$ and $b'\le C^{12}x^2\le1/2$. The individual parameters
are bounded by $C^{13}x$, so the sum of parameter norms is at most
$(2n^2+4n)C^{13}x\le A$. Approximate each ratio by its finite word
and use the inverse word in the other orientation. Use the exact
rounded ratio along the top, either identity or one unit shear.

Fix the triangulation before sending truncation precision to infinity.
Along the $G$ side every completed partial edge path from the start
converges to the rounded vertex there, by telescoping the exact ratios.
Once precision is high enough, each such product has relative error
at most $3A$ from the given sample, since the limiting bound is
$p\le A$ and the mesh is finite. Give each edge the starting time,
changing to the ending time on completion. Denote the terminal
polynomial matrix on this side by $H_*$. It tends to $U$.

Here is an explicit expression for $U H_*^{-1}$ using the triangular
faces. Use products for left multiplication. Label the constant
vertical sides by identities. In one horizontal strip let $b_i,a_i$
be the bottom and top edges going right from grid line $i$, and
$v_i$ the upward edge on that line. Write $B_i,A_i$ for the horizontal
products ending at line $i$ from the left. Put
\[
 D_i=A_i v_0 B_i^{-1} v_i^{-1}.
\]
Then $D_0=I$ and, denoting the diagonal by $c_i$,
\[
 D_{i+1}=(a_i D_i a_i^{-1})
          (a_i v_i c_i^{-1})(c_i b_i^{-1}v_{i+1}^{-1}) .
\]
This gives a product of conjugates of the two triangular boundaries per
cell, using each just once. At the last line $D_i=A_i B_i^{-1}$ since
both side labels are identity. Multiply these strip products with
higher strips to the left. The horizontal products cancel except
at the top and bottom, giving $U H_*^{-1}$. This expression and all
the conjugating paths are fixed before increasing precision.

After substitution of the finite words each triangular product $V$
tends to identity because the limiting ratios telescope, while each
conjugator $J$ and inverse stay bounded. Realize $JVJ^{-1}$ by the
three small edge words for $V$ followed on the left by
$V_*=[J,V]$. Only this latter correction uses the stabilized expression
\eqref{eq:comm}. Every completed conjugated triangle tends to identity.
Thus we may append the resulting product $U H_*^{-1}$ at time one
and choose precision so that the relative errors immediately before
and after each completed triangle are at most $3A$. At the same time
we meet the requested bounds for all corrections and their inverses.
Each belongs to $\mathcal E_k(n)$ since the edge labels do.

To include intermediate products, the total parameter norm along one
bottom edge or the three edges of a triangle is at most $3A$.
Every partial word has deviation at most $e^{3A}-1\le6A$. Combining
with the starting error gives $6A+3A+18A^2\le12A$. The end of the
correction is already included in the completed-triangle estimate.
This proves \eqref{eq:track} with the stated constant and exact endpoint.

For a right path $G$, track $G^{-1}$ on the left and invert the
products. This changes left steps into right steps of the permitted
types. The right relative error is at most $12A/(1-12A)\le24A$
by the geometric series. For two paths use a common sufficiently fine
time mesh. At each time perform all left moves assigned to it and
then all right moves assigned to it. Each product waiting for the
other is valid at that time, and both have the required bounds at
the next time before advancing. This proves Lemma~\ref{lem:tracking}.

\section{From integral paths to positive words}\label{sec:realization}
\running{Positive realization}

Apply Lemma~\ref{lem:tracking} on the left to $G_s$ in
Proposition~\ref{prop:real} and on the right to $J_s^{-1}$.
The synchronized products $P,Q$ on the two sides start at identity
and end at $U,W^{-1}$. At assigned times, including both ends of
every correction in size $n$, write
\begin{equation}\label{eq:z}
 P=(I+Z)G_s,\qquad Q=J_s^{-1}(I+Z'),\qquad
 \|Z\|_r+\|Z'\|_r\le e^{o(H)}r^k .
\end{equation}
The formal mark presentation is
\[
 P M_0 Q=(I+Z) M_s (I+Z').
\]
It differs from $M_s$ in weighted coefficient supremum by at most
$e^{o(H)}r^k$, since $\|M_s\|_{\infty,r}\le e^{o(H)}$.
For large $K$, even $r^{k/2} e^{o(H)}$
is negligible compared to $\eps e^{-o(H)}$ since
$k=K/2$ and $H=(\log_2 K)^5+1$.

In particular every entry in every degree $j\ge K$ of the formal
return series $I-P M_0 Q$ is positive with weighted lower bound
$\eps e^{-o(H)}$. Below $K=2k$ its diagonal is exactly $D$ and
below $k$ all entries are unchanged. Indeed the two multipliers are
identity modulo $t^k$, with diagonal deviations in $t^{2k}$, and the
starting low part is diagonal. The only possible negative coefficients
are off-diagonal in degrees $k$ through $K-1$, of absolute value at
most $e^{o(H)}r^k\mu^j$ in degree $j$. We first handle these and then
realize the small corrections of Lemma~\ref{lem:tracking}.

\subsection{Two buffers with the same coefficients}

Write $x=r^k$, $c_0=\sqrt x$ and $\rho=\max_i D_{ii}(r)$.
Then $\rho<1$ and $1-\rho\ge e^{-o(H)}$. Indeed the inverse in
Proposition~\ref{prop:normalize} has the formal expansion
$\sum_{j\ge0}D^j$ with nonnegative coefficients. Evaluation at $r$
gives the assertion by monotone summation.

For each off-diagonal position use the same integral polynomial
\[
 b_*(t)=\sum_{a=k}^{K-1}\left\lceil c_0\mu^a\right\rceil t^a.
\]
Apply left shears of total parameter $-b_*$ at each such position,
splitting into negative unit shears in descending degree.
Call the product $B_L$. Form $B_R$ by right shears in the same
fashion. Each of the two words has total parameter norm at most
$R=Kn^2(c_0+x)$. Every partial product differs from identity by
at most $e^R-1\le2R=e^{o(H)}c_0$ in norm, for large $K$. The
same states occur when undoing each buffer in reverse order.

Modulo $t^K$ there are no interactions between any two tracking or
buffering deviations since all have order at least $k$. A partial
left buffer at $i,j$ adds $b'(1-D_{jj})$ to the return series at
that position, for the part $b'$ of $b_*$ already filled. At a
completed degree $a\in[k,K)$ its weighted contribution is at least
\begin{equation}\label{eq:room}
 c_0-(c_0+x)\rho\ \ge\ c_0 e^{-o(H)} .
\end{equation}
Indeed each weighted coefficient of $b'$ is at most $c_0+x$, and
$x/c_0$ decays faster than $1-\rho$. At a partially filled degree
and at every lower one, the convolution with $D_{jj}$ is zero,
since $D_{jj}(0)=0$ and no lower degree has yet been filled.
The same holds on the right with $D_{ii}$ instead. Thus both partial
contributions are nonnegative, and one complete buffer suffices
to cover every possible deficit.

Start by adding both buffers at $M_0$. Between consecutive tracking
steps use $B_L P M_0 Q B_R$. For a left step remove $B_L$ by
its reverse path, perform the step and restore $B_L$, leaving $B_R$
complete throughout. For a right step interchange the two roles.
At the end remove both buffers. At the initial and final changes
$M_0,M_1$ already have nonnegative return coefficients. All high
coefficients stay positive, since the buffers together cause a
weighted error at most $e^{o(H)}c_0$ by convolution.

Here are explicit simultaneous bounds. For a presentation with
individual weighted coefficients bounded by $z$, changing it on
the left and right by multipliers whose deviations have individual
entry norms at most $a,b$ costs at most
\[
 L(z,a,b)=z(na+nb+n^2ab)
\]
per weighted coefficient, by expanding the three error terms.
Take $z=e^{o(H)}$ bounding $M_s$, $u=\eps e^{-o(H)}$ a lower
bound on all high return coefficients of $I-M_s$ in weighted
units, and $A$ as in Lemma~\ref{lem:tracking}. Put
\[
 e_0=L(z,12A,24A),\qquad
 e_1=L(z+e_0,2R,2R),\qquad u_*=u-e_0-e_1 .
\]
Then $e_0\le c_0-(c_0+x)\rho$ and $u_*\ge u/2>r^{2K}$
for all sufficiently large $K$. These bounds use only the common
estimates, independently of how many steps are taken. The bounds
apply at both ends of each correction, whose interior will be
treated next.

\subsection{A fixed set of spare marks}

Introduce $n$ isolated marks at the start, leaving them isolated
during ordinary moves. Consider a left correction $V_*$ of
Lemma~\ref{lem:tracking}, after removing the left buffer. Let $M$
and $M'=V_* M$ be the current and next presentations on the original
marks, both with the opposite buffer present. Both satisfy the bounds
just established. The right case uses the transpose calculation.

Put $a=t^K$, $F=I-M$, and
\[
 S=\begin{pmatrix}I&-aI\\ aI&I-a^2 I\end{pmatrix},
 \qquad F_*=F-a^2 I .
\]
The coefficient of degree $2K$ on every diagonal of $F$ is at least
one, by $u_*>r^{2K}$. Make the following change.
\begin{equation}\label{eq:double}
 I-S(M\oplus I)S^\top
  =\begin{pmatrix}F_*&aF_*\\ aF_*&a^2 I+a^2F_*\end{pmatrix}.
\end{equation}
First subtract $a$ times each spare row from its original row, then
do the transposed column operations. Next add $a$ times each original
row to its spare row, then do the transposed column operations.
The successive return matrices before the last group are
\[
 \begin{pmatrix}F&aI\\0&0\end{pmatrix},\qquad
 \begin{pmatrix}F_*&aI\\aI&0\end{pmatrix},\qquad
 \begin{pmatrix}F_*&aI\\aF_*&a^2I\end{pmatrix}.
\]
Within each group the affected rows, or columns, are distinct and
their source rows, or columns, do not change. Each intermediate
row or column is therefore one of its two endpoint values. This
proves nonnegativity for individual moves, with constant term zero.
The same construction is available at $M'$.

Every entry of the doubled return matrix has weighted lower bound
$u_*r^{2K}$ in every degree $j\ge4K+1$. The weighted coefficients
of the doubled presentation are uniformly bounded above in absolute
value for fixed $K$, by \eqref{eq:double} and the original bound
$z+e_0+e_1$. Both bounds are independent of the approximation
precision. The left factor required to connect the two doublings is
$S(V_*\oplus I)S^{-1}$. For a right correction the right factor
is $S^{-\top}(V_*\oplus I)S^\top$.

Choose any integer $l>4K$. Require every block parameter in the
eight-shear expression to have order at least $2l$ and each of its
entries to have norm at most $r^{2l}$. This is allowed by
Lemma~\ref{lem:tracking}. The following calculation keeps track of
total norm even when the number of unit moves is unbounded.

Regard each mark and its spare as a pair. Each of $S,S^{-1}$ and
their transposes preserves the pairs and has row norm at most four.
An off-diagonal block shear splits into commuting scalar shears
$I+p e_{ij}$, still with polynomial parameters. Choose a slot $v$
in a pair containing neither $i$ nor $j$, possible since $n\ge3$.
Use the identity
\[
 I+p e_{ij}=[I+t^l e_{iv},I+(p/t^l)e_{vj}],
 \qquad [D,E]=DED^{-1}E^{-1}.
\]
Each of the four factors has parameter norm at most $r^l$ and
order at least $l$. Now conjugate each by the required pair-preserving
matrix. The result has the form $I+Z$ with the rows and columns
of the support of $Z$ in disjoint pairs. It therefore splits into
commuting scalar shears with entries of norm at most $16r^l$ and
order at least $l$. All parameters remain integral polynomials.
Split them last into signed unit monomials, with no increase of
total parameter norm. Counting at most $(2n)^2$ scalar positions
at each of the two splittings gives the upper bound
\[
 8\cdot4\cdot16(2n)^4r^l .
\]

Choose $l$ large enough for the fixed $K$ that each partial product
preserves positivity in degrees $j\ge4K+1$. Indeed its deviation
from identity has norm bounded by the exponential of this last
bound minus one, and scalar convolution bounds each weighted
coefficient change by the deviation times $2n$ times the uniform
coefficient bound. Take this change below $u_*r^{2K}/2$.
All lower coefficients are unchanged. The complete product reaches
the exact doubling of $M'$. Undo that doubling and restore the
removed buffer. The left multipliers of the doubling, correction
and reversal together give
$S^{-1}S(V_*\oplus I)S^{-1}S=V_*\oplus I$
and the right ones cancel. For a right correction the roles are
exchanged. Thus each spare slot is available again, with no cumulative
action on it.

\subsection{Returning to the two actual graphs}

It remains to check eventual entrance and exit signs at every single
move. Use the polynomials $A_0,B_0$ padded by zero on the spare
slots. In this paragraph $P_*,Q_*$ include all operations so far,
on all $2n$ marks. Put
\[
 X_*=\frac{P_*A_0}{\sqrt\kappa\,d},\qquad
 Y_*=\frac{B_0Q_*}{\sqrt\kappa\,d}.
\]
Their weighted coefficients tend to the entries of the column
$\alpha=\sqrt\kappa P_*(r) A_0(r)$ and row
$\beta=\sqrt\kappa B_0(r) Q_*(r)$, by the expansion of $1/d$
in Section~\ref{sec:matching}. The current return matrix differs
from $P_*A_0B_0Q_*/d$ by a polynomial. Its weighted coefficients
therefore tend entrywise to $\alpha\beta$.

Initially both limiting vectors are positive on the original marks,
and both series vanish on spare marks. During ordinary moves each
original diagonal return has positive weighted lower bound in all
high degrees. At a row move $\beta$ is unchanged. Since the limiting
diagonal entries $\alpha_i\beta_i$ are positive, positivity of
$\beta_i$ implies positivity of the new $\alpha_i$. Column moves
give the reverse implication with $\alpha$ unchanged. This proves
positivity inductively at every ordinary move.

During the first two groups of the doubling the spare series remain
zero. The third group copies the corresponding entrance series
with a delay $K$, and the fourth copies the exit series with the
same delay. In particular each spare coordinate of each boundary
series is either identically zero or has positive weighted limit,
also during partial copying. During the conjugated correction all
$2n$ diagonal limits stay positive, so the one-sided argument applies
on every slot. The exact products identify the final boundary series
with the copies at $M'$, since
\[
 S(V_*\oplus I)S^{-1}S\binom{X}{0}=S\binom{V_* X}{0}
\]
for the old entrance column $X$ in a left correction, with the
transposed formula on the right. The original slots of the copy
have the undelayed series. Thus the reverse groups at $M'$ also
have the asserted signs, and both series vanish again on the
spares. This also verifies the induction at the next ordinary move.

Let $C_*$ be the unit subdivision of the central loops, with hub
coordinate $o$. Then $C_*$ is primitive with Perron value $\mu$
and $[(I-tC_*)^{-1}]_{oo}=1/d$. The two eventual boundary sequences
come from
\begin{equation}\label{eq:boundaryseries}
 P_* A_0 e_o^\top (I-t C_*)^{-1},\qquad
 (I-t C_*)^{-1} e_o B_0 Q_* .
\end{equation}
At the hub these series are $\sqrt\kappa X_*$ and
$\sqrt\kappa Y_*$. At each interior coordinate the corresponding
series is the hub series times a fixed monomial delay, by the unique
path along that loop. They consequently have nonnegative high
coefficients. They are integral by the original polynomial operations.
Equations \eqref{eq:tails} hold by the polynomial convolution proof.
Lemma~\ref{lem:chart} thus realizes the entire finite sequence by
nonnegative integral words, with possibly different sufficiently large
cuts at successive operations.

At the end the spare marks are isolated and can be removed.
On the original marks $P_*=U,\ Q_*=W^{-1}$ and the return matrix
is exactly $F_1$. By \eqref{eq:full} both
\[
 (U A_0-A_1)/d,\qquad (B_0 W^{-1}-B_1)/d
\]
are polynomial. Thus the two boundary series agree eventually with
the target series at the hub and hence at every interior coordinate.
A common finite cut therefore identifies the terminal graph with the
target chart. By the route calculation the complete map on mark
generators is exactly $U$. Since they generate the full module,
\eqref{eq:full} identifies it with $g$.

For the periodic action, every tracked short cycle now runs on a
designated direct loop of degree at most $m$. Every elementary shear
used in tracking, buffering or doubling has degree at least $k>m$.
The same holds for the corrections after choosing the truncation
precision. During cut changes the designated direct edges are left
alone. In fact the initial entrance and exit degrees are at least
$K$, and between successive positive cuts one may always increase
the cut above all stated bounds. By the aligned choices in
Lemma~\ref{lem:chart} all these moves fix the short points with
their specified phases. At equal charts the edge identifications
can preserve the chosen labels since those occurrences are present
at both ends and the remaining multiplicities agree. Thus this word
realizes the desired pair in the transported names.

\begin{proof}[Proof of Theorem~\ref{th:mixing}]
Necessity is Lemma~\ref{lem:necessary}. For sufficiency choose a
sufficiently large $K$ in the normalization sequence. Vanishing
at $m$, with the alignment chosen as in Section~\ref{sec:lift}, gives
\eqref{eq:zeroomega}. Proposition~\ref{prop:poly} supplies
the polynomial pair, Proposition~\ref{prop:real} the analytic path,
and Lemma~\ref{lem:tracking} the exact integral tracking. The buffer,
temporary stabilization and finite-cut arguments just given realize
the transported pair. Undoing the decorated endpoint changes
realizes the original pair. Forgetting the periodic assignment
gives the unprescribed assertion. Effectivity at $m$ follows from \eqref{eq:counts},
the terminating symbol calculation in Section~\ref{sec:character}
and the finite word graphs of \eqref{eq:Omega}. No choice of $K$
or analytic precision is needed to perform that test.
\end{proof}

\subsection{A finite sufficient condition}\label{subsec:finite}

We isolate what the last three sections give at a single cutoff.
This also specifies the scope of the formal verification. For this
statement only, start with any two weighted graphs of the form
\eqref{eq:normalized}, with $n\ge3$ marks and a common hub. Thus
$I-N_i$ has nonnegative integral coefficients and zero constant term.
Write $q_a=1-t/a$. Suppose
\begin{equation}\label{eq:window}
\begin{gathered}
 0<h<r<1,\qquad r<R,\qquad K=2k,\quad k\ge1,\\
 b\ge\max\{24,k,16+n+1/(2(1-r))\},\qquad
 0<\theta\le b^{-24},\qquad r^k\le\theta^4 .
\end{gathered}
\end{equation}
Use $e=b^5\theta$, $u=b^3\theta$, $\rho=1-1/b$.

\begin{prop}[One-cutoff test]\label{prop:onecut}
The unit expansions of the two graphs are strong shift equivalent
over $\N$ if all the following finite data are supplied. The word,
with a time adjustment, induces $U$ on the mark generators.
If the entries of $B_0$ and $d$ generate the unit ideal of $\Z[t]$,
it induces $L$ from \eqref{eq:full} on the entire module.
\begin{enumerate}
\item $A_i,B_i$ vanish modulo $t^K$ and $(Q_i)_{<K}=D$ for a common
diagonal matrix with $\|D\|_R\le\rho$.
\item $U,W\in\mathcal E_k(n)$ are given by words with
$U\equiv I\bmod t^K$. The matrices in \eqref{eq:full} are polynomial
over $\Z$ and satisfy $L N_0=N_1 J$.
\item Real polynomials $p,p',\sigma,\sigma'$ satisfy
\[
 d=q_r p,\qquad \det N_0=q_h p',\qquad
 \|1-\sigma p\|_R,\ \|1-\sigma'p'\|_R\le1/2 .
\]
With $f>0$, $p(r) f^2=1$, set $x_i=f A_i(r)$ and
$y_i^\top=f B_i(r)$. Both are strictly positive. Every ratio of
two entries in the same $x_i$ is at most $b$. Each entry of
$x_i y_i^\top$ is at most $e$.
\item There is a row $w$ with
\[
 w(d(I-Q_1)-A_1 B_1)(h)=0,\qquad
 w x_1>0,\qquad w U(h)x_0>0 .
\]
\item There are polynomial matrices $T_i$ with $2\|T_i\|_R\le e$ and
\[
 q_r T_i=\sigma\big[d(D-Q_i)-A_i B_i+p(t)(t/r)^K x_i y_i^\top\big].
\]
\item For a common integer $J_0\ge K$ let $q$ be a polynomial
with $dq\equiv1\bmod t^{J_0}$. Require entrywise
\[
 r^j \ct{j}{(Q_i+q A_i B_i)}\ge u
 \quad(K\le j<J_0),\qquad
 x_i y_i^\top\ge u+e(r/R)^{J_0}.
\]
\end{enumerate}
\end{prop}

\begin{proof}
The reciprocal bounds give $p^{-1},(p')^{-1}\in\calA_R$ by
geometric series. In \eqref{eq:tailform} we have $T_i=-\sigma p E_i$,
so $\|E_i\|_R\le e$. Thus the last condition gives the weighted
lower bound $u$ on every return from degree $K$ on. Beyond the
finite prefix, the contribution of $E_i$ is at most $e(r/R)^j$.
The block equation gives equal determinants, $U M_0=M_1 W$,
$W\equiv I\bmod t^K$ and $U(r)x_0=x_1$.

In the rescaled coordinates of Section~\ref{sec:analytic}, the
high lower bound becomes $u/b=b^2\theta$ and the regular error
is at most $be$. The inverse of $C$ has norm at most $b$ and
$b^2 e\le1/2$, whence $\|L_s\|_R\le2b$. In \eqref{eq:quadratic}
we may take
\[
 a=(n+2)be(2b),\qquad na\le b^{10}\theta\le1/2.
\]
Indeed the difference of two regular blocks has norm at most $2be$
and the entries of the rescaled pole part have weighted supremum
at most $be$ each. The correction per weighted coefficient is at most
$4(na)^2(be+b)\le8b^{21}\theta^2\le\theta$. Undoing the scaling
therefore leaves at least $\theta$ on the high returns, and the
absolute weighted coefficients of $M_s$ are at most
$b(b+2be+\theta)\le b^3$. The proof of \eqref{eq:backpole}
applies unchanged. The null row $w$ in the test is a positive
multiple of $w_1^\top$ by its pairing with $x_1$, and $w U(h)$
is a positive multiple of $w_0^\top$ by the block equation and
the other pairing. Thus the lifting step applies.

Use Lemma~\ref{lem:tracking} with its explicit constants.
Since $12A\le b^{17}\theta^4$, its smallness condition holds.
In the notation of the buffer argument take $z=b^3$,
$c_0=\theta^2$ and use $\rho$ as an upper bound for $D_{ii}(r)$.
Write $R_b=Kn^2(c_0+x)$ for the buffer bound to distinguish it
from the analytic radius $R$. With $v=n(12A)\le b^{18}\theta^4$,
\[
 e_0=b^3(3v+2v^2)\le5b^{21}\theta^4\le\theta/4,\qquad
 b e_0\le\theta^2/2\le b\big(c_0-(c_0+x)\rho\big).
\]
Here $x=r^k\le\theta^4$. Also $2R_b\le b^4\theta^2\le1$.
Putting $v'=2nR_b$ gives
\[
 e_1=(z+e_0)(2v'+(v')^2)\le6b^8\theta^2\le\theta/4 .
\]
This leaves $\theta/2>r^{2K}$, enough for the doubled construction.
Finally $q_r/d=1/p$ is regular with value $f^2$ at $r$, so all
boundary arguments apply with $\sqrt\kappa=f$. The weighted
operations therefore give strong shift equivalence by unit
subdivision. The route calculation gives the assertion on the marks.
The unit ideal condition makes the hub generator a polynomial
combination of them, and all private interiors are delayed
combinations of the original generators.
\end{proof}

These data can be taken algebraic for the pairs constructed in
Sections~\ref{sec:matching}--\ref{sec:lift}. Choose a sufficiently
large integral $b=e^{o(H)}$ bounding the constants in
\eqref{eq:window}, the column ratios and twice the diagonal inverse
norm. Increase it so the regular errors and leading products at
$r$ are at most $b\eps/6$ and the weighted high returns are at
least $2\eps/b$. This is possible by
Proposition~\ref{prop:normalize}. Set $\theta=\eps/b^4$.
Both remaining inequalities in \eqref{eq:window} hold for large
$K$ since $\eps$ decays exponentially in $H$, while $r^k$ decays
exponentially in $K$. One may also use any sufficiently close
algebraic choice with slack in these inequalities.

Choose $R>r$ rational sufficiently close to $r$ so the reduced
factors are units, $\|D\|_R\le\rho$ and $\|E_i\|_R\le e/3$.
Take polynomial truncations of the reciprocal series for
$\sigma,\sigma'$. The residual bounds then hold and
$\|\sigma p\|_R\le3/2$. The expression in brackets defining
$q_r T_i$ vanishes at $r$, so $T_i$ is polynomial and its bound
follows from $T_i=-\sigma p E_i$. Choose $J_0$ so that
$e(r/R)^{J_0}\le u$. The last test follows by the high lower bound
and its limit, taking $q$ to be the truncated inverse of $d$.
The null vector may be obtained over the real algebraic numbers
by linear algebra. All checks on supplied algebraic data are finite.
No uniform size bound on these witnesses is needed.

The Lean results for this one-cutoff criterion are
\textsf{certificate\_to\_sse} for ordinary strong shift equivalence,
\textsf{certificate\_to\_action} on the marks and
\textsf{certificate\_to\_word} on all generators with the unit ideal
hypothesis. The last includes a literal product assertion for every
supplied nonnegative representative. The lemma
\textsf{common\_certificates} constructs shared polynomial witnesses
over the reals given the analytic bounds with slack. The formal proof of the general decision theorem uses additional
results on periodic points, graph preparation and component actions.

\begin{example}[An elementary word with a forbidden first step]\label{ex:forbiddenfirst}
Let $n=3$, $K=b=2^{16}$, $k=K/2$, $r=1/2$,
$R=r(1+1/K)$, $\delta=2^{-512}$, $\theta=\delta/b^4$,
$d=1-2t$. Use the all-ones column $\one$ and take
\[
 U=[I-t^k e_{12},I-t^k e_{21}]
   =\begin{pmatrix}
     1+t^K+t^{2K}&t^{3k}&0\\
     -t^{3k}&1-t^K&0\\
     0&0&1
    \end{pmatrix},\qquad W=I .
\]
Define the two desired return matrices first,
\[
 F_0=\delta\,\one\one^\top(2t)^K/d,\qquad
 F_1=I-U+U F_0 .
\]
The commutator acts by left multiplication, starting on the right
with $I+t^k e_{21}$. This first factor alone would give $-1$ in
position $(2,1)$ of the degree $k$ return coefficient.

Nevertheless let $x_0=y_0=y_1=2^{-256}\one$ and $x_1=U(r)x_0$.
Take
\[
 A_i=x_i(2t)^{3K},\qquad B_i=y_i^\top(2t)^K,\qquad
 Q_i=(F_i)_{<4K}.
\]
These are integer polynomials. For example the denominators in $x_1$
divide $2^{2K+256}$, and $F_0$ has integral coefficients.
Every entry of $x_i y_i^\top$ lies between $\delta/2$ and
$2\delta$. In \eqref{eq:tailform} we have $D=E_0=0$ and
\[
 E_1=I-U+\delta\,(U(t)-U(r))\,\one\one^\top(2t)^K/d .
\]
This is polynomial of degree below $4K$. For $K\le a\le2K$,
$\|(t^a-r^a)/d\|_R\le aR^a$ by geometric summation.
There are at most three monomials in each row of $U-I$.
To bound the change of radius, Bernoulli's inequality gives
$(1-1/K)^{K/8}\ge 7/8$. Since $(1-1/K)(1+1/K)<1$,
we obtain $(2R)^K\le (8/7)^8<3$. Hence
$\|E_1\|_R\le(9+162K\delta)r^K<\delta/4$.
Thus all the high weighted returns are at least $\delta/4$, so
the $Q_i$ are nonnegative. From degree $4K$ on the series agree
with $A_i B_i/d$ alone. We have the required graphs and the full
block equation since $U A_0-A_1$ is divisible by $d$ over $\Z$
by primitivity of $1-2t$.

Take $h$ the positive root of
$\det N_0=1-2t-3\delta(2t)^K$ and $w=\one^\top U(h)^{-1}$.
Then $0<h<r$, $w M_1(h)=0$ and $w U(h)=\one^\top$.
In fact, with $a=h^k\in(0,1)$ the row is
\[
 w=(1-a^2+a^3,\ 1+a^2+a^4-a^3,\ 1),
\]
so all three entries are positive.
Use $p=f=\sigma=\sigma'=1$. We have
\[
 p'=1+(1-2h)\sum_{j=1}^{K-1}(t/h)^j,\qquad
 \|1-p'\|_R\le9K\delta
\]
since $1-2h=3\delta(2h)^K$. Take $T_i=-E_i$, $J_0=32K$
and the truncated inverse of $d$ for $q$. Indeed
$(r/R)^{J_0}\le2^{-32}$ and $u=\delta/b$, $e=b\delta$.
All the tests hold, including \eqref{eq:window}. Thus the two
unit expansions admit an SSE even though using the displayed
word directly fails.
\end{example}

The Lean theorem \textsf{Forbidden.example\_result} checks the
negative coefficient and the conclusion for every pair of unit
expansions. It uses symbolic powers throughout. In particular, the
identity
\[
 (t^a-r^a)/(1-2t)=-r^a\sum_{j=0}^{a-1}(2t)^j
\]
accounts for the support and norm of each polynomial correction.

\section{Returning to original time and joining components}\label{sec:components}
\running{Irreducible components}

We use forward \emph{row} products in this and subsequent sections.
For an intertwiner $AU=UB$ its action is realized if some positive
word has product $U B^a$ for some $a\ge0$. Recall the conversion to
column actions in Section~\ref{sec:positive}.

\subsection{Transient vertices, phases and matchings}

Order the strongly connected components upper triangularly. A vertex
on no cycle is a singleton component with zero diagonal. Eliminate it
by the factorization
\begin{equation}\label{eq:transient}
 \begin{pmatrix}C&a&X\\0&0&b\\0&0&D\end{pmatrix}
 =\begin{pmatrix}I&X\\0&b\\0&D\end{pmatrix}
   \begin{pmatrix}C&a&0\\0&0&I\end{pmatrix}
 \ \longrightarrow\
 \begin{pmatrix}C&CX+ab\\0&D\end{pmatrix}.
\end{equation}
Empty end blocks are permitted. Two nilpotents both reduce to a
single zero, and \eqref{eq:word} shows nilpotence is preserved. We
henceforth assume every vertex belongs to a recurrent irreducible
component. Write $P_i,Q_i$ for paired diagonal blocks once a matching
is fixed.

Let $L$ be a common multiple of all component periods on both sides.
Each irreducible component of period $p$ has cyclic classes indexed by
$\Z/p$, called phases, with an internal step advancing the phase by
one. The restriction of the $p$th power of the diagonal block to any
of its phases is a primitive \emph{return}. On the set of phases of an
endpoint define $\calR_d$ by existence of a path of length $d\bmod L$.
If a pair is allowed, every specified pair of vertices in those classes
can be joined at all sufficiently large lengths in that residue by
padding the two ends internally with multiples of $L$. Thus
$\calR_0$ is the reachability order of the primitive phase blocks of
the $L$th power. Distinct phases of the same original component are
incomparable. Appending internal paths of lengths $1$ or $-1\bmod L$
shows that advancing the target phase takes $\calR_d$ to
$\calR_{d+1}$. The dual rule holds at the source. In particular
simultaneous phase rotation preserves all relations, and
$\calR_1\calR_0,\calR_0\calR_1\subseteq\calR_1$.

Given a nonnegative shift equivalence
\begin{equation}\label{eq:se}
 AU=UB,\qquad VA=BV,\qquad UV=A^\ell,\qquad VU=B^\ell ,
\end{equation}
make $\ell$ a positive multiple of $L$ by increasing the reverse
factor by a power, leaving $U$ unchanged. The bipartite graph of
$U,V$ has square $\diag(A^\ell,B^\ell)$. Every vertex is recurrent.
Each bipartite component has period two and one primitive class on
either side since all recurrent blocks of the square are primitive.
This matches the phases, and each matched rectangle of $U,V$ has no
zero row or column by recurrence inside the bipartite component.

A forbidden phase pair on the $A$ side has zero block in $UV$.
Using the matched rectangles in this product forces both $U,V$ to
vanish in the forbidden positions. Since
$B^{\ell+nL}=V A^{nL}U$, the order on the $B$ side is contained
in that on the $A$ side and conversely. From
$A^{1+\ell+nL}=U B^{1+nL}V$ and the matched rectangles we get
$\calR_1^B\subseteq\calR_1^A$ and likewise equality. For each phase the
unique minimal target in $\calR_1$ under the common order is its
internal successor, since the successor permutation preserves
$\calR_0$. The matching therefore commutes with succession. Its orbits
match the original irreducible components with equal periods. Their
reachability orders agree since any path can be padded at the end to
length zero modulo $L$ by changing the ending phase. In a common upper
triangular ordering, $U,V$ are upper triangular and their diagonal
rectangles give shift equivalences on the components.

\begin{theorem}[Extension criterion]\label{th:extension}
After transient elimination and the nilpotent case, $A\SSE B$ if
and only if there exists a nonnegative shift equivalence as in
\eqref{eq:se} such that, for each paired irreducible component, the
diagonal action on one matched phase is realized between its two
primitive returns. In the sufficient direction the entire $U$ is
realized up to a common power. For a fixed shift equivalence between
the reduced graphs, realization of its full product up to delay is
itself equivalent to these tests on the selected returns.
\end{theorem}

The Lean counterpart of the first assertion is
\mbox{\textsf{extension\_criterion}}. Its quantifier over shift
equivalences is handled in Section~\ref{sec:arithmetic}. The theorem
\mbox{\textsf{prescribed\_reduction}} treats a fixed action. The file
also constructs recurrent models and primitive returns.

\subsection{Necessity and lifting a primitive return}

Call a rectangle filtered for two vertex labelings if a nonzero
entry goes from a label to a weakly larger one. For source labels
$g$ and a rectangle $R$ define target labels
\[
 (R_*g)(y)=\max\bigl(\{g(x):R(x,y)>0\}\cup\{0\}\bigr).
\]
This rule composes since the entries are nonnegative. If $RS$
is filtered for $g$, both $R,S$ are filtered for $g,R_*g$ in
their respective directions. Indeed $S(y,z)>0$ implies $g(x)\le g(z)$
for every contributor $x$ to the maximum. The new matrix $SR$ is
filtered too. Taking the rectangles between equal labels is
multiplicative, as any contributing intermediate label is trapped
between the two equal labels. Thus projection to a label carries
a whole positive word to a word with its actual restricted product,
including through transient intermediate vertices.

Use the common component order for $g,h$ at the two ends of
\eqref{eq:se}. Every target column of $U$ contains a positive
entry from its matched component, so $U_*g=h$. Also
$(A^b)_*g=g$ for any $b$, since every vertex has internal paths
of every length ending there. Projection of a realizing word with
product $A^bU$ therefore gives the desired component products.
Conversely any positive word gives a shift equivalence by
\eqref{eq:word}, with precisely its forward product.

On a matched pair $P,Q$ of period $p$, append shifts until the
exponent $b$ in $P^b U_{ii}$ is divisible by $p$. Replace each
step $(R,S)$ by the step $(R,S(RS)^{p-1})$ on the $p$th powers.
The product is unchanged. Apply the same projection argument, now
labeling by matched phases. The initial power preserves phases
and the product meets every target column on the matching.
This gives the asserted word on each primitive return.

For the converse on one component, let its consecutive links be
$C_0,\ldots,C_{p-1}$ with primitive return
$D=C_0\cdots C_{p-1}$. Choose phase zero to be the tested one.
For $p>1$ there is a positive word to the cyclic graph on $p$ copies
of phase zero with link $D$ at $0\to1$ and identities elsewhere.
For $j=p-1,\ldots,1$ take as forward factor the block diagonal
identity except for the current link $j\to j+1$ in position $j$.
The reverse rectangle is the current cyclic matrix with this link
replaced by the appropriate identity. Reversing the product pushes
the link back to its predecessor. The forward product on phase zero
is identity. On reversing this word append shifts to make the
round-trip length $bp$ for some $b$, giving the reverse product
$D^b$ there.

If $D=RS\to SR$ is a return step, factor out $R$ at phase zero
in this construction, leaving $S$ at link zero and moving $R$ to the
last link. Push $R$ back through phases $p-1,\ldots,1$ as before. The
new first link is $SR$ and the total forward rectangle is
$\diag(R,\ldots,R)$. For $p=1$ use the given step. Lift the return word
this way and undo the second cyclic presentation. The aligned component
word has the required action on phase zero up to a power of the return.
To see literal equality after a further delay, let $F$ be that
product and $G=P^a U_{ii}$ the desired product with the same delay
on phase zero. The rows there agree. Both products intertwine
$P,Q$. From a given vertex, take $r\le p$ steps to phase zero.
The corresponding rows of $P^rF$ and $P^rG$ agree, hence so do
those of $P^pF$ and $P^pG$ by right multiplication by $Q^{p-r}$.
This proves the assertion for every row even on singular matrices.

An irreducible nonnegative integer block of spectral radius one is a
permutation cycle. Otherwise branching gives two closed walks of the
same length at one vertex by repetition, contradicting spectral radius
one. With the matched phases aligned, a nonnegative shift equivalence
of two such cycles with lag a multiple of $L$ has both diagonal
component rectangles equal to identity, by the unit products on
single phases.

\subsection{Preparing the connections between components}

Call a strict pair of components \emph{active} if at least one has
Perron value greater than one. This is the same test on both sides
since paired blocks have the same nonzero spectrum. We also say
that a component with Perron value greater than one branches.
For a cut write
$M=\left(\begin{smallmatrix}C&X\\0&D\end{smallmatrix}\right)$.
The table gives two positive steps preserving both diagonal
superblocks and changing the cross block.
\begin{equation}\label{eq:cutfactors}
\begin{array}{c|c|c}
\text{new cross block}&\text{forward}&\text{reverse}\\ \hline
 CX&\begin{pmatrix}I&X\\0&D\end{pmatrix}&\diag(C,I)\\[3pt]
 XD&\diag(I,D)&\begin{pmatrix}C&X\\0&I\end{pmatrix}
\end{array}
\end{equation}
Call these left and right cuts. Replace $L$ by a sufficiently large multiple so that
each internal $L$th power dominates identity and has diagonal at
least two on components of Perron value greater than one. This
follows from primitivity on the phases, or by taking common
multiples of closed walks, including two equal-length choices at
every vertex in a component with branching. This enlargement preserves the
phase relations by the padding property. A cut iterated a multiple
of $L$ times now preserves all positive entries.

We use the following support argument separately at each end.
Fix the vertex set, component order and diagonal blocks. Consider
graphs on this set obtainable by filtered words, with the diagonal
blocks unchanged at the end. Here both rectangles at each step
are filtered, so the diagonal products are themselves realized by
words in both directions. Choose a graph $M$ with the largest number
of nonzero entries. This maximum exists since the vertex set is
finite. Any further such change retaining every positive position
cannot add a new one. Write $x\leadsto y$ for a path in $M$ of
length one modulo $L$. We claim
\[
  M(x,y)>0\quad\text{if }x\leadsto y
     \text{ and their component pair is active}.
\]

First, a path of length divisible by $L$ ending at $u$ in level $i$,
followed by an edge $u\to v$ to a strictly higher level, forces a
direct edge from its start to $v$. Apply the left cut after $i$ with
that power. The entire prefix lies in the first superblock.

Next let $u\to v$ be such a strict edge, to level $j$. Suppose $j$
branches. Given internal edges $x\to u$ and $y\to v$, choose an
internal path of length $a$ from $v$ to $y$ with $L\mid a+1$.
Close the edge to a walk and repeat the walk $L$ times to do this.
Apply the right cut after $i$ with exponent $L+a+1$, obtaining $M'$.
Row $u$ dominates twice row $y$. Indeed for each edge $y\to w$
use $u\to v$, either of two length-$L$ internal loops at $v$, the
return to $y$, and the edge to $w$ with its full multiplicity.
Row $y$ has not changed. For $f=e_{uy}$ put $D=M'-fM'$. The entries
of $D$ retain the support of $M'$ and
\[
 M'=(I+f)D \ \longrightarrow\ D(I+f)=D+Df .
\]
The resulting graph has $x\to y$. Both factors are filtered and
the diagonal blocks are unchanged. Maximality proves $M(x,y)>0$.

If level $i$ branches, take internal $u\to x,v\to y$ and a return
of length $a$ from $x$ to $u$ as above. A left cut after $i$ with
exponent $1+a+L$ makes column $v$ dominate twice column $x$, by
following any edge into $x$, the return to $u$, two choices of
loop there and the edge $u\to v$. With $f=e_{xv}$ take
$D=M'-M'f$. The step $D(I+f)\to(I+f)D$ forces $x\to y$.

The backward rule in the first case implies the forward rule as
well. For two internal forward edges make their return lengths
equal by padding the shorter with internal $L$-loops. Use the
backward rule along these returns. Thus from a strict edge on an
active pair we may move both ends forward by internal paths of
any equal length. For $x\leadsto y$, split a witnessing path at
its last strict edge $u\to v$. If the suffix after this edge has
length $e$, prepend $e$ internal steps ending at $x$. The new
prefix to $u$ has length divisible by $L$. The first rule gives a
direct edge to $v$, and moving both ends forward $e$ steps gives
$x\to y$. This proves the claim.

For the two preparations let $F_A,G_A$ and $F_B,G_B$ be their
forward and reverse products, with lengths $d_A,d_B$. Use
$G_A U F_B,G_B V F_A$ as the new equivalence. Its lag is
$\ell+d_A+d_B$. Its diagonal is realized up to powers by
concatenating the diagonal words. The two preparations can move
phases differently. No agreement of phase names throughout the
preparations is required. Returning through $F_A,G_B$ after
realizing the new product gives the original $U$ up to a power
by \eqref{eq:word}.

Write $A,B,U,V,\ell$ for the prepared data, increasing the reverse
lag by a power so $L\mid\ell$. Put $P=\diag(P_i)$ and $Q=\diag(Q_i)$.
Let $k$ bound the row sums of $Q$, and take $t=Lk$. On active pairs
we have the finite estimates
\[
 (P^t(A-P)P^t)_{xy}\ge k\quad(x\leadsto y\text{ in }A),
 \qquad (Q^t(B-Q)Q^t)_{xy}\ge k\quad(x\leadsto y\text{ in }B).
\]
One diagonal factor gives at least $2^k$ copies of the direct edge
and the other gives at least one.

\subsection{Cut diagrams and cancellation on a stable image}

Apply the steps \eqref{eq:cutfactors} at the same cuts to both systems.
On an upper triangular intertwiner $Z$ keep its diagonal superblocks
and transform its cross block $W$ by
\[
 W\longmapsto C_A W\quad\text{for a left cut},\qquad
 W\longmapsto W D_B\quad\text{for a right cut}.
\]
A direct multiplication with the cross-block equation of $AZ=ZB$
gives both the new intertwining equation and $F_A Z'=Z F_B$ for
the forward cut rectangles. These transformations preserve composition.
For example the left cross block for successive maps $Z,Y$ is
\[
 Z_L C_B Y_{12}+C_A Z_{12}Y_R
   =C_A(Z_LY_{12}+Z_{12}Y_R).
\]
The right case uses the suffix equation $D_BY_R=Y_R D_{\rm target}$.
They take identities to identities and the endpoint endomorphisms to
the new ones. In particular the transformed shift equivalence retains
its lag.

Use the ordered pairs $(A,B)$ and $(B,A)$ for $U,V$ respectively.
The relation $F_A U'=U F_B$ composes literally over any common
list of cuts. If each exponent is divisible by $L$, every edge
after the cuts expands into a path of length one modulo $L$ in
the graph before them. Thus every path expands preserving its
length residue, by concatenation.

Let $p$ now denote the number of original components and $n_B$ the
number of vertices of $B$. Choose $m$ divisible by $L$, at least $Ln_B$ and
positive, large enough that all diagonal actions are realized
with products $H_i=P_i^m U_{ii}$. This just appends shifts to
the component words. Take their direct sum by acting on one
component at a time, using identity forward rectangles on the
others. Write $d$ for the resulting word length, $H,K$ for its
forward and reverse products. Then
\begin{equation}\label{eq:H}
 H=\diag(H_i),\qquad HK=P^d,\qquad KH=Q^d,\qquad QK=KP .
\end{equation}
$K$ is also block diagonal. For a permutation pair the diagonal
lag products are identities, so $U_{ii}=H_i$ is a permutation
matrix. Indeed a pair of mutually inverse nonnegative integral
matrices permutes the indecomposable elements of the free positive
monoids, namely the standard basis vectors.

Choose $n$ large with $L\mid d+n$ and write $q=d+n+t$.
Perform $q$ left cuts at each boundary in descending order,
then $q$ right cuts at each boundary in ascending order. Use bars
for the images and write $B'=\bar B$, $Z=\bar A^m\bar U$.
Then there are strictly upper block triangular, nonnegative
integral $D,E,T$ such that
\begin{equation}\label{eq:leftdiv}
 \bar A=P+P^q D P^q,\qquad B'=Q+Q^q E Q^q,\qquad
 Z=H+P^q T,
\end{equation}
where $D\ge A-P$ and $E\ge B-Q$. Indeed the left cut after $i$
supplies the left power in row $i$, the last row of the prefix.
Later left cuts leave that row unchanged. Right cuts combine
blocks from the same row and retain its left factor. The right
cut before $j$ supplies the right power in column $j$, the first
column of the suffix. Subsequent right cuts leave that column
alone. In the middle factors, every other power acting on the
prefix or suffix dominates identity. The same reasoning on the
image of $A^m U$ gives the asserted left factor for $Z$.

We use a general identity for words. If a word from $P$ to $Q$ has
product $H$, then for any nonnegative integral $Y$ there is a word
\[
                P+HY\ \longrightarrow\ Q+YH
\]
with product $H$. In the elementary case $H=R$, replace the reverse
rectangle $S$ by $S+Y$. For a concatenation with products $H_1,H_2$
use $H_2Y$ for the first part and $YH_1$ for the second. The new
middle matrices agree.

Set $J=Q^{n+t}K=KP^{q-d}$, so $HJ=P^q$. Apply the identity
with $Y=JDP^q$. We obtain a word from $\bar A$ to $C$ with
product $H$, and a factorization of $Z$ as follows.
\begin{align}
 C&=Q+JDP^q H,& W&=I+JT,\label{eq:residual}\\
 \bar A H&=H C,& HW&=Z.\nonumber
\end{align}
In particular $C$ has diagonal $Q$ and $W$ has identity diagonal.
The difference $\Delta=CW-WB'$ is killed by $H$, hence by $Q^d$
using \eqref{eq:H}. Every column of $\Delta$ lies in
$\im Q^{n+t}$ over $\Q$. Indeed the strict parts of $C,B',W$ all
start with this power, their diagonal terms cancel and multiplication
by $Q$ preserves its image. Take $n$ at least the order of $Q$.
The image has stabilized, $Q^d$ acts injectively on it, and
$\Delta=0$. No inverse for any $H_i$ is needed.

We need a lower bound at positions $(x,y)$ on active pairs where
$(Q(W-I))_{xy}>0$. Since $\bar V H$ has diagonal $Q^{m+\ell}\ge I$,
\[
     (B')^{m+\ell}=\bar V H W\ \ge\ W.
\]
Prepending a $Q$ edge and expanding the cuts gives $x\leadsto y$
in $B$. Hence $B'_{xy}\ge k$ by \eqref{eq:leftdiv} and the prepared
bound, since $Q^{q-t}\ge I$. To bound $C$, set $J_0=Q^n K$, $R_0=H Q^{d+n}$. Then
\[
 C=Q+J_0(P^t D P^t)R_0,\qquad J_0 H=Q^{n+d}\ge I.
\]
Choose $x',y'$ with $J_0(x,x')H(x',x)>0$ and $V(y,y')H(y',y)>0$.
The second choice uses the diagonal $Q^{m+\ell}$ of $V H$.
Both choices preserve levels and $R_0(y',y)>0$. A length-$b$
path from $x$ to $y$ in $B$, $b\equiv1\bmod L$, gives a path
from $x'$ to $y'$ in $A$ since $H\le A^m U$ and
$A^m U B^b V=A^{m+b+\ell}$. Thus $x'\leadsto y'$, and the
prepared bound in $A$ gives $C_{xy}\ge k$ as required.

\subsection{Scheduling the remaining integral shears}

Process the strict blocks of $W$ by descending original component rows
and within each row $i$ by descending columns $j>i$. Use a unit event
for each unit $f=e_{uv}$ prescribed by $W_{ij}$. The product of the
forward factors $I+f$ is exactly $W$, since all forward cross terms
vanish in this order. At a current matrix $M$ the reverse factor is
$(I-f)M$ and the update is $M+Mf-fM$ since $fMf=0$.
Later component rows already equal $B'$ and earlier rows can only gain.

Block $ij$ begins at $c$ and finishes its events at $c'$,
with
\begin{align}
 c&=\sum_{h>i} C_{ih} W_{hj},\nonumber\\
 c'&=c+Q_i W_{ij}-W_{ij}Q_j
   =B'_{ij}+\sum_{i<h<j} W_{ih}B'_{hj}.\label{eq:cd}
\end{align}
For the first formula the completed later row factors right multiply
the still unprocessed rows. Larger columns of the same row cannot have
altered this column by upper triangularity. The second formula is
$CW=WB'$ on this block. In particular a finished row equals the
target after all the subtractions prescribed by smaller columns.
During column $j$, an already processed column $k'>j$ has value
\begin{equation}\label{eq:later}
 B'_{ik'}+\sum_{i<h<j}W_{ih}B'_{hk'}
       +W_{ij}^{\mathrm{remaining}} B'_{jk'}.
\end{equation}
This follows from \eqref{eq:cd} on column $k'$ by successively
removing the completed contributions. Thus subtracting $f B'_{jk'}$
is legal. Columns to the left receive no subtraction. We need only the
guard in the current block of $(I-f)M$.

For an active pair, schedule the $b$ units at any entry of multiplicity
$b>0$ at times $1/b,\ldots,b/b$, with ties in any order. Just before an
event $f$ at time $\tau$, let $F$ be the amount fired in the block and
$\delta=F-\tau W_{ij}$. The entries are in $[-1,0]$ and
$\delta+f\le0$. The current block of $(I-f)M$ is
\[
 (1-\tau)c+\tau c'+Q_i\delta-(\delta+f)Q_j .
\]
The last term is nonnegative. A loss from $Q_i\delta$ is at most
the maximum row sum of $Q_i$ and can occur only where $Q_i W_{ij}$
is positive. At those positions $c\ge C_{ij}$ and $c'\ge B'_{ij}$
both supply at least $k$, as proved above.

For two permutation components regard entries of $c$ as tokens at
positions of the rectangle. Put
\[
 b=W_{ij}Q_j,\qquad T(X)=Q_i X Q_j^{-1}.
\]
Each event moves a token from its position in $b$ to the position
given by $T$. Thus $c'=c+T(b)-b\ge0$. We claim that every orbit
used by $b$ starts with a token somewhere on it.

Suppose $W_{ij}(u,v)>0$. There is a path of length $N=m+\ell$
from $u$ to $v$ in $C$. Indeed
\[
 H W\bar V H=\bar A^{m+\ell} H=H C^{m+\ell},
\]
$H_i$ is a permutation and $\bar V H\ge I$. Write $Q_i u$ for
the successor vertex with the row convention. After $a$ internal
steps the first exit is from $Q_i^a u$ to $z$ in a higher
component. Shorten the remaining $N-a-1$ steps by deleting
repeated states in the graph recording the vertex and the length
residue modulo $L$. The new length $r$ is congruent to $N-a-1$
and is less than $Ln_B\le m$. Extend this suffix by $m-r$ steps
in cycle $j$. It ends at $Q_j^{a+1}v$ since $L$ divides $m,N$.
Consequently $(C-Q)C^m$ is positive at
$(Q_i^a u,Q_j^{a+1}v)$, on the same $T$-orbit as $(u,Q_jv)$.

To see the token in $c$, on block column $j$ we have
\[
 H(C-Q)C^m=(\bar A-P)\bar A^m H
 \ \le\ (\bar A-P)\bar A^m\bar U=H(C-Q)W.
\]
Here $H_j=U_{jj}=\bar U_{jj}$ and the other blocks in that column
of $H$ are zero. Remove the permutation $H_i$ in row $i$ and use
$c=((C-Q)W)_{ij}$. This proves the claim.

Greedily perform any remaining move with a token at its origin.
If stuck with nonzero remaining count $r'$, then
$c'=\mathrm{current}+T(r')-r'\ge0$ forces the predecessor of each
position with a remaining move to have a remaining move too.
The whole orbit would be waiting with no token, contradicting
conservation of the positive total there. The later-column guard
\eqref{eq:later} holds independently of these choices.

\begin{proof}[Conclusion of Theorem~\ref{th:extension}]
We have realized $W$ and reached $B'$. The equal-length cut words at
the two endpoints have length $d_*=2q(p-1)$ with forward products
$L_A,L_B$ and target reverse $R_B$. By the intertwiner diagrams the
whole positive word has forward product
\[
 L_A H W R_B=L_A Z R_B=A^m U L_B R_B=A^{m+d_*}U .
\]
Undoing the preparations realizes the original action up to a common
power. Necessity was proved above.
\end{proof}

\section{Selecting all component actions simultaneously}\label{sec:arithmetic}
\running{Simultaneous arithmetic}

We give the arithmetic decision needed to apply
Theorem~\ref{th:extension}. This avoids any oracle for shift
equivalence, for automorphism groups of shifts, or for the indices of
their dimension images.

\subsection{Filtered stationary isomorphisms}

Fix a matching of the phase sets preserving the successor permutation
and the order $\calR_0$ as in Section~\ref{sec:components}. All such
matchings can be enumerated. For $A$ use row vectors and write
\[
 V_A=\im A^d,\quad T_A=A|_{V_A},\quad s_A=T_A^L,\quad
 M_A=V_A\cap\Z^{\#A},\qquad G_A=\bigcup_{k\ge0}M_A s_A^{-k}.
\]
Here $d$ is at least the order $\#A$ and images in this subsection are
rational row images. The Fitting projection $\pi_A$ onto $V_A$ along
$\ker A^d$ is rational, and $T_A$ is invertible. The stationary row
group is $G_A$. In fact $[x,j]$ has representative
$x\pi_A T_A^{-j}$, which after multiplication by a sufficiently
large $s_A^k$ is the integral row $x A^{kL-j}$. Equality is precisely
eventual equality of the rows. The analogous notation applies at $B$.

For an upward closed subset $E$ of the phase order use
$V_{A,E}=V_A\cap\Q^E$ with coordinates supported on these phases.
This subspace is preserved by $s_A^{\pm1}$. The projection $\pi_A$,
a polynomial in $A^L$ by the Fitting decomposition of that power,
preserves $\Q^E$ as well. A signed filtered isomorphism for the matching
is a rational linear isomorphism $u:V_A\to V_B$ commuting with one-step
time, carrying $G_A$ onto $G_B$ and the indicated subspaces onto their
matched subspaces. It has integral representatives
\begin{equation}\label{eq:clear}
 xU=(x\pi_A)u s_B^a,\qquad yV=(y\pi_B)u^{-1}s_A^b
\end{equation}
for large $a,b$. These can be found by testing successively, since
there are finitely many coordinate rows. The matrices have
$\calR_0$ support by the principal upsets. They intertwine $A,B$ and
their products are $A^{(a+b)L}, B^{(a+b)L}$ for large $a,b$.
Conversely a nonnegative shift equivalence respecting the matching,
with reverse lag adjusted to a multiple of $L$, gives such a signed
filtered isomorphism. The reverse preserves the same filters after
inverting the lag power on the stable ranges.

On phase diagonals $U,V$ give signed shift equivalences between
matched primitive blocks of $A^L,B^L$. On an original component of
period $p$ their restriction to one matched phase likewise gives a
signed equivalence of the two primitive $p$-step returns with lag
$(a+b)L/p$. Indeed, diagonal blocks in a common upper triangular
order preserve products and the original one-step equations on
components hold. On the return, increasing an exponent in
\eqref{eq:clear} changes the indicated forward action only by a power
of the return. Actions on such diagonals compose with the clearing
exponents added.

\subsection{Perron signs suffice for positivity}

Matched primitive diagonal blocks have equal nonzero spectra.
The numerical sign by which a phase diagonal of \eqref{eq:clear}
takes one positive left Perron vector to a multiple of the other is
nonzero, since the reverse product is a power. It is computable over the
real algebraic numbers and unchanged by further clearing. These signs
multiply under composition. Alternatively one may determine a sign
with integers alone. For a phase diagonal $R$ and the source primitive
block $P$ in $A^L$, compute $P^j R$ until its entries are all strictly
positive or all strictly negative. Primitive convergence and the
nonzero Perron multiplier prove that one of these events occurs.
Multiplication by the positive left Perron row shows that the
observed sign is the required one.

\begin{lemma}\label{lem:sign}
A signed filtered isomorphism yields a nonnegative shift equivalence
by \eqref{eq:clear} for sufficiently large exponents if and only if all
its phase signs are positive.
\end{lemma}
\begin{proof}
Necessity follows from nonnegativity and the power products. For
sufficiency take $C=A^{qL},D=B^{qL}$ for a common $q$ large enough
that positive entries fill exactly the phase order on each side.
Write $Z=U$ after increasing the forward exponent until the matched
diagonal blocks are strictly positive. Then $CZ=ZD$. Let $H$ be the
block diagonal of $Z$.

The following weighted comparison gives a finite delay. Take a
strictly increasing rank $r$ on the phases with values in $[0,d]$,
for instance the size of the strict lower set. Take an integer
$a\ge1$ bounding every entry of $|Z|+CH+HD$, with absolute values
entrywise. Set $b=a^{d+1}$ and define block diagonals
\[
 X_{ii}=b a^{r_i} H_{ii},\qquad Y_{ii}=a^{d-r_i} H_{ii}.
\]
We claim that
\begin{equation}\label{eq:weights}
             CY\le YD,\qquad CY+XD\le bZ+CX .
\end{equation}
On diagonal blocks use $(CH)_{ii}=(HD)_{ii}$ and
$a^{d-r_i}(CH)_{ii}\le b H_{ii}$, since $H_{ii}$ has integral
entries at least one. In a strict block $i<j$ denote corresponding
entries of $CH,HD,Z$ by $u,v,z$. Both $u,v$ are at least one.
Writing $x=a^{r_i},y=a^{d-r_j}$ gives
\[
 yu\le ayv\le a^{d-r_i}v,\qquad
 yu+bxv+b|z|\le bx(u+v+|z|)\le bxa\le b a^{r_j}u .
\]
All forbidden entries are zero.

Multiply the second inequality of \eqref{eq:weights} on the left
by $C^k$ and on the right by $D^{n-k}$ and sum from $k=0$ to $n$.
The terms with $X$ telescope. Each term with $Y$ dominates
$C^{n+1}Y$ by the first inequality. Thus
\begin{equation}\label{eq:convolution}
 (n+1)C^{n+1}Y+XD^{n+1}\le(n+1)b C^nZ+C^{n+1}X .
\end{equation}
At every $n\ge a^{2d+1}$ we have $X\le nY$. Hence
$(n+1)b C^n Z\ge C^{n+1}Y$, strictly positive at all allowed
positions. Further powers of $A^L$ preserve nonnegativity. The
reverse has the same phase signs, so the argument applies to it too.
\end{proof}

\paragraph{Finite bounds using only integers.}
Even the preliminary diagonal sign step has a direct bound.
On one pair of matched blocks, now write $C,D$ for strictly
positive integer matrices and $Z,V$ for signed intertwiners
with $ZV=C^l,VZ=D^l$. One can make the lag an integral number
of these steps and at least two by increasing the reverse
exponent. Choose $b,c\ge1$ bounding all products $C_{ik}D_{hj}$
and satisfying $|Z||V|\le cC$, respectively. Then $C^{2n}Z$
has one strict sign for $n\ge b^2c^2$.

Indeed let $T(W)=CWD$. For $P\ge0$ any entry of $T(P)$ is at
most $b$ times any other. If $T(W)$ has neither strict sign,
at a nonpositive entry $T(|W|)\le T(|W|-W)$. Comparing each
side to the desired position costs a factor $b$ each. Using
$-W$ as well gives
\[
             T(|W|)\le b^2\big(T(|W|)-|T(W)|\big).
\]
A strict sign persists. If none has occurred by step $n$, sum
the losses after applying the remaining powers of $T$. Each
$T^{n-k}|T^kZ|$ dominates $|T^nZ|$, whence
\[
                 (n+b^2)|T^n Z|\le b^2 T^n(|Z|).
\]
Multiply on the right by $|V|$. The left side dominates
$(n+b^2)C^{2n+l}$. In the right side use
$D^n\le D^{n+l}\le |V|C^n|Z|$ to bound it by
$b^2c^2 C^{2n+2}\le b^2c^2 C^{2n+l}$. This proves the assertion
since $T^nZ=C^{2n}Z$.

The ordered comparison in Lean includes the proof
of Section~\ref{sec:components}. It checks both bounds above
and constructs a reverse matrix when one exists. For arbitrary
integral $R$, \textsf{ordered\_iff} decides whether $RB^a$
for some $a\ge0$ is the forward map of a nonnegative shift
equivalence. The theorem \textsf{word\_decision} reduces the
corresponding positive word problem to a supplied primitive test.
The bit bounds of Section~\ref{sec:fixed} use a different argument.

\paragraph{The choice of time for the sign test.}
The exponent that fills the phase blocks need not be $L$.
Replacing $L$ by any positive multiple leaves $G_A$ unchanged,
since a row which has become integral remains integral at every
later time. The same holds at $B$. If a pair of cleared matrices
is nonnegative at exponents $a,b$, then further independent
delays $i,j$ give the pair $A^i U,B^j V$, with lag increased
by $i+j$. This follows by moving the powers through the two
intertwining equations. The two delay progressions are cofinal.
Consequently a sign test made at a time filling the blocks decides
positivity for all sufficiently large $a,b$ in \eqref{eq:clear},
without a restriction on their difference.

The Lean proof uses the fixed rows of the Fitting projection as the
stable space. The representative of $[x,j]$ is the unique stable row
$v$ with $vA^j=x\pi_A$. Theorems \textsf{Clearing.Rep.equal} and
\textsf{Clearing.group\_iff} check the equivalence relation and the
description of the group. The theorem
\textsf{Clearing.FilteredIso.lemma\_sign} starts with a linear
isomorphism of these spaces and proves the criterion for independent
delays. The converse construction is
\textsf{Clearing.intrinsic\_of\_lag}.

\subsection{The signed existence problem}

Take the direct sums $V=V_A\oplus V_B$, $M=M_A\oplus M_B$,
$T=T_A\oplus T_B$, and $s=T^L$. In row convention form the finite
dimensional rational algebra
\[
 D=\{X\in\End_{\Q}(V):XT=TX,\ 
       (V_{A,E}\oplus V_{B,E})X\subseteq V_{A,E}\oplus V_{B,E}
          \text{ for all upsets }E\}.
\]
These are finite rational linear conditions. Form the full integral
order $\Lambda=D\cap\End_\Z(M)$ in lattice coordinates. The element
$s$ belongs to $\Lambda$, is central in $D$ and is invertible in $D$.
The ring of elements of $D$ preserving $M[1/s]=\bigcup_{a\ge0}M s^{-a}$
is precisely
\[
 O=\Lambda[1/s]=\bigcup_{a\ge0}\Lambda s^{-a},
\]
by clearing finitely many lattice generators. With $e,f$ the projections
onto the two summands, signed existence is exactly equivalence of these
idempotents in $O$, namely
\begin{equation}\label{eq:corners}
 x\in eOf,\qquad y\in fOe,\qquad xy=e,\qquad yx=f .
\end{equation}

Let $J$ be the Jacobson radical of $D$, the intersection of its
maximal left ideals. It is two-sided, since for every maximal left
ideal $M$ and $a\in D$ the kernel of $z\mapsto za+M$ is either
maximal or all of $D$. Recall that $x\in J$ exactly when every
$1+yx$ has a left inverse. Indeed a proper left ideal generated by
$1+yx$ would lie in a maximal one, which could not also contain $x$.
Conversely, if a maximal left ideal misses $x$, adding $Dx$ gives
$D$, so some $1+yx$ belongs to the ideal.

We compute $J$ as the nullspace of the regular trace pairing
$(x,y)\mapsto \tr(L_x L_y)$, where $L_x$ is left multiplication.
This nullspace is a two-sided ideal by cyclicity. Write $n=\dim D$ and put $k=n+1$.
The map $L_{x^k}$ is bijective on $x^kD$ by stabilization of the
images. Choose $c$ with $x^{2k}c=x^k$. Multiplying $x^kcx^k$ and $x^k$
on the left by $x^k$ gives the same result. Injectivity on $x^kD$
therefore gives $x^kcx^k=x^k$, so $e=x^kc$ is idempotent. If $x$ lies in
the nullspace, $\tr L_e=0$. An idempotent has trace equal to its
rank, so $e=0$ and $x^k=0$. Consequently every $yx$ is nilpotent
and the geometric sum inverts $1+yx$. This proves one inclusion.
For $x\in J$ we have $e\in J$ and $1-e$ has a left inverse,
forcing $e=0$. Thus every element of $J$ is nilpotent, so
$\tr L_{xy}=0$ for $x\in J$ and all $y$.

In fact $J^n=0$. If $W=J^a=JW$ had a nonempty minimal
list of left generators, the last would be a combination of the
list with coefficients in $J$. Moving its own term to the left and
using a left inverse would remove it. Hence the powers decrease
strictly until zero. Also a finite subfamily of the maximal left
ideals has intersection $J$, by finite dimension. The regular module
of $D/J$ therefore embeds in a finite sum of simple modules and is
semisimple. Compute quotient coordinates and denote images by bars. In particular
$\bar O=\bar\Lambda[1/\bar s]$.

Equivalence in \eqref{eq:corners} holds if and only if it holds after
reduction modulo $J$. For the reverse implication lift the two corner
maps, projecting with $e,f$ to place them in the required corners.
The products differ from the respective corner identities by elements
of a nilpotent ideal, hence are invertible in those corners by finite
geometric series. The lifted forward element has a left and a right
inverse between the corners and these coincide. In the quotient the
question is precisely isomorphism of the left modules
$\bar O\bar e,\bar O\bar f$, by evaluating module maps at the two
idempotents.

\begin{lemma}\label{lem:localized}
Let $D$ be a semisimple rational algebra, $\Lambda$ a full integral
order, $s\in\Lambda$ central and invertible in $D$, and
$O=\Lambda[1/s]$. Given idempotents $e,f\in\Lambda$ one can decide
whether the left modules $Oe,Of$ are isomorphic. One can also compute
a finite generating set of $O^\times$.
\end{lemma}
\begin{proof}
We use two standard facts about ordinary lattices over a semisimple
order. These are finiteness of isomorphism classes at fixed rank,
and effective isomorphism and automorphism group algorithms.
Section~\ref{sec:lattice} proves both directly, with explicit finite
bounds. We indicate the general theorems giving them as well.

In the rational module $D e$ set $P=\Lambda e$. Consider the graph
of full left $\Lambda$-lattices $N$ with $N[1/s]=Oe$, joining
$sN\subseteq N'\subseteq N$ by an undirected edge. All neighbors of
$N$ are effective finite lists from the subgroups between $sN,N$ or
$N,s^{-1}N$, by finite abelian quotient arithmetic and checking
stability under a basis of $\Lambda$. The localization is automatic
for every neighbor by the inclusions. The graph is connected. Finite
generation gives $s^a P\subseteq N\subseteq K=s^{-b}P$ for some
nonnegative $a,b$. First go from $P$ to $K$ by powers and then along
the chain $N+s^j K$ for $0\le j\le a+b$. Consecutive terms satisfy
the edge condition.

Two isomorphic vertices have isomorphic neighbor lists since a module
isomorphism extends rationally and commutes with $s$. Jordan--Zassenhaus
finiteness \cite[p.~544, Theorem (2.4)]{Bass} gives only finitely
many isomorphism classes of these order lattices, applying it to the
opposite ring if necessary. Isomorphism is decidable by the
Grunewald--Segal arithmetic orbit algorithm
\cite[Algorithms A and B]{GS}, as also summarized in \cite[p.~239]{Dixon}. Indeed
in integral bases it is simultaneous conjugacy of the tuples of
left multiplication matrices for a basis of $\Lambda$, under the
whole $\GL_r(\Z)$ for the lattice rank $r$. This is a rational
representation on the space of matrix tuples with the full integral
general linear group as arithmetic group. Explicitly, one may take
the graph of this representation in a larger general linear group,
acting also by its defining $r$-dimensional block on a zero vector.
Its integral points are exactly the graph over $\GL_r(\Z)$, since
a block diagonal integral matrix with integral inverse has the same
property on both blocks. The graph is defined over $\Q$ by explicit
equations. This gives an arithmetic group of index one in the integral
points with immediate membership test. Unequal ranks are rejected.
Witnesses can be enumerated on a positive answer. Consequently a
breadth-first search keeping one vertex per isomorphism class stops
without a prescribed bound on the class count. Every class occurs
by connectedness and the neighbor property.

Test whether $\Lambda f$ is isomorphic to one of the retained vertices.
If so, localization gives the desired isomorphism. Conversely pull
$\Lambda f$ back along an isomorphism $Oe\to Of$. The inverse image
is a full lattice in $De$ by rational extension, and its localization
is $Oe$, so its class occurs on the list.

For units use the graph with $e=1$. Every left-module isomorphism
between vertices extends to right multiplication by some $v\in D^\times$.
Localizing gives $Ov=O$, so $v\in O^\times$, and the multiplier
is read off by evaluating the rational extension at $1$. Retain such
a transporter from each enumerated neighbor to its chosen class
representative. The stabilizer of $\Lambda$ is the group of integral
points of the algebraic centralizer in $\GL_r$ of its left multiplication
tuple. It has effective generators by the arithmetic group generator
algorithm \cite{GS}. These generators and the retained transporters
generate $O^\times$. In fact every vertex reached along a path is a
chosen representative times a word in the transporters and their
inverses. Transfer the next edge back by the inverse of that word
to reduce to a listed neighbor. For $\Lambda v$ one has representative
$\Lambda$, hence $\Lambda v=\Lambda w$ for such a word $w$ and
$v w^{-1}$ is in the base stabilizer.

For clarity about the output, write $M_v$ for the matrix of right
multiplication by $v$ on coordinate columns in an order basis.
Then $M_{uv}=M_vM_u$. Thus applying each generating matrix to
the column of $1$ gives coordinates of a generating list of units.
Reversing the order of the factors of a word does not affect this
conclusion.
\end{proof}

Applying the lemma in the quotient decides \eqref{eq:corners}.
On success the original signed filtered isomorphism can also be
recovered by enumeration of elements of $O$ and testing the two
inverse equations.

\subsection{One finite list for every finite image}

Make the same algebra construction on the source summand alone. Its
localized order has unit group equal to the entire group of signed
filtered automorphisms of $G_A$. We need only its images in finite
groups. The algebra before quotienting need not be semisimple.

\begin{lemma}\label{lem:allimages}
Let $D$ be any finite dimensional rational algebra, $\Lambda$ a full
integral order, $s\in\Lambda$ central and invertible in $D$,
$O=\Lambda[1/s]$. One can compute a finite list in $O^\times$ whose
images generate the image of $O^\times$ under every homomorphism to
a finite group.
\end{lemma}
\begin{proof}
As above let $J$ be the rational radical and take bars in $D/J$.
Compute generators of $\bar O^\times$ by
Lemma~\ref{lem:localized}. Any lift in $O$ of a unit is a unit,
since lifting an inverse gives products in $1+(O\cap J)$ which are
invertible by nilpotence. Effective lifts follow from the known
lattices or enumeration of localized expressions.

The kernel has a descending filtration
$U_j=1+(O\cap J^j)$ starting at $j=1$ and ending at the identity.
Modulo $J^{j+1}$, multiplication in the $j$th layer adds the
deviations from $1$, since $2j\ge j+1$.
For every $j$ before the filtration ends, choose integral generators
of $\Lambda\cap J^j$ as an additive group, and include $1+x$ for
every such generator $x$. One may instead lift a basis of the
image lattice in $J^j/J^{j+1}$. Both choices are computable by
integral linear algebra.

Let the finite target have order $b$. We claim that the listed
units generate the image of the kernel. Suppose they already
generate a group containing the image of $U_{j+1}$. Take $x\in
O\cap J^j$ and $k$ with $s^kx\in\Lambda$. There are $i\ge0$ and
$l\ge k$ with $s^i-s^{i+l}=ba$ for some $a\in\Lambda$, by comparing
powers at multiples of $k+1$ in $\Lambda/b\Lambda$. Hence
\[
                   x=s^l x+b y,\qquad y=s^{-i}a x\in O\cap J^j .
\]
The first summand is integral. The second is the deviation of
$(1+y)^b$ modulo $J^{j+1}$, and this unit has trivial image. Thus
$1+x$ differs from a product of the listed units, their inverses
and $(1+y)^b$ by a member of $U_{j+1}$. Descending induction proves
the claim. Adding one lift of each quotient generator gives the
assertion for $O^\times$. The list is independent of $b$.

Section~\ref{sec:space} gives a version using all integral deviations
in a bounded box. For each quotient generator $v$, with common
coordinate denominator $d$, the lift in that version is
\[
        s^{-k}\,\iota(\bar s^k v),\qquad
        k=(\rank\bar\Lambda)\lceil\log_2 d\rceil ,
\]
where $\iota$ is a fixed additive section of the integral quotient.
The box test and these lifts only use the order data.

\end{proof}

\subsection{The character on rational time factors}\label{subsec:spectral}

We can describe the self-character more precisely. In particular
the nilpotent part of the arithmetic calculation can be omitted
when computing the joint image. The following argument is separate
from the finite generation argument above.

Use columns in this subsection. Let $V$ be a finite-dimensional
rational space, $T$ an invertible map preserving a full lattice $L$
in the sense $TL\subseteq L$, and write
\[
       M=L[1/T]=\bigcup_{a\ge0}T^{-a}L,\qquad t=T^{-1}.
\]
In an integral basis this is a stationary module. Write
$\theta_j(M,u)$ for the character of an automorphism $u$ commuting
with time. It extends to a rational map on $V$.
One can also pass from any stationary module of an integer matrix
to this form using its stable rational column range, as in the row
calculation at the beginning of this section. The characteristic
determinant is unchanged, so Lemma~\ref{lem:invariance} applies.

\begin{lemma}\label{lem:latticeindependence}
The character is additive for an invariant rational subspace
and the corresponding quotient, using the intersection and image of
$M$ there. For fixed rational $T,u$ it is independent of the choice
of $L$ for which $TL\subseteq L$ and $uM=M$.
\end{lemma}
\begin{proof}
For additivity let $W$ be invariant under $T,u$. Both are bijective
on $W$. Thus $M\cap W$ and the image of $M$ are obtained by
localizing $L\cap W$ and $L/(L\cap W)$ respectively. Use a lattice
basis starting with a basis of the saturated sublattice $L\cap W$.
The presentation $I-tT$ is block upper triangular, with the two
indicated presentations on the diagonal.

Take determinant-one polynomial pairs for the two diagonal
automorphisms as in \eqref{eq:pair}, adding separate identity
slots. They extend to an upper triangular pair for $u$.
Indeed, on a generator of the quotient block the required image
differs from the one given by the chosen diagonal left matrix by
an element of the submodule. Lift that difference using the first
block generators, giving the upper right block of the left matrix.
It takes all relations into relations, so there is a unique right
matrix. Injectivity of the two diagonal presentations forces this
matrix to be upper triangular with exactly the two chosen right
diagonal blocks. Both full matrices have determinant one.

Compute \eqref{eq:relative} using separate determinant coordinates
for the two diagonal blocks, as in the direct sum argument.
A normalizer is a product of the two diagonal normalizers and
an upper rectangle, since the diagonal presentations are invertible
modulo $t^j$. Similarly use separate lifts of the diagonal polynomial
matrices and an upper rectangle on each side. Collect all upper
rectangles to one side by the rectangular conjugation rule, including
the determinant and spare slots in their respective blocks.
The remaining diagonal comparisons are central. The collected
rectangle projects to identity, so its parameters are zero and
its lift is trivial. This proves additivity.

For independence, the two modules are commensurable. Indeed their
lattices are commensurable and $M/bM$ is finite for every integer
$b>0$ by the rank bound in Lemma~\ref{lem:lists}. The intersection
is invariant under both maps and their inverses. Any such
finite-index subgroup $N\subset M$ has the same stationary form,
using $N\cap L$, since multiplication by a power of $T$ puts any of
its elements in that intersection. It suffices to prove equality of
the characters for $N\subset M$. Refine the finite quotient by a
composition series for the commuting actions of $T^{\pm1},u^{\pm1}$.
The preimages are of the same stationary form. We may therefore
assume $M/N$ simple for these actions.

This simple quotient is a finite field $E$ additively, with $T,u$
acting by multiplication by two nonzero elements. In fact it is
a simple module over the commutative ring generated by the four
actions and the integers, hence a quotient by a maximal ideal.
Choose a generator $\xi$ of $E^\times$, and write the two multipliers
as $\xi^a,\xi^b$ with $a>0$, $b\ge0$. Let $p$ be the characteristic.
Take an integral companion matrix $C$ lifting the minimal polynomial
of $\xi$ over the prime field, in the convention of multiplication
by its variable. Its determinant is prime to $p$. On
\[
        P=\Z^{[E:\mathbb F_p]}[1/C^a]
\]
take time $C^a$ and automorphism $C^b$. These give exactly the
quotient actions on $P/pP=E$, since localization leaves this
reduction unchanged. The kernel $pP$ is isomorphic to $P$ with
both actions by multiplication by $p$.

Form the subgroup of $M\oplus P$ consisting of pairs with equal
images in $E$. It has finite index and is stationary by the
intersection argument. Projection to $M$ is onto with kernel $pP$,
and projection to $P$ is onto with kernel $N$. Both kernels are
intersections with rational invariant subspaces. Applying additivity
in the two ways and suppressing the automorphisms gives
\[
          \theta_j(pP)+\theta_j(M)=\theta_j(N)+\theta_j(P).
\]
The terms for $pP$ and $P$ agree. This proves independence.
\end{proof}

For a nonzero algebraic integer $\alpha$ put $F=\Q(\alpha)$ and
\[
 \calU_\alpha=\{\beta\in F^\times:
    \alpha^a\beta,\alpha^a\beta^{-1}\text{ are algebraic integers for some }a\ge0\}.
\]
Define $\xi_j(\alpha,\beta)$ on this group by taking time
multiplication by $\alpha$ and automorphism multiplication by
$\beta$ on $F$ with an admissible lattice. For example use the
additive lattice of the ring generated over $\Z$ by $\alpha$
and the two indicated algebraic integers. This is a full lattice,
since monic relations bound the powers needed to span the ring,
and localization makes $\beta$ a unit. Independence was just
proved. For a finite list take a common such ring. It follows
that $\xi_j(\alpha,\cdot)$ is a homomorphism to $B_j$.

\begin{theorem}[Determinant formula]\label{th:detcharacter}
Take one $\alpha$ from each conjugacy class over $\Q$ of eigenvalues
of $T$. Put $r=\dim_\Q V$ and
\[
 V_\alpha=\ker(T-\alpha I)^r\ \subseteq V\otimes_\Q\Q(\alpha),
 \qquad d_\alpha(u)=\det_{\Q(\alpha)}(u|_{V_\alpha}).
\]
Then $d_\alpha(u)\in\calU_\alpha$ and
\begin{equation}\label{eq:detcharacter}
             \theta_j(M,u)=\sum_\alpha \xi_j(\alpha,d_\alpha(u)).
\end{equation}
In particular the character of every unipotent automorphism is zero.
\end{theorem}
\begin{proof}
Fix $a\geq 0$ large enough that
\[
             g=T^a u,\qquad h=T^a u^{-1}
\]
both preserve $L$. Such a common power exists by applying the
definition of $M$ to the images of a lattice basis under $u$ and
$u^{-1}$. We prove the formula first for commuting maps $g,h$
preserving $L$ and commuting with $T$, with $gh=hg=T^k$ for some
$k\geq 0$. In particular $g$ acts invertibly on $M$. This covers
the displayed pair with $k=2a$, and also $g=T$, $h=I$ with $k=1$.

Pass to a rational composition series for the commuting operators
$T,g,h$. Every factor inherits a full lattice by intersection and
projection. Lemma~\ref{lem:latticeindependence} gives additivity on
the left. On the right, scalar extension is exact and so is passage
to the generalized $\alpha$-eigenspace. Indeed, set $D=T-\alpha I$
after scalar extension. In dimension $r$ the kernels of the powers
of $D$ stabilize by exponent $r$, so the space is the direct sum of
$\ker D^r$ and $\operatorname{im}D^r$. Any map commuting with time
preserves both summands, using a common exponent at least as large
as all the dimensions. Thus a surjection is still onto on the first
summands, and the kernel there is the first summand of the kernel.
Determinants multiply in these exact sequences. The determinant on
an absent primary summand is one.

On a nonzero simple factor $W$, the minimal polynomial $p$ of time
is irreducible. The kernel of any polynomial in time is invariant
under all three operators, so every nonzero polynomial operator is
invertible. This proves the assertion by factoring $p$. Let $\alpha$
be the chosen root of $p$ and make $W$ a vector space over
$F=\Q(\alpha)$ by letting $\alpha$ act as $T$. Both $g,h$ are
$F$-linear. The only primary determinant needed on $W$ is
$\det_F g$. To see this directly, the contraction
\[
         F\otimes_\Q W\longrightarrow W,\qquad b\otimes x\longmapsto b x
\]
kills the image of $D$. Modulo this image, $\alpha\otimes x$ equals
$1\otimes Tx$. By addition and multiplication the same relation
holds for every $b\in\Q[\alpha]=F$ in place of $\alpha$, with
$Tx$ replaced by $b x$. Hence the kernel of contraction is exactly
$\operatorname{im}D$. Separability of $p$ makes the primary
summand $\ker D$ complementary to this image. Contraction therefore
identifies that summand with $W$ and intertwines $g$. All other
chosen roots give zero primary summands on $W$.

Write $e=\dim_F W$. A nonzero vector and its first $e-1$ iterates
under $g$ give an $F$-basis. Indeed, a $g$-invariant $F$-subspace
is invariant under $g^{-1}$ by finite dimensionality, hence also
under $h=\alpha^k g^{-1}$. Simplicity proves the assertion by
taking the span of the iterates. The same argument applies to $h$.
Both operators satisfy monic integral polynomials by
Cayley--Hamilton on the inherited lattice. Their minimal polynomials
over $F$ thus have algebraic-integer coefficients, since their
roots are algebraic integers. In the respective cyclic bases the
two companion matrices have entries in the ring of integers
$\mathcal O_F$. In particular
\[
        d=\det_F g,\qquad d'=\det_F h,\qquad dd'=\alpha^{ke}
\]
give $d,d'\in\mathcal O_F$ and $d\in\calU_\alpha$.

In the cyclic basis for $g$ use the lattice $\mathcal O_F^e$.
The adjugate identity gives $\alpha^{ke}g^{-1}$ integral on this
lattice, so the change is allowed by
Lemma~\ref{lem:latticeindependence}. Let $P$ send each coordinate
vector to the next, cyclically. Then $P^{-1}g$ fixes the first
$e-1$ coordinates pointwise and acts on the one-dimensional
quotient by $d/\det P$. Its character is
$\xi_j(\alpha,d/\det P)$. A transposition fixes the kernel of
the difference of its two coordinates pointwise and acts by $-1$
on the quotient. Its character is therefore $\xi_j(\alpha,-1)$.
Factoring $P$ into transpositions and adding the two character
values gives $\xi_j(\alpha,d)$ for $g$. This includes $e=1$,
when $P$ is the identity.

This proves the two claims for $g$ on every factor and hence on
$V$. Finally
$d_\alpha(T^a u)=d_\alpha(T)^a d_\alpha(u)$, so the unit claim
passes to $u$. Subtracting $a$ times the formula for $T$ from
the formula for $T^a u$ gives \eqref{eq:detcharacter}. A unipotent
operator restricts to a unipotent operator on each primary
summand, with determinant one.
\end{proof}

\subsection{The joint finite image for one matching}

If a signed filtered isomorphism $u_0$ was found, all others are
$w u_0$ with $w$ in the source unit group, using row composition.
For each matched positive entropy component pair choose one paired
phase. Denote the two primitive returns there by $P,Q$. For this pair
take an effective $m$ as in Theorem~\ref{th:mixing}, since the signed
equivalence gives equal periodic counts. Different pairs may have
different levels.

Given any signed isomorphism, compute its tuple of all phase signs
and, on those selected returns, the classes $\Omega_m$ of the
following column maps. If $R$ is the corresponding phase rectangle
of the cleared forward $U$ in \eqref{eq:clear}, take
\[
       \calD_Q\longrightarrow\calD_P,\qquad [y]\longmapsto [R y].
\]
This is a stationary isomorphism since $PR=RQ$ and the other
rectangle supplies inverse up to a time power. One can compensate
for the clearing exponent by a power of $t$. Omitting it changes
no class by Lemma~\ref{lem:necessary}. By the conventions of
Section~\ref{sec:positive}, realization of this column map is
equivalent to realization of the desired forward row product up to
a power of the return. Positive phase sign gives the ordered hypothesis
of Theorem~\ref{th:mixing}.

Use the same periodic identifications for all arrows on each pair.
The tuple for source automorphisms is a homomorphism to a finite
abelian group by sign multiplication and character additivity. In
particular reversal of column composition has no effect on the sum.
For $w u_0$ its value is the tuple at $u_0$ translated by the value
at $w$. Thus Lemma~\ref{lem:allimages} computes the entire simultaneous
image by finite group generation. Testing whether the translate
contains the tuple with all signs positive and all characters zero is a
finite computation. There is no independence assumption on the separate
component actions.

In fact the radical generators in Lemma~\ref{lem:allimages} can be
dropped in this application. A source unit in $1+(O\cap J)$ is
unipotent on the full rational row space. On a phase take the quotient
of the stable subspace of its principal upset by that of its strict
upset. This is the stable phase space, by projecting to the phase
coordinates. Indeed $\pi_A$ preserves both supports and its phase
diagonal is the Fitting projection of the return, by the polynomial
description using $A^L$. Thus restriction and passage to the quotient
take the unit to a unipotent map on that space. The corresponding
column map is also unipotent, by \eqref{eq:dual} or the nondegenerate
row-column pairing on the two stable spaces. Here we undo the
clearing power before asserting unipotence. The Perron multiplier
is one and the full character is zero by Theorem~\ref{th:detcharacter}.
Restoring the clearing power preserves the sign and the quotient
class. Hence arbitrary lifts of the semisimple generators suffice.
In particular the character formula concerns changes of the chosen
action. The initial relative value between different endpoints is
still required.

\section{The algorithm and its termination}\label{sec:decision}
\running{The algorithm}

\begin{proof}[Proof of Theorem~\ref{th:main}]
The following procedure can use only integer and rational arithmetic.
For this take the integer period bound of Section~\ref{sec:positive},
the power test for signs in Section~\ref{sec:arithmetic} and the
lattice algorithm proved in Section~\ref{sec:lattice}.
The finite group operations are given
in Sections~\ref{sec:character} and \ref{sec:periodic}.
\begin{enumerate}
\item Remove transient vertices by \eqref{eq:transient}. Accept two
nilpotents and reject a pair with exactly one nilpotent. A zero-order
input, if allowed, is equivalent to a zero matrix by empty rectangular
factors.
\item Compute the recurrent irreducible components, their periods and
cyclic classes, and the common multiple $L$ of all periods. Compute
the orders $\calR_0$ by reachability for the $L$th powers. Enumerate
all bijections of the phases preserving these orders and the successor
permutations.
\item For each candidate matching, compute the two-object filtered
algebra and localized order of Section~\ref{sec:arithmetic}. Test the
idempotents in \eqref{eq:corners} using the semisimple quotient and
Lemma~\ref{lem:localized}. Discard a matching with no signed filtered
isomorphism. Otherwise find one $u_0$ by enumeration with the inverse
equations.
\item For that matching compute the single-object source order and
the finite list of Lemma~\ref{lem:allimages}. Choose a matched phase
for each pair of positive entropy components. For its two primitive
return matrices find an effective threshold $m$ by
\eqref{eq:counts}. Construct the finite quotient at this level by the
cyclic coordinates and the finite periodic permutations. Compute
\eqref{eq:Omega} with word length $3m+1$.
\item Evaluate the joint tuple of signs and classes on $u_0$ and on
the finite list of units. Accept if the translate of the subgroup
generated by their unit tuples contains the all-positive, zero-class
tuple. If all matchings fail, reject.
\end{enumerate}
The iteration in step 4 concerns only the finitely many selected
returns and the finitely many arrows to be evaluated in step 5.
The cyclic calculation terminates by Lemma~\ref{lem:kernel}
and the central-word procedure of Section~\ref{sec:character}.
Stable polynomial words can be obtained by the degree reduction
there. The searches over lattices terminate by
Lemma~\ref{lem:localized}. The other loops over candidate matchings,
periodic systems and finite group elements are finite. No analytic
inequality in the sufficiency proof must be tested by the algorithm.

On acceptance there is one signed filtered isomorphism with the
successful tuple. Lemma~\ref{lem:sign} gives a nonnegative shift
equivalence representing it up to a common power divisible by $L$.
Theorem~\ref{th:mixing} and the row-column conversion give the required
component return words. For a cycle the signed map at one phase is
an automorphism of $\Z$ and the positive sign forces $+1$.
Theorem~\ref{th:extension} now gives a positive word for the whole
matrices. Conversely any positive word supplies one of the enumerated
matchings, a signed filtered isomorphism with positive signs, and
realized component return actions by the necessity of
Theorem~\ref{th:extension}. Their classes vanish by
Lemma~\ref{lem:necessary}. Its tuple belongs to the translate tested
in step 5, so the algorithm accepts.

To produce an explicit witness on acceptance, enumerate finite lengths,
intermediate orders and entries of rectangular nonnegative integer
matrices together by increasing bounds and check their products.
Existence gives termination on the accepted instances. The decision
itself does not wait for such an enumeration on rejected instances.
Section~\ref{sec:space} proves a space bound for the decision by
replacing the unbounded searches for signed lifts and central word
identities with finite graph paths and the pivot calculation.
\end{proof}

\paragraph{Primitive recursion on matrix codes.}
The indicator of strong shift equivalence is primitive recursive.
This also holds for conjugacy in the two presentations of
Section~\ref{sec:intro}. To see this, use the bounded machine in the
proof of Theorem~\ref{th:space}. On input two orders and two lists
of entries, first form the binary code of
Section~\ref{subsec:bitdecision}. For order $n$ use exactly the
first $n^2$ entries, filling missing positions with zeros. This is a
bounded list operation. For $a>0$ the binary length of $a$ is one
plus the greatest $i\le a$ with $2^i\le a$. Use length one for zero.
Consequently the length calculations and all successive writes of
fields are primitive recursive.

For the fixed finite control, code each bit stack by a natural
number. Pushing a bit $b$ sends $x$ to $2x+b$ and popping sends it
to $\lfloor x/2\rfloor$. The tests of emptiness, parity and size
and the finite choice of the next instruction are primitive
recursive. Leave a halted state fixed. With $N$ the bit length of
the input code, iterate the step exactly
$2^{(N+2)^{1+\lfloor\log_2(N+2)\rfloor}}$ times and read the
answer. The bound ensures that iteration has reached a halt.
In Lean, \textsf{Machine.Bit.BoundedRun.primitive\_decision}
checks this construction. Compose with the classification for edge
shifts and the finite block presentation for forbidden lists to
obtain the two conjugacy tests. This argument bounds the decision
stage alone.

\section{Consequences and checks on the criterion}\label{sec:consequences}
\running{Consequences}

\begin{cor}\label{cor:periods}
If a nontrivial mixing shift has every least period $d\ge2$, every
ordered stationary isomorphism to another primitive system is
realized. More generally the original-time image of the dimension
action for a primitive matrix is a normal subgroup with finite abelian
quotient of the group of ordered stationary automorphisms.
\end{cor}
\begin{proof}
In the first case $\calJ_m=B_m$ by the successive rotation kernels
starting at $B_1=0$. In general the image is the kernel in
Theorem~\ref{th:mixing} of the homomorphism on ordered stationary
self-isomorphisms. At the one-point shift the statement is immediate.
\end{proof}

\begin{cor}[Finitely many named periodic points]\label{cor:finitepoints}
For primitive matrices of Perron value greater than one, one can
decide whether a decorated word has specified images for a finite
list of periodic points given by repeating words. The stationary
action can be prescribed as well.
\end{cor}
\begin{proof}
In the specified-action case first verify the ordered isomorphism
on its generators and inverse, using the stationary equations and
Perron sign. Alternatively, without specifying it, apply the signed
existence test to this one pair with its one phase. Choose $m$ as
in Theorem~\ref{th:mixing} at least every named period. Enumerate
all shift-commuting bijections $\pi$ of the systems through $m$
satisfying the specifications. For a prescribed action test for
$\delta_m(g,\pi)=0$. For variable action use a base isomorphism and
the finite image argument of Section~\ref{sec:arithmetic}, now
taking the self-character in $B_m$ with identity periodic bijection,
together with the sign. This is a homomorphism by additivity and
the target for each $\pi$ differs by the base value. Use the actual
stationary map here, compensating for any denominator clearing by
the inverse time power as in \eqref{eq:clear}. Explicitly, for
a prescribed direction on columns use the opposite direction on
rows. If the row representative there includes $aL$ extra steps,
multiply its column map by $t^{aL}$, using \eqref{eq:dual}. Forgetting the time power
would be valid only for the quotient test. Theorem~\ref{th:mixing}
proves both directions.

The input can consist of arbitrary nonempty repeated blocks, with
a start position and labels for parallel edges. Check the closing
edge of each block as well as its internal edges. Reduce each block
to its least period and retain its phase. The two periods in each
request must agree. Rule~\eqref{eq:edgecode} is independent of how
many copies of a block are given, since its value at a position uses
only that position and the next. This remains true under composition
and time translation. Thus a table test on exact periods handles
repetitions of different lengths, including several requests on
the same orbit.

Here are details of the input convention for the prescribed action
in the formalization. Write $r$ for the order of $A$. Supply the
\emph{inverse} column map $\calD_B\to\calD_A$ by the images
$[Xe_i,c]$ of the initial generators, with $X$ integral. If the
images are consistent, a power of $A$ kills $AX-XB$, so $A^r$
already does by stabilization of the kernel. Put $Y=A^rX$ and
check $AY=YB$. An ordered isomorphism has a nonnegative lag
representative. Moving to a common level shows that some $YB^a$
is a forward rectangle of a nonnegative lag pair. Conversely such
a pair gives the required ordered map with representative $YB^a$
at level $c+r+a$. Corollary~\ref{cor:poslag} bounds the search.
Each further raise of the rectangle increments the level by the
same amount. In particular the test retains the full time
correction even for singular inputs.

The Boolean procedures \textsf{Named.columns} and
\textsf{Named.variableAction} implement the two tests. For the
latter one can first compute the image modulo the cyclic subgroup
generated by the time character, then adjoin the time character
itself and close under differences in $B_m$. This recovers the
whole image because time is an ordered automorphism. Membership
is tested in $B_m$ before quotienting by any periodic permutations.
\end{proof}

\begin{example}\label{ex:exchangefixed}
In the full binary shift, prescribe exchange of the two fixed points
and pointwise fixation of the two points of least period two.
For the identity stationary action there is no such decorated word.
Indeed at $m=2$ the aligned identity has $\delta_2=0$ and the
prescribed permutation contributes $h_2\ne0$ by
\eqref{eq:exchange} and \eqref{eq:delta}. If the action is free to
vary, complementing every bit and then shifting once works. Bit
complementation is the identity step with a permutation of the
target edge labels and its stationary action is identity. It
exchanges both fixed points and the two phases of the alternating
orbit. The extra shift undoes the latter exchange and acts by $t$.
Equivalently, on the two fixed orbits the time map makes no
contribution. On the unique orbit of least period two it contributes
one rotation, with class $h_2$. This agrees with the class of the
required permutation, as the named-point criterion predicts.
\end{example}

\begin{cor}[Full shifts]\label{cor:full}
For any nonnegative integer matrix $A$ and integer $q\ge2$,
\[
 A\SSE [q]\quad\Longleftrightarrow\quad \det(I-tA)=1-qt.
\]
\end{cor}
\begin{proof}
The determinant is invariant under elementary equivalences by
$\det(I-tRS)=\det(I-tSR)$. Suppose conversely that it is $1-qt$.
Delete vertices on no closed walk by the elementary operations of
Section~\ref{sec:components}. Write $C$ for the result of order $n$.
It is nonempty, since the determinant for the empty system is one.
Its characteristic polynomial is $X^{n-1}(X-q)$. Put $D=C^n$.
Cayley--Hamilton gives $CD=DC=qD$. Every column of $D$ lies in
the rational eigenspace for $q$, which has dimension one since
$q$ is a simple root. Thus every two by two minor of $D$ vanishes.

Repeating a closed walk at any vertex gives a return of length
$j\ge n$. The identity $C^j=q^{j-n}D$ gives $D_{ii}>0$ for each
$i$. Now $D_{ij}D_{ji}=D_{ii}D_{jj}>0$, so $C$ is primitive.
For integral factors, fix an index $k$, set $c=D_{kk}$, and let
$g$ be the greatest common divisor of the entries of column $k$.
The equality $D_{ik}D_{kj}=cD_{ij}$ implies $c\mid gD_{kj}$
by taking the gcd over $i$. Consequently
\[
               U_i=D_{ik}/g,\qquad V_j=gD_{kj}/c
\]
are positive integers and $UV=D$. Cancel the nonzero row or column
in $CD=DC=qD$ to get $CU=qU$ and $VC=qV$. From $D^2=q^nD$
we get $VU=[q^n]$. These are the shift equivalence equations.
The full $q$-shift has every least period, as witnessed by words
with one distinguished symbol among copies of another. Apply
Corollary~\ref{cor:periods} with the full shift as source.
\end{proof}

\begin{cor}[Two-state mixing systems and Baker's family]\label{cor:baker}
Shift equivalence implies strong shift equivalence for a primitive
two-state matrix and any primitive partner. In particular, for every
integer $a\ge1$ the matrices
\[
 P=\begin{pmatrix}1&a+1\\a&1\end{pmatrix},\qquad
 Q=\begin{pmatrix}1&a(a+1)\\1&1\end{pmatrix}
\]
are strongly shift equivalent.
\end{cor}
\begin{proof}
An irreducible primitive two-state graph has both directions between
the states and a loop at one of them. A trip to the other state and
back with $d-2$ repetitions of the loop has least period $d$ for
each $d\ge2$, as the departure occurs just once. A shift equivalence
gives an ordered stationary isomorphism. For the displayed family
\[
 R=\begin{pmatrix}1&a+1\\1&a\end{pmatrix},\qquad PR=RQ,
 \qquad \det R=-1 .
\]
It induces an ordered isomorphism since it is positive, has an integral
inverse and acts positively on the Perron functional. Apply
Corollary~\ref{cor:periods}. More precisely, some positive word
from $P$ to $Q$ has forward product $RQ^b$ for an integer $b\ge0$,
by the row-column conversion of Section~\ref{sec:positive}.
\end{proof}

\begin{cor}[Sharpness at every stopping level]\label{cor:sharp}
For every $m\ge2$ there is an explicit primitive graph whose least
periods are exactly the integers greater than $m$, for which the
ordered stationary automorphisms modulo the realized subgroup form
the whole group $\bigoplus_{d=2}^m\Z/d$.
\end{cor}
\begin{proof}
Let $H=m+1$, $K=4H!$ and $D=H+K-1$. Use the return polynomial
\[
 P=3t^H(1+t+\cdots+t^{K-1})+t^K-t^{K+1},\qquad f=1-P .
\]
Write $p_i$ for the coefficient of $t^i$ in $P$. The support is
$[H,D]$ and every coefficient on the support is at least two.
On the vertices $0,\ldots,D-1$ put one edge from $i$ to $i+1$
when $i<D-1$ and $p_{i+1}$ edges from $i$ to zero. Thus a first
return to zero of length $i$ has precisely $p_i$ choices. This
construction uses $D$ vertices, with factorial growth in $m$.

Every closed path visits zero, so there is no period below $H$.
For a length $qH+a$ with $q\ge1$ and $0\le a<H$, use $q-1$
returns of length $H$ followed by one of length $H+a$. Mark the
last edge of this final return by using its second parallel copy,
taking first copies for all earlier returns. The distinguished edge
occurs exactly once, giving least period $qH+a$. Since every vertex
can reach zero and be reached from it, the same padding by returns
of arbitrary length at least $H$ proves primitivity.

The stationary column module has presentation $\Z[t]/(f)$.
Indeed the columns of $I-tA$ identify the generator at $i$ with
$t^i$ times the one at zero, and the remaining column gives exactly
$f$. Nonnegative polynomials in this generator represent positive
elements. Conversely multiplying the level-zero generators by any
common power of $t$ gives only such elements, so these polynomials
give the entire cone. In particular the cone is closed under
multiplication.

For $2\le d\le m$ put $u=1+t^d$. The polynomial $1+t+\cdots+t^{K-1}$
is divisible by $u$, by grouping in blocks of length $2d$.
Since $t^K\equiv1\bmod u$, this gives $f\equiv t\bmod u$.
Put $v=t^{d-1}$, $C=(f-t)/u$ and $z=1+vC$. Then $uz=1+vf$.

Here is an order check entirely in the cyclic module. In this
paragraph comparisons mean membership of the difference in its
positive cone. Substituting $P=1$ gives
\[
  1-t-t^H=2t^H P+t^K+t^{K+2}-3t^{H+K}-2t^{K+1}\ge0 .
\]
Indeed $H+K$ and $K+1$ are distinct and both are in the support
of $t^H P$. It follows that $1\ge t$ and $1-t^d\ge t^H$.
Every polynomial, in particular $z$, is bounded below by some
$-b$ with $b\in\N$ since $0\le t^i\le1$. The identity
\[
                    z=1-t^d+t^{2d}z
\]
first improves $z\ge-b$ to $z\ge-bt^H$ by iteration.
If $z\ge-bt^H$ with $b\ge1$, another substitution gives
$z\ge t^H-bt^{H+2d}\ge-(b-1)t^H$. Hence $z\ge0$.
Multiplication by $u$ is therefore an ordered automorphism.

The matrices
\[
 L=\begin{pmatrix}u&-vf\\-1&z\end{pmatrix},\qquad
 J=\begin{pmatrix}u&-v\\-f&z\end{pmatrix}
\]
are a determinant-one pair for $\diag(f,1)$ inducing this map.

At level $d$ the normalizer may be identity. We have
\[
 L=E_{12}(-u)w E_{12}(-z),\qquad
 J=E_{21}(-C)E_{12}(-v)E_{21}(-t)
\]
with the signed swap $w$ of Lemma~\ref{lem:rotation}. In $R_d$
one has $u=f=1$, $C=1-t$ and $z=1+v$. The lift of $L$ reduces
to $x_{21}(-1)x_{12}(-v)$ by the definition of the swap. Thus the
relative central word, after cyclic rearrangement, is
\[
 x_{12}(-v)x_{21}(t)x_{12}(v)x_{21}(-t)
      =\langle v,t\rangle=h_d .
\]
Transport identifies the scalar self-character with that on the
renewal graph. Here $\calJ_j=0$ for all $j\le m$ and the relative value
on a self-map is its intrinsic value. Hence at level $m$ the
character of $1+t^d$ is $h_d$ plus terms of index greater than $d$.
Descending induction gives all the coordinates, so the character
is onto. Apply Theorem~\ref{th:mixing} at the exact stopping level
$m$.
\end{proof}

Thus a nonzero relative class can obstruct a prescribed ordered
action. To obstruct equivalence of two unmarked matrices one must
also rule out cancellation by stationary automorphisms. This is
the reason for the translate test in the algorithm, as illustrated
at the first level by the phenomenon in \cite{KR}.

\section{Counting the strong classes inside a shift equivalence class}\label{sec:counting}
\running{Counting strong classes}

The decision also gives a finite classification within any one ordinary
shift equivalence class. We prove that every potential obstruction value
occurs when one is allowed to vary the endpoint. This requires a
construction, since computing a finite range group alone only bounds
the number of classes.

\begin{theorem}\label{th:count}
Given a nonnegative integer matrix $A$, its nonnegative integral
shift equivalence class splits into finitely many strong shift
equivalence classes. Their exact number and a list of representatives
are computable. In the primitive case with Perron value greater than
one, the number is
\begin{equation}\label{eq:index}
 \left[B_m:\calJ_m+\theta_m(\Aut^+(\calD_A))\right]
\end{equation}
where $\Aut^+$ means ordered stationary automorphisms and $m$ is as in
Theorem~\ref{th:mixing}. In general the answer is the number of
orbits of an explicitly computable finite group of affine permutations.
\end{theorem}

\subsection{Small representatives with prescribed character}

Fix $0<r<1$, $n\ge4$, a class $\beta\in B_m$ and a minimum
order $K\ge m$. There is a product $V$ of elementary matrices in
$\SL_n(R_0)$ such that
\[
 V\equiv I\bmod t^K,\qquad \partial_m(V)=\beta,\qquad Ve_4=e_4,
\]
with $\|V-I\|_r$ as small as desired. Here we use the reduced
Steinberg lift of the indicated word to read $\partial_m$.

Indeed express $\beta$ as a product of powers of the rotations
of Lemma~\ref{lem:rotation}, using \eqref{eq:cyclic}. At level
$b\ge K$ use exactly the same powers. For the rotation of length
$d$ take the word
\[
 H^{-1}\widetilde L H\widetilde J^{-1},\qquad
 H=h_{13}(1-t^d),
\]
where the tildes use the root words for $L,J$ in that lemma.
Expand all torus words into roots and use the polynomial
$\sum_{q=0}^{b-1}t^{dq}$ for $(1-t^d)^{-1}$. Inverse words are
formed by reversing and negating the root parameters. This
polynomial substitution is exact modulo $t^b$. Thus the product
$V_b$ projects to identity there, reduces to the specified class
at level $m$ and uses only the first three indices.

To control the size, fix $r<R<1$. At radius $R$ the geometric
sums have norm at most $(1-R)^{-1}$. All other parameters are
fixed and the number of roots is independent of $b$. By
submultiplicativity there is a constant $C$ with
$\|V_b\|_R\le C$ for all $b$. Comparing coefficients gives
\[
 \|V_b-I\|_r\le (r/R)^b(C+1).
\]
Choose $b$ large enough and take $V=V_b$.

\begin{lemma}\label{lem:saturation}
Fix a primitive system $X$ of value greater than one. Each element of
$B_m/\calJ_m$ is $\Omega_m(g)$ for some ordered stationary
isomorphism $g$ from $X$ to a primitive system.
\end{lemma}
\begin{proof}
Apply Proposition~\ref{prop:normalize} to $X,X$ and retain one
endpoint, choosing $K>m$ large enough to have at least four marks.
Keep the hub as a single vertex and write
\[
 N=\begin{pmatrix}I-Q&-A\\-B&d\end{pmatrix},\qquad
 d=1-c,\qquad F=Q+AB/d .
\]
Here $c$ counts the hub loops by length and $c(r)=1$. Take
$V$ as above with $\beta$ lifting the desired element. The
presentation $\diag(V,1)N$ has return series
\[
 F'=I-V(I-F),\qquad F'-F=-(V-I)(I-F).
\]
The polynomial blocks may now have signs. Still, $F'$ has
nonnegative integral coefficients. Indeed below $K$ the
coefficients are unchanged. By \eqref{eq:tailform} the entries of
$r^j\ct{j}F$ have a common positive lower bound $\eta$ for
$j\ge K$, and the absolute entries of $r^j\ct{j}(I-F)$ are bounded
by a constant $M$ for all $j$. Choose $M\|V-I\|_r<\eta/2$.
The convolution formula then gives the lower bound $\eta/2$ for
the weighted entries of $F'$ from degree $K$ on.

Put $P=VA/d$ and $S=B/d$. All their coefficients are integral
and eventually strictly positive in every entry. In fact $d$ has
a simple zero at $r$, with no other zero on or inside that circle.
This follows from the consecutive hub loop lengths and $c'(r)>0$.
The limits of the weighted coefficients of $P,S$ are therefore
$V(r)A(r)/(rc'(r))$ and $B(r)/(rc'(r))$. The second is positive.
Since the first times $B(r)$ is the limiting weighted coefficient
matrix of $F'$, the first is positive as well.

Write $P_0=P_{<l}$, $P_1=P-P_0$ and similarly $S_0,S_1$.
The cut at a sufficiently large common $l>K+1$ has presentation
\[
 N'=\begin{pmatrix}
 I-F'+dP_1 S_1&-dP_1\\-dS_1&d
 \end{pmatrix},\qquad
 \begin{pmatrix} V&P_0\\0&1\end{pmatrix} N
   =N'\begin{pmatrix}I&0\\-S_0&1\end{pmatrix}.
\]
The identity follows by multiplication. We verify directly that
$I-N'$ is a polynomial adjacency. Below $l$ the interfaces
$dP_1,dS_1$ vanish. From $l$ on they agree with the corresponding
coefficients of $cP_0,cS_0$ since $dP,dS$ are fixed polynomials.
Only the last $\deg c$ coefficients before the cut can contribute,
so the interfaces are nonnegative and nonzero on every mark.
The direct block $F'-dP_1S_1$ agrees with $F'$ below $2l$.
In higher degrees expand it as
\[
 I-V(I-Q)+(VA)S_0+P_0B-P_0S_0+cP_0S_0.
\]
Only the last term contributes there. Each index from $P_0,S_0$
that contributes lies within $\deg c$ of $l$, proving
nonnegativity. The direct edges at lengths $K,K+1$ join every
ordered pair of marks. Together with the interfaces they give a
strongly connected graph with consecutive loop lengths. Subdivision
therefore gives a primitive system.

The two presentations agree below $K$. Both $P_0$ and $S_0$
have order at least $K$, so their shear lifts reduce to identity.
The reduced lift of $V$ is central and has trivial constant part.
Consequently \eqref{eq:relative} with a common normalizer gives
$\beta$. The comparison fixes the fourth mark generator. Its
class is nonzero and positive on both sides, as witnessed by the
positive Perron functionals. The comparison thus has positive
stationary sign and is ordered. Lemma~\ref{lem:matched} and
transport along the normalization from $X$ prove the assertion.
\end{proof}

The same assertion in the reverse orientation follows by inverting
the isomorphism and negating the requested class. An ordered
stationary isomorphism between primitive systems supplies an ordinary
nonnegative shift equivalence. To spell this out, take nonnegative
intertwining representatives of the two inverse maps at sufficiently
high levels, as in Section~\ref{sec:positive}. Both products agree
with the corresponding time power on the stationary groups.
Multiplication by one further common power on one of the two
rectangles makes both product identities literal. This extra power
does not change the obstruction. Consequently the lemma also prescribes
the class of the column map given by a forward rectangle out of $X$.

For primitive $A$ label a partner $B$ by the class of the column map
$\calD_B\to\calD_A$ given by any such rectangle. Changing the
identification translates the label by the image of the ordered
self-group. On this group $\Omega_m$ is the reduction of $\theta_m$
modulo $\calJ_m$, by transport and use of the same normalizer at
both ends. Two partners are strongly shift equivalent precisely when
their labels agree in the quotient by this image, by composition
and Theorem~\ref{th:mixing}. Lemma~\ref{lem:saturation} proves
\eqref{eq:index}.

\subsection{Changing several irreducible components at once}

Suppose $A$ has no transient vertices. Write $P$ for its block
diagonal and order the irreducible blocks so $A$ is upper block
triangular. Choose an ordinary nonnegative shift equivalence on
each diagonal block and raise its lag to a common $n$ by
multiplying the reverse rectangle by the extra power. In block
diagonal form these data satisfy
\[
 PH=HQ,\qquad QK=KP,\qquad HK=P^n,\qquad KH=Q^n.
\]
A single sweep of the left cuts in \eqref{eq:leftdiv} suffices.
Take a common return time $q\ge n$ with a loop at every vertex.
The resulting source is $D=P+P^q X$ with $X$ strictly upper
block triangular and nonnegative. Thus for $Y=K P^{q-n}X$ we have
$D=P+HY$. Set
\[
 C=Q+YH,\qquad
 T=\sum_{j=0}^{n-1} C^{n-1-j}Y P^j,\qquad W=K+T.
\]
These are nonnegative matrices, and $Y,T$ are strictly upper
block triangular in the rectangular block sense. Immediately
$DH=HC$. Multiplying the sum on either side gives the two
telescoping identities
\[
 HT=D^n-P^n,\qquad TH=C^n-Q^n .
\]
Consequently $HW=D^n$ and $WH=C^n$. The same sum gives
$CT+YP^n=C^nY+TP$, so
\[
 CW=KP+YP^n+CT=KP+C^nY+TP=WD.
\]
This extends all prescribed component equivalences at once.
The sweep can be chosen in common for any finite family by
bounding their lags first.

For a component of period $p$ use the cyclic form of
Section~\ref{sec:components}. A shift equivalence $(R,S,d)$ on its
primitive return lifts between the two cyclic forms by repeating
$R,S$ on all $p$ diagonal positions, with lag $pd$. The two product
identities follow from the $p$th powers of the cyclic forms and
the intertwining follows on each link. Compose with the positive
words to cyclic form. This realizes arbitrary labels from
Lemma~\ref{lem:saturation} independently on all positive entropy
components. On cycles take the identity. The cut words at the source
contribute zero character on the respective returns.

\subsection{The affine action}

For each positive entropy component of the fixed reduced $A$ choose
a level $m_i$ for a primitive return, with identical choices whenever
the periodic counts agree. For example use the least integer at least
two above which all periods occur, found by bounding a tail and
testing the remaining degrees. Write
\[
 \mathcal H_A=\prod_i B_{m_i}/\calJ_{m_i}^{(i)}
\]
over those components. Each quotient uses its own primitive return
counts. The empty product is the trivial group.

An ordinary shift equivalence $U$ with source $A$ gives a permutation
between component sets, denoted $\sigma_U$, and a label $\beta_U$
in $\mathcal H_A$, using the column maps of the forward rectangles
on matched phases. This is independent of which phase is used in a
component. Indeed a consecutive link of the component gives a
positive step between the two returns, the reverse rectangle being
the product of all other links. The one-step intertwining equation
on components commutes with these changes of phase. They have zero
character, so additivity proves the assertion. For successive arrows
$U,V$, using row order, the labels satisfy
\begin{equation}\label{eq:affine}
 \beta_{UV}=\beta_U+\sigma_U^*\beta_V,\qquad
 (\sigma_U^*z)_i=z_{\sigma_U(i)} .
\end{equation}
This uses equality of the periodic counts on each matched return and
the fact that the labels take values in abelian groups. The matching
of the product is the composite, since the matched rectangles have
no zero rows or columns and their reverse products return to the
same phases after padding the lags to multiples of $L$.

For ordinary self-equivalences the permutations
$z\mapsto\beta_U+\sigma_U^*z$ form a group. Their inverses are
supplied by reverse rectangles with adjusted lag, since a time
power divisible by $L$ has identity matching and zero label.
Compute the group by applying Section~\ref{sec:arithmetic} to the
two copies of $A$, keeping every tuple with positive signs for
every matching. The possible tuples form a finite set and each
such tuple has a nonnegative representative by Lemma~\ref{lem:sign}.

\begin{proof}[Conclusion of Theorem~\ref{th:count}]
For two partners choose arrows $U:A\to B$, $V:A\to C$ and reverse
arrows $U',V'$ with the lags adjusted to multiples of $L$.
If there is a positive word $T:B\to C$, the self-arrow $UTV'$
takes $\beta_V$ to $\beta_U$ by \eqref{eq:affine} and $\beta_T=0$.
Conversely if a self-arrow $Y$ takes $\beta_V$ to $\beta_U$,
the arrow $U'YV:B\to C$ has zero label. It gives realized primitive
return actions by Theorem~\ref{th:mixing}, and the cycle actions
are automatic. Theorem~\ref{th:extension} gives $B\SSE C$.
Thus the orbits classify the partners. Every label occurs by the
preceding constructions. Transient elimination preserves both
equivalences and nilpotents give just one class. Finally enumerate
matrices, testing ordinary shift equivalence by the same procedure
with signs alone and keeping one per distinct strong class using
Theorem~\ref{th:main}. Stop at the computed orbit count. This gives
representatives and proves the theorem.
\end{proof}

\subsection{A second stopping rule for the enumeration}

There is also an enumeration that avoids computing generators for
the affine permutations. After recurrent reduction keep the
equivalence $U$ out of $A$ as part of the data of a partner.
Call two such marked partners equivalent when the prescribed
comparison $U'V$ is realizable, where $U'$ is a reverse rectangle.
Delays do not affect realizability. In particular inserting, between
two arrows, a reverse rectangle and its mate leaves the test
unchanged. Thus this is an equivalence relation. In the notation
above it is just equality of $\beta_U,\beta_V$, by the return and
extension criteria. Every tuple occurs, so the number of these
marked classes is $|\mathcal H_A|$.

This number admits finite upper certificates. At each growing
return with cutoff $m$ exhibit $s$ distinct vectors in
$\calJ_m$, giving their expressions in the rotation and exchange
generators. A bound $b$ is certified by $m!\le bs$. The exact
bound has such a certificate by taking all elements of the subgroup.
Use the product of the bounds and count a cyclic component as a
factor of one. Search concurrently for certificates of a product
bound $k$ and for $k$ recurrent marked partners with pairwise
nonrealizable comparisons. These tests are effective by
Section~\ref{sec:decision}. Equality of the upper and lower bounds
ensures that every marked class has been found. Forget the markings
and use the decision procedure to retain one matrix per strong
class. The resulting list and its length give the two outputs of
Theorem~\ref{th:count}.

\paragraph{Computing the permutation table from marked partners.}
The second stopping rule can also return the group in the
numbering of the marked classes. Let $A$ be the recurrent source,
of order $n$, and let $k$ be the number of marked classes. For
an integral square matrix $X$ consider the set of right factors
\[
 \mathcal V(X)=\{Z:\ V_x X Z U_x \text{ lifts for every marked partner }x\}.
\]
Here $U_x,V_x$ are the lag rectangles to and from $B_x$. An integral
rectangle $D$ lifts if a left delay of it is the literal forward
product of a positive word between the indicated endpoints. The
factors $Z$ are integral of order $n$. We use these sets only to
bound the search.

A delay on $X$ does not change the set, since it passes through
$V_x$. For two nonnegative self-pairs $(U,V)$ and $(W,Y)$ we have
\[
 Y\in\mathcal V(U)
 \quad\Longleftrightarrow\quad
 \text{the induced permutations agree}
 \quad\Longleftrightarrow\quad \mathcal V(U)=\mathcal V(W).
\]
Indeed the test on $x$ compares its pullbacks along the reverse
arrows $V,Y$. For the last equivalence use cancellation. If
$V_x U Y U_x$ lifts, so does a reverse, since reversing a word
only introduces a delay. Multiplying this comparison by
$V_x W Z U_x$ gives $V_x U Z U_x$ up to delay, by the lag
identities. Use the reverse for the converse. Finally $Y$ belongs
to $\mathcal V(W)$.

On the signed endomorphisms preserving a given matching,
right multiplication acts by permutations of these sets, by
taking preimages under left multiplication on the test factors.
A reverse gives the inverse. The power of time used to clear
denominators acts trivially. There are at most $2^n k^k$ states.
Indeed, record the signs and use a fixed reverse of the same signs
to correct them. After a delay the corrected pair is nonnegative.
Record its permutation of the $k$ marks. Equal records imply equal
sets by the preceding comparison and cancellation of the common
correction.

Use the finite image calculation with this action. After choosing a
bounded signed base for the matching, compose with its reverse to
obtain an endomorphism. A product of the bounded generators has
the required effect on the initial state. Remove segments between
repeated states, so at most $2^n k^k$ factors suffice. Multiply by
the base again. The resulting signed representative $X$ has
$\mathcal V(X)=\mathcal V(U)$ for the original self-pair. To see
that the remaining sign test succeeds, take $Z=V$ and the identity
marked partner. Then $XV$ lifts, so $XVU=XA^\ell$ is nonnegative
after a delay, where $\ell$ is the original lag. Hence the
positive clearing bounds apply in both directions. This gives a
computable lag bound for a representative inducing the entire
permutation. The finite rectangle search at that bound, followed
by comparison with the marked list, gives exactly the group.
The Lean theorems \textsf{SelfAction.compute} and
\textsf{SelfAction.orbit\_count} give the table algorithm and its
orbit count.

The group law on the labels can be recovered in the same
numbering. Search the binary tables on the $k$ indices, with a
candidate zero and inverse table, for an abelian group in which
every listed permutation $f$ satisfies
\[
 i+j=u+v\ \Longrightarrow\ f(i)+f(j)=f(u)+f(v).
\]
The component coordinates of \eqref{eq:affine} supply such a table.
Indeed a change of the initial phase can be made by a time shift
before restricting the lag to a primitive return. That shift fixes
the marked class. In the return quotient each coordinate then
changes by a translation, and rearranging components preserves
the displayed implication. Conversely, set $u=i+j$ and $v=0$.
It follows that $i\mapsto f(i)-f(0)$ is additive and bijective.
Thus any successful table exhibits the group as affine, even when
the table is not unique. The theorem
\textsf{AffineLabels.affine\_table} computes both tables together.

\section{An exact factorial example}\label{sec:factorial}
\running{An exact factorial example}

For a primitive $A$ let $a(A)$ be the number in
Theorem~\ref{th:count} and $i(A)$ the index of the realized subgroup
in the ordered stationary automorphism group. The two theorems give
\begin{equation}\label{eq:splitindex}
 a(A)\,i(A)=|B_m/\calJ_m|
 \ \le\ \prod_{\substack{2\le d\le m\\ b_d=0}}d\ \le\ m! .
\end{equation}
The first inequality can be strengthened to divisibility.
In the rotation coordinates of $B_m$, project onto the factors
$\Z/d$ for which $2\le d\le m$ and $b_d=0$. This is onto, by
extending a tuple by zeros. Its kernel is generated by the rotations
at periods that occur. Each of these is in $\calJ_m$, since we may
rotate one orbit of that period while fixing all the others.
Consequently $B_m/\calJ_m$ is a quotient of the product on the
missing coordinates. Its order divides the displayed product,
which in turn divides $m!$. In particular $a(A)$ divides the
product of the missing periods. In \texttt{SplitIndex.introduction}
we compute the product using \texttt{SplitIndex.missingProduct}
at the least admissible cutoff and characterize each missing period
on the actual two-sided paths.

Corollary~\ref{cor:sharp}
attains $i(A)=m!$ with $a(A)=1$. We now construct examples with the
opposite distribution. This checks in particular the distinction between
prescribing an action and allowing all ordered stationary isomorphisms.

\begin{lemma}[Dilation]\label{lem:dilate}
Let $d=\operatorname{lcm}(1,\ldots,m)$. The substitution
$t\mapsto dt$ acts as zero on $B_m$. If $f(0)=1$ and
$f\equiv1\bmod d$ coefficientwise, the scalar presentation
$f(dt)$ has zero self-character at level $m$.
\end{lemma}
\begin{proof}
The first assertion follows from Proposition~\ref{prop:dilateexact}
below, which is proved independently. Indeed $B_m$ is the product of
its primary parts for primes up to $m$, and $4\mid d$ if $m\ge4$.

For the second assertion $d$ is a unit modulo both $f(t)$ and
$f(dt)$, since both polynomials are congruent to one modulo $d$.
Thus substitution gives an isomorphism
\[
 \Z[u]/(f(u))\ \longrightarrow\ \Z[t]/(f(dt)),\qquad u\longmapsto dt.
\]
Its inverse sends $t$ to $d^{-1}u$. Every automorphism of the cyclic
module on the right is multiplication by a unit. Take the corresponding
unit on the left and choose polynomial representatives $b,b'$ of it
and its inverse. Write $bb'=1+af$. An explicit presentation pair is
\[
 L=\begin{pmatrix}b&-af\\-1&b'\end{pmatrix},\qquad
 J=\begin{pmatrix}b&-a\\-f&b'\end{pmatrix}.
\]
Both determinants are one and $L\diag(f,1)=\diag(f,1)J$.
Substitute $dt$ in the pair, its two lifting words and the
normalizer. The resulting comparison word is the substitution of
the old one. Evaluation at zero is unchanged, so removal of the
constant part commutes with this substitution. The first assertion
now gives zero.
\end{proof}

\subsection{A sharp divisibility criterion}

The next calculation uses a coloured cycle to compute the action
of substitution on a generator. For a prime $p\le m$ set
\[
 w=w(p,m)=
 \begin{cases}
 2 & p=2,\ m\ge4,\\
 1 & \text{otherwise}.
 \end{cases}
\]

\begin{prop}\label{prop:dilateexact}
For a positive integer $c$ the substitution $\sigma_c:t\mapsto ct$
kills the $p$-primary part of $B_m$ if and only if $p^w\mid c$.
\end{prop}
\begin{proof}
For $2\le j\le m$ let $P$ be the permutation matrix with an edge
$i\to i+1$ on $\Z/j$. Give each edge of this cycle $c$ colours,
so that $A=cP$. The elementary self-equivalence $(P,cI)$ with
the natural edge labels adds one to every phase and preserves
the colour at each position. Denote this operation by $E$.
The incoming relations are $g_{i+1}=ctg_i$, hence the presentation
reduces to $1-(ct)^j$. The column action of $P$ is multiplication
by $(ct)^{-1}$. Its inverse has character $-\sigma_c h_j$ by
substitution in the pair and normalizer of
Lemma~\ref{lem:rotation}. Consequently $\sigma_c h_j$ is the
periodic character of $E$ by Lemma~\ref{lem:necessary} and
\eqref{eq:delta}. In particular it is a sum of total rotations
at the separate periods and the exchange contributions
\eqref{eq:exchange}.

Fix a period $n\le m$ and write $q=p^{v_p(n)}$. There are no
$n$-periodic points unless $j\mid n$. For each orbit of least
period $n$ choose a point $x$. Write $Ex=S^{r_x}\pi x$, where
$S$ advances the position, $\pi x$ denotes the representative of
the image orbit and $r_x\in\Z/n$. We need the sum of the $r_x$
modulo $q$.

If $q\mid j$, the phase at position zero gives
$r_x=1+\operatorname{phase}(x)-\operatorname{phase}(\pi x)$
modulo $q$. Thus the sum is the number $b_n$ of these orbits
modulo $q$. The traces in every degree $a\ge1$ are $jc^a$ when
$j\mid a$ and zero otherwise. They are all divisible by $jc^j$.
By induction in $\operatorname{tr}(A^a)=\sum_{e\mid a}e b_e$
the same holds for $a b_a$. If $p\mid c$ then $q^2\mid jc^j$,
since $q\mid j$ and $v_p(n)\le j$. It follows that $q\mid b_n$.

If $q\nmid j$, choose one rotation of each cyclic colour sequence
and let $s_x$ be a shift taking the colours of $x$ to that choice.
This is unambiguous modulo $q$. Indeed if a shift $r$ preserves
the colours, then $\operatorname{lcm}(r,j)$ preserves both the
colours and the phases, so $n$ divides it. Since $q$ is a prime
power and $q\nmid j$, we have $q\mid r$. Now $E$ preserves colours,
whence $r_x+s_x=s_{\pi x}$ modulo $q$. The sum is again zero.

Suppose $p\mid c$. These two computations kill the $p$-part of
every rotation contribution. Exchange contributions have order
dividing two, finishing the proof for odd $p$. For $p=2$ only
even $j$ need be considered since $h_j$ has order $j$. Then all
orbit lengths are even. The exchange terms are supported at
indices divisible by four, so disappear if $m<4$. For larger $m$ a
second substitution by an even integer kills their $2$-parts.
Indeed at an index $e$ divisible by four each exchange contributes
a multiple of $(e/2)h_e$, and we have just proved that the
$2$-part of the image of $h_e$ has order at most two. This proves
sufficiency, using $\sigma_a\sigma_b=\sigma_{ab}$.

For necessity, at level $j$ all $jc^j$ points fixed by $S^j$ have
least period $j$. Thus the top coordinate of $\sigma_c h_j$ is
$c^j$ modulo $j$, by the phase calculation modulo $j$ itself.
Taking $j=p$ forces $p\mid c$. For the remaining case compute
$\sigma_2 h_2$ at level four. Its rotations vanish by the two
computations above. At period two the representatives starting at
phase zero correspond to the four ordered pairs of colours. The
phase change interchanges the two entries, inducing exactly one
transposition. Hence $\sigma_2 h_2=2h_4$ at this level. For $c=2a$
with $a$ odd the result is $2a^4h_4\ne0$, by the top coordinate
calculation. Reduction to a lower level commutes with substitution,
so the obstruction persists at every level at least four.
\end{proof}

\begin{cor}
Write\label{cor:spectralzero} $\det(I-tA)=1+\sum_i a_i t^i$. If
$p^{(w+1)i}\mid a_i$ for all $i\ge1$, then every signed stationary
automorphism of $A$ has zero $p$-primary character at level $m$.
The uniform exponent $w+1$ here cannot be decreased.
\end{cor}
\begin{proof}
We give a direct lattice proof which works also for singular $A$.
Set $q=p^{w+1}$ and let $n$ be the order of $A$. The order-zero
case is trivial. For $n>0$ put
\[
       \Lambda=\sum_{0\le i<n}q^{n-i} A^i\Z^n .
\]
This is a full lattice. By Cayley--Hamilton,
$A^n=-\sum_{i=0}^{n-1}a_{n-i}A^i$, so $A^n\Z^n\subseteq\Lambda$.
Applying $A$ to each summand now gives $A\Lambda\subseteq q\Lambda$,
including the last summand. In an integral basis of $\Lambda$ the
matrix is $qC$ with $C$ integral. If $D$ is the inclusion matrix and
$E$ is $A^n$ with codomain $\Lambda$, then
\[
 AD=D(qC),\qquad (qC)E=EA,\qquad DE=A^n,\qquad ED=(qC)^n .
\]
These identities give inverse stationary maps after a time correction.
They give equality of the two characteristic determinants as well,
since $D$ is rationally invertible. By Lemma~\ref{lem:invariance}
it suffices to work with $qC$.

Write $B=pC$ and $c=p^w$. On the stationary module of $cB$ write
an automorphism as $t^a U$ with $a\ge0$ and $U$ integral commuting
with $cB$. Clearing its inverse and increasing the common level gives
an integral $V$ with $VU=(cB)^l$ for some $l\ge0$. The matrix $U$
commutes with $B$. Moreover, with $k=(w+1)l$ we have
\[
                 V_0U=B^k,\qquad V_0=C^{wl}V .
\]
Thus $U$ acts invertibly on the stationary module of $B$ too.
For clarity we give the presentation pair exhibiting this fact and
its compatibility with dilation. Put
\[
 P=I-tB,\qquad H=t^kV_0,\qquad F=-\sum_{i=0}^{k-1}(tB)^i .
\]
Then $FP=HU-I$. The matrices
\[
 L=\begin{pmatrix} U&P\\ F&H\end{pmatrix},
 \qquad J=\begin{pmatrix} U&I\\ HU-I&H\end{pmatrix}
\]
satisfy $L\diag(P,I)=\diag(P,I)J$. Writing $l(X)$ and $r(X)$
for the lower and upper block shears, respectively, gives
$J=l(H)r(I-U)l(-I)r(I)$. Thus $\det J=1$, and cancellation of
$\det P$ gives $\det L=1$. The map induced by $L$ is $U$.

Substitute $ct$ for $t$ throughout this pair, its polynomial lifts
and a common normalizer in \eqref{eq:relative}. This computes the
character of $U$ at $cB$ by applying $\sigma_c$ to its character
at $B$. Hence its $p$-primary part vanishes by
Proposition~\ref{prop:dilateexact}. This argument includes $U=cB$
itself, taking $V=I$ and $l=1$. Its inverse is multiplication by $t$,
so additivity proves the assertion also for $t^aU$.

For sharpness, first suppose $w=1$. On $[p]$ use multiplication by
$p$. The $p^p$ points fixed by the $p$-th power of the shift consist
of $p$ fixed points and $(p^p-p)/p$ orbits of size $p$. By
Lemma~\ref{lem:necessary} and \eqref{eq:delta} the coordinate at $p$
of this time action is, up to orientation, $p^{p-1}-1$, a unit
modulo $p$. When $p=2$ and $m\ge4$ use multiplication by two on $[4]$.
Its character comes from that on $[2]$ by $\sigma_2$, by the same
presentation pair with $B=U=[2]$, $k=1$ and $V_0=I$.
Project to level four. The unique orbit of least period two on
$[2]$ contributes two modulo four after substitution, by the
exchange calculation. The period-three term contributes zero by
order and the period-four term is multiplied by $2^4$, hence also
vanishes. In both cases the matrix is $[p^w]$, which satisfies all
the divisibilities with $w$ in place of $w+1$.
\end{proof}

\subsection{Construction of the factorial family}

\begin{prop}\label{prop:factorial}
For every $m\ge2$ there is a primitive $A$ of order $6m$ and integer
Perron value, having precisely the least periods greater than $m$,
with $a(A)=m!$ and $i(A)=1$. Representatives of all $m!$ strong
classes can be given in order $18m$ with the same forward rectangle
in their shift equivalences to $A$. Given the $m-1$ residues of a
label, its representative can be constructed in time polynomial in $m$.
\end{prop}

\begin{proof}
\noindent\textit{Encoding the label.}
Write $\beta=\sum_{j=2}^m b_jh_j$ with $0\le b_j<j$.
Set $k=m+1$, $D=6m$ and let $[z]_e$ denote truncation through degree $e$.
Use the operation $a\circ b=a+b-tab$ to add $b_j$ copies of
$t^{j-1}$ for each $j$, starting with zero. Call the result $x_0$
and put $x=[x_0]_{m-1}$. Indeed
\[
 1-t(a\circ b)=(1-ta)(1-tb),\qquad
 1-tx=\left[\prod_{j=2}^m(1-t^j)^{b_j}\right]_m .
\]
By skew-symmetry and \eqref{eq:ds}, $\langle x,t\rangle=\beta$
in $B_m$. In coordinates in which a rotation is the positive
generator, the input residues here are the negatives of the rotation
coordinates, by Lemma~\ref{lem:rotation}.

Put
\[
 F=1-tx,\qquad r=\left[\sum_{i=0}^m(tx)^i\right]_m,\qquad
 p=[xr]_m,\qquad q=[tr]_m.
\]
Write $U(a)=I+ae_{12}$, $L(a)=I+ae_{21}$, and use the same
letters for the corresponding root words. Take
\[
 \begin{aligned}
 T&=L(-q)U(-x)L(t)U(p),\\
 J&=U(1)L(-1)U(1)\,L(r)U(-F)L(r),\qquad V_\beta=TJ .
 \end{aligned}
\]
Modulo $t^k$ we have $Fr=1$. In the Steinberg group at this level
$L(r)U(-F)L(r)=w_{12}(-F)$, so $J=h_{12}(F)^{-1}$.
Consequently $V_\beta$ has determinant one, projects to $I$ modulo
$t^k$, and its displayed lift has class $\beta$ at level $m$.
The degrees of the four parameters of $T$ are bounded by
$m,m-1,1,m$. Three parameters of $J$ are constant and the other
three have degree at most $m$. Hence $\deg V_\beta\le D$.

We will also use a stronger congruence on the diagonal.
Multiplication gives
\[
 (V_\beta)_{11}=1-(1-Fr)\big((1-Fr)+(Fp-x)\big)
             \equiv1\pmod{t^{2k}} .
\]
The determinant and the two off-diagonal congruences give
$(V_\beta)_{22}\equiv1\bmod t^{2k}$ as well.
For $e=(1,1)^\top$, $\one=(1,1,1)^\top$ set
\[
 W_\beta=\begin{pmatrix}V_\beta&(I-V_\beta)e\\0&1\end{pmatrix}.
\]
It fixes $\one$ and has the same diagonal congruence.
It is obtained from $V_\beta\oplus1$ by two left shears whose
parameters vanish modulo $t^k$. The lifted class is unchanged.
For the zero label the formulas give $V_0=I$ and $W_0=I$.

Here is the precision check for the comparison computation.
Multiply $W_\beta$ on the left, once for each $i\ne j$, by a shear
subtracting the current $(i,j)$ entry times row $j$ from row $i$.
The multiplier is divisible by $t^k$. Modulo $t^{2k}$ this clears
that entry and changes no other entry, since the current matrix
is $I$ modulo $t^k$. The product $R$ of the shears therefore gives
$RW_\beta\equiv I\bmod t^{2k}$. The displayed lift of this product
reduces to the original one modulo $t^k$. Thus a computation with
a common normalizer through level $2k$ gives the same class at
level $m$. Equivalently, in \eqref{eq:relative} insert the
intermediate presentation obtained by the row operations, transporting
the generators with it. The pair $(R,I)$ has zero contribution
at level $m$ since each of its root parameters vanishes there.

\smallskip
\noindent\textit{Sizes.}
Use the sum of absolute coefficients as a polynomial norm.
It is submultiplicative and truncation cannot increase it.
There are at most $m^2$ terms in the construction of $x_0$.
An addition of a monomial to a polynomial of norm at most $C\ge1$
gives norm at most $1+2C\le4C$. Thus $\|x\|\le 2^{2m^2}$.
Set
\[
 w=2m^2+(m+1)(2m^2+1)+1,\qquad b=7w+12,\qquad K=2^b+1 .
\]
The recursion $z\mapsto 1+txz$ starting at zero, iterated $m+1$
times, bounds the norm of $r$ by $2^{(m+1)(2m^2+1)}$.
Every nonconstant parameter above has norm at most $2^w$.
In multiplying two matrices of order two the maximum entry norm
is at most twice the product of the two maxima. The ten factors
therefore give maximum entry norm at most $2^{7w+9}$.
Forming the extra column and subtracting from the identity bounds
each entry norm of $I-W_\beta$ by $2^b<K$.

\smallskip
\noindent\textit{The scalar graph.}
Take $d=m!$, $B=3(D-m)d^2K$ and
\[
 P_*=\sum_{i=m+1}^D 3d^2K B^{i-1}t^i
     =\frac{1}{D-m}\sum_{i=m+1}^D(Bt)^i .
\]
Then $1-P_*=f(dt)$ where
$f=1-\sum_{i=m+1}^D 3dK(B/d)^{i-1}t^i$ is one modulo $d$.
Lemma~\ref{lem:dilate} applies since $d$ is a multiple of the
least common multiple. In particular every automorphism of this
cyclic presentation has zero self-character at level $m$.
All returns have length greater than $m$, so $\calJ_m=0$.
Every longer least period occurs by the renewal construction of
Corollary~\ref{cor:sharp}, since $D\ge 2m+1$ and each available
length has at least two choices. The graph is primitive.
Equation~\eqref{eq:index} and Theorem~\ref{th:mixing} now
give $a(A)=m!$ and $i(A)=1$.

\smallskip
\noindent\textit{Explicit representatives.}
Put $s=P_*/3$ and define
\[
 P_0=\one(s,s,s),\qquad P_\beta=P_0+I-W_\beta .
\]
All entries vanish outside degrees $m+1,\ldots,D$ and are
strictly positive at each of those degrees. The degree-by-degree
row sums are $P_*$. Since $W_\beta\one=\one$,
\[
 I-P_\beta=W_\beta(I-P_0).
\]
For $I-P_0$ the relations on the three generators identify them
all and impose exactly the scalar relation $1-P_*$. Thus these
presentations have the same cyclic module. The pair $(W_\beta,I)$
has common-normalizer value $\beta$ by centrality and the lifted
word calculation. Lemma~\ref{lem:matched} identifies this value
with its intrinsic character. Since every self-character vanishes,
every isomorphism between the presentations for $\beta$ and
$\gamma$ has character $\gamma-\beta$. Distinct labels therefore
preclude strong shift equivalence.

For $Q=\sum_{j=1}^D Q_jt^j$ take the companion with a first block
column of returns and an identity superdiagonal,
\[
 C(Q)=\begin{pmatrix}
 Q_1&I& &\\
 Q_2&0&\ddots&\\
 \vdots&&\ddots&I\\
 Q_D&0&\cdots&0
 \end{pmatrix}.
\]
The level records the time elapsed since the last return.
This graph has the stated first returns. It is obtained by
amalgamating private interiors with the same origin and elapsed
time, starting at elapsed time one. At each step the incoming
columns agree. Each origin has a return of length $D$, so every
level occurs. Write $A=C(P_*)$, $A_\beta=C(P_\beta)$.
The positive left eigenvector of $A$ with entries $B^{-i}$,
$0\le i<D$, has eigenvalue $B$ since $P_*(1/B)=1$. This is the
Perron value.

The common incidence $U=I_D\otimes\one$ satisfies $A_\beta U=UA$.
On each triple use the quotient map
$\pi(z_1,z_2,z_3)=(z_1-z_3,z_2-z_3)$.
Then $\pi(I-P_\beta)=V_\beta\pi$, so the induced map on the
quotient by the image of $U$ is $C(I-V_\beta)$.
Eliminating the delay columns of $I-tC(I-V_\beta)$ leaves
$V_\beta$ and identity blocks. Its determinant is one, hence
the map on this $2D$-dimensional quotient is nilpotent and its
$2D$-th power vanishes. Consequently
\[
 A_\beta^{2D}=U S_\beta
\]
where $S_\beta$ consists of the first row of each successive
triple of $A_\beta^{2D}$. It is nonnegative integral.
Injectivity of $U$ gives $S_\beta A_\beta=A S_\beta$ and
$S_\beta U=A^{2D}$. These are shift equivalences of lag $2D$.
There are exactly $m!$ labels, so the list is exhaustive.

Finally $\log B=O(m^3)$ since $d\le m^m$ and $w=O(m^3)$.
The largest scalar weight has $O(m^4)$ bits. The monomial additions,
geometric recursion, polynomial multiplications and assembly of
the companions all use polynomially many integer operations.
Even without intermediate truncations the polynomial degrees in
the recursions are polynomial in $m$, and the norm estimates
bound all intermediate coefficient sizes. This proves the time claim.
For precision, the input fields are $m,b_2,\ldots,b_m$, in that
order. The output fields are $18m$ and the entries of $A_\beta$
in row order. Each list uses the field operation of
Section~\ref{subsec:bitdecision} with terminal marker one.
In particular, the input does not include a table of representatives.
To implement the two recursions, keep a column of signed coefficients
through the required degree. For a product, coefficient $j$ uses only
indices $0,\ldots,j$ of the factors, so a discarded high coefficient
can never be needed later. The norm bounds above apply at every
prefix of both loops. A row number $3i+s$ specifies level $i$ and
slot $s$ with $0\le s<3$. The same division on the column number
identifies a return entry, a superdiagonal entry or a zero.
In the Lean namespace \textsf{Fast.Materialize},
\textsf{Label.time} gives polynomial time in $m$ for these
residue lists. For labels indexed internally by rotation
coordinates, the encoder changes sign before writing the residues. The theorem \textsf{bit\_time} also gives
polynomial time in the input bit length.

\end{proof}

\subsection{Two lower-order examples}

For the following computations we give another way of bounding
the self-character.
For $f=f_1\cdots f_s$ in $R_0$, with $f_i(0)=1$, write
$\theta_{m,f}(b)$ for the self-character of multiplication by
a unit $b$ modulo $f$. We claim
\begin{equation}\label{eq:scalarproduct}
 \theta_{m,f}(b)=\sum_{i=1}^s\theta_{m,f_i}(b\bmod f_i).
\end{equation}
This holds even when the factors fail to be comaximal.
It suffices to split a product $fg$. Choose polynomial representatives
$b,b'$ with $bb'=1+afg$ and put $D_f=\diag(f,1)$. Consider
\[
 L=\begin{pmatrix}b&1-bb'\\-1&b'\end{pmatrix},\qquad
 M=\begin{pmatrix}b&-ag\\-f&b'\end{pmatrix},\qquad
 J=\begin{pmatrix}b&-a\\-fg&b'\end{pmatrix}.
\]
All three determinants are one. Direct multiplication gives
\[
 LD_f=D_fM,\qquad MD_g=D_gJ,\qquad LD_{fg}=D_{fg}J .
\]
In each identity the left matrix induces multiplication by $b$
on the indicated cyclic quotient. In particular the top right
entry of $M$ is divisible by $g$, as required in the second identity.

Use the same polynomial lift of $M$ in the first two comparisons.
Take normalizers $Z_f,Z_g$ with the same spare determinant coordinate.
Their product normalizes $D_{fg}$. Before removing constants, set
\[
 C_f=Z_f^{-1}\widehat LZ_f\widehat M^{-1},\qquad
 C_g=Z_g^{-1}\widehat MZ_g\widehat J^{-1}.
\]
The comparison for $fg$ is $Z_g^{-1} C_f Z_g C_g=C_f C_g$, since
$C_f$ projects to the identity and is therefore central.
Removing constants is multiplicative on these words. This proves
\eqref{eq:scalarproduct} by induction, including repeated factors.

For the next two examples and their numerical tables in
Section~\ref{sec:sign}, we specify two choices in the construction.
The coefficients need not be multiples of three. Put
\[
 s=\lfloor P_*/3\rfloor,\qquad
 P_0=\one(s,s,P_*-2s)
\]
with coefficientwise rounding. Writing the three entries of the row
as $s_j$, the relations are $g_j=s_j\sum_l g_l$. Hence the
sum generates and has exactly the relation $1-P_*$, as is seen by
sending $g_j$ to $s_j$ modulo $1-P_*$. The identity
$I-P_i=W_i(I-P_0)$ still holds.

For these computations use the first-row companion
\[
 C_{\rm row}(Q)=
 \begin{pmatrix}
 Q_1& Q_2 &\cdots& Q_D\\
 I&0&\cdots&0\\
 &\ddots&\ddots&\vdots\\
 0&&I&0
 \end{pmatrix}.
\]
It records remaining delay to a target. Amalgamate the private
interiors with the same target and remaining delay, starting with
remaining delay one. Each amalgamation uses equal outgoing rows.
Here too $U=I_D\otimes\one$ intertwines the two matrices. The
quotient is $C_{\rm row}(I-V_i)$ by the same projection $\pi$,
and eliminating the delay rows leaves $V_i$. The argument for
lag $2D$ thus applies without change. In the two examples we
abbreviate $C_{\rm row}$ to $C$.

\begin{example}[Orders nine and twenty-seven]\label{ex:27}
At $m=2$ one can use small parameters. Put
\[
 F=1+2t+6t^2+5t^3+12t^4,\qquad
 P_*=1-(1-4t)F^2 .
\]
Its coefficients in degrees $3$ through $9$ are
$30,56,212,263,556,336,576$, with all other coefficients zero.
The same self-character proof applies. Indeed $F(1/4)=2$ is
a unit in $\Z[1/4]$, the units $2,-1$ on the linear summand
come from $1-2t$ by the single substitution $t\mapsto2t$ killing
$B_2$, and the other summand has multiplicity two.

Write $X(b)=E_{12}(b),Y(b)=E_{21}(b)$ and $v=t-t^2$.
For the nonzero class take
\[
 V=X(v)Y(t)X(-t)Y(-v)X(1)Y(-t^2)X(-1).
\]
Multiplication gives
\[
 V-I=\begin{pmatrix}
 -t^5+2t^7-t^8 &-t^3+t^4-t^5+t^6-2t^7+t^8\\
 t^3-t^4-t^5+t^6 & t^5-t^6
 \end{pmatrix}.
\]
The last three roots cancel modulo $t^2$. The first four give
the opposite-root commutator with parameters $t,t$, whose class
is $h_2$ by \eqref{eq:interchange}, since $t^2=0$ at that level.
For $W$ obtained from $V$ by the block formula above, the
coefficients of $I-W$ have
absolute value at most two. Thus the preceding formulas with
$D=9$ give two primitive matrices $A,A_{h_2}$ of orders $9,27$
and an ordinary shift equivalence of lag $18$. They cannot be
strongly shift equivalent. This conclusion uses only the finite
obstruction and the zero self-character calculation.
\end{example}

\begin{example}[Three classes detected at period three]\label{ex:30}
Here \eqref{eq:scalarproduct} lets us use factors which are not
comaximal. Take
\[
 F=1+3t+4t^2+84t^3,\qquad P_*=1-(1-9t)F^3 .
\]
The coefficients of $P_*$ from degree one to ten are
\[
 0,\ 42,\ 0,\ 1491,\ 10584,\ 12572,\ 177984,\
 523152,\ 169344,\ 5334336 .
\]
Here $F(1/9)=364/243$ is a nonunit of $\Z[1/9]$.
In the subdivided one-vertex graph there are $42$ orbits of least
period two and none of period one or three. Every period $n\ge4$
occurs, using one return of length four or five and a string of
returns of length two. The distinguished return prevents repetition.
Thus $m=3$ works, with $B_3/\calJ_3=(\Z/3)h_3$.
The three terms for $F$ in \eqref{eq:scalarproduct} vanish in this
quotient. On the linear factor every unit comes from $1-3t$ by
$t\mapsto3t$. This kills the third coordinate, acting by $3^3$
on $h_3$, and the image of $h_2$ has order dividing two.
Consequently $a(C(P_*))=3$ by \eqref{eq:index}.

Here are all three classes in order thirty. In the notation of
Example~\ref{ex:27} put
\begin{align*}
 V&=X(t)Y(t^2)X(t^2-t)Y(-t)X(-t^2)Y(t-t^2)\\
  &=[X(t),Y(t^2)]\,Y(t^2)[X(t^2),Y(-t)]Y(-t^2).
\end{align*}
The two commutators have opposite cubic terms, and
$V\equiv I\bmod t^4$. At level three both lifted commutators
are central, so \eqref{eq:interchange} gives
\[
 \partial_3(V)=\langle -t,t^2\rangle+\langle -t^2,-t\rangle
              =-2h_3+h_3=-h_3 .
\]
Use $V_0=I,V_1=V^{-1},V_2=V$ in the preceding formulas for
$W_i,P_i$ and $A_i=C(P_i)$ with $D=10$. The coefficients of
$V-I$ have absolute value at most two by multiplication, and its
degree is at most ten. The same holds for $V^{-1}-I$ by the
two by two adjugate. Thus the coefficient bound for $I-W_i$ is
four. Each $P_i$ is strictly positive in every supported degree
of $P_*$, and the three matrices agree through degree three.
The three incidences $U$ give shift equivalences of lag $20$
as before. Lemma~\ref{lem:matched} gives value $i h_3$ for the
arrow from $P_0$ to $P_i$, since the common edges through
degree three include all the short periodic orbits. The zero
self-image in the quotient proves pairwise separation.

Under time-aligned subdivision and amalgamation this comparison
from the scalar companion is induced by $U$ on columns. Indeed
the first generator of the scalar companion generates its module
by the incoming relations, read from the last delay back to the
first. The in-split sends that generator to the sum of the three
mark generators. The matrix $W_i$ fixes this sum, and amalgamations
of private interiors fix the mark generators. This identifies the
action used in the numerical check in Section~\ref{sec:sign}.
\end{example}

\section{An explicit lattice algorithm}\label{sec:lattice}
\running{An explicit lattice algorithm}

This section supplies an alternative to the external arithmetic group
algorithms and lattice finiteness theorem used in
Lemma~\ref{lem:localized}. It is included to make the termination
argument checkable with just finite-dimensional algebra and elementary
lattice geometry. The geometric idea is the well-rounded retract
of Ash. For its use with orders and Vorono\"i theory see
\cite[Section 3]{Voronoi}. Here a large finite graph of integral
matrix tuples suffices. We give the argument for arbitrary modules,
allowing nonfaithful actions and repeated simple summands.

\begin{prop}\label{prop:lattices}
Let $\Lambda$ be a full order in a finite-dimensional semisimple
rational algebra $D$. At any fixed abelian rank there are only finitely
many isomorphism classes of unital left $\Lambda$-modules free as
abelian groups. Given two such modules by integral action matrices,
one can test isomorphism and produce an isomorphism on success.
One can compute generators of their module automorphism groups.
\end{prop}

\subsection{Rational norms and a coordinate estimate}

We give bounds in terms of three integers. Let $s$ be the rank of the
order, let $r$ be the abelian rank of a module, and let $g$ bound the
absolute values of the structure constants in an integral basis
$a_1,\ldots,a_s$ of $\Lambda$. The case of unequal module ranks
is immediate. In the action tuple we include the identity as $a_0$.
We use columns for the action on a left module. Write $L$ for the
underlying lattice, $V=\Q L$, and $T_i$ for the action of $a_i$.
Put $C=1+sg$.

Use norms on rational spaces given by the maximum of the absolute
values of a finite separating family of rational linear functionals,
including zero. Call a norm $\alpha$ admissible if
\[
 \alpha(x)\ge1\quad(0\ne x\in L),\qquad
 \alpha(T_i x)\le C\alpha(x)\quad(x\in V,\ 0\le i\le s).
\]
For instance, in any integral basis of $L$ put
\[
                  \alpha(x)=\max_{0\le i\le s}\|T_i x\|_\infty .
\]
The identity gives separation and the first bound. The multiplication
table gives the second. If all action entries in this basis are at most
$H$ in absolute value, all basis lengths are at most $H$.

Here is an estimate using only the lower bound on lattice lengths.
Suppose a rational basis $b_1,\ldots,b_r$ in $L$ has lengths at most an
integer $B\ge0$. Put
\[
             G(r,B)=2rB+2,\qquad E(r,B)=2G(r,B)^r .
\]
In this basis every $x\in V$ has
\begin{equation}\label{eq:gaugecoord}
                         |x_i|\le E(r,B)\alpha(x).
\end{equation}
Indeed, writing $G=G(r,B)$, put the fractional parts of the coordinate
tuples of $kx$, $0\le k\le G^r$, into the $G^r$ half-open boxes of
side $1/G$ in the unit cube. Subtract two in the same box. There are
$1\le l\le G^r$ and an integral combination $z$ of the $b_j$ with
$|l x_j-z_j|\le 1/G$ for every $j$. Thus $\alpha(lx-z)\le 1/2$.
When $x_i=1$ we have $z_i\ne0$, hence
$1\le\alpha(z)\le G^r\alpha(x)+1/2$. Rescaling proves
\eqref{eq:gaugecoord} for any nonzero coordinate.

Apply this also in the order itself. Let $\tau(x)$ be the trace of left
multiplication by $x$. The pairing $\tau(xy)$ is nondegenerate. Indeed,
if $\tau(xy)=0$ for every $y$, the left ideal $Dx$ is generated by an
idempotent $e=ux$ since $D$ is semisimple. Then
$\tau(e)=\tau(xu)=0$. An idempotent has trace equal to its rank in
the regular representation, so $e=0$ and $x=0$. The norm
$\max_{1\le j\le s}|\tau(xa_j)|$ (adjoining zero) has minimum at least
one on nonzero order elements by integrality. We have
$|\tau(a_i a_j)|\le s^2g^2$ by multiplying the two regular matrices
and taking the trace. For the dual basis $c_i$ defined by
$\tau(c_i a_j)=\delta_{ij}$, \eqref{eq:gaugecoord} bounds every
coordinate by
\[
                     d=E(s,s^2 g^2).
\]
This bound requires no denominator estimate.

\subsection{Projections of bounded norm}

Put
\begin{equation}\label{eq:gaugebound}
                       M=2+r+C+s^2d C^2 3^r .
\end{equation}
For any admissible norm, every invariant rational subspace $W$ has
a projection $p$ onto it commuting with all $T_i$ and of norm at
most $M$. First construct an ordinary projection of norm at most
$3^{\dim W}$. For $W=0$ use zero. For $0\ne v\in W$ choose a signed
functional $f$ from the defining maximum with $f(v)=\alpha(v)$.
The projection $P x=f(x)v/f(v)$ has norm at most one. If $Q$ is the
projection given inductively for $W\cap\ker f$, take $P+Q(1-P)$.
It fixes $W$, has image in $W$ and costs at most $1+2\|Q\|$.

Given this ordinary projection $R$, write $\rho$ for the action of
$D$ and take
\[
                    p=\sum_i \rho(a_i)R\rho(c_i).
\]
The identities needed here are
\[
 \sum_i a_i c_i=1,\qquad
 \sum_i [x a_i]_j c_i=c_j x ,
\]
where brackets are basis coordinates. To verify the first, pair its
left side with $y$ by $\tau$ and use cyclicity to obtain
$\sum_i[y a_i]_i=\tau(y)$. Pairing the second with $y$ gives
$[xy]_j$ on both sides. The first identity shows that $p$ fixes $W$,
and invariance gives its image in $W$. The second proves commutation
by expanding $\rho(x)\rho(a_i)$. The bound is
$s^2 d C^2 3^r$, as required.

\subsection{Increasing the rank of the short vectors}

Let $W_\alpha(B)$ denote the rational span of the lattice vectors of
length at most $B$. Call two norms adjacent if each is at most twice
the other pointwise. We show that any two admissible norms with
$W_\alpha(H)=V$ at both ends, $H\ge2$, can be joined by a finite
chain of adjacent admissible norms with
\[
                 W_\alpha\bigl((8M)^{2r}H\bigr)=V
                 \quad\text{throughout}.
\]
There also exists such a spanning norm with bound $(8M)^{2r}2$,
independently of the input entries.

First, any two admissible norms $\alpha,\beta$ can be joined through
their maximum. Use
$\max(\alpha,2^{-k}\beta)$ for successive $k\ge0$ on one side
and interchange them on the other. The maxima remain admissible,
and each half reaches its endpoint since separating functionals
span the dual space. In particular, if $\alpha\le D_0\beta$ for
$D_0\ge1$, every norm in this chain is at most $D_0\beta$.
All the vectors short for $\beta$ at radius $B$ are then short
throughout at radius $D_0B$.

Suppose a chain has $\dim W_\alpha(B)\ge j$ throughout, for $B\ge2$
and $j<r$. At each norm make the following choice.
If $\dim W_\alpha(MB)\ge j+1$, leave it unchanged. Otherwise
\[
             W=W_\alpha(B)=W_\alpha(MB),\qquad \dim W=j .
\]
This is an invariant subspace since $C\le M$. Choose a commuting
projection $p$ as above. Choose a rational $0<t\le1$ so that
$t\alpha(x)\ge1$ off $W$ in $L$ and $t\alpha(x)\le2$ for at least
one such $x$. For example, take the largest $k\ge0$ for which
$\alpha(x)\ge2^k$ for every such $x$, and put $t=2^{-k}$. Replace
$\alpha$ by
\[
                \alpha_{p,t}(v)=\max(\alpha(pv),t\alpha(v)).
\]
It agrees with $\alpha$ on $W$, retains the minimum bound outside,
and is admissible by commutation.

Even allowing $\|p\|_\alpha\le4M$, the new norm has short span of
dimension at least $j+1$ at radius $8MB$. Indeed, take $x$ witnessing
$t\alpha(x)\le2$. Round the coordinates of $px$ in a basis of $W$
chosen among the $B$-short vectors down to integers. This gives
$y\in W\cap L$ with $\alpha(px-y)\le rB$. Then $x-y\notin W$ and
\[
 t\alpha(x-y)\le 2+t\alpha(px)+t\alpha(px-y)
                  \le 2+8M+rB\le 8MB .
\]
The projection part of its new length is at most $rB$.

We check that adjacent norms can be joined after these choices with
short rank at least $j+1$ at radius $(8M)^2 B$.
If just one changes, its replacement is at most $2M$ times the
unchanged neighbor. Join through the maximum as above. If both change,
their spaces $W$ coincide since $2\le M$ and both have dimension $j$.
Write the replacements as $\alpha_{p,t}$ and $\beta_{q,u}$.
The projection $q$ has norm at most $4M$ for $\alpha$.
Interpolate from $p$ to $q$ along their rational line segment,
keeping $\alpha,t$ fixed. Every intermediate map is still a commuting
projection onto $W$ of norm at most $4M$. Subdivide so each successive
difference has operator norm at most $t$ for $\alpha$. The triangle
inequality then gives adjacency of the corresponding new norms.
Finally $t\le4u$ and $u\le4t$, by using the witness for either scale
in the lower bound for the other. Thus
$\alpha_{q,t}\le8\beta_{q,u}$, so the maximum construction joins
them within the required bound. Two unchanged neighbors already
satisfy the requirement.

Start at $j=0$ with any chain between the two input norms. Iterating
the construction $r$ times fixes the endpoints throughout and proves
the assertion. Starting instead with just one admissible norm and
$B=2$ proves the independent existence assertion, since there are
no prescribed endpoints in that case.

\subsection{The finite graph and its labels}

If $W_\alpha(B)=V$, there is an integral basis of $L$ of lengths
at most $rB$. To see this take a rational basis $b_i$ of $B$-short
lattice vectors. The coordinates of $L$ in this basis have a common
denominator, by finite generation. For each $i$ among the vectors
of $L$ with later coordinates zero choose one with least strictly
positive $i$th coordinate. This coordinate is at most one by $b_i$.
Subtract integer multiples of earlier $b_j$ to put all earlier
coordinates in $[0,1)$. The resulting triangular family is independent.
It generates $L$ by successively dividing out the last nonzero
coordinate, since any positive remainder would contradict minimality.
The triangle inequality gives the stated length bound.

For a common action entry bound $H\ge2$ define
\begin{equation}\label{eq:changebound}
 P=M+(r+1)(8M)^{2r}H,\qquad F(s,r,g,H)=E(r,P)P^2 .
\end{equation}
Use all integral tuples $(X_i)_{0\le i\le s}$ of $r$ by $r$ matrices
with absolute entries at most $F$. An edge from $X$ to $Y$ has labels
$U,V'$ with the same entry bound and
\[
              UV'=V'U=I,\qquad X_i U=U Y_i\quad(0\le i\le s).
\]
It has its reverse with interchanged labels. A path gives an
isomorphism from the last tuple to the first by the product of the
forward labels. Tuples failing the action laws cannot be reached
from a valid input.

Conversely, take \emph{any specified} integral isomorphism and pull
the second basis back to the first lattice by it. In these two bases
use the admissible norms from the action tuples and join them by the
chain just proved. Keep the prescribed bases at the ends and choose
integral bases as above in between. All these bases have lengths at
most $P$ at their respective norms. Each action carries its basis
vectors to length at most $CP\le P^2$, and each neighboring basis
has lengths at most $2P\le P^2$ in the other norm. Thus
\eqref{eq:gaugecoord} gives the bound $F$ for all tuples and both
labels. The product of the changes of basis is exactly the specified
isomorphism.

This proves the decision and witness assertions. To generate the
automorphisms, store a path from the root to each reachable tuple,
using the empty path at the root. For each directed edge between
reachable tuples take the path to its source, the edge, and the reverse
path from its target. Every loop product is a product of these labels
by cancellation of the inserted paths. For finiteness use the
independent spanning assertion with $H=2$. Every class has a tuple
bounded by $F(s,r,g,2)$, so their number is at most
\[
                   (2F(s,r,g,2)+1)^{r^2(s+1)} .
\]
All the arguments allow the empty basis. The bit length of $F$ is
polynomial in $s,r,\log(2+g),\log(2+H)$ by the displayed formulas.
This proves Proposition~\ref{prop:lattices}.

\section{An alternative test by sign-gyration}\label{sec:sign}
\running{Sign-gyration on signed words}

This section gives a second way to run the decision. All tests of
$\Omega_m$ and $\delta_m$ can use signed integer factorizations and
counts on finite periodic systems. There is no need to perform
Steinberg word calculations in this version. We include the comparison
proof to specify the identification at \emph{different} endpoints,
where a comparison on loops alone would leave an unknown offset.

We use the polynomial extension principle of Kim and Roush
\cite[Sections 5--6]{KR}. The conventions below specify all
orderings, including a choice of periodic bases. We prove the
extension and the comparison in these conventions. The formula
uses a signed word for the action, whose existence we check first.

\subsection{Signed words for prescribed actions}

Allow arbitrary integer entries in a word $X=RS\to SR=Y$ and keep
the action $tS$ on columns, using inverse arrows as needed. Any
signed stationary isomorphism between integral matrices is obtained
by such a finite word. To see this, first reduce a singular matrix
$X$ by taking as $R$ a basis of the column lattice $X\Z^n$ and
writing $X=RS$ in that basis. The new size is smaller. Repeat
until both matrices are nonsingular, allowing size zero. Transport
the isomorphism by these words. At rank zero there is nothing
more to do.

Write the resulting map from $A$ to $B$ on columns as $t^a U$
and its inverse as $t^b V$, with $BU=UA$, $AV=VB$. We can take
$\ell=a+b>0$. As $A,B$ are now nonsingular they have the same
order $n$ and the two product identities $UV=B^\ell, VU=A^\ell$
are literal, since later powers can be cancelled. Use the lattices
\[
 L_i=U\Z^n+B^i\Z^n,\qquad 0\le i\le\ell .
\]
They start at $\Z^n$, finish at $U\Z^n$ and satisfy
$B L_i\subseteq L_{i+1}\subseteq L_i$. Take standard basis first
and the columns of $U$ last. In these bases inclusion $R_i$ from
$L_{i+1}$ to $L_i$ and multiplication by $B$ from $L_i$ to
$L_{i+1}$ give an elementary equivalence between the matrices
of $B$ in the two bases. The last matrix is $A$. The inverse
arrow at each step acts by $R_i$. Reading backwards gives $U$,
and time steps supply $t^a$. This constructs the desired word by
ordinary integer lattice operations.

\subsection{The finite sums}

For a nonnegative integer matrix order the edges by source, target
and the label among that ordered pair, with labels $1,\ldots,a_{ij}$.
For each least period $d$ use the lexicographically least rotation
of each orbit as its base point and list the orbits in this order.
For a commuting bijection $\pi$ between the two periodic systems
through $m$, use $g_d,s_d$ as in Section~\ref{sec:periodic},
measuring rotations from the target base points and signs in the
specified lists. Put
\begin{equation}\label{eq:sums}
 \mathrm{SG}_j(\pi)
   =g_j+\frac j2\sum_{\substack{a\ge1\\2^a\mid j}}s_{j/2^a}
           \pmod j,\qquad 2\le j\le m.
\end{equation}
The second term is zero for odd $j$. Write $\mathrm{SG}$ for
the vector, using the coordinates $h_j$. This vector adds under
composition. Write $\pi_0$ for the bijection identifying the lists
and base points. It has value zero.

For a nonnegative elementary step use \eqref{eq:edgecode}. At fixed
source and target number the half-edge pairs by intermediate vertex
and the two half-edge labels, in that order, on each side. Use the
resulting value of \eqref{eq:sums}. For a signed step $(R,S)$
replace each entry by a nonnegative integer congruent to it modulo
\begin{equation}\label{eq:sgmod}
    m_j^*=\prod_{p\mid j}p^{v_p(j)+\lfloor\log_p j\rfloor}
       \qquad(p\text{ prime})
\end{equation}
when computing the $j$th value. Use the two \emph{new} endpoint
graphs given by multiplying these nonnegative matrices. Negate for
an inverse step and add for a word, writing $\mathrm{SG}(W)$ for
the answer. Replacements can be independent for the different
steps, even at a common vertex of the word.

Here is a direct check of the modulus. In a nonnegative step,
the rotation sum in degree $j$ counts cyclic words of $j$
half-edge pairs. Test closure, least period and least source
rotation, and read the displacement from the least target rotation.
The sign in degree $d=j/2^a$, $a\ge1$, counts inversions of two
orbits of $d$ pairs each. This uses at most $2d\le j$ labels
from each rectangle. The comparisons use only the vertices and
the equality and order of the labels of each fixed half-edge type.
Increasing relabelling on any one type therefore preserves the
weight of every word or pair of words. The tests of least rotation
include strict comparison with every other rotation, excluding
any word of smaller period.

Vary a single entry $n$ and write $f(n)$ for the resulting
coordinate in $\Z/j$. Mark $j+1$ new labels, placed in order after
the existing $n$ labels. For each subset $U$ of these new labels
use just the original labels and $U$, with sign
$(-1)^{j+1-|U|}$. The preceding invariance shows that the
alternating sum is
\[
 \Delta^{j+1}f(n),\qquad \Delta f(n)=f(n+1)-f(n).
\]
Each contributing word or pair ignores at least one new label.
Among the subsets containing all labels it uses, toggling an
unused label cancels its contributions in pairs. Hence this
difference vanishes. This argument works separately for every
entry of either rectangle.

Translation by one is $1+\Delta$, so the binomial theorem gives
\[
 f(n+L)=\sum_{u=0}^j\binom Lu\Delta^u f(n)
 \qquad(n,L\ge0).
\]
Any positive $L$ satisfying $j\mid\binom Lu$ for $1\le u\le j$
is a period. For instance $j(2j)!$ works, as in
\cite[Section 5]{KR}, since $ju$ divides it and
\[
 u\binom Lu=L\binom{L-1}{u-1}.
\]
For the smaller value $L=m_j^*$, a prime $p$ dividing $j$
occurs in $u$ to order at most $\lfloor\log_p j\rfloor$.
The same identity therefore gives the required divisibility.
In particular $m_2^*=4$ and $m_3^*=9$. Each prime-power
factor of $m_j^*$ divides $(j!)^2$ since both
$p^{v_p(j)}$ and $p^{\lfloor\log_p j\rfloor}$ are at most $j$.

One can also evaluate directly on signed entries. At $n=0$
the translation formula expresses a coordinate as a sum of
binomial coefficients in the variable $L$. Repeat in every
entry, taking finite differences in the remaining entries.
Differences in distinct variables commute. For the vector of
entries $x=(x_\tau)$ and the nonnegative rule $F$, the result is
\[
 \sum_{0\le b_\tau\le j}
   \left(\prod_\tau\binom{x_\tau}{b_\tau}\right)
   \left(\prod_\tau\Delta_\tau^{b_\tau}\right) F(0).
\]
Only values with all entries between zero and $j$ occur.
For each $b\le j$, the generalized coefficient $\binom xb$
is integral at all integers, by
$\binom{-r}b=(-1)^b\binom{r+b-1}b$ for $r>0$.
Binomial convolution with $m_j^*$ shows that its value modulo
$j$ is unchanged under adding $m_j^*$, even for negative $x$.
Thus the displayed sum gives exactly the signed extension.

\subsection{An elementary check on loops}\label{subsec:triangles}

We first verify independence of the signed word by a direct argument.
This will allow an independent check of the cyclic group computation.
We use only the vector of residues in \eqref{eq:sums}, viewed here
in the abstract product $\prod_{d=2}^m\Z/d$. No assertion about
$K_2$ or lifts of presentations is needed for the following lemma.
The triangles give the usual mechanism of the factorization
theorem \cite[Sections 3--6]{KR}. We include an explicit reduction
of arbitrary signed loops to lattice diagrams.

\begin{lemma}\label{lem:triangles}
The sum on a signed word depends only on its endpoints and its
stationary action. On a decorated nonnegative word the sum is
the vector of the actual induced periodic bijection, with any
edge labels.
\end{lemma}
\begin{proof}
First a transposition of parallel edges acting on an edge shift
has vector zero. Write $\tau$ for this involution, $E_d$ for the
number of pairs of $d$-orbits exchanged, and $H_d$ for the number
of $d$-orbits on which it acts by a half-turn, zero for odd $d$.
On every remaining orbit it acts pointwise. There are as many
solutions of $\sigma^q x=\tau x$ as of $\sigma^q x=x$, where
$\sigma$ is the shift. In either case one freely chooses a based
closed path of length $q$, since the endpoint incidence is fixed.
The first equation determines the rest by successive applications
of $\tau$. Cancelling the pointwise orbits gives
\[
 \sum_{\substack{d\mid q\\q/d\ {\rm odd}}} 2d H_{2d}
     = \sum_{d\mid q} d(2E_d+H_d).
\]
The left side equals $\sum_{d\mid q}(2dH_{2d}-dH_d)$ by removing
the even quotients. Induction on divisors gives
$H_{2d}=E_d+H_d$ for every $d$. The shifts within an exchanged
pair have sum zero modulo $d$ and the other rotation sum is
$dH_d/2$ for even $d$. Iterating the recurrence proves vanishing
in \eqref{eq:sums}. Hence all permutations of parallel edges
have vector zero. Changing the pair labels of a step amounts
to such permutations at its two ends.

For a signed step write $c(R,S)$ for its vector. For all
compatible integer rectangles $P,Q,T$ with $PQT$ square,
\begin{equation}\label{eq:triangleSG}
 c(P,QT)+c(Q,TP)=c(PQ,T).
\end{equation}
For nonnegative entries use consistent triples of edge labels.
The first step moves a $P$-edge to the preceding triple and the
second moves the $Q$-edge, giving the same alignment as the
single step with $PQ$. Label independence just proved permits
these choices. For integers replace all three rectangles at once
by nonnegative ones modulo \eqref{eq:sgmod}, coordinate by
coordinate. The needed products have the same reductions. In
particular $c(I,X)=0$ for all integer $X$.

Consider an edge $X=RS\to SR=Y$ as having inverse column map
$R$ from the target to the source. At each vertex reduce the lattice
$L$ to $X L$, with time restricted from $X$. Use any chosen basis
on the image and the edge whose rectangles are inclusion and
$X$ with codomain restricted to its image. All edge maps $R,S$
restrict to the corresponding images. We claim that the sum around
each resulting square is zero.

If $R$ is injective, identify the two lattices with
$X L\subseteq M\subseteq L$, with $M$ the target, and denote
the common time operator by $X$. The fourth lattice is $X M$.
The inclusion $X L\subseteq M$ supplies a diagonal splitting the
square into two triangles of \eqref{eq:triangleSG}, with the
opposite maps given by time. For instance $X M\subseteq X L$
and $X(X L)\subseteq X M$ ensure the needed maps land in the
indicated lattices. This calculation needs no injectivity of $X$.

If $R:M\to L$ is surjective then $Y M=S L$. Use the diagonal
edge from $L$ to $Y M$ with rectangles $R|_{Y M}$ taking values
in $L$, and $S$ taking values in $Y M$. Through $M$ the forward
rectangle factors as $R$ times inclusion. Through $X L$ it
factors as inclusion times the restriction of $R$. In the first
case the two remaining products with the return rectangle are
$S$ and $Y$ with the corresponding codomains, in the second
they are $X$ and the restriction of $S$. Thus both triangles
are exact. For general $R$ factor it as inclusion of its image
times the surjection onto that image, with a basis there.
Equation~\eqref{eq:triangleSG} performs this subdivision, and
the same triangle holds on restriction to the three time images.
The assertions for injection and surjection prove the claim.

Thus for two words with the same endpoints, restricting all
vertices to their time images preserves the difference of the sums.
The vertical terms at the endpoints are the same. Equality of the
stationary actions is preserved as well, by the commuting squares
of inclusions, which are themselves stationary isomorphisms.
Repeat until all time maps are injective. This happens after at
most the maximum initial order, by stabilization of rational ranks.
The lattices themselves need not stabilize. This argument also
allows rank zero.

For an edge $X=RS\to Y=SR$, the triangle law gives
\[
 c(R,S)+c(S,R)=c(X,I)=c(Y,I).
\]
Thus the value of a time edge $(X,I)$ is a common value $w$
throughout the two words. Replace each backwards traversal by
the forward edge $(S,R)$, increasing the sum by $w$ and multiplying
the inverse stationary action by one time step. Indeed $S$
replaces $tS$. Let the numbers of backwards traversals be $d,e$,
respectively. Prepend $e$ time edges to the first converted
word and $d$ to the second. Both sums have increased by $(d+e)w$
and the inverse stationary actions are still equal.

Now take the ambient lattice $H$ to be the initial one and
let $T$ be its time map. Embed each successive lattice in $H$
by the product of the forward rectangles up to that point.
Each rectangle is injective since $SR$ is. The two final
embeddings agree on the nose. In fact their stationary actions
agree, so for any input the two images agree after some
iterate of $T$, and $T$ is injective. Each step is now an
inclusion of based lattices
\[
               T L\subseteq M\subseteq L
\]
with return rectangle given by $T$. After $a$ steps the
lattice contains $T^a H$. Take $b>0$ at least both path lengths.

Replace each $L$ by $L+T^a H$ for $a=0,\ldots,b$. At successive
levels of a step we have
\[
 T(L+T^aH)\ \subseteq\ M+T^{a+1}H\ \subseteq\ L+T^aH .
\]
Both $M+T^aH$ and $L+T^{a+1}H$ lie between $M+T^{a+1}H$
and $L+T^a H$, and applying $T$ to either intermediate
lattice lands in $M+T^{a+1}H$. Thus the square splits into
two triangles. Choose a common basis of $H$ at level zero,
the given bases at level $b$ and matching endpoint bases on
every level. The difference of the two sums is constant by
cancellation of the vertical edges, and is zero at level zero
since all steps there are $(I,T)$. This proves the lemma.
\end{proof}

\subsection{A dynamical check of the finite group}\label{subsec:dyncheck}

We next give a second derivation of the order and of the fact about
polynomial lifts used in Section~\ref{sec:character}. This reverses
part of the reasoning in that section. We explain the dependencies
because applying the main theorem as a black box here would be circular.
In this subsection $K_2$ means just the kernel of the stable Steinberg
projection. We need its centrality, which follows also from the
rectangular rule. A word of identity projection acts trivially on
every root from its support to an outside index and on roots back.
Expressing any root as a commutator through a fresh index proves
centrality.

\begin{prop}\label{prop:dynamicK}
One can deduce
\[
 |B_j|=j!,\qquad
 \im\big(K_2(\Z[t])\longrightarrow K_2(R_j)\big)=K_2(\Z)
 \quad\text{inside }K_2(R_j)
\]
from the Steinberg relations, the positive construction in
Sections~\ref{sec:markers}--\ref{sec:realization} and
Lemma~\ref{lem:triangles}. In particular this deduction does not
require homotopy invariance for $K_2$, a Dennis--Stein presentation
or a prior computation of the order.
\end{prop}

\begin{proof}
\emph{An upper bound from one layer.}
For $j\ge2$ work over $R_j$. When $ab=0$, write
\[
 Z(a,b)=[x_{12}(a),x_{21}(b)]
\]
in multiplicative notation. This word is central by its projection,
is additive in either entry wherever the products remain zero,
is unchanged under simultaneous renaming of the two indices and
satisfies $Z(a,b)=Z(b,a)^{-1}$. For renaming use a signed permutation
with all sign corrections outside the given coordinates. Conjugation
on roots is the usual matrix action, by factoring a root through a
fresh index. For $abc=0$ we have
\begin{equation}\label{eq:opposed}
 Z(a,bc)=Z(ab,c) Z(ca,b).
\end{equation}
Indeed set $X=x_{12}(a),\,Y=x_{23}(b),\,W=x_{31}(c)$.
Conjugating $[Y,W]$ by $X$ gives $[U Y,V W]$ for
$U=x_{13}(ab)$ and $V=x_{32}(-ca)$. The two crossed commutators
$[U,W],[Y,V]$ are central, $U,V$ commute, and
$[Y,W]=x_{21}(bc)$ commutes with both $U,V$, by $abc=0$.
Expanding thus gives $[U,W][Y,V][Y,W]$ and proves
\eqref{eq:opposed}. Consequently
\[
 Z(t^a,t^b)=Z(t^{a+b-1},t)^b
 \quad(a,b\ge1,\ a+b\ge j).
\]
In particular terms of total degree greater than $j$ vanish.
Writing $\eta=t^{j-1}$ and $z=Z(\eta,t)$, the same identity for
$a=1,b=j-1$ gives $z^j=1$.

We show directly that the kernel of $K_2(R_j)\to K_2(R_{j-1})$
is generated by $z$. In the Steinberg group modulo $\langle z\rangle$
let $D$ be generated by the deep roots $x_{ip}(\eta)$ and
$h_{ip}(1-\eta)$ for all $i\ne p$. They reduce to identity
on the preceding layer since $h_{ip}(1)=1$. The deep roots commute
with each other by $\eta^2=0$ and the preceding calculation,
including for $j=2$. Each torus generator commutes with them
since its scaling factors are one modulo $\eta$.

Here are the additional group identities needed in this argument.
With $x=x_{ip}$ and $y=x_{pi}$ one has for $s=\eta,-\eta$
\begin{equation}\label{eq:deepconst}
 x(-1)y(s)x(1)=y(s)h_{ip}(1-s)x(-s).
\end{equation}
To check this set $u=1-s$. With $w=w_{ip}$ we have
$w(v)=y(-v^{-1})x(v)y(-v^{-1})$ for each unit $v$,
by conjugating $x(v)$ by $w(v)$ and cancelling the last
$x(v)$. Hence $w(-1)w(u^{-1})w(-1)^{-1}=w(u)$.
Now write the left side of \eqref{eq:deepconst} as
\[
 w(-1)x(1)y(-u)x(1)
   =w(-1)x(1-u^{-1})w(u^{-1})x(1-u^{-1}).
\]
Use $u^{-1}=1+s$ and the signed swap to get the asserted formula.

It follows that all $h_{ip}(1\pm\eta)$ belong to $D$. Indeed the
formula first puts the conjugate with $s=\eta$ in $D$, hence its
inverse as well. These torus factors commute with one another
in our quotient. To see this, conjugation by any of them replaces
$x(-1)$ on the left side of \eqref{eq:deepconst} by that root times
a deep root. The deep root commutes with $y(s)$ in the quotient,
so the conjugate is unchanged. The two outside deep factors on
the right are also unchanged. This proves commutation.

The projection of $D$ to matrices is injective. For a finite word,
take a spare coordinate $*$ and use the second identity of
\eqref{eq:torus} to express the torus letters on $1-\eta$ through
$H_i(1+\eta)=h_{i*}(1+\eta)$. That identity follows from the signed
swap commutator there, with no symbol calculation. All the resulting
letters commute. In their projections the deviations from identity
add and are $\eta$ times the off-diagonal matrix units and the
diagonal differences $e_{ii}-e_{**}$. These are independent over
$\Z$, and $a\eta=0$ for $a\in\Z$ implies $a=0$. A word projecting
to identity thus has all total exponents zero.

Moreover $D$ is normal. Conjugating its torus generators by any
root adds only a deep root, by scaling. Conjugation of a deep root
by any root of parameter in $(t)$ has no effect, including on the
opposite root by \eqref{eq:opposed} and the quotient by $z$.
For conjugation by a root with parameter $-1$ use the ordinary
relations or \eqref{eq:deepconst}. This proves inclusion in $D$.
It is equality, since the projection of $D$ consists of all
$I+\eta L$ for finite-support integral $L$ of trace zero, and
conjugation by an integral elementary matrix is bijective on
that set. Injectivity on $D$ proves the assertion for the inverse
conjugation as well. These conjugations generate all the required ones.

The kernel of reduction of the Steinberg groups is normally generated
by the deep roots, by their presentations. Its image in our quotient
therefore lies in $D$. An element of this kernel with identity matrix
projection is trivial in the quotient. This proves the claim about
the one-layer $K_2$ kernel. In particular $|B_j|\le j!$ by induction
from $B_1=0$.

\emph{Work first modulo polynomial central words.}
Put
\[
 \overline B_j=
 K_2(R_j)/\im\big(K_2(\Z[t])\to K_2(R_j)\big).
\]
It is a quotient of $B_j$ since constants are in the denominator.
The kernel of $\overline B_j\to\overline B_{j-1}$ is still
generated by the image of $z$. Indeed if the reduction of a
central word lifts to a polynomial central word, divide by that
same word reduced at level $j$. This gives an element of the
one-layer kernel just computed. Also every $\overline B_j$ is
generated by central words on two indices. For each $2\le d\le j$
take the displayed word for $\langle t^{d-1},t\rangle$ in
Section~\ref{sec:character}. Its projection is identity by direct
matrix multiplication. At level $d$ it is the indicated generator
of the kernel up to inversion, by cyclically permuting a central
commutator. These words are compatible with reduction, so induction
gives generation. This argument uses the explicit words alone.

We spell out what survives in the proof of prescribed positive
realization with coefficients in $\overline B_j$.
\begin{enumerate}
\item Polynomial determinant-one matrices have stable elementary
words by the degree reduction and nilpotent flag argument of
Section~\ref{sec:character}. Two such words for the same matrix
differ by a polynomial central word, hence are identical for the
purpose of \eqref{eq:relative} with values in $\overline B_j$.
Lemma~\ref{lem:exacttransfer} holds before any quotient, so
the independence proof of Lemma~\ref{lem:invariance} applies.
\item The first assertion of Lemma~\ref{lem:depth} follows from
the two-index generators just found. In its second assertion,
triviality in $\overline B_{2k}$ means exactly that one can adjust
the polynomial lift by a polynomial central word to make its
reduction identity. The rest of the proof is unchanged, with
Lemma~\ref{lem:stability} supplying stability.
\item The top rotation calculation of Lemma~\ref{lem:rotation}
uses the displayed two by two pair at $d=j$. It gives $z$ up
to inversion just from the roots. The swap of omitted pivots in
Lemma~\ref{lem:swap} requires only the vanishing above degree $j$,
proved in \eqref{eq:opposed}. Thus the comparison of periodic
normalizers, necessity and Lemma~\ref{lem:matched} apply with
this quotient. No exchange formula is needed here.
\item In Section~\ref{sec:lift} a prescribed pair of value zero
at $m$ needs only the ability to cancel each successive one-layer
kernel by the corresponding protected rotation. This holds even
if that kernel has order less than its level. The reverse word
there cancels exactly after reduction, so the argument needs
only the second assertion of Lemma~\ref{lem:depth}. The theorem
\textsf{Marks.polynomial\_reduced}
checks the construction from the presentations and a comparison
in this quotient.
All geometric, analytic and positive operations in
Sections~\ref{sec:markers}--\ref{sec:realization} then apply
verbatim.
\end{enumerate}
We have proved the following implication without assuming a group
order or comparing the signed sums with a Steinberg lift. If the
prescribed obstruction of an ordered pair vanishes in
$\overline B_m$, with $m$ as in Theorem~\ref{th:mixing}, a
decorated positive word realizes that pair.

\emph{The lower bound by independent rotations.}
Apply this implication at $m=j$ to the single matrix $[2]$ at
both ends. It has all least periods. Choose one orbit of each
length $2,\ldots,j$ and consider the subgroup of permutations
rotating them independently, fixing all other short points.
This subgroup has order $j!$. Its self-character in $\overline B_j$
is injective. In fact, a permutation in the kernel, prescribed
together with identity on the stationary module, gives zero
relative value by \eqref{eq:delta}. Thus there is a decorated
positive word with those data. Lemma~\ref{lem:triangles} forces
its periodic vector to be zero by comparison with the empty
word. For this permutation the vector consists of just the
individual shifts, so the permutation is identity.

We conclude
\[
            j!\ \le\ |\overline B_j|\ \le\ |B_j|\ \le\ j!.
\]
The image of polynomial central words contains the constant
subgroup and intersects the augmentation kernel trivially.
Splitting by constants therefore gives precisely the claimed
image. This also shows that the various projected rotations
supply a direct cyclic basis, without the unit-symbol formulas
for its coordinates.
\end{proof}

In particular the proof of decidability could use rotation words
for the finite group and enumerate equalities with their products
by the Steinberg relations after removing constants. The exchange
images could be computed by the same procedure on the permutation
graphs. The explicit coordinates in Section~\ref{sec:character}
and the algorithms below give more direct evaluations.

\subsection{The comparison to be proved}

\begin{theorem}\label{th:sg}
Let $W$ be any signed word between two nonnegative integer matrices,
inducing the stationary column isomorphism $g$. For any $m\ge2$
and any commuting bijection $\pi$ on the systems through $m$,
\begin{equation}\label{eq:sgcomparison}
        \delta_m(g,\pi)=\mathrm{SG}(\pi)-\mathrm{SG}(W).
\end{equation}
In particular the right side is independent of the chosen signed
word. For the primitive pair and $m$ of Theorem~\ref{th:mixing},
an ordered $g$ is realized precisely when the vector of its signed
word belongs to the subgroup of vectors of finite periodic
permutations. With $\pi$ specified, realization of the pair is
equivalent to equality of the two vectors.
\end{theorem}

For a positive word \eqref{eq:sgcomparison} follows already from
Lemma~\ref{lem:necessary} and \eqref{eq:delta}, since the character
of a periodic permutation is minus its vector in \eqref{eq:sums}.
For signed intermediate matrices we will compute the relative
value by passing to delayed companions. We first describe the
local rule for the pivots used in the endpoint construction.

\subsection{Local changes of elimination order}

Work in $R_m$. For a matrix $M=I-P$ with acyclic constant adjacency
support, use the following lift $D_{\prec}(M)$ with a single determinant
slot $*$, recursively in any specified order of pivots. If $p$ is
the first pivot, $o$ the remaining indices, and the blocks in
$(o,p)$ order are $\left(\begin{smallmatrix}T&B\\C&a\end{smallmatrix}\right)$,
use the word
\begin{equation}\label{eq:generalpivot}
 u(B/a)\,D_{\prec}(T-BC/a)\,h_{p*}(a)\,v(C/a).
\end{equation}
An empty matrix has empty word. Every pivot has constant one, by
acyclicity. The projection is $\diag(M,\det(M)^{-1})$ by block
multiplication, taking the original positions of all indices. At an
omitted vertex under the separation conditions this is \eqref{eq:pivot}.

Swapping adjacent pivots changes the lift by a central word depending
only on the current two by two block $J$ on these pivots. To check
this let the pair be $B_0$, with remaining set $o$. The two successive
steps give
\begin{align*}
 &u(M_{oB_0}J^{-1})\,
       D_{\prec}(M_{oo}-M_{oB_0}J^{-1}M_{B_0o})\,
       D_{\prec}(J)\, v(J^{-1}M_{B_0o}).
\end{align*}
Here the outer factors are the two rectangular blocks, and all
words use the same determinant slot. Indeed move the roots internal
to the two pivots past the outer rectangles using the rectangular
rule. These internal roots commute with the middle lift on $o$.
A torus factor on one pivot and the determinant slot commutes with
the roots between $o$ and the other pivot, and scales roots at its
own pivot by ordinary conjugation. Thus one collects the upper and
lower rectangles on the two sides without exchanging two torus
factors or crossing opposite outer roots. Their projections determine
the parameters uniquely by block multiplication. The internal factors
occur in exactly the order of \eqref{eq:generalpivot} for $J$.
Only that word changes under the swap, and preceding pivot factors
do not affect its central difference.

\subsection{Comparison on delayed companions}

Write $P=I-\sum_{s\le0}t^{1-s}p_s$ for a square integral
polynomial presentation with constant matrix $I$, setting $p_s=0$
also for $s>0$. For $H$ at least its degree use levels
$-H,\ldots,H$ and define the signed integer matrix
\[
       C_H(P)_{sr}=[s=r+1]I+[r=0]p_s .
\]
Here and below brackets around a condition denote its indicator.
If $a$ is the row of residue classes of the standard generators
of $\coker P$, use the row
\[
       a_s=[s\le0]t^{\max(0,-s)}a
\]
on level $s$. Indeed the columns of $I-tC_H(P)$ off level zero
express each such generator successively in terms of the one
above it, starting with zero at the top. The remaining columns
give exactly $aP=0$. Thus the cokernels are identified, with no
choice of a basis for the stationary module.

For an isomorphism $g\colon\coker P\to\coker Q$, let $T_H(g)$
denote the sign and gyration vector through $m$ of a signed word
for the induced forward column map between $C_H(P)$ and $C_H(Q)$.
Such words exist by the lattice construction above. By
Lemma~\ref{lem:triangles} their values are well defined and add
under composition, once the order at every intermediate matrix is
fixed. Use the same numbering of the levels and slots at both ends
when the sizes are equal.

\begin{lemma}\label{lem:endpoint}
Suppose $m\ge 2$, $P(0)=Q(0)=I$, $P\equiv Q\bmod t^{m+1}$ and
$\det P=\det Q$. Let $g$ be given by \eqref{eq:pair} in their
common size, with any common identity padding needed for elementary
words for $L,J$ and to give at least four slots. Use these padded
presentations in the companions. For $H$ at least both degrees,
and for every common numbering,
\[
                       \omega_m(g)=-T_H(g).
\]
Here $\omega_m$ uses the common normalizer, and the vector on the
right uses the basis \eqref{eq:cyclic}.
\end{lemma}
\begin{proof}
First assume $P\equiv Q\bmod t^{2k}$ for some $k>m$ and allow
$H$ to be sufficiently large. We verify vanishing on changes of presentation by individual
shears of degree greater than $m$.

\smallskip
\noindent\emph{A zero contribution.}
Suppose every nonzero entry of a square integer matrix $R$ goes
from a level $s$ to a level $r>s+m$, except for diagonal entries
equal to one. Suppose entries of $S$ go down at most one level.
The step $(R,S)$ then has zero vector. In fact, on lifting the
two factors to nonnegative integers keep all zeros and ones.
A closed walk of at most $m$ pairs cannot use an upward jump
of $R$. Its $R$ half-edges are forced identities. Thus its
source and target orders and phases coincide, for any common
numbering. The same argument applies when some diagonal entries
are zero.

Consequently one may erase an acyclic terminal part disjoint
from level zero, and likewise an acyclic initial part, at zero
cost. Here a terminal part has no exits, and an initial part
has no entrances. To see this, take a vertex with zero row in
the terminal part and let $D$ be identity with that diagonal
entry replaced by zero. For the current matrix $A$ one has
$DA=A$ and $AD$ clears the column as well. Use $(D,A)$.
For a zero column use the inverse step. Iterate, keeping empty
slots. These steps preserve all the generators at level zero.
The argument requires only that $A$ go down at most one level.

\smallskip
\noindent\emph{Two shear calculations.}
Put $A=C_H(P)$, $F=I+t^dE$ with $d>m$, and
$E=z e_i e_j^\top$, $i\ne j$. Thus $E^2=0$.
In each calculation below we give $T$ with $T^2=0$, supported
on upward jumps greater than $m$, and a single boundary block
$D$ such that, with $A'=C_H(P')$,
\begin{equation}\label{eq:delayshear}
       A(I+T)=(I+T)(A'+D).
\end{equation}
Take $H$ greater than $d$ plus both polynomial degrees.
The signed step $(I+T,(I-T)A)$ then goes from $A$ to
$A'+D$ and has zero contribution. In particular $(I-T)A$
still goes down at most one level. We remove the boundary
block by erasing the same initial or terminal part on both sides
of the comparison of $A'+D$ with $A'$.

For $P'=FP$ take
\[
 T_{sr}=-[r=s+d,\ r\le0]E,\qquad
 D_{-H,-H+d-1}=E.
\]
For $P'=PF$ take
\[
 \begin{split}
 T_{sr}&=[r=s+d,\ r>0]E
          -[s<0,\ 0<r\le d]\,p_{s+d+1-r}E,\\
 D_{H-d+1,H}&=E .
 \end{split}
\]
Unspecified blocks of $D$ are zero. In the second formula a
nonzero correction requires $r\ge s+d+1$. The second $T$ has
only positive target levels, and at positive source levels
only its first summand can remain. Hence $E^2=0$ gives $T^2=0$
in both calculations, and also $TD=0$.

Here are the block checks of \eqref{eq:delayshear}. Write $p'_s$
for the coefficients of $P'$ in the same convention and put
$\nabla T_{sr}=T_{s-1,r}-T_{s,r+1}$, using zero outside the
levels. We must check
\[
 \nabla T_{sr}+p_sT_{0r}-[r=0]\sum_l T_{sl}p'_l
          =[r=0](p'_s-p_s)+D_{sr}.
\]
In the row calculation $\nabla T_{sr}=D_{sr}-[r=0,\ s+d=1]E$,
$T_{0r}=0$ and the sum is $-Ep_{s+d}$ since $E^2=0$.
This gives $p'_s=p_s+Ep_{s+d}-[s+d=1]E$.
In the column calculation the first summand of $T$ gives the
same expression for $\nabla$ with the new $D$. The second
summand gives
\[
                   [r=0]p_{s+d}E-[r=d]p_sE.
\]
Indeed the two terms cancel for $0<r<d$, using $p_v=0$
for $v>0$ and the lower cutoff on the support at $-H$.
Now $T_{0r}=[r=d]E$ and the sum is zero. This gives
$p'_s=p_s+p_{s+d}E-[s+d=1]E$.

The bottom $d$ levels in the first calculation form a terminal
part and the top $d$ in the second form an initial part.
They are acyclic even with $D$ present. Every other internal
edge descends one level at a fixed slot, and the extra edge
changes slot from $i$ to $j$, so cannot recur on an internal path.
This proves the asserted removal. To check the action, express
the target generators in the source module by the inverse column
map $I+T$. Their level-zero row is $a(I-t^dE)$ for $FP$ and
$a$ for $PF$. These are precisely the required identifications.
Every shear in $\mathcal E_k$ is a product of the indicated
monomial shears. Thus if $LP=QJ$ with $L,J\in\mathcal E_k$,
going by rows to $LP$ and back by columns from $QJ$ gives
$T_H(g)=0$ for all sufficiently large $H$. Only finitely many
polynomial degrees occur.

\smallskip
\noindent\emph{Cancellation by rotations.}
Suppose first that $\omega_{2k}(g)=0$. Choose a polynomial
elementary word for $L$. Lift its reverse inverse word with
each parameter multiplied by $c\det Q$, where
$c\det Q\equiv1\bmod t^{2k}$. The resulting matrix is
$D=I+(\det Q)C=I+QY$ with $Y=\operatorname{adj}(Q)C$.
Its word followed by that of $L$ reduces to identity in the
Steinberg group. Replace the pair by
\[
                     DL,\qquad (I+YQ)J .
\]
This leaves $g$ unchanged. The first matrix reduces to identity,
as does the second since $P,Q$ have equal invertible reductions.
The first has zero boundary at $2k$ by construction, so the
second does also by the formula for $\omega_{2k}$. By
Lemma~\ref{lem:depth} both are in $\mathcal E_k$.
The shear calculation now applies.

For general $g$ write $\omega_{2k}(g)=\sum_{d=2}^{2k}v_d h_d$.
Append at both ends a scalar $1-t^d$ with an identity slot
for each $d$, taking action $t^{v_d}$ with a nonnegative
representative of $v_d$. By Lemmas~\ref{lem:invariance} and
\ref{lem:rotation} the enlarged arrow has zero relative value
at $2k$. Its elementary words are available in the enlarged size,
by the two-slot calculation of Lemma~\ref{lem:rotation}.

Order the original companion first, with its given numbering,
and append the companion blocks. The signed sum adds on such
direct sums. Indeed for a simultaneous block step one may take
blockwise nonnegative representatives. Closed walks stay in their
block and the order between different blocks is preserved.
One can run one word at a time by using $(I,X)$ on each
unchanged block $X$. On the companion of $1-t^d$ there is just
one orbit, of length $d$, and the time step $(X,I)$ acts by $t$
and shifts it by one. Identity slots have no periodic orbits.
Vanishing for the enlarged arrow therefore gives
\[
                 T_H(g)+\sum_{d=2}^{m}v_d h_d=0.
\]
The second term is precisely $\omega_m(g)$ by reduction.
We have proved the assertion for $P\equiv Q\bmod t^{2k}$ and
sufficiently large $H$. We now remove both restrictions.

\smallskip
\noindent\emph{The precise cutoff.}
Take $k=m+1$ and work first in $R_{2k}$. The ideal
$J_0=t^kR_{2k}$ has square zero. Write
$PQ^{-1}=I+D$ there. All entries of $D$ belong to $J_0$ and
$\operatorname{tr}D=0$. In fact every nonidentity determinant
term moves at least two indices and the diagonal product is
$1+\operatorname{tr}D$.

There is a polynomial product $U$ of shears of degree at least $k$
in constant integral elementary bases, with
$U\equiv I+D\bmod t^{2k}$. To see this, multiplication of
the corrections adds their entries. Off the diagonal use
$I+ze_{ij}$ with $z\in J_0$, expanding any representative into
monomials of degrees at least $k$. For $i\ne j$ use also
\[
 (I-e_{ji})ze_{ij}(I+e_{ji})
    =z(e_{ij}+e_{ii}-e_{jj}-e_{ji}).
\]
Removing the two off-diagonal entries gives the difference of
diagonal units. Fixing one index for all differences gives every
trace-zero diagonal, with the empty case immediate.

The indicated lift of $U$ reduces to the identity in $\St(R_m)$
itself. Thus replacing $Q$ by $UQ$ and $L$ by $UL$ does not change
$\omega_m$ in the common normalization. It also leaves $T_H$
unchanged for large $H$. Here are details of the latter point.
The monomial calculation covers the original basis. Conjugating
by a constant change of basis $C$ conjugates the companion by the
block matrix $\widehat C$ acting by $C$ at every level. For
$A=C_H(Q)$ use the signed step with factors
$\widehat C^{-1},\widehat C A$. Its value is the same for two
presentations agreeing modulo $t^k$. Indeed the first factor
preserves level, the second descends at most one level, and
the two second factors can differ only on jumps up by at least $m$.
Such a jump is impossible on a closed walk of at most $m$ pairs.
Use identical representatives for coincident entries in the
nonnegative lifts, keeping all zeros. The walks, both orders
used for the signs and the phase shifts then agree. In comparing
a shear in the changed basis, the two basis steps consequently
cancel. On labels the basis step multiplies the generator row
by $C^{-1}$, so the conjugated move induces the required change
of generators. Repetition gives the assertion for $U$.
Now $P\equiv UQ\bmod t^{2k}$, and the case already proved applies.

\smallskip
\noindent\emph{The height.}
When both degrees are at most $H$, passing from $H$ to $H+1$
adds a bottom level with zero rows and a top level with zero
columns. Delete the bottom level first. Writing $E$ for the
matrix whose columns include the remaining slots, the larger
matrix $A$ has the factorization $E(E^\top A)$, and the reverse
product is its restriction. For the top level use the inverse of
the step from the restriction to the larger matrix with factors
$E^\top,AE$. The first type of move restricts the generator list
and the second adds zero labels at the top. In each case the
first factor preserves level. The closed-walk argument just given
applies to rectangular factors as well, for any common choice of
numberings on each side. Hence the two endpoint changes have
identical values. Additivity proves invariance under increasing
$H$, which proves the formula at every stated height.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sg}]
Choose $k>m$. Make positive changes at both endpoints to weighted
graphs with the same edges of all lengths less than $2k$, matching
short edges in their given slots. We recall why this is possible
without using the comparison under proof. Use the separation and
loop extraction of Section~\ref{sec:pivots}, at cutoff $2k-1$.
Those two operations concern just one graph and its polynomial
presentation. They use row and column routing and out-splitting.
They isolate, through this cutoff, one loop on its own slot for
each factor $1-t^d$ of the Euler product in
\eqref{eq:pivoteuler}. Their combined multiplicities agree at
the two endpoints since their determinants agree. Align the slots
by length, add empty slots as necessary and use the same ordering.
Only the graph operations and the uniqueness of the Euler
exponents enter here. The pivot formula for a signed word is
proved later.

Let $P,Q$ be the resulting presentations, and $\tilde g$ the
transported action. Choose common padding for \eqref{eq:pair}
and Lemma~\ref{lem:endpoint}. All graph changes so far induce
positive words on subdivisions. The companions used in the
lemma also give positive changes from the weighted presentations.
Indeed in $C_H(P)$ discard positive source levels and dead
ends. Starting with the deepest remaining negative level,
out-split each negative slot into one copy per departure,
duplicating its entrances. Continuing up to level $-1$
makes the descending paths private. The result is exactly
subdivision of the edges encoded by $p_s$ into paths of
length $1-s$. The level-zero generators are unchanged throughout,
and the same holds for $Q$.

In these two companions identify the short periodic points by
their identical labelled walks. Every such walk stays in the common
part since using an entry of $p_s$ requires a return of length
at least $1-s$. With the same numbering this identification has
vector zero, including the base phases. It agrees with matching
the short edges at equal time positions in the subdivisions.
Transport it back to the original endpoints and call the resulting
bijection $\pi_*$. If the two positive changes to the companions
have vectors $u,v$ respectively, Lemma~\ref{lem:triangles} gives
\[
 \mathrm{SG}(\pi_*)=u-v,\qquad
 T_H(\tilde g)=-u+\mathrm{SG}(W)+v .
\]
Now Lemmas~\ref{lem:necessary} and \ref{lem:matched} identify
$\delta_m(g,\pi_*)$ with $\omega_m(\tilde g)$. By
Lemma~\ref{lem:endpoint} this is
$\mathrm{SG}(\pi_*)-\mathrm{SG}(W)$.
Changing $\pi_*$ to $\pi$ adds
$\mathrm{SG}(\pi\pi_*^{-1})$ by \eqref{eq:delta}
and Lemma~\ref{lem:rotation}. This proves
\eqref{eq:sgcomparison}. The realization assertions follow
from Theorem~\ref{th:mixing}.
\end{proof}

In the formalization, a word with forward column action $g$
has a first rectangle acting in the opposite direction.
The predicate \textsf{Forward.WordValue} therefore uses $g^{-1}$.
The isomorphism from rotation coordinates to $B_m$ sends a
unit rotation to $-h_j$ in slot $j$, whereas the vector in
\eqref{eq:sums} uses $h_j$. The conversion
\textsf{Forward.symbols} includes this minus sign.
The declarations \textsf{Forward.comparison},
\textsf{Forward.aligned} and \textsf{Forward.endpoint\_word}
give the comparison, its value on a common normalization and the
delayed companion identity in these conventions.

Thus step 4 of the decision may use signed words, with the
finite sums just described, instead of word graph normalization.
One computes the coset of $-\mathrm{SG}(W)$ modulo the explicit
subgroup in Section~\ref{sec:intro}. For a prescribed periodic
bijection use \eqref{eq:sgcomparison} before that quotient.
The comparison needs neither a lifting assertion for finite-ring
characters nor the availability of a positive word between the
input endpoints.

\paragraph{Computing the representative from a stationary map.}
Here is a uniform version that does not require a word as input.
Give $A,B$, integral rectangles $X,Y$ and nonnegative integers
$\ell,a$ with
\[
 AX=XB,\qquad BY=YA,\qquad XY=A^\ell,\qquad YX=B^\ell,
 \qquad g^{-1}=t^a X .
\]
The four matrix identities can be checked directly. Every stationary
isomorphism has such a presentation, by clearing delays in both
composites and raising the two representatives. Use a pair of
nonnegative lists for each signed rectangle, taking their difference
in row order. On failure of the identities the algorithm returns
a list of the requested length filled with zeros.

For degree $j$ enumerate delays $k\ge0$ and signed words of forward
steps from $A$ to $B$ whose product of first rectangles is $A^kX$.
Interleave the searches by increasing code of the joint certificate. Such a word exists.
Indeed, take any signed word for $g$ as above and replace its
backward steps by the swapped pairs. If $b$ steps were replaced
and the resulting product is $Z$, then $t^bZ=t^aX$ on the stationary
module. At some common level $a+k=b+r$ we therefore have
$A^kX=A^r Z$. Prepending $r$ copies of $(A,I)$ gives the required
product. If the word found has degree-$j$ sum $c$, return
\[
              c-(a+k)\,\mathrm{SG}_j(A,I)\pmod j .
\]
Indeed, its inverse column map is $A^kX$, and correcting by
$a+k$ inverse time steps on the source gives the word for $g$.
Lemma~\ref{lem:triangles} makes the answer independent of the search.

The resulting list includes the zero coordinate in degree one.
The Lean proof gives a total computable list function with variable
cutoff. It proves primitive recursion for each fixed register
program with a prescribed width by storing only the portion of each
row that can be queried. This applies both to an individual edge
sum and to membership in the periodic subgroup. The unbounded
search above belongs to the computation of a prescribed action.
The complexity estimates in Section~\ref{sec:space} use the
separate bounded decision procedure.

\subsection{A check with ordinary integer matrices}

For clarity, at level two write the three terms of the formula
of \cite[p.~551]{KR} as
\begin{align*}
 a&=\sum_{i<j,\ k>l} R_{ik}S_{ki} R_{jl}S_{lj},\\
 b&=\sum_{i<j,\ k\ge l} R_{ik}S_{kj} R_{jl}S_{li},\\
 c&=\sum_{i,k}\binom{R_{ik}}2 S_{ki}^2.
\end{align*}
Then $\mathrm{SG}_2(R,S)=a+b+c\bmod 2$. With our orderings,
distinct source vertices give $a$ from fixed point inversions
and $b$ from rotations of orbits of length two. At a common
source and intermediate vertex with multiplicities $r=R_{ik}$,
$s=S_{ki}$, the fixed point inversions give
$\binom r2\binom s2$. The two-cycle rotations give
$\binom r2\binom{s+1}2$ since the first labels must increase
and the second weakly decrease. Their sum is $\binom r2 s^2$.
At common source and distinct intermediate vertices the orders
agree. This gives the stated formula and its signed extension.

Here is a reproducible numerical check on Example~\ref{ex:27},
separate from its proof. Start at the larger companion $X=A_{h_2}$.
Order the vertices by companion level, and within each level
by the three block indices in their displayed order.
For $X$ of order $d$ put
$L_i=\Z^d\cap\im_{\Q} X^i$ on columns. Start with $B_0=I_d$.
Use for $B_i$ the transpose of the nonzero rows in the reduced
row echelon form of $(X^i)^\top$. In this example and the
three below all these matrices are integral. They give bases
of $L_i$, since the coefficients of a column in their rational
span can be read in their pivot rows. With steps numbered from
one, determine $R_i,S_i$ by
\[
 B_{i-1}R_i=B_i,\qquad B_i S_i=X B_{i-1}.
\]
Thus $R_i$ represents inclusion, $S_i$ represents $X$, and
$R_iS_i$ and $S_iR_i$ represent $X$ on successive lattices.
In each case include the last step with both bases equal to
the incidence matrix $U$ of Section~\ref{sec:factorial}.

One can check the bases using small matrices throughout.
Check the two products at each step, the reduced echelon
condition on $R_i^\top$, and full row rank of $S_i$ by an
integer certificate $S_iV_i=d_iI$ with $d_i>0$. The pivot
rows of a product of such forward factors are obtained by
composing the increasing lists of pivot rows. Indeed each
pivot row selects the corresponding row of the next factor,
and all earlier rows vanish on the new pivot column.
Moreover $X^i=B_i S_i\cdots S_1$, so $B_i$ has the desired
rational image. These tests also verify integrality without
forming high powers of $X$.

For $d=27$ the successive orders are $27,25,24,\ldots,9,9$.
We obtain a signed word of length 18 to $A$, with product of
forward rectangles $U$. The only steps of odd parity were
\[
 \begin{array}{c|r r r}
   \text{orders}&a&b&c\\ \hline
   27\to25 &35520&-71040&144817\\
   22\to21 &76032&-55151&17424\\
   18\to17 &0&-82369&0
 \end{array}
\]
The same parities follow from orbit counts after lifting each
factor to entries in $\{0,1,2,3\}$. Indeed $a,b$ only use the
entries modulo two and $\binom{r+4}2-\binom r2=4r+6$.
Thus the total is one.

\subsection{A formula at period three}

Here is an evaluation of $\mathrm{SG}_3(R,S)$ with $O(n^3 m')$
arithmetic operations for $R$ of size $n$ by $m'$.
In this subsection $k$ indexes the second vertex set, and $u,v,w$
index the first. Write
\[
 A_k(u,v)=R_{uk}S_{kv},\quad M_{uk}=A_k(u,u),\quad
 C_{uk}=\sum_{w>u}M_{wk},\quad D_{uk}=\sum_{l>k}M_{ul}.
\]
Use $A_{>k}=\sum_{l>k}A_l$ and similarly for $A_{\ge k}$. In the
last sum below take $r=R_{uk},s=S_{ku},M=M_{uk}$. The formula is
\begin{align*}
 \mathrm{SG}_3(R,S)
 &\equiv \sum_{\substack{k,u,v,w\\u\le v,\ u<w}}
   \big[ A_{\ge k}(u,v) A_{>k}(v,w) A_k(w,u)\\[-2pt]
 &\hspace{119pt}{}- A_{>k}(u,v) A_k(v,w) A_{\ge k}(w,u)\big]\\
 &\quad +\sum_{u,k}\left[
   M C_{uk}^2+\binom{M+1}{2} C_{uk}+\binom M2 D_{uk}
                       +s\,\frac{r^3-r}{3}\right] \pmod 3 .
\end{align*}
The tail sums can be updated while scanning $k$ downwards. One
may reduce the input entries modulo nine before evaluating.

For a precise count, charge one operation for each integer addition,
subtraction, multiplication or division by two or three. Constants and
reads are free. The following bound gives an integer representative
before the final reduction modulo three. Preparing every suffix of
$A_k(u,v)$ takes at most $2n^2m'$ operations, one product and one
addition per entry. Each summand of the first sum then costs at most
eight operations, including multiplication by the indicator.
For the second sum the cost per pair $(u,k)$ is at most $9n+25$.
Indeed $D_{uk}$ is already available, and even recomputing $C_{uk}$
in each of its three occurrences costs at most $3n$ per occurrence.
The remaining operations include the products defining $M$, the
two binomial coefficients and the cubic term. Charging one addition
per index at every nesting level of a sum, we obtain the bound
\[
 9n^3m'+11n^2m'+26nm'+n^3+n^2+2n+1\le 51n^3m'
 \qquad(n,m'\ge 1).
\]
If either size is zero the result is the constant zero.

To prove the formula start with nonnegative factors. The source
and target full edges at position $h$ have tags
\[
 (i_h,i_{h+1},k_h,a_h,b_h),\qquad
 (k_h,k_{h+1},i_{h+1},b_h,a_{h+1}),
\]
where $a_h,b_h$ label the two half-edges and indices are cyclic.
If their minimum rotations start at $e,f$, the contribution is
$e-f$. There is no sign term. For a nonconstant vertex triple
$(u,v,w)$ the minimum starts at zero precisely for $u\le v,u<w$.
Apply this on both sides, fixing $e=0$. A target minimum at
position two contributes $1$, and at position one contributes $-1$.
Specifying its vertex $k$ gives the first sum.

If the $k$ triple is constant, a unique least source vertex $u$
gives $f=2$ and $M C_{uk}^2$ choices. When the source begins
$u,u,w$ with $u<w$, the target edges at positions two and zero
compete. Position two wins even at equality, as its next edge is
smaller than the edge at position one. Their label pairs each have
$M$ independent possibilities. This gives the weak comparison
$\binom{M+1}{2}$. For a constant source triple and a nonconstant target triple,
keep $e=0$. The source comparison forces $k_0\le k_1,k_2$.
This rules out $f=1$, and $f=2$ requires $k_2=k_0<k_1$.
The comparison at the source is then
$(a_0,b_0)<(a_2,b_2)$, giving $\binom M2 D_{uk}$.

Suppose both vertex triples are constant. Write the three
letters as $(a,x),(b,y),(c,z)$ in the source and
$(x,b),(y,c),(z,a)$ in the target. In a three-letter word a
strictly least rotation starts at zero precisely when its first
letter is weakly below its second and strictly below its third.
This test also excludes the constant word. Put
$B_d=\binom d2$, $T_d=\binom d3$ and $F_d=2T_d+B_d$.
Applying the test at the source and at the indicated target
position gives the following disjoint cases. The last column
counts choices of the two label triples.
\[
\begin{array}{c|l|l|l}
 f&\text{first labels}&\text{second labels}&\text{count}\\ \hline
 2&a=b<c&z\le x\le y&B_r(T_s+2B_s+s)\\
 2&a<b,\ a<c&z\le x,\ z\le y&F_r(2T_s+3B_s+s)\\ \hline
 1&a=c<b&y\le x<z&B_r(T_s+B_s)\\
 1&a<b,\ a<c&y<x,\ y<z&F_rF_s\\
 1&a<c<b&y=x<z&T_rB_s
\end{array}
\]
Indeed $e=0$ implies $a\le b,c$. For $f=2$, equality
$a=c$ would force $x<z$ at the source and $z\le x$ at the
target. For $f=1$, equality $a=b$ forces $x\le y$ and the
strict comparison $(y,c)<(x,b)$ then fails. In the remaining
case $a<b,c$ with $f=1$, the comparison $(y,c)\le(z,a)$
forces $y<z$, and equality $y=x$ is allowed precisely when
$c<b$. These tests yield the rows displayed above. For example
$F_d$ counts triples whose first entry is strictly least, by
separating the two orders and the tie of the other entries.
The weak comparisons follow by allowing the indicated equalities.
The first two rows minus the last three give the integer
\[
 (B_r+T_r)(2s+3B_s)
 =s\,\frac{r^3-r}{3}+3(B_r+T_r)B_s.
\]
This proves the claimed term modulo three. All contributions
are unchanged modulo three when the factors change by multiples
of nine. For the binomial terms use invertibility of two, and
for the cubic term divide the congruence modulo nine by three.
The signed extension follows by taking nonnegative representatives
modulo a common multiple of nine and the modulus in
\eqref{eq:sgmod}.

For Example~\ref{ex:30} the same lattice prescription as at
level two gives words of respective lengths $11,21,21$ from
$A_0,A_1,A_2$ to the scalar companion. Indexing steps starting
at one, the nonzero values are as follows.
\[
\begin{array}{c|c|c|c}
 &\text{steps of value one}&\text{steps of value two}&
       \text{sum modulo three}\\ \hline
 A_0&\varnothing&\varnothing&0\\
 A_1&6,9&2,5,7,8&1\\
 A_2&6,11&2,3,4&2
\end{array}
\]
The product of the forward rectangles is $U$ in each case.
The column map used in Example~\ref{ex:30} is therefore the
\emph{inverse} word action. The sign in
\eqref{eq:sgcomparison} gives precisely the sums in this table
for that map in the quotient.

\subsection{An integral certificate for the seven-state example}

The following application uses the matrices and the five residue
tests of Kim and Roush \cite[Section 7]{KR}. We give an integral
certificate for the obstruction, then compute the full number of
strong classes and the range of the ordered action in this case.
Set
\[
 A=\begin{pmatrix}
0&0&1&1&3&0&0\\
1&0&0&0&3&0&0\\
0&1&0&0&3&0&0\\
0&0&1&0&3&0&0\\
0&0&0&0&0&0&1\\
1&1&1&1&10&0&0\\
1&1&1&1&0&1&0
\end{pmatrix},\quad
 R=\begin{pmatrix}
-1&0&1&1\\
1&-1&0&0\\
0&1&-1&0\\
0&0&1&-1
\end{pmatrix}\oplus I_3,\quad
 S=AR^{-1},\quad B=RS .
\]

\begin{cor}\label{cor:KR}
The shift equivalence class of $A$ consists of precisely two strong
classes, represented by $A$ and $B$. Every ordered stationary
automorphism of either matrix is realized.
\end{cor}
\begin{proof}
We include details for reproducing the integer calculations. The
matrices $S,B,RA^6$ are nonnegative integral, and $A^9,B^9$ are
strictly positive. The rectangles $S,RA^6$ give a nonnegative shift
equivalence of lag seven. There are no orbits of lengths one or two.
There are two different simple cycles of length three based at
vertex one, via $3,2$ and $5,7$ respectively. There are also simple
cycles of lengths four and five based there, via $4,3,2$ and
$5,7,6,2$. Using copies of the first three-cycle and one chosen
cycle of length three, four or five with a departure different from
the first gives every least period from three on. Hence $m=2$ suffices
and $\calJ_2=0$.

The characteristic polynomial in the eigenvalue variable is
\[
              P(z)=z^7-23z^4-28z^3-33z^2-17z+1 .
\]
Seven successive fifth powers give $z^{5^7}=z\bmod(5,P)$, and
$P$ has no root modulo five. Thus the factor degrees modulo five
divide seven and cannot be one, proving irreducibility. It has two positive
roots by its signs at zero, one and infinity and Descartes' rule.
It has one negative root since $P(-x)$ is strictly concave on $x>0$,
is positive at zero and tends to minus infinity. The second derivative
is $-42x^5-276x^2+168x-66<0$ there.

Since $\det A=-1$, the signed stationary automorphisms are the
integral unimodular centralizer $G$ of $A$. Its rational ambient
centralizer is the field $\Q[A]$ by irreducibility. In particular
$G$ is abelian and $G/G^2$ has dimension at most five over $\Z/2$.
For the bound, use the logarithms of absolute values at the three
real embeddings and one from each of the two conjugate pairs.
The determinant condition puts these in a hyperplane of dimension
four. A bounded logarithm vector bounds all matrix entries by a fixed
diagonalization of $A$. By integrality there are only finitely many
such matrices. The image is therefore discrete of rank at most four
and the kernel is $\{\pm I\}$ by a real embedding. For the discrete
group assertion, take a maximal real independent list and reduce
modulo its integer span into a compact parallelepiped.

The following five polynomials give representatives of a basis of
$G/G^2$. Use $z$ and $-1$ as first and last, and use these rows in
ascending powers for the middle three.
\[
 \begin{pmatrix}
 2518&3210&328&-414&-2317&-503&380\\
 -420&1207&4871&7066&6267&2014&585\\
 533&6625&11032&9285&7209&524&523
 \end{pmatrix}.
\]
Their evaluations $X$ at $A$ all have determinant $-1$ (equivalently,
take the determinant of polynomial multiplication modulo $P$).
Reduce at the simple roots $(p,z)=(17,2),\allowbreak(17,4),\allowbreak
(41,3),\allowbreak(11,1),\allowbreak(11,10)$
of $P$ modulo the indicated primes. Each eigenspace of $A$ there
is a line. Every member of $G$ acts on it by a nonzero scalar.
Writing one for nonsquare, the five resulting characters on the
listed matrices, one row per line, give
\[
 \begin{pmatrix}
 0&1&1&1&0\\
 0&0&1&0&0\\
 1&0&0&0&0\\
 0&0&1&0&1\\
 1&1&0&0&1
 \end{pmatrix},
\]
of determinant one. This proves the basis assertion.

For the signed self-steps use $X,Y=X^{-1}A$. For the middle three
the ascending coefficient lists of $Y$ modulo four are
\[
 \begin{pmatrix}
 2&2&2&2&2&1&3\\
 0&1&1&1&1&1&0\\
 1&3&3&1&3&2&3
 \end{pmatrix}.
\]
They can be checked by multiplying the two polynomials modulo
$(4,P)$ to obtain $z$. In the level-two formula above the three
parities $(a,b,c)$ are respectively
\[
 (0,0,0),\quad (0,1,1),\quad (1,0,1),\quad (0,1,1),\quad (0,0,0).
\]
Thus the character vanishes on $G$ by Theorem~\ref{th:sg} applied to
the inverse column actions, since it vanishes on squares. For the step
$(S,R)$ from $A$ to $B$ the parities are $(1,1,1)$. Its relative
value cannot be cancelled. This gives the separation of \cite{KR}.
Now \eqref{eq:index} gives exactly two strong classes. The vanishing
on signed self-maps transports across the signed step. Apply
Theorem~\ref{th:mixing} on both sides for the final assertion.
\end{proof}

\subsection{Two binary matrices of order five}\label{subsec:five}

The example below also illustrates the need to test the sign and
the periodic class together. The full signed self-image contains
the relative value. Only the ordered self-image gives the
obstruction. The separation uses just the necessity of the
sign-gyration condition, and so can also be read using
\cite[Sections 5--6]{KR} independently of the realization argument.

\begin{prop}\label{prop:five}
The two primitive binary matrices
\[
 A=\begin{pmatrix}
 1&1&0&0&0\\
 0&0&1&0&1\\
 1&0&0&1&0\\
 1&1&0&0&1\\
 1&0&0&0&0
 \end{pmatrix},\qquad
 B=\begin{pmatrix}
 1&1&1&0&0\\
 0&0&1&0&0\\
 0&0&0&1&0\\
 1&1&0&0&1\\
 1&0&1&0&0
 \end{pmatrix}
\]
are shift equivalent at lag seven and are not strongly shift
equivalent. Their shift equivalence class contains exactly two
strong classes. Every ordered stationary automorphism of either
matrix is realized.
\end{prop}
\begin{proof}
Each graph has a Hamiltonian cycle, one fixed point and no
orbit of length two. At vertex one the loop and a three-cycle
give every least period at least three by using the three-cycle
once. Consequently $m=2$ works and $\calJ_2=0$.

Take
\[
 R=\begin{pmatrix}
 1&0&1&0&0\\
 0&1&0&1&0\\
 1&1&1&0&0\\
 0&1&1&1&0\\
 0&0&0&0&1
 \end{pmatrix},\qquad
 S=\begin{pmatrix}
 0&0&1&0&0\\
 0&-1&0&1&0\\
 1&1&-1&0&0\\
 0&1&1&-1&1\\
 1&0&0&0&0
 \end{pmatrix}.
\]
Direct multiplication gives $RS=A$, $SR=B$, and
\[
 SA^6=\begin{pmatrix}
 23&15&9&3&11\\
 7&2&4&2&3\\
 16&9&2&4&4\\
 26&20&9&2&13\\
 20&11&7&4&8
 \end{pmatrix}.
\]
Thus $R,SA^6$ give the required shift equivalence and $(R,S)$
is an ordered signed step.

The common characteristic polynomial is
$P(z)=z^5-z^4-3z^2-1$. It is irreducible modulo five.
For a direct check it has no root there and $z^{5^5}=z\bmod(5,P)$
by five successive fifth powers. Thus all factor degrees divide
five and none is one. The polynomial has one real root by its
strict negative sign on the nonpositive axis and Descartes' rule.
The ordered stationary automorphism group $G^+$ of $A$ is the
integral unimodular centralizer acting positively on the Perron
line, since $\det A=1$. It is free abelian of rank at most two.
Indeed it lies in the field $\Q[A]$, and its logarithm image in
the one real and two complex places is discrete in a plane as in
Corollary~\ref{cor:KR}. The kernel is trivial by positivity at
the real place.

Set
\[
   q=z^3-2z^2+z-1,\qquad h=z^4-z^3-2z+1,\qquad Q=q(A),\quad H=h(A).
\]
Then $qh=z\bmod P$ and $H$ is nonnegative. Hence $Q,H$ are in
$G^+$. Take the two simple roots of $P$ given by $(p,z)=(19,10)$
and $(23,6)$. The values of $(z,q)$ in the two residue fields
are $(10,11)$ and $(6,11)$, respectively. The nonsquare bits
are $(1,0)$ and $(0,1)$. As before these are characters of the
whole group by action on the two eigenlines. Thus $A,Q$ generate
$G^+$ modulo squares.

The three integer sums in the level-two formula are small enough
to give before reduction.
\[
 \begin{array}{c|rrr|c}
    &a&b&c&\mathrm{SG}_2\\ \hline
 (R,S)&0&-3&0&1\\
 (A,I)&0&0&0&0\\
 (Q,H)&3&-9&12&0\\
 (-I,-A)&0&0&1&1
 \end{array}
\]
The middle two rows kill the whole ordered self-character by
additivity and the exponent two of the target. In particular no
ordered self-action cancels the first row. The last row exhibits
a cancellation if one forgets order. This proves separation.
The count follows by \eqref{eq:index}, and the ordered realization
claim follows by transport and Theorem~\ref{th:mixing}.
\end{proof}

\begin{remark}\label{rem:generalresidue}
The residue test works more generally for a primitive unimodular
matrix with irreducible characteristic polynomial of degree $n$
and $r$ real roots. Fix a prime $p$. On the full signed group
$G$ one has
\[
          \dim_{\mathbb F_p}G/G^p
          \le (n+r)/2-1 + [p=2].
\]
To see this, the rational space is a vector space of dimension
one over $K=\Q[A]$, so the full integral centralizer embeds in
$K$. The elements of $G$ and their inverses satisfy monic integer
equations, hence belong to the unit group of the integers of $K$.
The logarithm argument above bounds the rank by $(n+r)/2-1$.
The torsion consists of $\{\pm I\}$ by the real Perron embedding.
Alternatively, a positive stationary unit $X$ with $X^e=I$ and
$e>0$ must equal $I$. Otherwise $I+X+\cdots+X^{e-1}=0$ in the
field. Multiplying by a sufficiently high common power of $A$
makes the summands nonnegative and the first nonzero, which is
impossible. Adjusting the sign to give positive Perron action
is a homomorphic retraction $G\to G^+$.
The ordered group therefore injects into the logarithm lattice,
and the extra sign generator survives modulo powers only for $p=2$.

Use simple roots modulo primes $\ell$ with $p\mid\ell-1$. Each
root gives a line invariant under every integral centralizer unit,
since the geometric multiplicity is bounded by the algebraic one.
Project the eigenline scalars to
$\mathbb F_\ell^\times/(\mathbb F_\ell^\times)^p$, a cyclic
group of order $p$. Choose an identification of each such group
with the additive group of $\mathbb F_p$. A nonzero minor of size
equal to the bound exhibits a basis of $G/G^p$. Thus after sign
adjustment the selected elements generate the ordered image in
any finite abelian $p$-group. Indeed the remaining quotient
equals its own group of $p$th powers, hence is trivial.
This gives a sufficient finite certificate even when the order
generated by the matrix is smaller than its integral centralizer.

\end{remark}

\section{Evaluation by successive pivots}\label{sec:pivots}
\running{Evaluation by successive pivots}

Here is a third algorithm for the finite test. It computes the whole
quotient value of a signed word by ordinary Schur complements, scalar
power series arithmetic and the Dennis--Stein relations. For each step the matrix order used is at most
the sum of the two side lengths of the rectangle. In particular this method avoids enumerating
periodic points or constructing the long word graphs. The full
unquotiented test with a prescribed periodic identification is
discussed at the end.

Use the normalizer $D_\prec$ of \eqref{eq:generalpivot}. Take the
given vertex order at each graph, using the same order whenever
it appears again. Write $H_i(a)=h_{i*}(a)$ as in
Section~\ref{sec:character}. All matrix operations for the local
comparison below use $R_m$.

\subsection{The change at one interchange}

Let $p,q$ be adjacent positions in the current elimination order.
First eliminate all their predecessors. Write the block then seen
on these two positions as
\[
 J=\begin{pmatrix}a&b\\c&d\end{pmatrix},\qquad
 \Delta=ad-bc .
\]
Suppose $a,d$ have constant one and $bc$ has constant zero.
Put
\begin{equation}\label{eq:swapvalue}
 \Lambda(J)=\langle-b,c/\Delta\rangle+\{a,\Delta/a\}
       \quad\text{in }B_m .
\end{equation}
Then the normalizer with $q$ before $p$ equals the one with $p$
before $q$ multiplied by the central class $\Lambda(J)$.

Indeed the local comparison in Section~\ref{sec:sign} allows us to
discard all other positions. Use indices $1,2$ for $p,q$. For units
$x,y$ we have
\begin{equation}\label{eq:splittorus}
 h_{12}(y^{-1})H_1(xy)=H_1(x)H_2(y)
\end{equation}
by \eqref{eq:torus} and the product formula on one index.
The two words in the old and new orders are
\begin{align*}
 D_{12}&=x_{21}(c/a) H_2(\Delta/a) H_1(a) x_{12}(b/a),\\
 D_{21}&=x_{12}(b/d) H_1(\Delta/d) H_2(d) x_{21}(c/d).
\end{align*}
In $D_{21}$ move the last root just past the tori. Its parameter
becomes $cd/\Delta$. Apply \eqref{eq:interchange} to the two roots
and move the upper root back to the end, giving the outside roots
of $D_{12}$. Write $u=\Delta/(ad)$. The intervening expression is
\[
 \langle-b/d,cd/\Delta\rangle\,
 h_{12}(u^{-1}) H_1(au)H_2(d).
\]
By \eqref{eq:splittorus} the tori give
$\{u,d\}\{a,ud\}H_2(ud)H_1(a)$. The product relation expresses
the first symbol as $\langle-b,c/\Delta\rangle\{u^{-1},d\}$.
This proves \eqref{eq:swapvalue}. All central terms have zero
constant class.

For a signed elementary step $(R,S)$ from $X=RS$ to $Y=SR$ put
\[
 N=\begin{pmatrix}I&-R\\-tS&I\end{pmatrix}.
\]
Start with the elimination order consisting of all $Y$ positions
and then all $X$ positions, internally in their chosen orders.
Move the $X$ positions one after another, in order, to precede
the $Y$ positions. Let $b_*(R,S)$ be the sum of \eqref{eq:swapvalue}
over these swaps. At the crossing of $X_i$ with $Y_k$ the preceding
set consists of $X_{<i},Y_{<k}$, and $J$ is taken in order $Y_k,X_i$.
All the constant-term requirements hold because the constant
adjacency has edges in only one direction. As in
Lemma~\ref{lem:bipartite}, the comparison for the forward column
action $tS$ in the two ordinary normalizers is the old word divided
by the new one. Its value is therefore $-b_*(R,S)$. For the inverse
column action $R$ the value is $b_*(R,S)$.

\subsection{The endpoint correction}

For an ordinary nonnegative matrix $A$ of order $n$, compute the
successive pivots $f_i$ in $I-tA$ in order $1,\ldots,n$, this time
keeping terms \emph{through} degree $m$. Write $z_a=1-t^a$ and
factor each pivot uniquely as
\begin{equation}\label{eq:pivoteuler}
 f_i=\prod_{a=1}^m z_a^{u_{ia}}\pmod {t^{m+1}}.
\end{equation}
One obtains $u_{ia}$ by negating the coefficient at $a$ after
dividing out the preceding factors. In fact $u_{ia}$ counts
orbits of least period $a$ with largest vertex $i$, since $f_i$
is the ratio of the leading principal determinants at orders $i$
and $i-1$. Apply \eqref{eq:counts} to their two induced graphs
or expand their formal logarithms. In particular all the exponents
are nonnegative.

In $B_m$ put
\begin{equation}\label{eq:vertexcost}
 c_m(A)=\sum_{i>j}\ \sum_{1\le b<a\le m}
                u_{ia}u_{jb}\{z_a,z_b\}.
\end{equation}
We prove that this is the change needed from the ordinary
normalizer to a common periodic one. We specify the periodic
identification by positive operations to see this.

\smallskip
\noindent\textit{Separating one pivot.}
At the first vertex write the current relation matrix as
\[
  \begin{pmatrix}f&-B\\-C&D\end{pmatrix},\qquad f=1-P .
\]
All terms of the adjacency have positive degree. Route each
incoming off-diagonal edge at this vertex by rows, in increasing
degree through $m$. This multiplies on the left by a lower shear
of parameter $C/f$ through degree $m$. Indeed an incoming edge
followed by another loop gives the next incoming edge to be routed.
Route the outgoing off-diagonal edges by columns similarly,
multiplying on the right by the upper shear of parameter $B/f$.
The remaining block is $D-CB/f$ and both cross blocks are zero
through degree $m$. All statements here are truncated equalities
of genuine polynomial graph operations. Each list is finite by
strict increase in length.

The two shears remove precisely the outside roots of
\eqref{eq:generalpivot}, giving zero relative value if the resulting
normalizer uses the middle word there. Apply this successively to
the remaining blocks. High edges involving earlier vertices cannot
change any low coefficient in these operations. At the end we have
isolated scalar loop polynomials in the low degrees, with torus word
\[
               H_n(f_n)\cdots H_1(f_1).
\]

\smallskip
\noindent\textit{Extracting a loop.}
At a scalar slot with pivot $f$ and some loop of degree at most $m$,
choose a shortest loop, writing its monomial as $U=t^a$ and the
other loops as $V$, so $f=1-U-V$. Put $a_0=1-U$, $b_0=f/a_0$.
Out-split the chosen loop from all other departures. On the two slots
in question the new relation matrix is
\[
  \begin{pmatrix}1-U&-U\\-V&1-V\end{pmatrix}.
\]
The left matrix of the split from the original with one padding
slot is $E_{12}(-1)$ and the right matrix through degree $m$ is
$E_{12}(-1)E_{21}(V)$, in the convention $LN=N'J$.
Indeed adding row two to row one, subtracting column one from
column two and then clearing row two by the identity pivot recovers
the padded original. For external departures in row two the same
clearing uses additional parameters of degree greater than $m$.
On the module the inverse identifies both copies with their parent,
as required for the out-split.

Transport the original $H_1(f)$ by this pair. In $\St(R_m)$ the
new word on these slots is
\begin{align*}
 &x_{12}(-1)H_1(f)x_{21}(-V)x_{12}(1)\\
 &\qquad=x_{12}(-1)x_{21}(-V/f)x_{12}(f)H_1(f)\\
 &\qquad=x_{21}(-V/a_0) h_{12}(b_0^{-1})H_1(f)x_{12}(-U/a_0)\\
 &\qquad=x_{21}(-V/a_0) H_1(a_0)H_2(b_0)x_{12}(-U/a_0).
\end{align*}
Here $\langle1,-V/f\rangle=0$ and the last line uses
\eqref{eq:splittorus}. Other torus factors commute with the split
roots, so the replacement is at the position of the original factor.
Separate the first pivot as above. The result is the extracted
loop and the remaining scalar return series $V/(1-U)$ to degree
$m$, with torus factors in the displayed order and zero relative
cost. The number of shortest loops decreases by one. Iterating
therefore terminates degree by degree, and the numbers extracted
are exactly the exponents in \eqref{eq:pivoteuler} by uniqueness.

\smallskip
\noindent\textit{Comparison.}
After extraction all edges through degree $m$ are individual loops
on separate vertices. Identity slots can be added and the vertices
renamed, transporting the words by conjugation. Order the torus
factors by increasing loop length, keeping the current order
among ties. Each inversion contributes precisely $\{z_a,z_b\}$
by \eqref{eq:torus}, with $a>b$ in their original order. Before
sorting, the vertex blocks occur in decreasing pivot order and
within each block lengths increase weakly. The original word is
therefore the sorted word times $c_m(A)$, in additive notation for
the central correction. The relative value of the normalization
path from the ordinary normalizer to the sorted one is $c_m(A)$.

For two graphs with the same determinant, name these final loops in
sorted order and align phases at the scalar slots. After padding to the
same size the resulting graphs agree through degree $m$. The sorted
word is a common normalizer at level $m$. By Lemma~\ref{lem:matched}
with $K=m+1$ it gives the intrinsic periodic comparison, using the
specified identification.

\begin{prop}\label{prop:pivotformula}
Let a signed word from nonnegative $A$ to nonnegative $B$ have
forward column action $g$ and letters $(R,S)$ with signs $\eta=1$
for forward use and $-1$ for inverse use. Then
\begin{equation}\label{eq:pivottest}
 \Omega_m(g^{-1})
 =c_m(A)-c_m(B)+\sum \eta b_*(R,S)
           \pmod{\calJ_m}.
\end{equation}
Equivalently this is the class of $\mathrm{SG}(W)$ in that quotient.
\end{prop}
\begin{proof}
The ordinary relative value of $g^{-1}$ is the displayed signed
sum of pivot changes. Precompose with the inverse of the positive
normalization at $B$ and postcompose with the normalization at $A$.
Their values are $-c_m(B)$ and $c_m(A)$. The resulting value is the
intrinsic one by the comparison just proved, and transport preserves
the quotient class. The last assertion follows from
Theorem~\ref{th:sg}.
\end{proof}

For a prescribed correspondence $\pi$ in the direction of $g^{-1}$,
keep the actual correspondence $\pi_*$ obtained by the two positive
normalizations and the sorted identification. Before taking the
quotient the right side of \eqref{eq:pivottest} is
$\delta_m(g^{-1},\pi_*)$. Add
$\mathrm{SG}(\pi\pi_*^{-1})$ to get $\delta_m(g^{-1},\pi)$.
One may track the normalizations explicitly on the finite systems in
this variant. For the ordinary decision the exponents and the local
pivot changes alone suffice. No split graph needs to be constructed.

For a step with $n$ first positions and $l$ second positions, all
crossings can for example be computed by $n$ successive scans of a
matrix of order $l+1$. At first position $i$ start with the submatrix
on that position and all second positions after eliminating just
$X_{<i}$. Its second diagonal block is
\[
 I-tS_{\bullet,<i}R_{<i,\bullet}.
\]
The first diagonal entry is one and the other two blocks are row $i$
of $-R$ and column $i$ of $-tS$. Eliminate second positions in
increasing order, recording the comparison before each elimination.
Though the swaps for one $i$ occur in reverse order, the preceding
set is the one in this scan, and the ordinary Schur complement depends
only on that set. Thus there are $nl$ symbol pairs and $O(nl^3)$
truncated ring operations for the matrices, updating the initial
second block by one outer product at each new scan. The scalar symbols
can be evaluated by the degree recursion of
Section~\ref{sec:character}. This count excludes the cost of finding
the signed word and of choosing the stationary maps.

\subsection{Integer evaluation and an exact modulus}

We give a second evaluation of the scalar symbols in
\eqref{eq:swapvalue}. In this calculation the extra coefficient of
degree $m$ is essential. For any integer series $f$ with $f(0)=1$ let
$E_j(f)$ be the Euler exponents of \eqref{eq:pivoteuler}, so that
\[
                f=\prod_{j=1}^m(1-t^j)^{E_j(f)}
                    \pmod {t^{m+1}} .
\]
They are integers by the successive coefficient rule, even for signed
input. The map $f\mapsto(E_j(f))_{1\le j\le m}$ takes multiplication
to addition. The map
\[
        \Phi(f)=\langle(1-f)/t,t\rangle\in B_m
\]
does the same by \eqref{eq:ds}, reducing the first argument only
\emph{after} dividing by $t$. Thus
\begin{equation}\label{eq:eulersymbol}
 \Phi(f)=\sum_{j=2}^m E_j(f)h_j,\qquad
 \langle x,t^i\rangle=i\Phi(1-x t^i)\quad(i\ge1),
\end{equation}
where the second formula uses the product rule.

To compute $\langle x,y\rangle$ take $x(0)=0$ by antisymmetry and
assume $y\ne0$ in $R_m$. Use ordinary polynomial lifts and let
$v=\ord y$. Put $e_j=E_j(1-xy)$ and $D_{ji}=E_j(1-t^i y)$, and solve
\[
        e_j=\sum_{i=1}^{m-v}D_{ji}c_i,\qquad v< j\le m .
\]
This is triangular with diagonal $[t^v]y\ne0$. The solution is integral.
Indeed the degree clearing of Section~\ref{sec:character} applied to
$x$ under $a+b-yab$ through degree $m-v$ gives just this system by
multiplying the corresponding units $1-y a$. Terms of higher degree
$i$ make no contribution to the symbol by \eqref{eq:eulersymbol}.
If $i=m$ occurs we may include it in the clearing, since $t^m=0$
in $R_m$. Consequently
\begin{equation}\label{eq:eulertri}
        \langle x,y\rangle
      =-\sum_{j=2}^m\left(\sum_{i=1}^{m-v}i D_{ji}c_i\right)h_j .
\end{equation}
All these formulas allow arbitrary signs on the coefficients. They
also give the bit bound of Lemma~\ref{lem:polypivot} below. Indeed
$-tf'/f$ has coefficients $\sum_{j\mid d}j E_j(f)$ in degrees $d$
from one to $m$, computable by ordinary integral convolution and
reciprocal series. The exponents then use only proper-divisor
subtractions and exact divisions. Each of these numbers has polynomial
bit length by the geometric expansion for $1/f$ and M\"obius inversion.
The same holds for the triangular solve by minors. Direct convolution
uses $O(m^3)$ arithmetic operations for all the columns and the solve.

\begin{prop}\label{prop:exactmodulus}
For $2\le d\le m$, put
\[
             q_d=d\prod_{p\mid d}p,\qquad p\text{ prime}.
\]
The $h_d$ coordinate of a relative Dennis--Stein symbol depends only on
the coefficients of its arguments modulo $q_d$. The $h_d$ coordinate
of $b_*(R,S)$ depends only on the entries of the two rectangles modulo
$q_d$. For either assertion every uniform positive modulus must be a
multiple of $q_d$. In particular all pivot coordinates through $m$
require at most the common modulus
\[
                  Q_m=\prod_{p\le m}p^{1+\lfloor\log_p m\rfloor},
\]
with the product over primes.
\end{prop}
\begin{proof}
We first show that for $s\ge1$, $p$ prime and $xy\in(t)$,
\[
             \langle p^s x,y\rangle\in p^{s-1} B_m .
\]
Induct on $s$, starting with the trivial case $s=1$. In the step
from $s$ to $s+1$ induct also on the nilpotence index of $xy$.
Write $u\oplus_y v=u+v-yuv$. The sum $w$ of $p$ copies of $p^s x$
under this operation is $p^{s+1}x$ plus a multiple of
$p^{2s}x^2y$, by induction on the number of copies. Thus
\[
 p^{s+1}x=w\oplus_y(p^{s+1}z),\qquad
 z\in (x^2y),
\]
since $2s\ge s+1$ and $1-wy$ is a unit. The first summand gives
$p\langle p^s x,y\rangle\in p^sB_m$ by the outer induction.
The correction vanishes if $xy=0$. Otherwise $zy$ is a multiple
of $(xy)^2$ and the inner induction applies.

If $x'-x$ is divisible by $p^s$ and both symbols are defined, use
\[
 \langle x',y\rangle-\langle x,y\rangle
        =\langle (x'-x)/(1-xy),y\rangle .
\]
The new first argument is $p^s$ times an element whose product with
$y$ has zero constant, since the constant ring is torsion free.
The preceding result and antisymmetry allow changes of either argument.
If the zero constant switches sides, first change the argument whose
new constant is zero. Thus each $p^a\mid d$ with $a>0$ requires at
most $p^{a+1}$ for the coordinate modulo $p^a$. This proves the upper
bound for symbols. All the Schur operations are integral polynomial
operations, including inversion at constant one by a finite geometric
series. In \eqref{eq:swapvalue} one can use
$\{a,v\}=\langle a,(1-v)/a\rangle$. The same bound therefore works
for the pivots.

For necessity, the following single test at level $d$ suffices for
a proposed modulus $N>0$:
\begin{equation}\label{eq:terminaltest}
       [\langle z,t\rangle]_d=0 \quad(z\in N R_d).
\end{equation}
Here the brackets give the coefficient of $h_d$. For symbols this
follows immediately by lifting the multiple of $N$ to $R_m$ and
truncating. For pivots we give the details. Write
$z=\sum_{k=0}^n x_k t^{n-k}$ with each $x_k\in N\Z$. At level $m$
take $S=I$, and let $R$ have ones immediately above the diagonal
in rows $0,\ldots,n-1$ and last row $(x_0,\ldots,x_n)$, with other
entries zero. For the scan at $i$ the second block has diagonal one
and only the superdiagonal entries $-t$ in rows $j<i$ off the
diagonal. Eliminating its initial segment leaves the trailing block
unchanged. The column from the second positions to $X_i$ stays
$-t$ at $i$ and zero elsewhere on the remaining positions. Thus
only the crossing at $k=i$ can contribute, since $a=1$ throughout.
When $i<n$ the entry $c$ there is zero. At $i=n$ the successive
entries in the last row satisfy $c_0=-x_0$,
$c_k=-x_k+t c_{k-1}$, so the final block is
\[
              \begin{pmatrix}1&-t\\-z&1\end{pmatrix}
\]
using the displayed lift of $z$. Its value is
$\langle t,-z/(1-zt)\rangle=\langle z,t\rangle$ by antisymmetry
and the addition rule. With the zero last row the value is zero.
Reduction to level $d$ gives \eqref{eq:terminaltest}.

Apply the test first to $Nt^{d-1}$ to get $d\mid N$. By the
difference formula the test also allows changing the first argument
by any multiple of $N$ when the second is $t$. For a prime $p\mid d$
put $r=d/p$, $x=N(p-1)!$. Sum $x$ copies of $t^{r-1}$ under
$\oplus_t$. In $R_d$ the result is
\[
             \sum_{j=1}^p(-1)^{j-1}\binom{x}{j}t^{rj-1}.
\]
This is the polynomial expansion of $(1-(1-t^r)^x)/t$ before
truncation. Its symbol paired with $t$ has zero $d$ coordinate
because $d\mid x$. For $j<p$ we have $N\mid\binom{x}{j}$ by
$j\binom{x}{j}=x\binom{x-1}{j-1}$. Removing these terms leaves
only a multiple of $t^{d-1}$, hence $d\mid\binom{x}{p}$.
Now $\binom{x-1}{p-1}\equiv(-1)^{p-1}\pmod p$, so the same
identity at $j=p$ forces $v_p(N)\ge1+v_p(d)$. This proves sharpness.
Taking the least common multiple over $d$, with the largest power of
each prime attained at $d=p^{\lfloor\log_p m\rfloor}$, gives $Q_m$.
\end{proof}

This bound is for the pivot value before quotienting. It does not
assert minimality for a particular quotient or for the lexicographic
finite sums of Section~\ref{sec:sign}.

\begin{cor}\label{cor:coeff}
For $N\ge2$ put $N'=N/\prod_{p\mid N}p$ with prime factors only.
In the coordinates of Lemma~\ref{lem:kernel}, reduction of coefficients
modulo $N$ on $B_m$ is the coordinatewise quotient
\[
 K_2\big((\Z/N)[t]/(t^m),(t)\big)
      =\bigoplus_{d=2}^m(\Z/\gcd(d,N'))\bar h_d .
\]
For $m\ge2$, the least $N\ge2$ giving an isomorphism is $Q_m$.
At $m=1$ both relative groups are trivial and every $N\ge2$ works.
The group structure for $N=p^s$, $s\ge2$, is also Theorem A of
\cite{Zhang}. We give the argument to identify the reduction map.
\end{cor}
\begin{proof}
Here is a proof directly with stable words. This also identifies the
kernel of reduction without assuming a presentation theorem for
relative $K_2$ over a finite coefficient ring.

\smallskip
\noindent\textit{One coefficient.}
For a commutative ring $A$ generated over $\Z$ by $t$ and $a t=0$
write
\[
            C(a,t)=[x_{12}(a),x_{21}(t)].
\]
This is central. The indices are immaterial, as one sees by
conjugating with signed permutations using spare indices. Modulo this
element every $x_{ij}(a)$ commutes with every $x_{kl}(ty)$.
Only opposite roots require checking. Write $ty=bt+t^2z$ with
$b\in\Z$. For the second term express $x_{ji}(t^2z)$ as
$[x_{jp}(t),x_{pi}(tz)]$ with $p$ fresh. Both factors commute with
$x_{ij}(a)$. For the first term use powers.

Suppose first that $a\in(t)$, so $a^2=0$. Then
\[
             \ker(K_2(A)\longrightarrow K_2(A/(a)))
                  =\langle C(a,t)\rangle .
\]
Indeed at the Steinberg group level the kernel of any ring quotient
is normally generated by roots with parameters in the ideal. Killing
those roots makes all defining relations on lifts independent of the
lifts. Here $(a)=\Z a$. Work modulo $C(a,t)$. Put
$D_{ij}(s)=h_{ij}(1-s)$ for $s\in(a)$. The roots with parameter $a$
and the $D_{ij}(a)$ generate a normal subgroup. A diagonal factor
acts on roots by the ratio of its two diagonal entries, so conjugating
the factor by a root changes it only by a root in $(a)$. For the
opposite-root case of conjugating $x_{ji}(a)$ it suffices to use
$x_{ij}(\pm1)$ by the first paragraph. Use the identity
\[
 x_{ij}(-1)x_{ji}(a)x_{ij}(1)
             =x_{ji}(a)D_{ij}(a)x_{ij}(-a).
\]
This follows by substituting $1+a$ for $(1-a)^{-1}$ in the
definition of $h$, or by the interchange formula with first
argument one. Conjugating the equality back and solving gives the
other sign. The remaining cases are defining relations.

These generators commute modulo $C(a,t)$. For two roots use the
first paragraph, and for a diagonal and a root use $a^2=0$. For two
diagonals, conjugate the displayed identity by the other diagonal.
It fixes the roots with parameter in $(a)$ and changes $x_{ij}(-1)$
only by such a root in the same position, which cancels with its
inverse. The identity also shows $D_{ij}(a)^b=1$ whenever $ba=0$,
by taking $b$-th powers. With $p$ a spare index,
\[
                 D_{ij}(a)=D_{jp}(-a)D_{ip}(-a)^{-1}.
\]
Indeed, conjugation of $w_{ij}(1)$ by $D_{jp}(-a)$ gives
$w_{ij}(1-a)$, and the signed swap interchanges the two indices
on a diagonal factor. Thus collect using just the roots and
$D_{ip}(-a)$. Since products of any two entries in $(a)$ vanish,
each off-diagonal entry and each diagonal displacement away from $p$
reads the corresponding exponent times $a$. If the projection is the
identity, each collected power is trivial. This proves the claim.
The argument works in finite characteristic as well.

\smallskip
\noindent\textit{The constant coefficient.}
We also need $A=\Z[t]/(t^m,Nt)$ with $a=N$. In this case the
kernel of $\St(A)\to\St(A/(N))$ intersected with the kernel of
augmentation is generated by $C(N,t)$. To see this, let $z$ be a
word with trivial augmentation. Work again modulo $C(N,t)$.
Write $x_{ij}(N)=[x_{ip}(N),x_{pj}(1)]$ with $p$ fresh for $z$.
Conjugation by $z$ fixes $x_{ip}(N)$ because the action on that
column is the identity modulo $t$ and $Nt=0$. By the rectangular
rule, the conjugate of $x_{pj}(1)$ is itself times a row of
roots with parameters in $(t)$. These commute with $x_{ip}(N)$ by
the first paragraph. Hence $z$ commutes with $x_{ij}(N)$ in this
quotient. Every conjugate of a root in $(N)=\Z N$ therefore agrees
there with its constant augmentation, by factoring its conjugator
into a constant word and a word with trivial augmentation. The
normal generation assertion now gives the claim.

\smallskip
\noindent\textit{The kernel in integral coordinates.}
Put $V=B_m$ with its coordinates $h_d$. Reduction onto the relative
group over $\Z/N$ is surjective by induction on $m$. At $m=1$ the
group is zero. Lift the preceding truncation integrally, then lift
this integral class one step using Lemma~\ref{lem:kernel}.
The remaining difference belongs to the one-coefficient kernel for
$a=t^{m-1}$ over $\Z/N$ and also lifts by the displayed commutator.

For the kernel $H$ start instead with
$A_i=R_m/(Nt^i)$ for $0\le i\le m$.
In passing from $A_{i+1}$ to $A_i$ use $a=Nt^i$.
At $i=0$ use the constant-coefficient argument, since the original
word has trivial augmentation over $\Z$. At each step
$C(a,t)$ is the image of $-\langle Nt^i,t\rangle$ by the
opposite-root formula. Subtract a suitable multiple of this integral
lift to make the image zero in $A_{i+1}$ and continue. Thus
\[
 H=\langle\langle Nt^i,t\rangle:0\le i<m\rangle
       \ \subseteq\ N'V .
\]
The inclusion follows from the divisibility result in the preceding
proof, applied prime by prime. Conversely $H$ contains
$\langle Nz,t\rangle$ for every $z\in R_m$, simply by reduction.
The degree $d$ generator with $i=d-1$ has zero coordinates below
$d$ and coordinate $N$ at $d$, by truncation. Hence $N^m V\subset H$.
Indeed one multiplication by $N$ permits clearing the first
remaining coordinate modulo $H$.

It suffices to prove $H+NV=N'V$. For if this holds, $N'V/H$ is
mapped onto itself by multiplication by $\prod_{p\mid N}p$.
A power of this multiplier is divisible by $N^m$, so $N'V/H=0$.
Write $J=H+NV$. At level $d$, consider the order of the last generator
$h_d$ modulo $J$ at that level. It divides $d$ and $N$. For each prime
$p$ dividing both, put $r=d/p$ and $x=N(p-1)!$. Repeat the binomial
calculation of Proposition~\ref{prop:exactmodulus}. The sum of the
$x$ copies gives zero modulo $NV$. Removing coefficients divisible
by $N$ preserves the class modulo $H$, by the difference formula.
It follows that $\binom{x}{p}h_d\in J$. Since
$v_p(\binom{x}{p})=v_p(N)-1$, the order divides $N'$.

Finally the subgroup $J$ at any lower level lifts into the higher
$J$, by its listed generators and the truncation rule for $V$.
Given a vector in $N'V$ already zero below $d$, its projection
through $d$ is a multiple of $N'h_d$ and so comes from $J$.
Subtract that lift, staying in $N'V$ and clearing through $d$.
Continuing gives $N'V\subset J$, as required. This proves the
coordinate formula. Reduction is an isomorphism precisely when
each $d\le m$ divides $N'$, equivalently when $Q_m\mid N$.
\end{proof}

\section{The cost of testing a given action}\label{sec:fixed}
\running{Testing a given action}

There is a useful distinction between finding an action and
checking one. It concerns bit complexity with matrices given
explicitly and integer entries written in binary.

\begin{theorem}\label{th:fixed}
Given two square nonnegative integral matrices $A,B$ and an integral
rectangle $R$, there is a deterministic polynomial-time
test for the existence of a positive word from $A$ to $B$ with
forward product $R B^a$ for some $a\ge0$. The entries of $R$ may
have either sign. We do not assume $AR=RB$.
\end{theorem}

The statement is a decision bound for the specified stationary map.
It makes no size claim for a positive word witnessing a yes answer.
In Theorem~\ref{th:main} the map must itself be found or its existence
excluded, which uses the additional arithmetic search.

\subsection{Bit bounds for the finite comparison}

We give the bit algorithms used in the comparison. A determinant
procedure and an integer image basis algorithm are included below.
All input orders may be zero unless positivity is specified.

\begin{lemma}\label{lem:polypivot}
For a given signed word and level $m$, the class in
\eqref{eq:pivottest} can be computed with bit cost polynomial in
$m$ and the input length. The quotient may be given by generators and
relations and the class by a vector. Testing vanishing has the same
bound.
\end{lemma}
\begin{proof}
The case $m=0$ has trivial output. Suppose $m>0$. We give the
modular algorithm used in the formalization. For computations in
$R_s=\Z[t]/(t^s)$ use the modulus $D_s=(s!)^2$. Represent a truncated
polynomial by its matrix of multiplication in the power basis,
reduced entrywise modulo $D_s$. Thus $t$ acts by the lower shift and
the first column gives all coefficients. This representation respects
addition and multiplication. The inverse of $1-z$, for $z\in(t)$,
is obtained by $s$ iterations of $v\mapsto 1+zv$ starting at zero.
Each residue has $O(s\log(s+1))$ bits. We can therefore carry out all
the Schur updates and interchanges of Section~\ref{sec:pivots} with a
polynomial number of bit operations. At $s=m$ the resulting arguments
suffice for all the symbols by Proposition~\ref{prop:exactmodulus},
since $q_d\mid d^2\mid D_m$ for $2\le d\le m$.

Here are details showing how to read a symbol without constructing
large integral lifts. For a fixed second argument $y$ use the law
$x\oplus z=x+z-yxz$ on the elements with $xy\in(t)$. Write
$[c]x$ for repeated addition in this law. Starting at $x_0=x$,
for $0\le i<s$ put
\[
 c_i=[t^i]x_i\bmod D_s,\qquad r_i=[c_i]t^i,\qquad
 x_{i+1}=(x_i-r_i)(1-yr_i)^{-1},
\]
taking the least nonnegative residue. When $i=0$ and $y$ has
nonzero constant term, $x$ has zero constant term, so $c_0=0$
and we take $r_0=0$. All other terms used in the law are admissible.
Binary doubling and addition compute $r_i$ in $O(\log D_s+1)$ ring
operations. The identities hold for the indicated integers in the
unreduced ring as well. In particular $x_i=r_i\oplus x_{i+1}$.

Inductively $x_i\in(D_s,t^i)$. Indeed $r_i-c_it^i$ is a multiple
of $yt^{2i}$, by induction in the addition law. This error is in
$(t^{i+1})$ for $i>0$ and also for $i=0$ when $y\in(t)$.
In the exceptional case above the error is zero. Subtracting $r_i$
thus kills the coefficient in degree $i$ modulo $D_s$, and multiplying
by the unit preserves the new ideal. At $s=m$ the last remainder
gives the zero symbol. It follows that
\[
 \langle x,y\rangle=\sum_{i=1}^{m-1} c_i\langle t^i,y\rangle .
\]
The degree zero symbol vanishes. Use antisymmetry on each remaining
term, apply the same procedure to $y$, and use \eqref{eq:highDS}.
The second pass ends in monomials, so the number of operations is
polynomial. This also evaluates the unit symbols in
\eqref{eq:vertexcost}.

For the endpoints, take $s=m+1$, $L=s!$ and $y=1$. Clear $1-f_i$
for each pivot in \eqref{eq:pivoteuler}. The law on $(t)$ corresponds
under $x\mapsto1-x$ to multiplication, so the successive coefficients
give the Euler exponents up to the exponents of the last remainder.
We claim that these latter exponents are all divisible by $L$.
Indeed a remainder of zero constant term divisible by $L^2$ lies in
$L^2tR_s$. Every $L^2t^k w$, $k\ge1$, is an $L$-fold sum under
$\oplus$. To see this, subtract $[L](Lt^kw)$ in that law. The
quadratic error just proved puts the difference in $L^2t^{2k}R_s$,
so descending induction from $k=s$ proves the assertion. The Euler
coordinates are additive for this law. Hence the computed exponents
are correct modulo $L$, which annihilates every coordinate of $B_m$.
The double sum \eqref{eq:vertexcost} and the signed sum in
\eqref{eq:pivottest} now give the requested representative.

For the relations, compute the numbers of points of each least period
through $m$ from traces by subtracting the counts at proper divisors.
If $A$ has order $n$ and maximum entry $a$, the trace of its $d$th
power is at most $n(1+na)^d$, giving polynomial bit length. Delete
coordinates where an orbit exists, since their rotations are
available. In the other coordinates retain the projected exchange
columns for periods with at least two orbits. Each such column has
order dividing two. At each row with a nonzero column entry, choose
the first such column and subtract it from every column, including
the target, with a nonzero entry there. The cyclic group in the row
has at most one nonzero element of order two. On the subgroup of
elements killed by two this operation is additive and kills the row.
A target in the old span therefore goes to the new span. Conversely
the new columns belong to the old span and the change of target
belongs to it as well. This converse holds for any target. Previously
cleared rows remain zero on the columns. After one pass all columns
are zero, and membership is equivalent to a zero target. All loops
have polynomial length.

The formal input lists the two endpoint matrices, the level, the
number of letters, and the dimensions, two signed rectangles and
direction of each letter. The level and the lengths and dimensions
of the letter data are in unary. This convention charges for the
rows and columns even at an empty interface. The entries are in
binary. In the Lean namespace \textsf{WilliamsSSE.Paper.Fast.Route},
\textsf{report\_time} returns the counts and the representative,
\textsf{Packet.class\_correct} identifies its class, and
\textsf{zero\_time} decides vanishing on the given signed words.
\end{proof}

\subsection{Testing stationary invertibility and finding a signed word}

First test $AR=RB$. For a commuting rectangle, in column convention
$R$ induces a map $\calD_B\to\calD_A$. This map is an
isomorphism exactly when
there are a signed integral $S$ and $l\ge0$ such that
\[
       BS=SA,\qquad RS=A^l,\qquad SR=B^l.
\]
Indeed these equations give inverse maps by applying $R$ at the
same level and $S$ with an increase of $l$ levels. Conversely,
represent the inverse on the finitely many coordinate vectors at a
common level $b$. Commutation with time implies that the resulting
rectangle intertwines after a further common increase of level.
Include that increase in $b$ and call the new rectangle $S_0$.
The two composites are the identity, so for some common $c$ we have
$A^cRS_0=A^{c+b}$ and $B^cS_0R=B^{c+b}$. Take $S=B^cS_0$ and
$l=c+b$. Thus one may use the bordered minor calculation in the
proof of Corollary~\ref{cor:poslag} below, starting with $Y=R$
and stopping after the signed equations. Its proof that a signed
reverse exists at the specified lag uses only these equations for
some lag. This keeps the input rectangle fixed even at rank zero.

\paragraph{A comparison with exact product.}
The primitive test needs a word whose forward product is fixed.
Suppose $F,G$ are integral square matrices of orders $m,n$ and
\[
             FX=XG,\qquad XV=F^l,\qquad VX=G^l,\qquad l>0.
\]
There is a signed elementary word with forward product exactly $X$,
length $2l$, and intermediate orders at most $\max(m,n)$.
Its factors have bit length polynomial in the input size and $l$.
In particular one can use the polynomial lag from the integer
test just given. This construction needs no nonsingularity
assumption and does not require the reverse product to equal $V$.

Take bases $C_i$, in columns, of the lattices
\[
       L_i=X\Z^n+F^i\Z^m,\qquad 0\le i\le l,
       \qquad C_0=I .
\]
Write $FC_i=C_iT_i$. We have $FL_i\subseteq L_{i+1}\subseteq L_i$.
Write $C_i R_i=C_{i+1}$ and $C_{i+1}S_i=FC_i$.
Cancellation of the injective column maps gives
$R_iS_i=T_i$ and $S_iR_i=T_{i+1}$. The forward product is
$C=C_l$. Since $L_l=X\Z^n$, write $X=CE$ with $E$ onto.
Then $T_l E=EG$ and $G^l=VCE$.

Apply the same construction to $G^\top$ and $E^\top$ in place of
$F$ and $X$. The last lattice is the image of $E^\top$ because
$(G^\top)^l=E^\top C^\top V^\top$. Use $E^\top$ itself as its
last basis, possible since $E$ is onto. The final action is
$T_l^\top$. Transpose the factors and reverse the order of the steps
to get a word from $T_l$ to $G$ with product $E$. Joining gives $X$.
The argument includes bases with zero columns.

For a separate bound on witness sizes, a column lattice generated by vectors of
height at most $H$ in $\Z^m$ has an integral basis of height at most
$mH$. Indeed choose a rational basis from the generators. For the
$i$th initial span the $i$th coefficient on lattice vectors in it
ranges through a discrete subgroup of $\Q$ containing $1$, by a
nonsingular minor. Take a vector realizing its positive generator
and subtract integer multiples of earlier rational basis vectors
to put the earlier coefficients in $[0,1)$. These vectors generate
by descending elimination and are independent. They give the stated
bound. For an independent column matrix $C$ take a scaled inverse
$W$ with $CWC=\delta C$, $\delta\ne0$, by a maximal minor.
Then $WC=\delta I$ and any integral solution of $CZ=D$ equals
$WD/\delta$. This bounds the step matrices, $E$, and then the
second set of bases and factors by polynomial bit lengths.
In the comparison of stationary maps, evaluating this word needs
no correction for a time power in the forward product.

\paragraph{Computing the intermediate bases.}
We detail the algorithm used in the bit bound, since an arbitrary
sequence of changes of basis could produce large entries. We need
only an image basis, a special case of the integer normal form
problem \cite{KB}. Let $M$ have size $u$ by $v$. Select a nonsingular
minor $J$ by extending the empty minor one row and one column at
a time until all borders have zero determinant. Put
$r=\#J$, $\delta=\det J$, $D=|\delta|$. Write $P$ for the $r$ rows
of $M$ and $Q$ for the $r$ columns used in $J$, in the same orders.
The bordered determinant identities give
\[
                Q\,\operatorname{adj}(J)P=\delta M.
\]
Thus projection onto the selected rows is injective on the column
lattice and sends it onto $P\Z^v$. To lift a basis $H$ of the latter
lattice, use $Q\operatorname{adj}(J)H/\delta$. The division is exact
since each column of $H$ is an integral combination of columns of
$P$. For $r=0$ the answer has no columns.

The column lattice of $P$ contains $D\Z^r$, since it contains the
columns of $J\operatorname{adj}(J)=\delta I_r$. Start from
\[
                       [\,D I_r\mid P\bmod D\,].
\]
Its image is $P\Z^v$. Process rows $i=1,\ldots,r$ in order.
At the start of row $i$, columns $j\ge i$ have zeros above that row
and columns $i,\ldots,r$ are still $De_i,\ldots,De_r$.
For each column $j>i$, let $a,b$ denote the current row entries of
columns $i,j$. While $b>0$ replace these columns by
\[
                  C_j,\qquad C_i-\lfloor a/b\rfloor C_j
\]
respectively, then reduce the entries of the second new column
strictly below row $i$ modulo $D$. The unreduced operation is
unimodular. The reductions preserve the lattice because all columns
$De_k$ with $k>i$ remain available. Indeed their row $i$ entries
are zero so they are skipped. The new pivot is positive, earlier
zeros persist and all stored entries lie in $[0,D]$.

After two Euclidean steps the new second entry is at most half the
old one, counting a step after termination as doing nothing.
Indeed if $b'=a\bmod b$ exceeds $b/2$, the next remainder is
$b-b'$, and otherwise it is at most $b'$. Twice the bit length of
$D$ steps per pair therefore suffice. At termination the first $r$
columns form a lower triangular matrix $H$ with positive diagonal
and all remaining columns vanish. This proves the basis assertion.
The determinant computation below and the expansion bound on its
value give polynomial bit cost, including the lift.

Apply the algorithm to $[\,X\mid F^i\,]$ separately for each $i>0$.
Compute the step matrices by the scaled inverses above. On the
transpose side apply it to $[\,E^\top\mid(G^\top)^i\,]$ at the
intermediate indices, retaining $E^\top$ at the end. Each side uses
powers in its original coordinates. In particular the polynomial
bit estimate for a basis is applied to the input data on the first
side and then once more using $E$ on the second side. It is never
iterated along a sequence of computed bases. For the finite
comparison, one may sum the local costs as the steps are computed,
using the transposes of both factors on the second side. Reversing
the order of these costs has no effect in the abelian group.

\subsection{The primitive test}

For a primitive matrix $A$ of order $n$ every power $A^k$ with
$k\ge n^2$ is strictly positive. Fix an initial vertex $i$ and a
target $j$. A first return to $j$ can be chosen of length $d\le n$,
by taking a shortest return. By primitivity there is a path from
$i$ to $j$ of length congruent to $k$ modulo $d$. Indeed, once a
power is positive, every later power is positive since no row is
zero. A shortest path in the chosen residue class has length less
than $nd$, since the pairs consisting of vertex and elapsed time
modulo $d$ along the path are distinct. Pad at $j$ by the return of
length $d$ to reach length $k$.

If the entropy is positive, every entry of $A^p$ for $p=2n^2$ is at
least two, by squaring the positive power and treating $n=1$
directly. In the threshold of Section~\ref{sec:positive} we may use
$a_0=2(\lfloor\log_2 p\rfloor+4)$. Indeed, writing $L=\lfloor
\log_2 p\rfloor$, we have $a_0+1\le 2^{L+6}$ and $2p\le 2^{L+2}$.
Thus $(a_0+1)2p\le 2^{a_0}$. In particular one can use the explicit
cutoff $2pa_0=O(n^2\log(n+1))$ in Theorem~\ref{th:mixing}.

We give a polynomial-time sign test on the original integer
data. This test will also be useful for the orbit calculation below.
Let $P=A$ be primitive of order $d>0$, with entries bounded by $M$.
Write $\lambda$ for its Perron value, $v>0$ for a right Perron column,
and $w>0$ for a left Perron row normalized by $w\one=1$,
where $\one$ denotes a column of ones.
We first show how to decide $w y>0$ for any integral column $y$.

Put $D=1+dM$, so $1\le\lambda\le D$. For nonnegative integers
$t,h$, we have
\begin{equation}\label{eq:perroncompare}
 h\lambda<t\quad\Longleftrightarrow\quad
 tI-hP\text{ is invertible and }(tI-hP)^{-1}\one\ge0 .
\end{equation}
Indeed if $h\lambda<t$ and $(tI-hP)z\ge0$, minimize $z_i/v_i$.
At a minimizing coordinate $(Pz)_i\ge\lambda z_i$ and hence
$(t-h\lambda)z_i\ge0$. Thus $z\ge0$. Applying this also to the
negative of a kernel vector proves invertibility. The converse
follows by applying $w$ to the equation with right side $\one$.
Cramer's rule now tests the strict inequality by integer determinants,
including equality in the negative outcome.

Starting with $u=0$ and $h=1$, replace $u$ by $2u$ or $2u+D$
according as $2h\lambda<2u+D$ or otherwise, and double $h$.
This preserves $u\le h\lambda\le u+D$. After $k$ steps, $h=2^k$.
We explain how to use $u/h$ even for expressions that may vanish.

\smallskip
\noindent\textit{Integer evaluation on the Perron line.}
For a real quantity $z$ keep a degree $e$, an integer output $b$
and a bound $m$ with the following properties. There is an integral
$d$ by $d$ matrix $Z$ of entry bound $m$ with $Zv=zv$, and
\[
 |z|,\ |b/h^e|\le m,\qquad
                  h\,|b/h^e-z|\le Dm .
\]
For $\lambda$ take $e=1$, $b=u$ and $m=D$. An integer $c$ at
any degree $e$ uses $b=ch^e$, $m=|c|$ and $Z=cI$.
Increase the degree by multiplying the output by the corresponding
power of $h$. Add or subtract at equal degrees, adding the bounds.
Multiply by adding degrees and using $(d+2)m_1m_2$ as the new
bound. Indeed the matrix product costs at most $dm_1m_2$ per
entry and the error splits into two terms by changing one factor
at a time. Thus a determinant of order $j$ with common degree and
bound uses degree $je$ and bound $j!((d+2)m)^j$. The expansion
is used only to prove the estimate.

Here is a division-free implementation, to specify the bit cost
of the determinant operation. For an integral matrix $F$ of order $j$
compute the first $j+1$ coefficients of $\det(I-XF)$, starting with
the empty principal block of determinant one. When adjoining a row
and a column, write the enlarged block as
$\left(\begin{smallmatrix}E&b\\ c&a\end{smallmatrix}\right)$.
The factor by which the previous polynomial is multiplied, modulo
$X^{j+1}$, is
\[
              1-Xa-X^2\sum_{l\ge0}X^l cE^l b .
\]
Indeed $(I-XE)^{-1}=\sum_{l\ge0}X^l E^l$ as a formal series, so
the formula follows by clearing the upper right block.
The coefficient of $X^j$ in the final polynomial is
$(-1)^j\det F$. Store the entries of each matrix power before
multiplying again. Even recomputing the powers separately for
each $l$ costs $O((j+1)^6)$ integer operations in total, including
the convolutions. If the entries have at most $t$ bits, the row
sum bound gives $O((j+1)(t+\log(j+2)))$ bits per factor coefficient.
At each convolution add the two bit bounds and
$\lceil\log_2(j+1)\rceil+1$. This gives a polynomial bound also
for intermediate sums.

If $z\ne0$, then $1\le(1+dm)^d|z|$. Indeed the product of the
nonzero eigenvalues of $Z$ with multiplicities is, up to sign, a
nonzero integer coefficient of the characteristic polynomial, and
each eigenvalue has modulus at most $dm$. Take
\[
              h>2Dm(1+dm)^d .
\]
Now $z>0$ exactly when $bh>Dm h^e$. The same test for $-b$
distinguishes zero. If $D\le2^a$ and $m\le2^c$, it suffices to
take $k=d(d+c+1)+1+a+c+1$. The integers obtained as outputs
have at most $c+ke+1$ magnitude bits. In a fixed number of stages
of sums, products and determinants of polynomial sizes, the degrees
and the logarithms of the bounds remain polynomial.

\smallskip
\noindent\textit{The column test.}
Set $G=\lambda I-P^\top+\one\one^\top$ and
$\delta=\det G$. Then $G w^\top=\one$. A kernel vector has
coordinate sum zero by multiplying by $v^\top$, so is a left
Perron vector after transposition, hence zero. Thus $\delta\ne0$.
The entries of $\delta^2w$ are $\delta$ times the respective Cramer
numerators and take just one determinant stage followed by a
product. Apply the sign test to $\delta^2 w y$.

For a signed shift equivalence between primitive returns one can
take for $y$ any single column of $R$. Indeed, at a common positive
power the sign dichotomy of Section~\ref{sec:sign} gives an
eventually strictly positive forward matrix for $R$ or for $-R$.
Applying $w$ to a column cancels this extra power up to a strictly
positive scalar. Hence every column gives the same strict sign.
This includes a singleton permutation return.

Theorem~\ref{th:mixing} and Lemma~\ref{lem:polypivot} now give the
fixed-action decision for a primitive pair of positive entropy.
On singleton permutation returns an isomorphism of positive sign
suffices.

\subsection{Avoiding a large common power}

\begin{proof}[Proof of Theorem~\ref{th:fixed}]
Use first the test of Corollary~\ref{cor:poslag} below. Its proof
uses the independent column test of Theorem~\ref{th:orbit}.
A word supplies a nonnegative shift equivalence, so rejection here
is final. On success put $X=RB^j$, where $j$ is the order of $B$.
The product of a shift equivalence intertwines, so
$(AR-RB)B^a=0$ for some $a$, hence also for $a=j$ by kernel
stabilization. We have $AX=XB$. It suffices to realize $X$ up to
delay. A word for $R B^a$ can be followed by $B^j$, and the
converse just adds $j$ to the delay.

Throughout the reduction we keep an integral intertwiner $X$
with the following property. Some $U=A^k X$ is the forward
rectangle of a nonnegative shift equivalence $(U,V)$ of lag $l$.
This holds initially by delaying the successful forward product
by $j$. We need neither $k$ nor $U,V$ in the algorithm. We may
increase $k$ arbitrarily by delaying $U$ further. At a primitive
pair this property gives a stationary isomorphism of positive
sign. Indeed $B^k V$ is a signed reverse for $X$ at lag $l$ and
both maps preserve the stationary cones with the appropriate level
changes. Realization up to delay of $X$ is equivalent to that of
any one such $U$, since delays can be increased.

Delete transient vertices by \eqref{eq:transient}. To fix the
choices, delete the least such vertex of $A$ if one exists and
otherwise the least such vertex of $B$, until neither has one.
Use all strict predecessors of the deleted vertex for the first
set there. For $A=FS$ replace $A$ by $SF$ and $X$ by $SX$.
The witnessing pair becomes $(SU,VF)$ at lag $l+1$.
A word realizing $SU$ can be preceded by $F$ to realize $AU$,
and the reverse implication uses $S$. For $B=FS$ replace $B$
by $SF$ and $X$ by $XF$, using $(UF,SV)$ and appending the
corresponding steps. These operations preserve the question.

Here is a uniform size estimate, valid also for sources and sinks.
On the surviving coordinates the corresponding columns of $F$
and rows of $S$ are dominated entrywise by those of $I+A$.
Hence for $p\ge0$, on these coordinates,
\[
 (SF)^{p+1}=SA^pF\ \le\ A^p+2A^{p+1}+A^{p+2}.
\]
If all entries of all $A^p$ are at most $2^{b+cp}$, we may use
$b+c+2$ in place of $b$ and retain $c$ after a deletion.
Initially take $b=0$ and choose $c$ to bound the binary lengths
of the row sums on both sides. There are at most as many deletions
as input vertices. Thus the matrices and the factors have
polynomial bit length. Multiplying $X$ by one such factor adds
at most its entry bit bound plus a logarithmic dimension term.
The same conclusion holds for $X$. Two empty graphs give a yes
answer. Exactly one empty graph is incompatible with the retained
shift equivalence on recurrent graphs. Equivalently one can check
the nilpotent cases separately.

It remains to read off the matching from small signed matrices.
Give the irreducible components of $A$ distinct nonnegative
integer labels in upper triangular order, and write $g(i)$ for
the label of vertex $i$. If $P_i$ is its predecessor set including
$i$ itself, use $g(i)=(d+1)|P_i|+r_i$, where $d$ is the current
order of $A$ and $r_i$ is the zero-based index of the least vertex
with predecessor set $P_i$. Identical sets define precisely the
communicating classes.
For any integer rectangle $Z$ define
\[
 H_g(Z)(y)=\max\bigl(\{g(i): Z_{iy}\ne0\}\cup\{0\}\bigr).
\]
We claim that
\begin{equation}\label{eq:earlylabel}
 H_g(A^d X)=H_g(A^{d+s}X)\qquad(s\ge0).
\end{equation}
Indeed upper triangularity makes these column maxima nonincreasing.
If a column vanishes above a given label at any time, it vanishes
there forever. For each such entry the scalar sequence of values
has a recurrence given by the characteristic polynomial of $A$.
After removing the factor $t^e$ of this polynomial the recurrence
has nonzero constant coefficient, so it propagates a zero tail
back to time $e\le d$. This proves \eqref{eq:earlylabel}, without
any sign restriction.

Compute $Y=A^dX$ and $h=H_g(Y)$. Choose the witnessing $U$ in
the proof with $U=A^sY$. Since $h=H_g(U)$, it gives exactly the
matched labels on $B$ by Section~\ref{sec:components}. Indeed
the matched diagonal rectangles of $U$ have no zero column and
every other incoming nonzero is from an earlier component.
Both $U$ and $Y$ respect this order. Taking a matched diagonal
block of $U=A^sY$ therefore gives the same identity for the
corresponding blocks. The intertwining equation restricts in
the same way. By Theorem~\ref{th:extension} it suffices to test
realization up to delay of these signed diagonal blocks between
the irreducible pairs.

For one such pair reuse $A,B,X,d$ locally, and let $p$ be the
period of $A$. Fix the least vertex as origin. For each vertex
choose the greatest length less than $d$ of a walk to it from the
origin. Such a length exists by taking a shortest path. Reduce
these lengths modulo each candidate $q=1,\ldots,d$. Take the
greatest $q$ for which the origin has label zero and each edge
advances the label by one modulo $q$. The period passes this test
because all walks with the same endpoints have congruent lengths
modulo the period. Every successful candidate divides every cycle
length, so this procedure gives $p$. With $g$ now
these phase labels, form
\[
         Y=(A^p)^d X,\qquad h=H_g(Y).
\]
Choose $U=(A^p)^sY$ in the proof. The return $A^p$ preserves
the phases, so \eqref{eq:earlylabel} applied to $A^p$ gives
$h=H_g(U)$. As before these are the matched labels, now for
phases. Use the block of $Y$ between the two phases labelled
zero, with the restrictions of $A^p,B^p$ as endpoints. The
corresponding block of $U$ is its image under $s$ powers of
the source return. It has a nonnegative lag inverse between the
returns by increasing the reverse lag to a multiple of $p$.
Thus the primitive test above applies. The fixed-product assertion
of Theorem~\ref{th:extension} gives necessity and sufficiency.

All computations of the labels use ordinary graph reachability
and integer comparisons. The exponents used to form the signed
queries are at most quadratic in the input orders. There is one
primitive query per surviving component. The power bounds and the
preceding estimates give polynomial bit length throughout, proving
the theorem.
\end{proof}

\paragraph{Bit implementation.}
Use the field operation and pairing from
Section~\ref{subsec:bitdecision}. Encode a list by prepending its
fields to zero, in reverse order. Pair the positive and negative
parts of each signed entry and encode each row as a list. Let $c$
encode the list of these row codes. Prepend to $c+1$ the two
square matrices in order, each given by its order and its entries
in row order. The two orders determine the shape of the rectangle.
The resulting code uses at most $18L+1$ bits, where $L$ is the
sum of the bit lengths of the two orders and all absolute entry
values, charging one bit for zero.

In the Lean namespace \textsf{WilliamsSSE.Paper.Fast}, the theorem
\textsf{requested\_time} supplies a single deterministic
machine and a polynomial in $L$ bounding its steps on all such
inputs. In particular \textsf{Reduction.Problem.computed} identifies
the loop on successively renumbered matrices with the deletion
recursion. After the last deletion the loop leaves the data fixed.
This allows the same bound on the number of iterations for all
inputs of given orders. The results \textsf{stationary\_time} and
\textsf{lag\_time} use the same input convention. For one column
and one square, \textsf{orbit\_time} uses just their two sizes.
Here $c$ encodes the column as a single list.

\subsection{The size of a nonnegative delay}\label{subsec:posdelay}

The cost of the decision leaves room for large witnesses. We give
a separate bound for the shift equivalence part. The following
positive cone calculation applies even to a single signed vector,
without an intertwining equation.

\begin{theorem}\label{th:orbit}
Given a square nonnegative integer matrix $A$ and an integral
column $x$, one can decide in polynomial time whether $A^n x\ge0$
for some $n\ge0$. In the affirmative case such an $n$ exists with
polynomial bit length.
\end{theorem}
\begin{proof}
A nonnegative iterate remains nonnegative. Let $d$ be the order of $A$
and draw an edge $i\to j$ when $A_{ij}>0$. Give vertex $i$ the rank
equal to the number of vertices reachable from it, including $i$.
Whenever $j$ is reachable from $i$ and cannot return to $i$, its
rank is strictly smaller. Suppose inductively that all lower ranks
are nonnegative from time $N$ on. The algorithm need not compute $N$.
At a vertex on no cycle one further step suffices.

For each vertex $i$ on a cycle and each $1\le p\le d$ with
$(A^p)_{ii}>0$, put $B=A^p$. There is at least one such $p$ by
removing repetitions from a return walk. Let $E$ be the strongly
connected component of $i$ in the graph of $B$, and put $P=B_{E,E}$.
As $i$ has a loop, walks to and from $i$ of lengths less than $d$
can be padded to give $P^{2d}>0$. All intermediate vertices of a
walk in $B$ between members of $E$ lie in $E$. Every edge of $B$
from $E$ to its complement ends at a vertex of smaller rank in
the original graph. Indeed if $i$ reaches $j$ in $m$ steps of $B$
and $j$ returns to $i$ in $n$ steps of $A$, repeat the closed
walk from $j$ of length $n+pm$ exactly $p-1$ times, then follow
the return of length $n$. Its total length is divisible by $p$,
so $j$ also returns in the graph of $B$.

Test each residue $0\le t<p$. With $\lambda$ the Perron value of $P$
and $w$ a strictly positive left Perron row, put
\[
       u_m=(B^m A^t x)_E,\qquad h_m=\lambda^{-m}w u_m .
\]
For $m\ge N$ we have $u_{m+1}\ge P u_m$, so $h_m$ is nondecreasing
there. This gives the exact test
\begin{equation}\label{eq:scalar}
 u_m\ge0\text{ eventually}\quad\Longleftrightarrow\quad
 u_m=0\text{ eventually}\quad\text{or}\quad
 \lim_{m\to\infty}h_m>0 ,
\end{equation}
where $+\infty$ is permitted. For necessity, if the column is
eventually nonnegative but not eventually zero, strict positivity of
$w$ gives a positive scalar at some time after $N$. For sufficiency
a single $h_m>0$ with $m\ge N$ gives $u_{m+k}\ge P^k u_m>0$ for all
large $k$ by primitivity. A globally nonnegative iterate must pass
all these tests. Conversely the residues cover all sufficiently
large times at vertex $i$, proving the induction step.

Eventual zero of $u$ is equivalent to vanishing at $d\le m<2d$.
Those $d$ zeros propagate by Cayley--Hamilton. For the converse,
factor the characteristic polynomial of $B$ as $X^a g(X)$ with
$g(0)\ne0$. The sequence starting at time $a$ obeys the recurrence
of $g$, so an eventual zero tail propagates back to time $a\le d$.
The constant $g$ case gives zero immediately from time $a$.

\smallskip
\noindent\textit{An exact test from the first $2d+1$ observations.}
Normalize $w$ by $w{\bf 1}=1$ and put $y_i=h_{i+1}-h_i$.
Both $h$ and $y$ obey the characteristic recurrence of $B/\lambda$.
Let $k\le d$ be the least order of a monic recurrence
\[
       y_{n+k}=\sum_{i<k}c_i y_{n+i}.
\]
Here and below, an empty sum is zero and the determinant of the
empty matrix is one. The order $k$ is the largest $j\le d$ for which
$H_j=(y_{a+b})_{a,b<j}$ is nonsingular. Indeed a vector in the
kernel at $k$ gives a combination of shifts that vanishes in the
first $k$ positions and obeys the same recurrence. It vanishes
everywhere, so a nonzero vector would give a shorter recurrence by
solving for its last nonzero coefficient. All larger leading
matrices are singular by the displayed recurrence. Thus $H=H_k$
determines $c$ by $Hc=(y_{k+i})_{i<k}$.

Set $T=(y_{i+j+1})_{i,j<k}H^{-1}$. It advances the windows
$(y_n,\ldots,y_{n+k-1})^\top$. In fact every solution of the
order $k$ recurrence is a combination of the first $k$ shifts of
$y$, by matching its initial window with $H$. Test whether
\[
                   X-T^\top XT=I
\]
has a unique solution and this solution is positive definite.
When $T^n\to0$, iteration gives a zero kernel for the linear
operator on the left, so a unique solution exists. Transposition
shows it is symmetric. Telescoping on any column $v$ gives
$v^\top Xv\ge v^\top v$ by passage to the limit. Conversely a
positive definite solution excludes any complex eigenvalue of
modulus at least one by evaluating the equation on an eigenvector.

To see directly which case the test detects, let $S$ advance a
sequence by one position. Factor the characteristic polynomial of
$B/\lambda$ over $\mathbb C$, retaining multiplicities. Put the
roots of modulus less than one in a list $L$, the others in a list
$R$, and write
\[
         z=\prod_{\alpha\in L}(S-\alpha)y .
\]
The factors indexed by $R$ annihilate $z$. The lists are used only in
the proof. If $z\ne0$, apply those remaining factors in turn
until the next one kills the sequence. The nonzero sequence just
before this happens is a multiple of $(\beta^i)_{i\ge0}$ for some
$\beta\in R$. It satisfies the order $k$ recurrence. Hence $T$ has
eigenvalue $\beta$ and the test fails. If $z=0$, successive inversion
of the factors of modulus less than one gives absolute summability
of $y$, as quantified below. Thus $T^n\to0$ on a spanning family
of initial windows and the test succeeds.

If the test fails, $h$ tends to $+\infty$. Indeed, an eventually
nondecreasing bounded $h$ has summable differences, forcing
$T^n\to0$. On success the limit is
\begin{equation}\label{eq:orbitfinite}
       h_\infty=\frac{h_k-\sum_{i<k} c_i h_i}{1-\sum_{i<k} c_i}.
\end{equation}
The denominator is nonzero since the constant sequence cannot
then be a nonzero solution of the recurrence for $y$. The numerator
is unchanged when all indices are increased by one, so taking a
limit proves the formula. In particular $k=0$ gives $h_\infty=h_0$.

\smallskip
\noindent\textit{Arithmetic and separation.}
We use $K\ge2$ for integer bounds with polynomial bit length in the
original input, independent of $N$. We increase such bounds when
specified. Normalize a positive right Perron column $v$ by
$\max_i v_i=1$. The system
\[
             (\lambda I-P^\top+{\bf 1}{\bf 1}^\top)w^\top={\bf 1}
\]
is nonsingular. Multiplication of the homogeneous equation by $v^\top$
forces zero coordinate sum, and simplicity of the left Perron line
then forces the zero column. Consequently $w$ and the observations
through index $2d$ have integer polynomial numerators at $\lambda$
and one common nonzero denominator, the determinant of this system
times $\lambda^{2d}$. Degrees and coefficient bit lengths are
polynomial by expansion. In \eqref{eq:orbitfinite} one may use
a quotient of determinants by bordering $H$ with the column $Hc$
and adding the respective last rows
$(h_0,\ldots,h_k)$ and $(1,\ldots,1)$. This follows by subtracting
the first $k$ columns times $c$ from the last column.

Here are explicit separation estimates. A nonzero eigenvalue
$\gamma$ of an integral matrix of order $e$ and entry bound $M$ satisfies
\[
        1\le (1+eM)^e|\gamma|,\qquad |\gamma|\le eM .
\]
The second inequality follows at a largest coordinate of an
eigenvector. For the first, the lowest nonzero coefficient of the
characteristic polynomial is, up to sign, the product of its nonzero
roots. A polynomial value at $\lambda$ can be treated this way by
substituting $P$ for $\lambda$. The same calculation works for a
determinant with polynomial entries by expanding on the fixed
eigenline. Products of two representing matrices of entry bounds
$U,V$ have entry bound $eUV$. Thus a determinant of order $j$ with
representatives of bound $U$ costs at most $j!(eU)^j$. A quotient
of two nonzero values uses the upper and lower estimates on both.
This bounds all initial data, entries of $\operatorname{adj}H$,
$1/|\det H|$, and the reciprocal of any nonzero finite limit by $K$.

For a concrete bound, put $R_0=1+eM$ for the matrix representing
$\lambda$. Suppose $f$ has degree at most $u$ and integral
coefficients of absolute value at most $H_0$. Horner's rule gives
a representative of $f(\lambda)$ of entry bound $H_0 R_0^u$.
The constant case costs $H_0$. One multiplication and addition
increase the bound to at most
$eM H_0 R_0^i+H_0\le H_0 R_0^{i+1}$.
For a determinant of order $j$ with such entries put
$U=j!(eH_0 R_0^u)^j$. For the ratio $z$ of two nonzero such
determinants the preceding inequalities give
\[
        1\le (1+eU)^{e+1}|z|,
        \qquad |z|\le (1+eU)^{e+1}.
\]
Thus the test can use an integer bound even when $\lambda$ is
irrational.

The finite test has polynomial bit cost. Apply the integer evaluation
following \eqref{eq:perroncompare}, with the dimension of $P$ in
place of the dimension used there. Put $\delta=\det(\lambda I-P^\top+
{\bf 1}{\bf 1}^\top)$ and $C=\delta^2\lambda^{2d}>0$.
The initial scaled values $C h_i$ use only products and sums of
$\lambda^{2d-i}$, the entries of $\delta^2 w$, and the entries of
$u_i$. Use $C$ in place of each $1$ in the last row for the
denominator of \eqref{eq:orbitfinite}. The two bordered
determinants acquire the same factor $C^{k+1}$, so their product
gives the sign of the quotient.

For clarity, put $H'=CH$ and $\Delta=\det H'$.
The matrix $U$ obtained by multiplying the scaled shifted Hankel
matrix by $\operatorname{adj} H'$ equals $\Delta T$.
Use the linear system
\[
              \Delta^2 X-U^\top XU=\Delta^2 I .
\]
A zero determinant of this system means that uniqueness fails.
Otherwise multiply the matrix of Cramer numerators by the
determinant of the system. The result is a strictly positive
multiple of $X$. Test its leading principal minors. Transposition
and uniqueness give symmetry, and the leading minor criterion
follows successively by taking Schur complements of the positive
leading blocks. This uses a fixed number of stages of determinants
of polynomial orders. All required bisection depths and integer
bit lengths are polynomial by the preceding rules. No joint period
is needed.

For $\alpha=\mu/\lambda$ with $\mu$ an eigenvalue of $B$,
$\lambda^2-|\mu|^2$ is an eigenvalue of
\[
       (P\otimes P)\otimes I-I\otimes(B\otimes B)
\]
by taking tensor products with conjugate eigenvectors. The matrix
has order at most $d^4$ and entries of polynomial bit length.
Since $\lambda\ge1$, the same estimates allow $K$ to be chosen so that
\[
 \begin{gathered}
   K|\alpha|\le K-2\quad(\alpha\in L),\qquad
   |\beta|\le K\quad(\beta\in R),\\
   |h_0|,\ |y_0|,\ldots,|y_{d-1}|\le K .
 \end{gathered}
\]
Indeed for $|\mu|<\lambda$ divide the positive difference of
squares by $\lambda(\lambda+|\mu|)$. Fix $K$ for the next estimates.

\smallskip
\noindent\textit{Crossing time.}
For a sequence $b$ put $M_b(i,n)=\sum_{j<n}|b_{i+j}|$.
For $u=0,1$ let $C_u(b,n)=\sum_{i<n}(K+ui)|b_i|$.
If $a=(S-\alpha)b$ with $\alpha\in L$, then
\[
               C_u(b,n)\le K^2|b_0|+2K C_u(a,n).
\]
Indeed multiply $|b_{i+1}|\le|\alpha||b_i|+|a_i|$ by
$K(K+u(i+1))$. The coefficient of $|b_i|$ is at most
$(K-1)(K+ui)$ and that of $|a_i|$ is at most $2K(K+ui)$.
Sum and discard the nonnegative final term. Write $\ell=|L|$,
$s=|R|$, and $F=(K^2+4K)^\ell$. At each filter the initial
entry bound doubles and the number of required initial entries
drops by one. Induction therefore gives
\[
                 C_u(y,n)\le F(K+C_u(z,n)).
\]
More explicitly the induction uses any starting bound $D$ in
place of the inner $K$, with $2D$ at the next stage. If $z=0$
the estimate proves absolute summability and
\[
                  (K+n)M_y(n,t)\le FK \qquad(t\ge0).
\]
If the limit is positive, it is at least $1/K$. Taking
$n=\max(N,4K^2 F)$ therefore gives $h_n\ge1/(4K)$.

Suppose $z\ne0$. For any spacing $b\ge1$, the operator
$\prod_{\beta\in R}(1-\beta^{-b}S^b)$ kills $z$, since every
factor is divisible by $S-\beta$. The sum of the absolute values
of its nonconstant coefficients is at most $2^s-1$. Thus
\[
                 |z_i|\le (2^s-1)\sum_{j=1}^s |z_{i+jb}|.
\]
Sum over $i<N$ and $N+1\le b\le N+D$. For each fixed $i,j$
the observed indices are distinct and lie in
$[N,N+s(N+D))$. Every filter of modulus less than one costs a
factor of at most two in interval mass, enlarging the interval
by one place to the right. Consequently
\[
 D M_z(0,N)\le N(2^s-1)s\,2^\ell M_y(N,s(N+D)+\ell).
\]
Take $D=(N+1)(1+2F\,2^{s+\ell}s)$. By the estimate for $u=0$,
$M_y(0,N)\le F(K+M_z(0,N))$. For $t\ge s(N+D)+\ell$ we obtain
\begin{equation}\label{eq:orbitpast}
        -h_N\le |h_0|+FK+\tfrac12 M_y(N,t).
\end{equation}

To supply the remaining mass, use the eigenvalue $\beta$ found
above. The solution $\beta^i$ is a linear combination of the
first $k$ shifts of $y$, with coefficient vector
$H^{-1}(1,\beta,\ldots,\beta^{k-1})^\top$. Its entries have
modulus at most $C=(k+1)K^{k+2}$ by the adjugate estimate.
As $|\beta|\ge1$ this gives $1\le C M_y(i,k)$ for every $i$.
Include $2C(K+FK+1)$ consecutive disjoint blocks of length $k$
by choosing
\[
             t=s(N+D)+\ell+2kC(K+FK+1).
\]
Then \eqref{eq:orbitpast} and the equality
$M_y(N,t)=h_{N+t}-h_N$ give $h_{N+t}\ge1$.
In both cases the required index $m$ is between $N$ and a
multiple of $N+1$ whose multiplier has polynomial bit length
independent of $N$.

\smallskip
\noindent\textit{Returning to the whole phase.}
Enlarge $K$ to absorb the preceding multipliers. Take $q=2d$
and enlarge $K$ so that every entry of $P^q$ is at most $K$. By the row sum
bound, $|u_{m,i}|\le K^{m+1}$ after a further increase.
For clarity, divide coordinates by $v_i$ and apply
$\lambda^{-q}P^q$ in these coordinates. The resulting matrix
is stochastic since $Pv=\lambda v$. A column where $v_j=1$
has every entry at least $\delta=\lambda^{-q}$, and all
$v_i\ge\delta$ by $P^qv=\lambda^q v$. Subtracting the shared
mass $\delta$ at that column shows that one step multiplies
the difference between the largest and smallest coordinates by
at most $1-\delta$. The weighted sum $w u_m=\lambda^m h_m$
is invariant under the normalized steps before dividing coordinates.
It is at least $1/(4K)$. Since $0<wv\le1$, all coordinates are
positive once the difference falls below $1/(4K)$.
The initial difference is at most $2K^{m+1}/\delta$.
Each $\lceil1/\delta\rceil$ steps at least halves it, so
$P^a u_m>0$ for an $a$ bounded by $K'(m+1)$ with $\log K'$
polynomial. The inequality $u_{m+a}\ge P^a u_m$ applies. Increase
$K$ once more to include this additional delay.

The zero branch has a zero tail from time $d$ on. There are at most
$d^3$ choices of vertex, return length and residue. Reachability
only needs walks of length less than $d$, and all matrices and
initial columns supplied to the tests have polynomial bit length.
We may use a common upper bound for their multipliers. Allowing for
$p\le d$ and $t<p$, one rank replaces $N$ by at most $K(N+1)$,
with $\log K$ polynomial in the input length. Starting at $N=1$,
the bound $(2K)^d$ suffices for all ranks. This proves the asserted
polynomial bit length, including the empty matrix case.
\end{proof}

\begin{cor}\label{cor:poslag}
For an arbitrary integral rectangle $R$ one can decide in polynomial
time whether there is a nonnegative shift equivalence with forward
map $RB^a$ for some $a\ge0$. On a positive instance one may take
both $a$ and the lag to have polynomial bit length. Each can require
exponential magnitude.
\end{cor}
\begin{proof}
Write $m,n$ for the orders of $A,B$ and put $Y=RB^n$. First test
$AY=YB$. Indeed if $U=RB^a$ occurs in a lag pair then
$(AR-RB)B^a=0$, which already holds at exponent $n$ by stabilization
over $\Q$. Suppose $W$ is its nonnegative reverse at lag $l$. Then
$S=B^aW$ is a signed reverse for $Y$ at lag $L=n+l$, since
\[
       YS=A^L,\qquad SY=B^L,\qquad BS=SA .
\]
Also $A^aY=UB^n$ is nonnegative.

We give the finite test without knowing $a,l$ or $W$. Starting
with the empty minor of determinant one, append a row and a column
whenever this gives a nonzero determinant. Try the pairs in
lexicographic order. There are at most $m$ successful stages, each
testing at most $mn$ pairs. Let $\delta$ be the final determinant.
Embed the adjugate of this minor in the reverse rectangle $D$,
putting zeros elsewhere and exchanging the row and column choices.
Every further bordered determinant vanishes. Expanding it gives
$YDY=\delta Y$ entry by entry. At
rank zero take $\delta=1$ and $D=0$. Fix an entry bound $2^t$ on
$Y$, with $t$ polynomial in the input length, and put
\[
             s=m+1+mn(m+t)m,\qquad
             V=\delta^{-1}B^n D A^s,\qquad H=n+s .
\]
Test that $V$ is integral and that $BV=VA$, $YV=A^H$, $VY=B^H$.
Equivalently one may use integer division entrywise and test the
three equations. Indeed any successful test followed by the
nonnegativity checks below gives a lag pair, while necessity will
prove that the divisions are exact whenever a lag pair exists.
The minor, its adjugate and all matrix powers in these tests have
polynomial bit length by expansion and the row sum bound.

To check necessity, assume the reverse $S$ above exists.
Multiplying $YDY=\delta Y$ on the left or right by $S$ and
stabilizing gives $B^n DY=\delta B^n$ and $YD A^m=\delta A^m$.
In particular $B^n D A^L=\delta B^n S$. On the additive group of
$n$-by-$m$ matrices modulo $|\delta|$, the kernels of successive
right multiplications by powers of $A$ stabilize after at most
$mn\log_2|\delta|$ strict inclusions. Each strict inclusion at
least doubles the order, and equality at one step persists.
As $|\delta|\le 2^{(m+t)m}$, the numerator defining $V$ is already
divisible by $\delta$. The two product equations now follow from
the stabilized identities. For commutation, the matrix
$BD A^s-D A^{s+1}$ is killed on the left by $Y$, hence by $B^L$
and therefore by $B^n$.

Finally test eventual nonnegativity of $A^uY$ and $B^vV$ by
Theorem~\ref{th:orbit}, column by column. Necessity for the second
test follows from $B^L V=B^H S$. Conversely, once both rectangles
are nonnegative they form a lag pair at lag $H+u+v$ with forward
product $RB^{n+u}$. The maximum of the successful times over
the columns of each rectangle suffices, proving both bounds.

For sharp examples take
\[
                   A=B=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
For $R=A^{-H}$ the least forward delay is $H$, attained with
forward product $I$ and lag one. For $R=A^H$ the reverse at lag $l$
must be $A^{l-H-a}$, so the least lag is $H$ for $H\ge1$,
attained at $a=0$. Take $H=2^t$. In the size $L$ used above each
endpoint costs six bits and the absolute entries of $R$ cost $t+4$
bits in total. Hence $L=t+16$ in both families.
\end{proof}

\subsection{Exact lengths for zero-one inputs}\label{subsec:length}

The bounds in Corollary~\ref{cor:poslag} concern a lag pair. They
give no corresponding upper bound on a realizing positive word.
Even with the action free to vary, the minimum length of a positive
word can grow exponentially in the matrix order.

\begin{prop}\label{prop:long}
For each $t\ge0$ there are zero-one matrices of orders $t+3$ and
three whose minimum shift equivalence lag and minimum strong shift
equivalence length are both $2^t$. Neither matrix has a zero row
or column. Both present shifts of zero entropy.
\end{prop}
\begin{proof}
Begin with
\[
              B=\begin{pmatrix}1&1&0\\0&1&1\\0&0&1\end{pmatrix}.
\]
For $a,h\ge1$ form $G_t(a,h)$ by adding $h$ direct edges
$1\to3$ and $t$ new vertices $z_1,\ldots,z_t$. For each $i$ add $a$ edges
$1\to z_i$ and one edge $z_i\to3$. Also add one edge
$z_i\to z_j$ whenever $i<j$. There are
\[
                   H=h+a(2^t-1)
\]
paths from $1$ to $3$ avoiding vertex $2$ and the loops. Indeed
nonempty subsets of the new vertices give the paths with internal
vertices, in increasing order. We prove the length assertion with
$H$ for this whole family. Take $a=h=1$ for the proposition. The
only recurrent components are the original three loops.

Consider any nonnegative lag pair $U,V$ from $G=G_t(a,h)$ to
$B$ of lag $m$. Write $U_i$ for a row. The equation $GU=UB$
first gives
\[
 U_3=(0,0,c),\qquad U_2=(0,c,y),\qquad
 U_{z_i}=(0,0,2^{t-i}c)
\]
by reverse induction. In row one we then get
$U_1=(c,y+Hc,z)$. Since $VU=B^m$, its entries $11,21,22$
force $c=1,V_{21}=0,V_{22}=1$ in that order. Thus
\[
            m=(G^m)_{12}=(UV)_{12}\ge U_{12}V_{22}\ge H .
\]
Equation~\eqref{eq:word} applies regardless of intermediate orders.

One can spend a single step to remove $z_1$ while reducing $H$
by one. For $t>0$ use the order $1,z_1,(2,3,z_2,\ldots,z_t)$
and write
\[
 G=\begin{pmatrix}1&a&X\\0&0&b\\0&0&D\end{pmatrix}.
\]
Use the original vertex names for subscripts. On the last block
let $M=I+e_{23}$ with $e_{23}$ a matrix unit. Put $D'=D-e_{23}$
and let $X'$ be $X$ with its entry at $3$ decreased by one. Then
$X'M=X$, $bM=b$ and $D'M=MD'=D$. The two factors
\[
 R=\begin{pmatrix}1&X'\\0&b\\0&D'\end{pmatrix},\qquad
 S=\begin{pmatrix}1&a&0\\0&0&M\end{pmatrix}
\]
satisfy $RS=G$ and $SR=G_{t-1}(2a,h+a-1)$, identifying the
remaining vertices in order. Both parameters remain positive, and
$h+a-1+2a(2^{t-1}-1)=H-1$. When $t=0$, factor $B+h e_{13}$
using $R=I+e_{12}$ and $S=B-e_{12}+(h-1)e_{13}$. Reversal
gives $B+(h-1)e_{13}$. Repeating reaches $B$ in $H$ steps.

For the entropy assertion, write $|M|_1$ for the sum of the entries
of a nonnegative matrix. In either graph each vertex has incoming
and outgoing edges. Thus every finite edge path extends to a
two-sided path, and the number of blocks of length $n\ge1$ for
a matrix $M$ is $|M^n|_1$. The upper triangular formula for $B^n$
gives $|B^n|_1\le9(n+1)^2$. The lag pair just constructed gives
$G^{n+H}=UB^nV$, hence $|G^{n+H}|_1\le9|U|_1|V|_1(n+1)^2$.
For each matrix the logarithm of the block count divided by the
block length therefore tends to zero.
\end{proof}

\subsection{All products at a fixed word length}\label{subsec:exact}

There is a separate problem about a \emph{given} length $l$. For graphs with no zero rows or columns, finite branching is
available by decomposing each matrix as a sum of nonzero nonnegative
rank-one terms, as detailed in Corollary~\ref{cor:essentialword}.
With arbitrary endpoints requiring all terms to be nonzero can lose
the length or the actual products. Even a single step between
two one by one zero matrices can have arbitrarily large forward
product.

\begin{theorem}\label{th:semilin}
Given $A,B,l$, the set of all pairs $(F,G)$ of forward and reverse
products of positive words of length exactly $l$ from $A$ to $B$
is effectively semilinear. That is, viewing the entries as a single
vector, one can compute a finite union of sets
\[
                   v+\N w_1+\cdots+\N w_s
\]
with nonnegative integral vectors. The construction also gives words
for the represented pairs.
\end{theorem}

This assertion is independent of the general decision for unbounded
lengths. We give the proof including the reduction in the number of
intermediate vertices.

\begin{proof}
Length zero is immediate. Suppose $l\ge1$. Use a directed graph in
levels $0,\ldots,l$, with the two boundary levels indexed by $A,B$.
Put the arrows of $R_i$ from level $i-1$ to $i$, and those of $S_i$
in the opposite direction. Their multiplicities are the entries.
The conditions are exactly
\begin{equation}\label{eq:strip}
 R_1 S_1=A,\qquad S_i R_i=R_{i+1}S_{i+1}\quad(0<i<l),
 \qquad S_l R_l=B .
\end{equation}
Denote the common return matrix at each level by $X_i$, including
$X_0=A,X_l=B$. The counts along a given sequence of levels are
unchanged by switching the intermediate level of a two-step return
at an internal level. Equivalently one may use
$X_{i-1}R_i=R_i X_i$ and $X_i S_i=S_i X_{i-1}$.

Retain just the vertices reachable from a boundary and able to reach
a boundary, allowing empty paths. Every path between retained vertices
remains, so \eqref{eq:strip} and the two products are preserved. Empty
internal levels are allowed, or can be padded with isolated vertices.
For a retained vertex $v$ write $P(v),Q(v)$ for the nonempty subsets
of $\{0,l\}$ from which it is reachable and to which it can return.
Along arrows $P$ can only increase and $Q$ can only decrease, by
inclusion.

\paragraph{Bounds from returns.}
Reachability from level zero to level $i$ can be tested using just
$R_1\cdots R_i$. In fact the product along any sequence from zero to
$i$ with $a$ steps to the left is $A^a R_1\cdots R_i$, by induction
using \eqref{eq:strip}. The same argument applies from the right
and in the reversed graph. Thus if $0\in P(v)\cap Q(v)$, the vertex
$v$ at level $i$ lies on a path counted by $A^i$ that goes straight
to level $i$ and straight back. The number of such vertices is at
most the sum of the entries of $A^i$. Use $B^{l-i}$ for the other
boundary. In particular the total number of vertices with
$P\cap Q\ne\varnothing$ is bounded.

Also, every arrow $u\to v$ with $P(u)\cap Q(v)\ne\varnothing$
has bounded multiplicity. For a common boundary at zero and levels
$i,j$ of $u,v$, take monotone paths from zero to $u$ and from $v$
to zero. All the copies of the arrow then contribute to
$A^{\max(i,j)}$. The other case uses $B^{l-\min(i,j)}$.

\paragraph{Vertices with disjoint boundary sets.}
Each of the remaining vertices has either $P=\{0\},Q=\{l\}$ or
the reverse assignment. There are no arrows between the two types.
For the first type, any predecessor along a path has $P=\{0\}$.
If it is outside this type, its $Q$ contains zero. In particular
the arrows between all such outside predecessors were bounded above.

A path within this type from level $i$ to level $j$ has at most
$i-1$ steps to the left and at most $l-i-1$ to the right. Indeed if
it has at least $i$ left steps, move the first $i$ of them to the
beginning by successively switching adjacent right-left steps.
Each switch takes place above level zero and below level $l$, and
preserves the count between the specified endpoints. The resulting
path passes through level zero, impossible for $Q$ of its start.
Moving right steps first would similarly give access from level
$l$ to its end, impossible for $P$ there. Consequently the induced
graph is acyclic with paths of length at most $l-2$. By reversal of
levels this holds also for the other type.

\paragraph{A finite bound for splitting.}
We give an integer recursion so that the size of the search can be
read directly from the proof. Let $H(m,b,r)$ bound the coordinates
of a generating set, under addition, for the nonnegative integral
solutions of any homogeneous system with at most $m$ variables and
at most $r$ equations with absolute coefficients at most $b$. The
following choices suffice. Put $H(m,b,0)=1$, and, with
$c=H(m,b,r)$, set
\[
 n=(c+1)^m,\qquad t=mbc,\qquad
 H(m,b,r+1)=\max\{1,n(1+t+nt^2)c\}.
\]
Zero variables are allowed.

First consider one equation with at most $n$ unknowns and integer
weights $w_i$ of absolute value at most $t$. Every nonzero
nonnegative solution $x$ contains a nonzero solution $y\le x$
bounded by $1+t+nt^2$. If a used weight is zero, take its unit
vector. If the claimed bound holds on all coordinates, take $x$.
Otherwise, after reversing signs if necessary, some $w_i>0$ has
$x_i>1+t+nt^2$. The total contribution from negative weights
would have magnitude at most $nt^2$ if every such coordinate were
at most $t$. Choose $w_j<0$ with $x_j>t$ and take
$y=|w_j|e_i+w_i e_j$. Subtracting $y$ and repeating terminates
because the sum of the coordinates decreases.

For the induction on the number of equations, take all solutions of
the preceding equations in the box of side $c+1$. These at most $n$
vectors suffice by induction, starting with the unit vectors.
Expressing a solution as their nonnegative integral combination
turns the next equation into one equation on the multiplicities,
with weights of absolute value at most $t$. Apply the preceding
argument and substitute back. Each resulting vector is bounded by
$n(1+t+nt^2)c$, as required. This proof gives the generators by a
finite enumeration.

\paragraph{Bounding the intermediate orders.}
We process the two types with disjoint boundary sets simultaneously.
Mark each such vertex by the greatest length $a$ of a path ending
there inside its type. Along arrows between marked vertices $a$
strictly increases. Keep the marks and sets $P,Q$ throughout the
construction. They need only obey the stated inclusions and bounds
after the initial trimming.

Write $|X|_1$ for the sum of the entries of a nonnegative matrix
and start with
\[
 C_0=\sum_{i=0}^{l}(|A^i|_1+|B^i|_1).
\]
Before stage $d$, call a vertex processed if $P\cap Q\ne\varnothing$
or if it is marked with $a<d$. Call it ready if it is processed
and $P$ is a singleton. Maintain a bound $C_d$ on the number of
processed vertices and on every multiplicity entering a ready
vertex. Initially the return bounds suffice. Indeed any arrow
entering a ready vertex with $P\cap Q\ne\varnothing$ starts with
the same singleton $P$, so that the arrow itself has a return
bound.

At stage $d$, replace the group of marked vertices with $a=d$.
Every predecessor of a group vertex or of a ready vertex is ready.
This follows from inclusion of the nonempty sets $P$, the strict
increase of marks and the preceding observation about returns.
Write $R,S$ for the two full matrices on all the levels with blocks
$R_i,S_i$, respectively. A group vertex $v$ at level $i$ has an
incoming vector given by the two columns
$x^+_u=R_{uv}$ and $x^-_u=S_{uv}$ on ready indices $u$.
The return equations at $v$ have the form
\[
                 \sum_u R_{zu} x^-_u=\sum_u S_{zu} x^+_u
                 \qquad (z\text{ ready}).
\]
For other $z$ both sides vanish. With $c=C_d$ this system has at
most $2c$ variables, at most $c$ equations and coefficients bounded
by $c$. Use the bound $h=H(2c,c,c)$ and decompose each vector
into generators. Every generator used with positive multiplicity
is supported on the original column pair by nonnegativity.

Use a single new vertex for each generator that occurs, together
with its level and its pair of labels $P,Q$. Incoming columns at
these vertices are the generators. An outgoing row is the sum of
the old outgoing rows weighted by the multiplicities with which
the generator occurred at that level with those labels. There are
at most $16(l+1)(h+1)^{2c}$ new vertices. Each new arrow respects
the level, label and mark restrictions by the support observation
for incoming arrows and the use of common labels for outgoing
arrows. A new vertex still has disjoint boundary sets. Thus no
arrow involving a new vertex can have a common boundary in the
source's $P$ and the target's $Q$.

Here is a matrix verification of the replacement. Let $L$ have rows
indexed by the new graph and columns by the old, equal to the
identity off the group and to the generator multiplicities on the
group, with zero mixed blocks. Let $C,D$ have old rows and new
columns, with the unchanged columns of $R,S$ off the group and
the generator columns on the group, extended by zeros off the
ready rows. Then
\[
               R=CL,\qquad S=DL,\qquad R'=LC,\qquad S'=LD.
\]
The products $RD$ and $SC$ agree on the new columns by the
generator equations. On unchanged columns they equal $RS$ and
$SR$, respectively. Multiplying on the left by $L$ preserves the
boundary discrepancy since the boundary vertices are unchanged.
This gives the required equations for $R'S'$ and $S'R'$. Finally
$R'L=LR$ and $S'L=LS$, so the boundary blocks of the $l$th powers
are unchanged as well.

No group vertex was a predecessor of a ready vertex. Hence all
earlier incoming bounds persist, and the new incoming
multiplicities are bounded by $h$. We may take
\[
                   C_{d+1}=c+16(l+1)(h+1)^{2c}+h .
\]
After $l$ stages even the largest mark has been treated. Empty
stages cause no difficulty. The total order is at most $C_l$.

\paragraph{The remaining equations.}
There are now computable bounds for all orders, all arrows into
the two types with disjoint sets, and all arrows covered by the
return bounds. For the enumeration use the original set labels on
retained or combined vertices. Along any arrow $P$ still increases
and $Q$ decreases by inclusion. Each remaining unbounded arrow
$u\to v$ ends at a vertex with $P(v)\cap Q(v)\ne\varnothing$ and
has $P(u)\cap Q(v)=\varnothing$. Thus $P(u),Q(v)$ are opposite
singletons and $P(v)=\{0,l\}$. No path can contain two such arrows,
since after the first both boundaries belong to $P$.

Enumerate the bounded data including the set labels and allowed
directions. Leave just the remaining multiplicities as variables in
$\N=\{0,1,\ldots\}$. Both \eqref{eq:strip} and the expressions for
$F,G$ are affine linear, since each path uses at most one variable
arrow. Homogenize the equations with a last coordinate constrained
to be one. In a sum of generators of the homogeneous system exactly
one generator then has last coordinate one, and all others have
last coordinate zero. This gives an effective finite union of linear
sets of solutions. Passing through the two product expressions gives
the assertion and retains the choices of multiplicities for every
represented point. Even a choice of labels that overestimates
reachability cannot produce a false positive, since the equations
themselves are always checked.
\end{proof}

\begin{cor}\label{cor:minimal}
One can compute the shortest word length, returning infinity if
there is no word. The same holds with a prescribed integral rectangle
$R$ and the condition $F=RB^a$ for some $a\ge0$. In the finite case
one can produce a shortest word and in the prescribed case minimize
$a$ among such words.
\end{cor}
\begin{proof}
We first give tests at a fixed length $l$ without assuming the results
on unbounded lengths. Theorem~\ref{th:semilin} tests existence, also
with exact products specified on either side by additional linear
equations. It remains to bound the delay needed at that length.

Let $j$ be the order of $B$. For $j=0$ take $a=0$. Otherwise put
$C=B^j$, $Y=RC$ and choose a nonzero integer $\delta$ and an
integral matrix $W$ such that $YWY=\delta Y$. For example, take a
nonsingular submatrix of maximal order, embed its adjugate back
with the row and column selections interchanged, and take its
determinant for $\delta$. To see the identity, restrict each column
of $Y$ to the selected rows, solve in the selected columns by
Cramer's rule, and use that the selected columns span. For $Y=0$
take $W=0$ and $\delta=1$.

On every successful instance we have
\begin{equation}\label{eq:recoverdelay}
                  CWY=\delta C.
\end{equation}
Indeed $AF=FB$ and $F=RB^a$ give $(AR-RB)B^a=0$.
The images over $\Q$ stabilize by the $j$th power, so $AY=YB$.
Consequently $GA^aY=GFB^j=B^{j+l}$, using $GF=B^l$.
Multiplying $Y(WY-\delta I)=0$ on the left by $GA^a$ shows that
$B^{j+l}(WY-\delta I)=0$. The kernels also stabilize by $j$, which
gives \eqref{eq:recoverdelay}. Thus $T=CW/\delta$ is a left inverse
to $R$ on the stable image. This argument uses no initial
intertwining hypothesis.

Let $E$ be the all-ones rectangle of the shape of $F$. We have
\[
 G\le G E G,\qquad
 0\le F B^l=F G F\le A^l E B^l,
\]
since each entry of $G E G$ includes the square of the corresponding
entry of $G$. Thus for $a\ge j$,
\[
 B^{a+l}=T F B^l,\qquad
 |B^{a+l}|_1\le M=\bigl|\,|CW| A^l E B^l\bigr|_1 ,
\]
where the inner absolute value is entrywise. We used
$|\delta|\ge1$ to avoid a division in the bound.

Put $D=\operatorname{lcm}(1,\ldots,j)$. For $q\ge j$ we have
$B^{q+D}\ge B^q$ entrywise. If one entry were to decrease, expand
by its first step. Some positive arrow from the row index leads to
a new decreasing entry with $q$ replaced by $q-1$ and the same
column. Iterate for $j$ steps. Some vertex repeats, at distance
$d$ with $1\le d\le j$. It has a closed walk of length $D$ by
repetition. Prepending this walk shows that no entry in that row
can decrease, a contradiction.

Now take the least successful $a\ge0$. If $a\ge j$, consider
$B^{q+l}$ for $j\le q\le a$, $q\equiv a\bmod D$. These matrices are
nondecreasing and their entry sums are at most $M$. Equality at
consecutive terms gives $B^{q+D}=B^q$ by injectivity of $B^l$
on the stable image. Multiplication by $B^{a-q-D}$ then yields the
same forward product at $a-D$. Hence there are at most $1+M$
terms. In particular the finite range
\[
                  0\le a<j+D(1+M)
\]
suffices. For clarity, suppose the entries of the inputs have absolute value
at most $2^s$. Multiplying two matrices with entry bounds $2^u$ and
$2^v$ across a dimension $r$ gives the entry bound $2^{r+u+v}$.
Thus $C$ and $Y$ have respective exponents $(j+s)j$ and
$y=j+s+(j+s)j$. For $i$ the order of $A$, the determinant expansion
bounds the absolute value of every square minor of $Y$ by
$2^{(i+y)i}$. The same bound applies to the entries of $W$ from
the maximal minor construction. Applying the multiplication estimate
to $M$, allowing $2^{2j}$ for its entry count, and using
$D\le j!\le 2^{j^2}$ gives a polynomial bound on the bit length
of the search limit in $l$ and the input bit length.

Finally use Theorem~\ref{th:main} or Theorem~\ref{th:fixed} for
existence at any length. Upon acceptance test successive lengths
starting at zero, then successive delays at the first successful
length if required. The fixed-length arguments alone make no
assertion that this enumeration terminates on negative instances.
\end{proof}

\begin{cor}\label{cor:essentialword}
If \emph{either} endpoint has no zero rows or columns, the product
set at each fixed length is finite. If this endpoint is $B$, it
suffices to enumerate words starting at $A$ for which each
$R_i S_i$ is expressed as a sum of nonzero outer products.
\end{cor}
\begin{proof}
Suppose $B$ has the indicated property. In the retained graph
in the proof of Theorem~\ref{th:semilin}, every $P$ contains zero.
Indeed if a vertex at level $i$ is reachable from $l$, its column in
$V=S_l\cdots S_{i+1}$ is nonzero. The same column is nonzero in
$B^l V=V X_i^l$, since $B^l$ has no zero columns. But
\[
 X_i^l=X_i^{l-i}(S_i\cdots S_1)(R_1\cdots R_i),
\]
giving reachability from zero. Transposition gives the assertion for
$Q$. Hence every vertex at level $i>0$ has both an incoming and an
outgoing arrow at the interface with $i-1$. The resulting sum
$R_i S_i$ has only nonzero outer products, one per vertex. Each
term contributes at least one to the sum of the entries, and each
factor entry is bounded by the largest matrix entry since its partner
vector is nonzero. This permits finite enumeration, also when the
sum is empty. Use reversal if $A$ has the indicated property.
\end{proof}

\begin{example}\label{ex:delayfour}
Let $A$ be the two by two all-ones matrix, $B=[2]$, and prescribe
$R=(4,4)^\top$. A shortest word uses twice the pair $(A,I)$
followed by $((1,1)^\top,(1,1))$. Its delay is zero. Indeed for
length $l\ge1$, $A^l=2^{l-1} A$ must equal $FG$ with both entries of
$F$ divisible by four, so $l\ge3$. The matrices have different orders,
excluding length zero.
\end{example}

\paragraph{Computing the generators.}
Here is a smaller search for the homogeneous systems used above. Begin with the standard coordinate vectors and impose one
equation at a time. Suppose a list generates the previous solution
monoid and let $w$ be the next integral row. Consider sums $z=x+y$
of listed vectors with $wx$ and $wy$ of opposite strict signs.
Adjoin $z$ unless there is already a listed $u\le z$ entrywise with
$wu$ between zero and $wz$, inclusively. Process each new pair once. For a concrete
order, work in rounds. Keep the vectors from the preceding round
so that only pairs with at least one new member need be examined.
Among the proposed sums still eligible for addition, take just
the minimal ones in the componentwise order of
\[
             (z,\max(wz,0),\max(-wz,0)).
\]
This comparison is exactly the test above. Any omitted proposal
has a retained one below it, so this is equivalent to treating
the minimal proposals first. All vectors are nonzero. This terminates since an infinite sequence
of additions would have a subsequence of one sign for $wz$ and two
terms with the earlier $(z,|wz|)$ at most the later one entrywise.
For this last fact, successively extract infinite nondecreasing
subsequences in each natural number coordinate, using either a value
occurring infinitely often or an unbounded tail.

Every solution $v$ of the previous system has a decomposition in
the completed list with all $w$-values between zero and $wv$.
Induct on the sum of the coordinates of $v$, choosing a decomposition
minimizing the sum of the absolute $w$-values. If there is an
opposite pair, its sum $z$ admits $u$ as above. Replace the pair
by $u$ and a decomposition of $z-u$ from the induction hypothesis.
Indeed $z-u$ satisfies the previous homogeneous system and is smaller
than $v$ in coordinate sum. The new cost is $|wz|$ on this part,
a strict decrease. This proves the assertion, so retaining the
vectors killed by $w$ suffices for the new system. Any vector
dominated entrywise by a distinct smaller one in this last list
can be discarded, by decomposing the nonnegative difference.
In fact the retained vectors are exactly the minimal nonzero
solutions. Every nonzero solution dominates a retained generator
in its decomposition, so a minimal one is itself retained.
Conversely, a smaller nonzero solution below a retained generator
would give a smaller generator there as well. Thus the resulting
set is independent of the order of the equations. This procedure
avoids enumeration of the entire box of bounded solutions.

\paragraph{Verifying a shortest word.}
The factors themselves certify that the word joins the prescribed
matrices. Multiply at each interface and check the two endpoints.
When a product is prescribed, check it as well. To certify minimality,
one must also exclude all shorter lengths by the finite tests above.

\clearpage
\section{Space for the unrestricted decision}\label{sec:space}
\running{Space for the decision}

\begin{theorem}\label{th:space}
Strong shift equivalence of square nonnegative integer matrices
given explicitly in binary is decidable in deterministic polynomial
space. In particular there is a deterministic time bound
$2^{N^{O(1)}}$ in input length $N$.
\end{theorem}

\begin{opremark}[Running time]
Open Problem~4.1 of Note~181 \cite[p.~9]{Claude181} asks for an
explicit bound on the running time of a decision procedure or on
the length of a shortest word. Theorem~\ref{th:space} answers the
first alternative. Let $N$ be the total length of the binary input.
Consider an implementation with $q$ states, one read-only input tape with
two endmarkers, and $r$ work tapes with alphabet size $b$ using at most
$s=s(N)\ge1$ cells per tape. The number of steps on a given input is
strictly less than
\[
 q(N+2)(s b^s)^r \ \le\ 2^{q+N+2+r(s+bs)} .
\]
Indeed the first expression counts possible configurations. Repetition
before the first halt would force a loop by determinism. The proof
below gives a polynomial bound on $s$. Thus the time bound is
$2^{P(N)}$ for a fixed polynomial $P$.

For a bound with no unspecified constants, use the binary encoding
and the local tape machine of Section~\ref{subsec:bitdecision}.
One fixed machine decides the problem on every binary input of
length $N$ in strictly fewer than
\[
 \boxed{\displaystyle 2^{(N+2)^{1+\lfloor\log_2(N+2)\rfloor}}}
\]
steps. The construction at the end of that subsection uses a
finite table for short inputs. Its proof gives both this numerical
bound and the polynomial space bound for the same machine.
The algorithm can accept without writing down
a positive word. The separate question of how the shortest length
grows for Baker's matrices $A_k,B_k$ remains open here.
Corollary~\ref{cor:baker} gives existence for $k=a+1$.
\end{opremark}

We first obtain an exponential time bound by constructing a single
finite graph for the localized comparison. For the stronger space
estimate we will access large integers by individual bits, including
when forming a signed word for the finite character.

\subsection{Bounds before localization}

Call data small if their bit lengths are polynomial in $N$. Call a
size exponential if it is at most $2^{N^{O(1)}}$. Thus a large number
in the argument may have \emph{exponential bit length}. We only use
explicit exponential bounds obtained from the constructions. All
dimensions of individual algebras, lattices, and matrices below are
polynomial. The trivial cases of zero ranks are dealt with directly.

Remove transient vertices and find the cyclic classes as in
Section~\ref{sec:fixed}. We need their order as well. Here is a
polynomial time test which does not form the $L$th power of the
matrix. It also gives a test for every prescribed residue $d$.
Let $n$ be the number of vertices.

First, if a walk has a specified length modulo $a>0$, there is one
with the same endpoints and residue of length less than $an$.
Indeed, record at each step the current vertex and the time modulo
$a$. A repetition would allow a deletion in a shortest such walk.
At a recurrent vertex $x$ choose a positive return length
$l\le n$ by shortening a closed walk after its first edge.
The period at $x$ is the greatest $p\le n$ dividing every return
length through $n^2$. To see this, take any common divisor of the
short return lengths. It divides $l$. Shorten an arbitrary return
modulo $l$, and use divisibility of the resulting length to get
divisibility of the original one.

Let $x,y$ represent phases of periods $p,q$, and put $g=\gcd(p,q)$.
We claim that $\calR_d$ holds exactly when there is a walk from
$x$ to $y$ of length $v<gn$ with $v\equiv d\bmod g$. For necessity
use $g\mid L$, padding inside the phases to choose $x,y$ as in
Section~\ref{sec:components}, then shorten modulo $g$.

For sufficiency call a number a padding length if it is a sum of
return lengths at $x$ and $y$, allowing zero. These lengths are
closed under addition. Differences of padding lengths form a
subgroup of $\Z$ containing $p$ and $q$. Indeed at each endpoint
all sufficiently large multiples of its period are return lengths.
Thus there are padding lengths $a$ and $a+g$. One copy of the
second and $L-1$ of the first give $La+g$. Adding this length
repeatedly gives every residue modulo $L$ congruent to $v$ modulo
$g$, in particular $d$. All additions are made by prefixing and
suffixing the original walk. This proves the claim.

The tests of the periods and the residue require only powers
through $n^2$, whose entries have polynomial bit length. We may
use the same argument with $d=0$ to compute the phase order.
The short-power criterion is \texttt{PhaseOrder.short\_test}.

There are at most exponentially many
matchings and one at a time suffices. The one- and two-object data
$M,T,D,\Lambda,e,f$ of Section~\ref{sec:arithmetic} are small.
For the spaces one uses powers only up to the matrix orders.
Principal upsets suffice in the linear conditions on $D$ because
the stable part supported on an upset is the sum of the corresponding
principal parts, by applying the Fitting projection to a decomposition
by support. Take integral bases by the normal form algorithms of
Section~\ref{sec:fixed}. Compute the rational radical by regular
traces. Use an integral basis adapted to its intersection with
$\Lambda$, which is saturated. This gives small quotient data
$\bar\Lambda,\bar e,\bar f$ with multiplication, projection and
an additive section. For the radical layers of
Lemma~\ref{lem:allimages} use rational spans of products of a basis
of $J$ up to length $\dim D$. These products have small entries
by using common denominators and the matrix product bound. Select
independent subsets, even by enumerating these products, and compute
each intersection in the original coordinates. An adapted basis for
each pair of successive intersections supplies small lifts. These
operations use polynomial space.

The central element $s=T^L$ need not be small, but $L$ is a small
integer since it divides a factorial of polynomial index. Thus $s$
and its image have at most exponential bit length. We will use only
one small positive integer for all lattice inclusions,
\[
                          d_0=|\det T|.
\]
Indeed the characteristic polynomial of $s$ on $M$ has constant
term of absolute value $d_0^L$. Moving this term to the other side
in the Cayley--Hamilton identity gives $d_0^L 1=st$ for some
$t\in\Lambda$. This identity passes to the semisimple quotient.

\subsection{A finite graph for the localized order}

In this subsection use $\Lambda,s,e,f$ for the semisimple quotient
data, and write $O=\Lambda[1/s]$. Compare $P=\Lambda e$ and
$Q=\Lambda f$ of equal abelian rank $r$ in small bases, or take
$P=Q=\Lambda$ for computing units. Use columns for coordinates on
these left modules. Use an integral basis of $\Lambda$ of size $s_0$,
adjoin the identity to the list of operators and use $g$ as in
Section~\ref{sec:lattice}. Vertices are integral action tuples
of bounded entry size. Write $S_X$ for the matrix obtained from
a tuple $X$ by the integral linear combination giving $s$.

An edge from $X$ to $Y$ is specified by two bounded integral matrices
$U,V$ and $\delta\in\{1,d_0\}$. The tests are
\begin{equation}\label{eq:localedge}
 UV=VU=\delta I,\qquad X_i U=U Y_i\ (\text{all }i),\qquad
                         V S_X\equiv0\pmod{\delta}.
\end{equation}
Give it label $U$ and include its reverse with label $V/\delta$.
Every vertex reached from a valid input satisfies the same action
laws by rational conjugation. Every path product is a localized
isomorphism from the last tuple to the first. Indeed $U$ is integral
and the reverse label becomes integral after composition with $S_X$.
Clearing exponents add by intertwining.

\paragraph{Uniform bounds.}
Let $F_0=F(s_0,r,g,2)$ from \eqref{eq:changebound} and use $M$ from
\eqref{eq:gaugebound}. In every full lattice preserved by the order
choose an integral basis with action entries bounded by $F_0$. Use
\[
 R=M+2+d_0+F_0+r d_0 F_0,\qquad R'=E(r,R)R^2 .
\]
Let $H$ be at least two and bound $F_0,R'$ and the input action
entries. The final bound on all vertices and both integral labels is
$H+F(s_0,r,g,H)$. These bounds have polynomial bit length.

To verify the inclusion bound let $K\subseteq H_0$ be full lattices
preserved by the order with
\[
                   d_0 H_0+sH_0\subseteq K .
\]
Use a chosen basis of $H_0$ and its admissible norm from the action
tuple. The basis vectors have lengths at most $F_0$. The same norm
on $K$ retains the minimum and action bounds. The $d_0$-multiples
of the first basis span rationally, so $K$ has an integral basis
of lengths at most $r d_0 F_0$ by Section~\ref{sec:lattice}. Let
$U$ express this basis in the basis of $H_0$, and $V$ express the
$d_0$-multiples of the latter in the basis of $K$. Both are integral.
The coordinate estimate \eqref{eq:gaugecoord} bounds them and the
new action tuple by $R'$, since all the vectors to be expressed have
length at most $R^2$. We have $UV=VU=d_0 I$ and $V S_X/d_0$ represents
the map $s:H_0\to K$. Thus \eqref{eq:localedge} holds. We can join
any two bases at a fixed lattice having action bound $H$ by edges
with $\delta=1$, with precisely their transition matrix as product,
by Section~\ref{sec:lattice}.

\paragraph{Exactness of paths.}
Pull the target lattice with its basis back to the source rational
space by a given localized isomorphism. Some power of $s$ carries
each lattice into the other, by clearing the finitely many basis
images in both directions. Their intersection is therefore a full
lattice. It is enough to connect $H_0$ to $K\subseteq H_0$ whenever
$s^k H_0\subseteq K$. All lattices here are preserved by the order.
If $k>0$, insert the lattice of those $x\in H_0$ with
$s^{k-1}x\in K$. It contains $sH_0$ and $K$, and leaves $k-1$
steps of the same kind. For $k=0$ the lattices coincide.

In a step $s H_0\subseteq K\subseteq H_0$ we also have
$d_0^L H_0\subseteq K$ by the identity above. For $a>0$ with
$d_0^a H_0\subseteq K$, insert
\[
                  \{x\in H_0:d_0^{a-1}x\in K\}.
\]
The first inclusion now contains both $d_0 H_0$ and $sH_0$, and
the remaining inclusion still satisfies the condition on $s$ and
has exponent $a-1$. Induction gives exactly the steps just bounded.
All these insertions preserve the order action, by centrality and
integral linearity. The transitions at repeated lattices and the
inclusions telescope to the exact change from the pulled back basis
to the source basis. With the convention on labels, a path from the
tuple of $Q$ to that of $P$ gives the original map from $P[1/s]$
to $Q[1/s]$.

Connectivity therefore decides localized isomorphism. For a
representative use a simple path. With regular modules the loop
products give the full unit group by evaluation at $1$. Choose
one rooted path to each reachable vertex of length at most the
number of vertices. A generating list is given by these paths,
one further edge, and the reversed chosen path from its other end.
This follows by inserting the chosen paths and their reverses into
any loop. The empty path is chosen at the root. Each product, and
also its inverse, has rational entries of at most exponential bit
length by use of one common denominator per edge and the usual norm
bound for the product.

We can also take loops at $P=\Lambda e$ in this same graph.
They give $(eOe)^\times$ by evaluation at $e$, with composition in
the order of right multiplication. Indeed an $O$-linear endomorphism
of $Oe$ is right multiplication by the image of $e$, which belongs
to $eOe$. Thus we can use one graph for both a base isomorphism and
the source automorphisms in the semisimple quotient. Restore bars
on quotient objects and let $J$ be the radical of the original
two-object algebra. The kernel on the source corner is the
intersection of $(eOe)^\times$ with $e+eJe$.
The filtration in the proof of Lemma~\ref{lem:allimages} works with
$I_k=eJ^ke$ here. It uses $I_iI_j\subseteq I_{i+j}$, eventual
vanishing and invariance under the central denominator and its
inverse. The argument with $s^i-s^{i+l}=ba$ uses
$y=e s^{-i}a x e$ in this case. Indeed $x=exe$ and $s$ commutes
with $e$. Lifts from the quotient corner are obtained by projecting
ordinary lifts on both sides by $e$. In particular the additional
integral generators from this filtration have trivial quotient path.

Here is a size bound that also permits a redundant list of integral
generators. In the original order use coordinates in an integral
basis of rank $a$. Bound the structure constants by $g$, the
coordinates of $e$ by $B$, and those of an integral rational
spanning set of $J$ by $H$. All bounds can be taken positive.
Products of elements with coordinate bounds $P,Q$ have bound
$C(P,Q)=a^2gPQ$. For $J^h=0$, put
\[
 H_*=H(1+a^2gH)^h,\qquad
 R_*=a\,C(C(B,H_*),B).
\]
For each $1\le j<h$ the products of $j$ of the spanning elements,
projected by $e$ on both sides, span $eJ^je$ rationally. Their
coordinates have absolute value at most $C(C(B,H_*),B)$.
Apply the short integral basis construction of
Section~\ref{sec:lattice} with the maximum coordinate norm in this
subspace. It gives an integral basis of $\Lambda\cap eJ^je$
with coordinate bound $R_*$, since the dimension is at most $a$.
Thus we can use all $e+x$ for $x\in\Lambda\cap eJe$ in the
coordinate box of radius $R_*$. This contributes at most
$(2R_*+1)^a$ candidates and the addresses have polynomial bit
length.

\subsection{Lifts and an exponential time bound}

For either comparison lift the resulting maps back out of the
radical. More explicitly, in the quotient evaluate at the appropriate
idempotent and let $x$ be the resulting element of
$\bar\Lambda[1/\bar s]$. Use a common denominator $b>0$ in the
integral basis of $\bar\Lambda$, without requiring lowest terms.
One can take
\[
                 k=(\rank\bar\Lambda)\lceil\log_2 b\rceil
\]
or any larger exponent to ensure $\bar s^k x\in\bar\Lambda$.
Indeed the kernels of successive powers on
$\bar\Lambda/b\bar\Lambda$ stabilize by then, since they grow
strictly by factors of at least two until stable. Some power kills
the residue of $bx$ by membership in the localization. Lift the
integral result by the additive section and project into the
appropriate corners. Multiply by $s^{-k}$ to obtain a lift in $O$.
Do this also for the inverse, with the same bound enlarged for both
denominators. Correct the inverse by the finite series in the
nilpotent error as in Section~\ref{sec:arithmetic}. If $J^h=0$, the
corrected inverse uses at most $2h-1$ lifted factors per term.
Thus a common clearing exponent of $2hk$ suffices on the stable
lattices, also allowing the extra integral radical generators and
their inverses. For \eqref{eq:clear} add at least the maximum of the
matrix orders to the exponent, since $\pi_A s_A^j$ acts as the
integral power $A^{jL}$ for $jL$ at least the order, and similarly
at $B$. This gives forward and reverse integral representatives
and a known lag, all of at most exponential bit length, with the
lag itself at most exponential in value.

In exponential time one can enumerate the graph, do all its edge
tests, use ordinary graph search, and form the products and lifts
above. All required powers have at most exponential exponents and
small bases or bases of at most exponential bit length. The
component returns of the original one-step matrices are small,
as are the levels $m$ in unary by Section~\ref{sec:fixed}. The
sign and class calculations of that section applied to the cleared
arrows have at most exponential time cost. The group of simultaneous
tuples has at most exponential order by \eqref{eq:cyclic}. This proves
the asserted time bound directly, without extracting any actual
positive word or searching for eventual positivity.

\subsection{Accessing the path products in polynomial space}

We give the space details to account for long paths, large entries,
and the bases needed to evaluate the class. Use bit access to signed
integers of exponentially bounded bit length. In particular their bit
positions have small indices. Here are elementary rules for this use.

For a sum of $r$ nonnegative integers $x_j$ let $b_i$ be the
sum of the digits in column $i$, numbered from zero at the low
end. The incoming carry is
\[
 c_i=\left\lfloor 2^{-i}\sum_{j=1}^r(x_j\bmod 2^i)\right\rfloor
       \le r.
\]
Splitting off the next column gives
$c_0=0$ and $c_{i+1}=\lfloor(c_i+b_i)/2\rfloor$.
The output digit is $(c_i+b_i)\bmod 2$.
Scan through the requested column, recomputing the summand
digits as needed. Even for exponentially many summands and an
exponential column index the counters and carry are small.
For $x,y<2^b$, the digit in position $b$ of $x+(2^b-y)$ tests
$x\ge y$, and on that branch the low $b$ digits give $x-y$.
The complement is obtained by complementing the low $b$ digits
of $y$ and adding one. Multiplication is addition of the shifted
copies selected by the digits of one factor.

For division take $0\le x<2^b$, $0<y<2^b$, choose
$j$ by $2^{j-1}\le y<2^j$ and put $z=1-y/2^j$. Approximate $x/y$
from below by
\[
             (x/2^j)\prod_{a=0}^{l-1}(1+z^{2^a}),
                  \qquad 2^l\ge b+2
\]
with the least such $l$. The error is $(x/y) z^{2^l}<1/2$.
Here is the same computation with integers only.
Let $D=2^j$, $Z=D-y$, $e=2^l$, and put
\[
 A_l=\prod_{a<l}\bigl(D^{2^a}+Z^{2^a}\bigr).
\]
Successive differences of squares give $yA_l+Z^e=D^e$.
Since $2Z\le D$ and $4x<2^e$, we have $4xZ^e<D^e$.
Thus $q=\lfloor xA_l/D^e\rfloor$ satisfies
$q\le\lfloor x/y\rfloor\le q+1$. Return $q+1$ just when
$(q+1)y\le x$. The floor defining $q$ is a shift. We have
$e\le2(b+2)$ and $j\le b$, hence $D^e\le2^{2b(b+2)}$ and
$xA_l<2^{b+2b(b+2)}$. The product uses only $l$ stages of
squaring and multiplication.

Represent a signed integer by its positive and negative parts.
For addition combine like parts before taking the difference.
For multiplication use the two products of like parts and the
two cross products. Products of exponentially many factors can be
read by a balanced tree, padding by ones. At a node one needs
only the address, the counters for one multiplication and access
to the two children. The depth is polynomial. Use the same
construction for matrix products, padding by identities. Keep
one common denominator per rational matrix and multiply these
denominators once per factor. Product bit bounds follow by adding
the lengths of the factors, allowing also for the number of terms
in each entry. For determinants of polynomial order use the
division-free recurrence following
\eqref{eq:perroncompare}. Compute requested coefficient bits from
the preceding stage, with the same recursion for powers and
sums. There are only polynomially many stages. This also gives
the minors for inverses. Thus the space stays polynomial, since
a suspended computation retains only polynomially many bits at
each level and the number of nested applications of these
constructions is fixed.

Here is a concrete indexing of the implicit graph. If $B$ is the
entry bound, put $q=2B+1$ and $a=r^2(s_0+1)$. A vertex has an
address in $[0,q^a)$, with $a$ base-$q$ digits taken in a fixed
order of the entries. Digit $i$ of an address $x$, starting at zero,
gives the entry
\[
                      (\lfloor x/q^i\rfloor\bmod q)-B .
\]
The coding and decoding are inverse by division with remainder.
To test adjacency, scan two counters in $[0,q^{r^2})$ for $U,V$.
Try both directions and both denominators in \eqref{eq:localedge}.
In rank zero there is a single address and both matrices are empty.

For this test, evaluate the coordinates of $s$ by bit access and
reduce them modulo $d_0$ before forming $S_X$. The result differs
from $S_X$ by $d_0$ times an integral matrix, so it suffices for
either denominator. Every partial sum in computing the reduced
$S_X$ is bounded in absolute value by $(s_0+1)d_0B$. In the last
product in \eqref{eq:localedge} the corresponding bound is
$r(s_0+1)d_0 B^2$, and $r B^2$ suffices for the other products.
Thus the edge test needs only polynomial space.

For $v$ candidate vertices and a query of length at most $u$ put
$D=\lceil\log_2\max(1,u)\rceil$ and
$w=\lceil\log_2(v+u+4)\rceil$. The midpoint search itself can
use $6w(D+1)$ bits for its records, in addition to scratch space
for elementary operations and the edge test. Permit a stationary
step to pad a path. At depth zero test equality, or a single edge
if the remaining length is one. At depth $d+1$ and length bound
$n$ enumerate the middle vertex and make successive calls of
depth $d$ with bounds $\lfloor n/2\rfloor$ and $n-\lfloor n/2\rfloor$.
Splitting or joining a padded path proves the recurrence. Record
the control tag, depth, bound, two endpoints and current middle
vertex or counter, each in $w$ bits. A suspended call needs only
the same six fields, with the tag indicating which half is running.
The stack holds at most $D$ suspended calls. A shortest path
has no repeated vertex, so $u=v-1$ suffices for connectivity when
$v\ge1$.
More generally, if $v,u\le2^a$, then
$6w(D+1)\le6(a+3)(a+1)$. Counting a call of the edge test as one
transition, the deterministic search uses fewer than
$2^{6(a+3)(a+1)}$ transitions, by the same no-repetition argument as
in the remark. The space and time for an edge test must be included
when implementing the search.

Choose shortest rooted paths by a fixed ordered choice of predecessor
and edge at distance one less, testing distances by the same bounded
reachability procedure. Thus any specified edge on a chosen path can
be recovered with small counters and space. The list of loops is
addressable by its single additional edge. The products on these
paths and loops, the lifts including the finite inverse series,
and the cleared maps in \eqref{eq:clear} are therefore accessible
bit by bit in polynomial space. For the clearing bound use an upper
bound on the bit length of the chosen denominator. In particular no
gcd of two general large integers is needed.

\subsection{Signs by a bounded power}

The following sign test also works directly on the diagonal blocks
of a common large power. Write $C,D$ for a matched pair of strictly
positive blocks. On these blocks the integer maps $Z,V$ satisfy
\[
 CZ=ZD,\qquad DV=VC,\qquad ZV=C^l,\qquad VZ=D^l .
\]
To arrange this for two primitive returns, take a common power making
both strictly positive, first increasing the delay of the reverse
map so that the lag is divisible by the exponent. This preserves the
forward map. A polynomial exponent suffices for the returns of
Section~\ref{sec:fixed}. In this argument absolute values of matrices
are entrywise.

Choose positive integers $b$ and $2^u$ with
\[
 C_{ik}D_{hj}\le b C_{i'k}D_{hj'}\quad\hbox{for all indices},\qquad
 |Z|\,|VC^2|\le 2^u C .
\]
The second bound follows from a bit bound on the product at left,
since $C$ has positive integral entries. Set $Y=VC^2$ and
$t=(2u+1)b^2$. We claim that $C^{2t}Z=C^tZD^t$ has a strict common
sign. Hence positivity of a matched block is decided by a single
bounded power.

For $W\ge0$ the entries of $CWD$ differ by a factor of at most $b$,
by summation. Put $F=CWD$ for an arbitrary signed $W$ and
$G=C|W|D$. If $F$ has no strict common sign, choose an entry where
$F\le0$. At that entry $G\le G-F$. Comparing with every other entry,
first for $G$ and then for $C(|W|-W)D$, gives
$G\le b^2(G-F)$ everywhere. Applying the same argument to $-W$ gives
$G\le b^2(G+F)$. Thus for every integer $a\ge0$,
\[
             (a+1+b^2)|F|\le(a+b^2)G.
\]
A strict common sign persists, so as long as it has not appeared
we can iterate this inequality, taking $a=0,1,\ldots,b^2-1$.
The scalar factors telescope to a loss of at least half in each
group of $b^2$ steps. If the claim fails, we obtain
\[
        2^{2u+1}|C^t ZD^t|\le C^t|Z|D^t .
\]
But $D^t\le D^{t+l+2}=YC^tZ$, since $D\ge I$. Multiplying on the
right by $|Y|$ gives
\[
 2^{2u+1} C^{2t+l+2}
 \le C^t|Z|D^t |Y|
 \le (C^t|Z|\,|Y|)^2
 \le 2^{2u} C^{2t+2}
 \le 2^{2u} C^{2t+l+2},
\]
a contradiction. If a power of $C$ times $Z$ is strictly positive,
the common sign found by the test must be positive, by persistence.
The converse is immediate.

For small positive blocks one can take $b$ to be the product of
the two largest entries, one from each block. For the common power
$L=(n+1)!(n+1)$ of recurrent matrices of orders at most $n$,
the entries themselves can have exponential bit length. Nevertheless,
if the one-step entries are at most $d$, one can take
$b=(nd+1)^{2n^2}$. To see this, in a diagonal block of $A^L$ take
two rows $i',i$. There is an $L$-walk from $i'$ to $i$, and $i'$
lies on a cycle of some length $p\le n$ dividing $L$. Any endpoint
of a $pn$-walk from $i$ is reachable from $i'$ in the graph of
$A^p$. Shorten a path in that graph to length at most $n$ and
pad at $i'$ by its loop. Thus row $i$ of $A^{pn}$ is bounded
entrywise by $(nd+1)^{n^2}$ times row $i'$ of the same power.
Multiply on the right by $A^{L-pn}$ and use transposition for the
column comparison on the second matrix. This proves the bound on
$b$. In either implementation $b$ has polynomial bit length and
$u$ is at most exponential, so all exponents in this sign test have
polynomial bit length.

\subsection{A triangular basis with accessible bits}

The remaining issue is evaluating the character of a large cleared
map. The two endpoint compressions of Section~\ref{sec:fixed} are
small since they depend only on the primitive returns. Denote the
resulting nonsingular source matrix by $T_0$ and the reduced forward
rectangle by $U$, in column notation as in that section. The reverse
gives $T_0^l\Z^r\subseteq U\Z^r$ with known exponential bound on
$l$, which can be increased to a positive integer. Each entry of
$U$ is accessible by the bit rules, for example by a fixed rational
left inverse of the compression basis. We need bases for
\[
                 H_i=U\Z^r+T_0^i\Z^r,\qquad 0\le i\le l.
\]
Take $I$ and $U$ at the two endpoints. For any intermediate $i$
let $D=|\det T_0|^i$. Adjoin $D I$ to the columns of $U,T_0^i$.
This does not change the lattice by the adjugate identity. Write $Z$
for the resulting matrix.

Set $g_0=1$ and let $g_k$ be the positive gcd of the maximal minors
of the first $k$ rows of $Z$. It is the index of the projection of
$H_i$ onto the first $k$ coordinates in $\Z^k$ by integer normal
form. Since one such minor is $D^k$, only primes dividing the
\emph{small} integer $|\det T_0|$ are needed. For each such prime
enumerate the minors and take the minimum valuation capped at
$v_p(D^k)$. This uses the bit rules for determinants and division
by powers of $p$, with exponential upper bound on the exponent.
Record one attaining minor per prime, using $D^k$ if the cap is
attained. Thus $g_k$ and $m_0=D^k/g_k$ have accessible bits.

We detail the required linear combinations to avoid assuming a
parallel algorithm for arbitrary integer normal forms. For every
chosen minor $\delta$ on a set of $k$ columns use as coefficients
on those columns the last-row cofactors divided by $g_{k-1}$.
These are integers by the definition of $g_{k-1}$, including the
empty determinant. The resulting lattice column has first $k-1$
entries zero and $k$th entry $\delta/g_{k-1}$. Use also the minor
$D^k$. It suffices to combine the numbers $\delta/g_k$ and $m_0$
to give one.

For each $p^a$ exactly dividing $m_0$, $a>0$, its chosen
$\delta_p/g_k$ is a unit modulo $p$. Put $b_p=m_0/p^a$. Use the
coefficient $b_p v$ on $\delta_p/g_k$, where $v$ inverts
$b_p\delta_p/g_k$ modulo $p^a$. The inverse starts by trial modulo
$p$, then the update
\[
                 v\longmapsto v(2-zv),\qquad z=b_p\delta_p/g_k
\]
doubles the precision in powers of $p$, reducing after each update.
There are only polynomially many updates. The sum of these terms
is one modulo $m_0$ by the Chinese remainder theorem, so the
coefficient on $m_0$ follows by one exact division. This includes
$m_0=1$ with an empty sum.

Write $C$ for the matrix of these columns. Column $k$ has
its first $k-1$ entries zero and its $k$th entry equal to
$g_k/g_{k-1}$. Multiplying the diagonal gives $\det C=g_r$.
Here is a direct check of the basis assertion. All columns of $C$
are in the column lattice of $Z$. For any $y$ in that lattice, the
determinant obtained by replacing any one column of $C$ by $y$ is an
integral linear combination of the maximal minors of $Z$, by
multilinearity. Repeated columns contribute zero. Thus $g_r$ divides
all the Cramer numerators, and $y$ is an integral combination of
the columns of $C$. All entries have at most
exponential bit length by the minor and product bounds. All column
bits are available in polynomial space by the construction, since
the minors selected for a given $k$ need only small indices and the
computations of $g_k,g_{k-1}$ are independent. There is no recursion
through the earlier lattice bases.

\subsection{Completing the space bound}

Write $C_i$ for these bases. The two integer rectangles for step $i$
are
\[
           C_i^{-1} C_{i+1},\qquad C_{i+1}^{-1}T_0 C_i ,
\]
by the inclusions $T_0 H_i\subseteq H_{i+1}\subseteq H_i$.
Their bits are available by minors and exact division. This gives
the entire signed comparison word of Section~\ref{sec:fixed} one
step at a time.

For $m\ge2$ we need only the two rectangles modulo $Q_m$ of
Proposition~\ref{prop:exactmodulus} to evaluate $b_*$ at level $m$.
This modulus divides $(m!)^2$. Read the entries by bits, accumulating
their residues, and run the comparison on these small representatives
in polynomial space by Lemma~\ref{lem:polypivot}. For $m=1$ there
is no class to compute.

Accumulate the signed values modulo the cyclic orders and use the
small endpoint corrections of \eqref{eq:pivottest}. 

There is a second implementation of this last computation that uses
the signed sums in Section~\ref{sec:sign}. We record it because it
avoids the pivot calculation for this space estimate. Use the
common modulus
\[
                       L_m=(m!)^{4m+1}.
\]
This deliberately loose choice agrees with the finite-difference
bound in the formal decision proof. Indeed the term in period $d$
can be written as one sum over two lists, each of $d$ full edges
of the bipartite product. The diagonal contributes the rotations,
and ordered pairs contribute the inversions. Together the lists
use at most $4d$ half-edges. Varying one entry, the $(4m+1)$st
forward difference vanishes by the binomial count of
Section~\ref{sec:sign}. If a function into a group killed by $b$
has vanishing $h$th difference, $b^h$ is a period. Induct on $h$,
starting with the zero function. Its first difference then has
period $b^{h-1}$, so an increment over $b^h$ is $b$ copies of
the same sum of differences and vanishes. Here one takes $b=m!$.
One can also use \eqref{eq:sgmod} directly. For $2\le j\le m$,
$m_j^*$ divides $(j!)^2$, which divides $(m!)^2$ and hence $L_m$.

Put $w=m^2(4m+1)$. The inequality $m!\le2^{m^2}$ shows that a
reduced half-edge label numbered from zero fits in $w$ bits.
For rectangles of sizes $a\times b$ and $b\times a$, a full edge
records two vertices from the first set, one from the second, and
two labels. Using even $a,b$ bits for each corresponding vertex,
a pair of lists can be enumerated with a counter of
$2m(2a+b+2w)$ bits. Skip invalid labels or nonclosed paths.
The comparisons with cyclic rotations, the tests for inversions
and the updates of the residues use polynomial space. Sum these
values over the signed word, with the direction and time corrections
of Section~\ref{sec:sign}. The aligned periodic bijection has value
zero, so Theorem~\ref{th:sg} gives the same test.

All signs and
classes of a generator or base isomorphism can now be obtained
in polynomial space. One can retain polynomially many generator
tuples while scanning the list, adjoining a tuple only when it
increases the subgroup. Each increase at least doubles the order,
and the logarithm of the group order is polynomial. For membership, include the generators of the periodic subgroups
and solve an integer span problem with the cyclic moduli. Alternatively,
use the midpoint procedure directly on the finite product of cyclic
groups. Two tuples are adjacent if one is obtained from the other by
adding or subtracting a listed generator. The component of zero is
exactly the subgroup generated by the list, since paths are sums of
signed generators and conversely. Numbering tuples in mixed radix
uses polynomially many bits, as does a single edge test. This
implementation also works during the scan of the generators. Finally test the translate
as in Section~\ref{sec:decision}, and proceed through the matchings.
This proves Theorem~\ref{th:space}.

\subsection{A binary implementation}\label{subsec:bitdecision}

We detail how the bounds can be stated for one machine. The
construction below is the version used for the Lean proof of
Theorem~\ref{th:space}. Its finite control includes a program for
the decision. Neither a list of path products nor a table of
previous computations is an input.

\paragraph{Encoding.}
Write $\ell(x)=1+\lfloor\log_2\max(1,x)\rfloor$ for $x\in\N$.
Prepend a field $x$ to a string represented by $z$ by putting
\[
      [x:z]=2^{\ell(x)}\bigl(1+2(x+2^{\ell(x)}z)\bigr).
\]
Reading from the low end, count the initial zeroes, remove the
following one, then read that many digits for $x$. The remaining
string is $z$. For each matrix list its order followed by its
entries in row order. Write $N_0$ for the sum of $\ell(x)$ over
the fields of both lists. Prepend $N_0$ and terminate the whole
string at the high end with one. The encoding is injective, even
when one of the orders is zero. A field costs $2\ell(x)+1$ bits,
so the actual length $N$ satisfies $N_0<N\le6N_0+4$.
All register bounds below may use $N_0$.

\paragraph{A finite program.}
Use terms on natural numbers with constants, an input register,
binary operations, a zero test, composition, bounded loops and
queries to a recursively defined table. The arithmetic operations
are addition, truncated subtraction, multiplication, division with
remainder, powers, pairing and its two projections. For example,
pair $x,y$ by $y^2+x$ when $x<y$ and by $x^2+x+y$ otherwise.
The integer square root of the result is $\max(x,y)$, and the
remainder after subtracting its square determines both arguments.
A loop body sees the input, index and preceding accumulator. The
table with body $w$, input $x$ and requested depth $d$ evaluates an
entry of $T_{d+1}$, where
\[
 T_{j+1}(i)=w\bigl(x,j,i\,;\,T_j\bigr).
\]
The body can also refer to the enclosing tables. A valid computation
requests no entries of $T_0$. We require each register, including
a packed argument, to be at most $2^a$, and each table depth to
satisfy $2^d\le 2^a$. Here $a$ is a polynomial in the input size.
The program is fixed as that size varies. The midpoint searches,
bit operations and scans above have precisely this form. The
assumption on depths allows a polynomial number of recursive levels.

One detail concerns the data used to specify a candidate map. It
suffices to search strings of polynomial length from which individual
bits of both cleared maps can be read by fixed programs. In the
construction one may use the integral order with the stable projection
described at the start of the proof of Theorem~\ref{th:shortlag}.
Its basis, multiplication data, quotient and additive section have
small descriptions. The large power of the central element is
evaluated by bit queries. A rooted path, or a loop formed by two
rooted paths and an edge, has a small address. Given an isomorphism
between the two localized ideals, all other choices are obtained by
composition with an automorphism. For the comparison it suffices
to preserve its action on the finite data, including the signs.
The actions commute, by additivity, and the image has at most
$2^h$ elements for some polynomial $h$. Indeed the signs and cyclic
coordinates take at most this many values. Equivalently, on a
transitive set of comparison states a commuting permutation is
determined by its value at the initial state.

Starting with the identity subgroup, adjoin a generator whenever
it enlarges the subgroup. There are at most $h$ enlargements. In a
product of the chosen generators we may collect equal factors and
reduce each exponent to the interval $[0,2^h)$. Thus the addresses
and exponents, together with the data of a base comparison and
the small lifting data, fit in the proposed string. The bit
calculations above apply to this product as well. There is a useful way to read the reverse. If $U,V$ are
the two signed rectangles of lag $l$, take an integral $Z$ and
$c\ne0$ with $UZU=cU$, using a maximal nonsingular minor as in
Section~\ref{subsec:smallpair}. Then
\[
       cVUV=(VU)Z(UV)=B^l Z A^l .
\]
The last expression can be read from $U$ and the lag, so exact
division gives the delayed reverse $VUV$. It intertwines the
two matrices and its products with $U$ have lag $2l$. This
calculation also works at rank zero with $c=1$ and $Z=0$.

These arguments prove existence of a successful string whenever
a positive word exists. The checker need not validate the choice
of basis or the history of the computation encoded in the string.
For each string, cap all register values and table depths in its
decoding procedures at the proved bounds. Use zero for a missing
initial table entry. These total procedures agree with the original
ones on the intended strings, by induction on the terms and on the
level of each table. Now check the phase matching, the two support
conditions, both intertwining and both product equations at the
specified lag, and the signs. Apply the prescribed-map criterion
to the resulting forward map, using the signed periodic sums
described above. Acceptance therefore gives a positive word even
on a string with spurious auxiliary data. Exhaustive search uses
only a counter for the strings and the working space of the tests.
This is the role of \texttt{Machine.deliver} and
\texttt{Machine.recurrent\_test} in the formalization.

\paragraph{Bit cost of the interpreter.}
For a register term $p$ let $B_p(a)$ be given by the following
recursion. Add $12$ to the sum of the bounds for the immediate
subterms, with no summands for an input or constant. In a table term
replace the summand for its body $w$ by $(a+1)(B_w(a)+12)$.
For fixed $p$ this is a polynomial. The interpreter uses one stack
of pending instructions and one of table bindings, with a binding
consisting of the body, original input and level. At an ordinary
call retain the continuation and the operands still needed. At a
loop retain the body, input, bound and counter, with the accumulator
in the value register. The occupied space does not grow with the
number of completed iterations. At a query save the return instruction
and recompute the entry one level lower. Restore the binding on
return. To refer to an enclosing table, temporarily transfer the top
binding to the continuation stack. Each of these operations needs at
most twelve additional fields per suspended call. Induction on
a computation gives at most $B_p(a)$ fields for a closed term.
More precisely, if calls to enclosing tables need at most $b$ further
fields, the bound is $b+B_p(a)$. For a table of depth $d$ the
successive levels add at most $(d+1)(B_w(a)+12)$ to $b$, which
explains the table clause in the recursion.

Encode each stack by the same field operation $[x:z]$, this time
with empty stack zero. The stored words are bounded by $2^a$ plus
a constant depending on the program and instruction codes. The
length of each encoded stack is therefore polynomial. One step on
these two strings uses arithmetic, field operations and finite
selection. For unrestricted candidate strings, a power subject to
a cap $M$ can be evaluated by successive multiplications, replacing
each partial product by its minimum with $M$. Indeed
$\min(\min(x,M)y,M)=\min(xy,M)$ for natural numbers. This also
bounds the size of the operands during a test for the length of
a binary field.

Finally use a fixed number $k$ of binary stacks, with the low
digit at the top and zero represented by the empty stack. A control
state can test emptiness, parity or the presence of a second
digit, change the control state, push a bit, pop a bit or halt.
To copy a register, reverse it onto an auxiliary stack with an
initial marker one. Reverse it back while sending the bits also to
the destination. A carry or borrow removes the initial run of
equal digits and uses a unary count of its length on an auxiliary
stack to restore the opposite digits. Thus addition and truncated
subtraction can be done by unit updates and a counter. Multiplication
and powers follow by iteration, and division and square root by
bounded search. Temporary stacks are returned empty. These slow
implementations suffice, since all intermediate lengths are bounded
by polynomials and the program halts. Each stack can be stored on
one tape with its head at the top and a bottom marker. All these
tests and single-digit operations take a bounded number of tape
moves.

For this model, if every stack uses at most $b$ digits and there
are $q$ control states, the number of configurations is at most
$q\,2^{bk}$. Each remaining distance to the first halt requires a
distinct configuration. In particular the formal conclusion
\texttt{Machine.Bit.sse\_machine} gives one machine and a polynomial
$P$ such that every pair of order and entry lists as above leads to
a halt in fewer than $2^{P(N)}$ steps with at most $P(N)$ digits
per stack. The first stack is empty at the halt exactly when
$A\SSE B$.

\paragraph{A numerical bound for every input.}
We give the details for the bound in the remark following
Theorem~\ref{th:space}. Count one step for one instruction of the
finite control acting on the binary stacks. As usual the machine
description is fixed before the input is given. The following
modification may greatly increase the size of that description.

Take the machine just constructed, with $P$ a polynomial with
nonnegative integer coefficients. Put
\[
 Q(X)=P(X)+4X+4,\qquad T=\max\{Q(1),2^{\deg Q}\},\qquad
 E(N)=(N+2)^{\ell(N+2)} .
\]
For $N\ge T$, writing $d=\deg Q$, we have
\[
 Q(N)\le Q(1)(N+2)^d\le (N+2)^{d+1}\le E(N).
\]
The last inequality uses $2^d\le N+2$. For every $N\ge0$ we
also have $3N+2\le (N+2)^2\le E(N)$.

Store the initial marker $c=1$ in the finite control. While
$c<2^T$ and the first stack is nonempty, pop its low bit $b$ and
replace $c$ by $2c+b$. This takes three instructions per bit,
testing for emptiness, branching on the low bit, and popping.
The update of $c$ is part of the choice of state. After $i$ pops,
$2^i\le c<2^{i+1}$. To recover the original stack, push the low bit
of $c$ and replace $c$ by $\lfloor c/2\rfloor$ until $c=1$.

If the stack empties before $T$ pops, use a table in the finite
control. For each possible $c$, reconstruct the input on an empty
stack and simulate the original machine for at most $2^{P(T)}$
steps, recording whether its first stack is empty at the end.
These simulations are part of constructing the machine. They
terminate even for strings that do not encode matrices. On a valid
input in this branch $N\le T$, so the simulation reaches the
original answer. Count one final emptiness test and one instruction
to enter a halt state, pushing a one precisely on rejection.
The time is $3i+2\le 3N+2$, strictly below both $2^{Q(N)}$ and
$2^{E(N)}$.

Otherwise $T$ bits were read. Restore them and transfer control
to the original machine. The overhead is $4T+2$ steps. If the
original run takes $t$ steps, then
\[
 t+4T+2 < 2^{P(N)}+4N+4\le 2^{Q(N)}\le 2^{E(N)} .
\]
The scan and restoration never use more than $N$ stack digits
and the short branch can end with one digit. Thus one fixed
machine uses at most $Q(N)$ digits per stack and fewer than
$2^{\min\{Q(N),E(N)\}}$ steps on every matrix pair.
The Lean theorem is \texttt{Machine.Bit.Explicit.sse}.

\paragraph{Implementation on work tapes.}
Take a one-way binary input with a right endmarker, and one
initially blank, one-sided work tape for each stack. A transition
reads the state, the input symbol and the scanned work symbols.
It may consume one input bit, write on one work tape and move that
head by at most one cell. All the other heads stay put. There is
a fixed finite table of transitions.

On each tape reserve position $0$ for the head of an empty stack.
Use four symbols, a blank, a marked one, and ordinary zero and one.
Write a nonzero number from position $1$ in high-to-low order,
marking just its leading one. The head is on the last digit.
Thus a blank means empty, a marked one means exactly one digit,
and an ordinary digit means at least two. All four tests of the
stack machine can now be read from the scanned symbol. All cells
to the right are blank. Pop by erasing and moving left, doing
nothing on empty. To push, move right preserving the old symbol
and then write the new digit, with a mark if the stack was empty.
Pushing zero on empty does nothing.

Use two moves per instruction, padding if necessary. In the first
move the finite control remembers both the pending write and the
next state. In the second it performs the write, if any, and goes
to that state. A stack of at most $s$ digits thus uses positions
$0,\ldots,s$, including during a push. Read the input high end
first, pushing each bit on the first stack in two moves. Each
prefix then represents its binary value. Use one move at the
endmarker to start the simulation and one at halt to accept
precisely when the first stack is empty. A run of $t$ stack
instructions on $N$ input bits therefore takes exactly
$2(N+t+1)$ moves. This count includes loading the input.
In fact it is still strictly below $2^{\min\{Q(N),E(N)\}}$,
with at most $Q(N)+1$ cells per work tape. In the finite-table
case $t=3i+2$ with $i\le N$, so
\[
 2(N+t+1)\le 8N+6<2^{4N+4}.
\]
Here $Q(N)\ge4N+4$ and $E(N)\ge(N+2)^2\ge4N+4$.
In the other case $T\le N$ and $t=t_0+4T+2$, where
$t_0<2^{P(N)}$. Consequently
\[
 2(N+t+1)<4\bigl(2^{P(N)}+4N+2\bigr)
 \le 2^{Q(N)}\le 2^{E(N)}.
\]
The middle inequality follows from $2^b+d\le 2^{b+d}$.
In the Lean namespace \verb|Machine.Bit| the local simulation is
\texttt{Tapes.simulation}. The sharper time bound, including the
cost of reading the input, is \texttt{Explicit.tape\_timing}.

For this implementation the configuration count is slightly smaller
than in the remark. With $q$ states, $r$ work tapes, and the heads
confined to the first $s$ cells, there are at most
$q(N+1)(s4^s)^r$ configurations on a fixed input. Indeed the unread
suffix is determined by its length in $\{0,\ldots,N\}$. Cells
outside the indicated range are blank initially and no transition
can write there. A halting run visits one more configuration than
its number of moves, all distinct. This proves the strict bound on
moves in \texttt{Machine.Bit.Tapes.Path.configurations}.

\paragraph{Polynomial-time computations with output.}
The simulation also applies to the algorithms in
Sections~\ref{sec:factorial} and~\ref{sec:fixed}. A stack gains
at most one digit per instruction. Thus $N+t+1$ work cells per
tape suffice through the $2(N+t+1)$ moves. At halt read the
occupied cells of the first tape in increasing order, treating
the marked bottom digit as a one. This gives the entire binary
output, with the empty string for zero. For the Boolean tests of
Section~\ref{sec:fixed}, the true bit is one, so accept on a
nonempty first stack.

In \texttt{WilliamsSSE.Paper.Fast}, the proof
\texttt{Polytime.on\_bits} gives this transfer with cost measured
in the actual input length. The tests for a prescribed action,
a positive lag and an orbit entering the nonnegative cone are
\texttt{requested\_local}, \texttt{lag\_local} and
\texttt{orbit\_local}. The outputs include the full pivot report
in \texttt{report\_local} and the entire matrix of order $18m$
in \texttt{Materialize.Label.local\_bits}.

\paragraph{Rejecting malformed strings.}
The same bounds hold for a machine whose language consists exactly
of the encodings of strongly shift equivalent pairs. We give the
extra checks to specify its behavior on \emph{every} binary string.

First work with the input as a natural number $y$, using $\ell(y)$
as the size parameter. Extend the field parser to all $z$ by taking
$w=2^{v_2(z)}$ for $z>0$, and $w=1$ for $z=0$. Put
\[
 u=\left\lfloor z/(2w)\right\rfloor,\qquad
 h(z)=u\bmod w,\qquad t(z)=\lfloor u/w\rfloor .
\]
Test $[h(z):t(z)]=z$ at every field. At the first field record
the proposed length $N_0$. At each order field with value $n$,
advance through exactly $n^2$ entries. Require that the suffix
after two matrices is exactly $1$, and that the sum of the lengths
$\ell$ of the two orders and all entries equals the recorded $N_0$.
Each proper encoding passes. Conversely, induction from the last
field back to the first reconstructs the input from the two parsed
matrices. Thus these tests characterize the image of the encoding.

Even on invalid inputs each successive suffix and each parsed value
is at most $y$. The counters through $n^2$ and the accumulated length
therefore have $O(\ell(y))$ bits. Indeed there are at most
$2(1+y^2)$ fields in the two tentative matrices, each contributing
at most $y+1$. Their total contribution is at most
$2(y+1)^3\le 2^{3\ell(y)+1}$. One can recompute any entry by
iterating the suffix operation. The field tests, sums and comparisons
use the bounded program operations above. Run the original test only
after validation, when $N_0<\ell(y)$. This gives a program on all
natural numbers with polynomial space in $\ell(y)$. The numerical
bound applies to this program as well, with its own fixed control.

At the level of binary strings, reject immediately if the first
symbol is missing or zero. Every other string is the unique
high-to-low representation of a positive integer, by induction
on its length, appending one low bit at a time. The initial check
can share the first transition of the copying phase, so it costs
no additional moves. The theorem
\texttt{Machine.Bit.Tapes.Language.both\_languages} gives one
machine with the displayed bounds on every finite binary string,
for both SSE and conjugacy of the encoded edge shifts.

\subsection{An exponential bound for a nonnegative lag pair}\label{subsec:smallpair}

The graph above bounds the size of signed representatives.
It takes a further argument to obtain the following bound in
the nonnegative integers.

\begin{theorem}\label{th:shortlag}
For explicit binary inputs of length $N$, the following assertions
hold with a common effective polynomial $P$.
\begin{enumerate}
\item If $A,B$ are shift equivalent over the nonnegative integers,
there is a nonnegative shift equivalence of lag at most $2^{P(N)}$.
\item If $A\SSE B$, such a pair $U,V$ can be chosen with the
additional property that some positive word from $A$ to $B$ has
forward product $UB^a$ for some $a\ge0$.
\end{enumerate}
\end{theorem}

The first assertion is independent of the mixing criterion.
The construction in the proof of Proposition~\ref{prop:long} with
$t=0$, $h$ variable, gives a lower
bound exponential in input length already in order three.
No bound on $a$ or on the length of the word in the second
assertion is claimed here. The difficulty with using
Theorem~\ref{th:orbit} on a signed pair directly is that its
\emph{bit length} can be exponential. For example, an upper
unitriangular shear can cost a delay linear in its entry size, as
in Corollary~\ref{cor:poslag}. We will change the signed action
while preserving its finite data.

\paragraph{An order with a stable projection.}
First take recurrent inputs, allowing empty index sets. Put
$n=\max(\#A,\#B)$ and take $L=(n+1)!(n+1)$. Each vertex lies
on a simple cycle of length at most $n$. Hence the power with
exponent $(n+1)!$ has positive diagonal. In its graph every
reachable vertex is reachable by a walk of length at most $n$,
and the diagonal loops allow padding to length $n+1$. Thus the
two $L$th powers have saturated support. For the given lag pair
increase the delay on the reverse rectangle so that the lag is
a multiple of $L$. Use the resulting phase matching from
Section~\ref{sec:components}. Write $C=A\oplus B$ and
$N_0=(\#A+\#B)^2+1$.

We describe the order explicitly to keep track of the two directions
of a map. Let $D$ consist of the rational matrices commuting with
$C$ and supported on the phase order, with matched phases carrying
the same label. Write $R$ for its integral matrices. Denote the
stable projection of $C$ by $\Pi$. This projection is a polynomial
in $C^L$, by the coprime factors for the nilpotent and invertible
parts. Thus it is central in $D$. With $e_0,f_0$ the two coordinate
projections, take
\[
 \Lambda=R+\Pi R,\quad e=\Pi e_0,\quad f=\Pi f_0,\quad
 s=C^L\Pi+1-\Pi,\quad O=\Lambda[1/s].
\]
Here $s$ is central and invertible in $D$, and $\Lambda$ is a
ring because $\Pi^2=\Pi$. The observation of $x$ is $\Pi x$.
Observations preserve products. After multiplication by
$C^{LN_0}$ all observations of $\Lambda$ are integral, since
$C^{N_0}\Pi=C^{N_0}$. On the observed summand multiplication
by $s$ is multiplication by $C^L$. A pair of integral off-diagonal
blocks with products $C^{Lk}e_0,C^{Lk}f_0$ therefore gives inverse
arrows between $e$ and $f$ over $O$. Project both and multiply
the second by $s^{-k}$. This construction keeps the original
forward product up to delay.

We give the size details for this choice of order. For an integral
matrix $Z$ of small entries and polynomial dimensions one can find
a small integral matrix $W$ and a small integer $d>0$ satisfying
$ZWZ=dZ$. Place the adjugate of a maximal nonsingular minor in the
transposed positions and adjust both signs to make $d$ positive.
The remaining entries are zero. The identity follows by expanding
bordered minors, and the determinant bound gives the size. At
rank zero take $W=0,d=1$. Apply this to $Z=C^{2N_0+1}$ and put
$H=C^{N_0}WC^{N_0}$. In the stable and nilpotent decomposition
only the stable block survives in $H$, where it equals $dC^{-1}$
on that block. In particular
\[
     CH=HC=d\Pi,\qquad
     s\bigl(H^L+d^L(1-\Pi)\bigr)=d^L 1.
\]
The first equality gives small integral entries for $d\Pi$.
Also $H^L$ is integral and is a polynomial in $C^L$ over $\Q$,
as follows by taking the inverse on the stable summand and zero
on the other summand. Hence the second equality takes place in
$\Lambda$. In the graph construction we can use $d$ for $d_0$.

For clarity, the same minor calculation gives two useful bounds
for integral equations $Zx=b$. The columns of $dI-WZ$ lie in the
kernel and span it rationally, since the matrix acts there as $dI$.
If $b$ is small and an integral solution exists, start with
$Wb/d$, a small rational solution. Write the difference from it
to an integral solution as a rational combination of those columns.
Subtract the floors of the coefficients times the columns from the
integral solution. What remains is an integral solution of small
size. These arguments use no bound on the initial integral solution.

Apply the kernel bound to the defining equations of $D$. It gives
short integral spanning vectors in $R$. The maximum entry norm
multiplied by $d$ has minimum at least one on nonzero elements of
$\Lambda$, since $d\Lambda$ is integral. Thus the short basis
construction of Section~\ref{sec:lattice} gives a small integral
basis of $\Lambda$. The coordinate bound \eqref{eq:gaugecoord}
gives small structure constants and small coordinates of $e,f$.
All observed basis matrices can be cleared by $d^2$ with small
resulting entries.

Let $J$ be the radical and take bars modulo $J$. If $(b_i)$
is this integral basis, the linear forms
$x\mapsto\operatorname{Tr}(L_{xb_i})$, with $L_y$ denoting left
multiplication by $y$, have small integral coefficients and common
kernel $J$. On the quotient their maximum absolute value is a
norm with minimum at least one on nonzero elements of
$\bar\Lambda$. The images of the $b_i$ span and have small norm.
The same basis argument and the integral solution bound applied to
these forms give a small quotient basis and small integral lifts,
hence an additive section. Multiplying lifts bounds the quotient
structure constants by \eqref{eq:gaugecoord}. The kernel bound also
gives small integral spanning vectors of $J$. This verifies the
size hypotheses for the graph and its lifts with the present order.

Throughout this subsection a rational factor is an isomorphism
between the indicated idempotents over $D$. Its observed block
is a rational filtered isomorphism of the stable spaces commuting
with time. A small factor has polynomial bit length in both
directions in the bases just chosen. Only the original matching,
its inverse and the identity matchings are needed. Maps on the
stable spaces act on rows.

\begin{lemma}\label{lem:realbound}
The observed block $X$ of any small rational factor $x$ with
positive phase signs satisfies $A^j X\ge0$ for some $j$ of at most
exponential value, writing $A$ for its source. The same conclusion
holds for a convex combination of such blocks with a uniform
polynomial bit bound on the factors.
\end{lemma}
\begin{proof}
Consider first a loop at $e$. On each phase the diagonal block of
$A^L$ is positive. A positive left Perron row $w$ of this block
satisfies $wX_{\rm diag}=\lambda_x w$ by simplicity of the Perron
line. The scalar is additive and multiplicative in the loop corner
because the diagonal blocks respect products. The projection $e$
has multiplier one, by applying $w$ to the identity
$A^{LN_0}\pi_A=A^{LN_0}$. In particular the multiplier kills $eJe$.
For $\lambda_x>0$ every column of $X_{\rm diag}$ has positive
pairing with $w$. Multiplication by a sufficiently large power of
the diagonal block therefore makes all those columns positive.

Clear the rational entries by a positive integer. The weighted
comparison of Lemma~\ref{lem:sign} now gives eventual nonnegativity
on the full matrix. It uses only support, intertwining and eventual
strict positivity on the matched diagonal blocks. The inverse of a
positive loop has positive multipliers too. For a map between the
two objects compare with the positive reference $u_*$ obtained
from the original pair. The loop $x u_*^{-1}$ has positive
multipliers exactly when $x$ has positive signs. Both directions
of $u_*$ are eventually nonnegative by construction. Thus composition
gives eventual nonnegativity in both directions for $x$, since
delays add by intertwining. This also explains why the signs of
invertible arrows can be read on the quotient. On the source
corner the multipliers factor through it and do not vanish on
units. For a map to the second object use the same reference there.

For the quantitative assertion clear the entries of $X$ itself.
The denominator and the resulting integer entries are small by
the observation bound. Theorem~\ref{th:orbit} applied to each
column gives a common exponential delay depending just on the
input size and the bit bound. Nonnegativity persists under further
powers, so this delay works for every convex combination.
\end{proof}

The next argument uses the paths giving the signed representatives
in the proof of Theorem~\ref{th:space}. The size of a product can be
much larger than the size of its factors. We will use different
rational coordinates at the intermediate vertices of a path and
retain its exact product at the two ends.

\begin{lemma}\label{lem:smallfactors}
Let $u\in eOf$ be a signed filtered isomorphism with positive phase
signs. Suppose right multiplication by $\bar u$ is given by a path
of at most exponential length in the bounded graph from the tuple
of $\bar\Lambda\bar f$ to that of $\bar\Lambda\bar e$.
For any action of $(eOe)^\times$ on a set of at most exponential
size and any point $\xi$ of that set, there exists a unit $v$ fixing
$\xi$, with
$v,v^{-1}\in e\Lambda e$, such that $vu=z w$. Here $w$ is
a product of at most exponentially many small rational factors
having positive signs. The source automorphism $z$ and its inverse
are convex combinations of small rational factors having positive
signs.
\end{lemma}
\begin{proof}
Write $P=\bar D\bar e$, $Q=\bar D\bar f$ and let $r$ be their
dimension. Denote the rational modules at the vertices by
$V_0=Q,V_1,\ldots,V_m=P$ and the edge labels by
$Y_j:V_j\to V_{j-1}$. In case of a length-zero path use the
identity coordinate change once. Every $Y_j$ and its inverse have
polynomial bit length. For each internal vertex choose a small
rational module isomorphism $F_j:P\to V_j$ with small inverse.
For existence, the remaining path provides an isomorphism. For size,
write the intertwining equations as $Zv=0$ on the $r^2$ entries.
The minor calculation above gives a small integral matrix $W$ with
$ZWZ=\delta Z$ for a small nonzero integer $\delta$. Thus
$\delta I-WZ$ has image the rational kernel, since it maps into
that kernel and acts there as $\delta I$. Reshape its output into
an $r$ by $r$ matrix. The determinant is a nonzero polynomial of
degree at most $r$ in the input coordinates, so it is nonzero
somewhere on the grid $\{0,\ldots,r\}$ in each variable. Indeed,
starting at a nonzero value, reset one coordinate at a time using
the univariate root bound. This produces a small integral matrix
whose inverse is small by the minor estimate.

Take $F_m=1_P$, $F_0=1_Q$ and replace each label by
$F_{j-1}^{-1}Y_j F_j$. The product is unchanged. The new maps are
endomorphisms of $P$ except for the map from $P$ to $Q$ at the
last step of traversal. Evaluating them at $\bar e$ gives small
elements of the appropriate corners, and the inverse elements are
small by evaluation of the inverse maps. Since the maps act by right
multiplication, taking them in traversal order gives a factorization
of $\bar u$ in the algebra. Lift each factor to its rational corner
by the small additive section and corner projection. Lift its
inverse in the same fashion and correct by the finite inverse
series in the radical. All these lifts and inverses are small, since
there are only polynomially many multiplications in each such
series, with a common denominator available for each power.

Write the lifted product as $x_1\cdots x_{m-1}y$, with the $x_i$
in the source corner. Its quotient is $\bar u$, so
\[
              z_0=u(x_1\cdots x_{m-1}y)^{-1}\in e+eJe .
\]
The phase multipliers on the source corner are unital algebra
homomorphisms by the diagonal intertwining equations. They kill
the nilpotent ideal $eJe$. Thus $z_0$ has multipliers one, and the
lifted product has positive phase signs.

Identify the sign vectors of the $x_i$ with vectors over
$\mathbb F_2$. Select a basis of their span among these vectors.
There are at most as many basis vectors as phases. For each prefix
of length $i$ choose a product $h_i$ of the selected factors with
the sign vector of that prefix, using each selected factor at most
once and $h_0=e$. All $h_i$ and their inverses are small. Now use
\[
                 h_{i-1} x_i h_i^{-1}\quad(1\le i<m),
                 \qquad h_{m-1}y .
\]
Every factor has positive signs. The inserted factors cancel exactly,
so the product is unchanged. This step uses only sign vectors of
available factors and requires no realization of arbitrary sign
patterns.

It remains to control the factor in $e+eJe$. Put $I_k=eJ^ke$
and choose $h\le\dim D+1$ with $J^h=0$. At each level $1\le k<h$
use a small integral basis $(a_{ki})$ of $\Lambda\cap I_k$,
as in the bound $R_*$ above. Write $c$ for the size of the set
acted upon and $\xi$ for the distinguished point. For each basis
vector choose $1\le b_{ki}\le c$ such that
$(e+a_{ki})^{b_{ki}}$ fixes $\xi$. Such a power exists by the
cycle of $\xi$. The unit and its inverse are integral by nilpotence.

Start with $z=z_0$. At level $k$ write
$z=e+y+x$ with $x\in I_k$, where $y$ is the sum already retained
from earlier levels. Initially $y=0$. Express
$x=\sum_i t_i a_{ki}$ and multiply $z$ on the left by the product
of the units
\[
             (e+a_{ki})^{-b_{ki}\lfloor t_i/b_{ki}\rfloor}.
\]
The product fixes $\xi$, and modulo $I_{k+1}$ the effect is
addition of the displayed exponents times $a_{ki}$, also for
negative powers. This uses $I_k I_1\subseteq I_{k+1}$.
Retain in $y$ the additional sum
$\sum_i(t_i-b_{ki}\lfloor t_i/b_{ki}\rfloor)a_{ki}$.
The new residual lies in $I_{k+1}$. At the end $z=vz_0$ with
$v,v^{-1}\in e\Lambda e$ and $v$ fixing $\xi$.

Each retained coefficient lies in $[0,c]$. By interpolating
between its two neighboring integers, independently in each
coordinate, $z-e$ is a convex combination of integral elements
of $eJe$ with coordinate bound $h(\dim D)cR_*$. This has polynomial
bit length. For the inverse use
\[
                z^{-1}=e+\sum_{j=1}^{h-1}(-1)^j(z-e)^j .
\]
Sums and products of convex combinations are convex combinations
of sums and products, by multiplying the weights. Every product here
has at most $h-1$ factors, so the coordinate estimate $C(P,Q)$
above keeps all the resulting integral vertices small. Adding $e$
gives positive rational factors with multipliers one. Their inverses
are small by the same finite series. This proves the assertion
for both directions.
\end{proof}

In Lean, \textsf{PhaseColor.real\_bound} gives one delay for the
source and target blocks in both directions. The theorem
\textsf{Corner.preserve\_point} writes $w$ as a list of source
loops followed by one factor to the target. Its inverse begins with
the inverse of the final factor, even when the list is empty.
Both convex representations use rational weights.

\paragraph{The finite action.}
Use right actions, so $(\xi\cdot v)\cdot w=\xi\cdot(vw)$.
In Lean the multiplication of \textsf{Corner.Loop} reverses that
of the forward matrices. This turns a right action into a homomorphism
to the permutation group with its usual function composition.
For the first assertion of Theorem~\ref{th:shortlag} it suffices
to act on phase sign vectors by translation. For the second
assertion we describe the additional states used to remember
realizability. This avoids any bound on the order of a full
permutation group.

For $x\in(eOe)^\times$ choose an integral block $X$ by observing
$x$ and multiplying by a sufficiently large power of $A^L$.
Define $\mathcal C_x$ to be the set of all integral rectangles
$H$ from $A$ to $B$ such that $A^j XH$ is the forward product of
a positive word for some $j\ge0$. This set is independent of the
chosen power, by prolonging a word. The rule
$\mathcal C_x\cdot y=\mathcal C_{xy}$ is well defined. Indeed
$\mathcal C_{xy}$ is the inverse image of $\mathcal C_x$ under
$H\mapsto YH$ for any such representative $Y$ of $y$.
Thus every unit permutes these sets. The state $\mathcal C_e$
tests realization up to delay.

There are at most exponentially many distinct sets. To see this,
group the units by signs. Within each nonempty sign class choose
one right multiplier that makes these signs positive, for instance
the inverse of a member. On the resulting positive maps record
the finite tuple of Section~\ref{sec:arithmetic}. Its range is at
most exponential by the period bounds used in the proof of
Theorem~\ref{th:space}. If two adjusted units $x',y'$ have the
same tuple, $x'(y')^{-1}$ has positive signs and zero relative
classes on the selected returns. Its sufficiently delayed integral
representatives, and those of its inverse, are realized up to delay
by Theorems~\ref{th:mixing} and~\ref{th:extension}. Consequently
$\mathcal C_{x'}=\mathcal C_{y'}$. In fact a realizing word for a
delayed quotient can be prefixed to a realizing word for $Y'H$,
and the time powers commute past that quotient. The inverse proves
the converse. Cancelling the common right multiplier proves the
bound within each sign class.

Take the product of this action with translation on sign vectors.
The distinguished point $\xi$ has zero sign vector and state
$\mathcal C_e$. If $v$ fixes it, then $v u_*$ has positive signs
and retains realization up to delay whenever $u_*$ has it. Indeed
an integral representative of $u_*$ then belongs to $\mathcal C_e$
and hence to $\mathcal C_v$.

\begin{proof}[Proof of Theorem~\ref{th:shortlag}]
For shift equivalence take the given nonnegative pair. For strong
shift equivalence take the forward and reverse products of a word.
Use the reference $u_*$ and the corresponding action above, with
$c$ states. Let $b$ be a lifted base isomorphism from a simple
path in the quotient graph. We have $u_*=g b$ for a source unit
$g$. Use the lifted source generators and the integral radical
generators from the proof of Theorem~\ref{th:space}. Their images
generate the action by Lemma~\ref{lem:allimages} applied to the
finite permutation group. A shortest word in these generators and
their inverses taking $\xi$ to $\xi\cdot g$ has length less than
$c$, since a repeated state permits deletion. Write $g'$ for the
product. Then $g'g^{-1}$ fixes $\xi$, so $u=g'b$ retains the
required properties.

Let $v_0$ be the number of vertices of the quotient graph. The
base path has length at most $v_0$. Each generator and its inverse
contribute a loop of length at most $2v_0+1$ or an identity in
the quotient. Thus the quotient path for $u$ has length at most
$v_0+c(2v_0+1)$. The clearing exponents of its two directions
are at most exponential, by adding the exponents for the chosen
lifts. Apply Lemma~\ref{lem:smallfactors} at $\xi$. The resulting
$vu$ still has the required properties, with the same clearing
exponents since $v$ and its inverse are integral.

By Lemma~\ref{lem:realbound} the delays for all the factors and
their inverses are bounded by a common exponential. Delays add
by intertwining, so the two total delays are at most exponential.
Choose one positive integer $m$ at least both clearing exponents
plus $N_0$ and with $Lm$ at least both total delays. It can still
be at most exponential. Observe both maps after multiplication
by $s^m$. Their blocks $U,V$ are integral and nonnegative. Their
products are $A^{2Lm}$ and $B^{2Lm}$, since the extra powers
absorb the projections. In the word case some $A^aU=UB^a$ is a
forward product by the choice of the state.

For general inputs delete the transient vertices. The two deletion
words have total lag at most the sum of the original orders.
For an explicit size check let $R,S$ give such a word from $A$ to
a recurrent matrix $A'$ at lag $k$. Each column of $R$ and each
row of $S$ is nonzero. Indeed for each vertex choose a positive
return of length at least $k$ there, and factor that power using
$SR=(A')^k$ at the end or at the beginning. Every entry of $A'$
is therefore bounded by an entry of $RA'S=A^{k+1}$.
This also covers the empty recurrent matrix, with no entries to
bound. Hence the reduced matrices have small entries. Compose
the supplied pair with the deletion words, shorten in the recurrent
case, then compose back. The last step adds at most the sum of the
original orders to the lag. Realization up to delay is preserved
by composition in both directions.

For the input length one may charge a positive digit count for
each order and entry, using one digit at zero. Each dimension and
entry bit length is then at most $N$. All the exponents bounding
the lag above are obtained by sums and products of polynomial
bounds, including the estimate $(n+1)!\le(n+1)^{n+1}$ for the
period. Replacing a subtracted constant by zero when taking an
upper bound gives one effective polynomial for both assertions.
\end{proof}

\paragraph{A degree and coefficient for the lag bound.}
With $N$ the actual length in Section~\ref{subsec:bitdecision},
one may take
\[
                    \boxed{P(N)=2^{64}N^{34}}
\]
in Theorem~\ref{th:shortlag}. We explain the arithmetic behind the coefficient and degree.
We use a logarithmic bound $k$ for a magnitude $z$ when $z\le 2^k$.
Multiplication adds bounds. Addition of terms with bounds $k,l$
uses $k+l+1$. A sum of at most $r$ terms with a common bound $k$
uses $r+k$, since $r\le 2^r$. The estimates allow zero terms
and empty matrices.

Let $u$ be the sum of the digit counts of the two orders and all
entries, with one digit for zero. Then $u+1\le N$. First read the
calculation below as ordinary arithmetic with $x=u$. To bound
a resulting expression by $c(u+1)^d$, evaluate the same expression
a second time with $x=(1,1)$, using the rules
\[
 (c,d)+(a,b)=(c+a,\max(d,b)),\qquad
 (c,d)(a,b)=(ca,d+b).
\]
The first holds since $u+1\ge1$. A numeral $c$ stands for $(c,0)$
and powers mean repeated products. All letters below are local to
this calculation. For the sum of the two orders take the bound $\delta=2x$.
The trimmed entry bound $\mu=(2x+1)(x+1)$ and the period bound
$(x+1)^2+(x+1)$ both give $(6,2)$. The first uses the bound on
$A^{k+1}$ above, and the second uses $(x+1)!\le(x+1)^{x+1}$.

\paragraph{Order and quotient.}
Set $s=4x^2$ for the common dimension bound. The minor and basis
estimates give $j,B$. The multiplication table, stable projection,
idempotent coordinates and observation map use $a,p,b,r$, respectively.
\begin{align*}
j&=32x^5+80x^4+44x^3+34x^2+12x,\\
B&=192x^4+160x^3+100x^2+j+10x+5,\\
a&=s^2+(B+3)s+2B+2x+1,\\
p&=32x^5+96x^4+84x^3+56x^2+35x+5,\\
b&=s^2+(B+3)s+p+2x+1, \qquad r=B+p+2x.
\end{align*}
Here is one way to reproduce the first five rows. Write
\[
 P_0(t)=(\delta+\mu+1)t,\qquad M=P_0(2(s+1)+1).
\]
A power of exponent $t$ has bound $P_0(t)$, including the sums
in the matrix products. In the minor calculation use
$j=(\delta+M)\delta$ for the determinant. For a system with at
most $v$ rows and coefficient bound $k$, use
$I(v,k)=2v+(v+k)v$ for the cleared inverse. The two outside
powers in the matrix $H$ above and the extra multiplication by $C$ then give
$p=3\delta+\mu+2P_0(s+1)+I(\delta,M)$.

For the integral kernel estimate with $n$ variables and $v$ rows,
the determinant, adjugate and final sum in the kernel columns give
the bound
\[
 G(n,v,k)=(v+k)v+I(v,k)+n+v+k+1.
\]
The equations for the order use at most $2s$ rows, with coefficient bound
$2(\delta+\mu)+2$, by commuting with the matrix and setting
forbidden entries to zero. The lattice basis estimate, including
the clearing denominator, gives
$B=s+j+G(s,2s,2(\delta+\mu)+2)$. For coordinates in a basis of
bound $t$, \eqref{eq:gaugecoord} adds
$C_s(t)=1+s(s+t+3)$. Thus $a=C_s(B)+\delta+2B$ and
$b=C_s(B)+\delta+p$.

The trace forms have bound $v$ and give the section and kernel
bounds $\ell,m$. Use $c,d$ for the quotient table and the two
quotient idempotents. For the finite action, $i$ is the periodic
cutoff bound and $K$ bounds the logarithm of the number of
continuation states. The signs cost at most another $x$ bits.
\begin{align*}
v&=3s+2a,\qquad \ell =3s^2+(3v+10)s+2v+2,\\
m&=2s^2+(2v+4)s+v+1,\\
c&=2s^2+(v+5)s+a+2\ell +v+1,\\
d&=2s^2+(v+3)s+b+v+1,\\
i&=32(2x^2+1)^2, \qquad K=x+x^2+xi(i+1).
\end{align*}
In $v=3s+2a$, two sums compute the trace of a product of
regular matrices and one forms a linear combination of trace
coefficients. For the kernel use $m=G(s,s,v)$. The norm bound
on the quotient basis is $s+v$. Applying the integral solution
estimate to lift this basis gives
$\ell=s+m+2s+I(s,v)+(s+v)+1$. Passing to coordinates costs
$C_s(s+v)$. To it add $v$ for applying the traces, then
$2s+2\ell+a$ for a product of lifts, or $b$ for an idempotent.
For $i$ we use the periodic cutoff $32p_0^2$ with
$p_0=2x^2+1$. In $K$, allow one bit per vertex for the signs
and one per ordered pair of vertices for the matching. Record
the cyclic data at each of at most $x$ vertices, allowing $i+1$
bits in each of $i$ slots.

\paragraph{Integral graph and lifts.}
The integral graph uses the tuple bound $L$, the radius and
transition estimates $w,W$, and the total $g$ before adjoining
the central denominator. Put $Z=g+j$.
\begin{align*}
L&=3s^2+(2c+11)s+3c+8,\\
w&=(4L+16)s^2+(10L+41)s+5L+2j+19,\\
W&=(2L+13)s^2+(5L+2c+2d+w+38)s+2L+4c+4d+2w+25,\\
g&=(2L+8)s^2+(5L+W+19)s+2L+3W+6.
\end{align*}
For example, put $C'_s(t)=C_s(t)+2t$ to include denominators.
The dual lattice and the two changes of scale in the graph
construction give
\[
 L=5s+C_s(2s+2c)+3(s+c+1)+4.
\]
An idempotent restriction has bound $R=3s+2(c+d)+6$. With
matrix bound $t$ the transition estimate is
$D_s(t)=C'_s((2L+7)s+L+t+2)$. The initial change, the bound
allowing that change at an end of an edge, and the product
with the last transition give respectively
\[
 \begin{aligned}
 w&=L+s+2(j+D_s(1))+5,\\
 W&=C'_s(R)+D_s(1)+C'_s(w)+4,\qquad
 g=W+D_s(W)+1.
 \end{aligned}
\]

For the intertwining equations the kernel estimate is $D$.
Combining the numerator and denominator estimates gives $f$,
then the frame bound $h$ and the bound $q$ after lifting through
the nilpotent ideal. The path length and clearing time use $t,T$.
The convex approximation uses $z$.
\begin{align*}
D&=s^4(s+1)^2+(Z+4)s^2(s+1)+Z+2,\quad f=s^3+3s^2+s+(s+1)D,\\
h&=8s^2+4s(c+d)+72x^3+(12x+6)f+(6x+2)Z+50s+12(c+d)+38,\\
q&=19s^2+(8a+7b+3h+3\ell +26)s+10a+9b+4h+4\ell +2,\\
y&=(Z+2)s^2(s+1),\\
t&=2y+K+x+3, \qquad T=y+3s+K+Z+x+5,\\
z&=2s^3+(a+m+16)s^2+(K+6a+2b+4m+x+25)s+2K+7a+4b+4m+2x+5.
\end{align*}
To see the contributions in these expressions set $e=(s+1)s^2$.
The stacked intertwining equations cost $D=e+I(e,Z+1)+Z+2$.
Adjoining the common denominator to the chosen matrix costs
$f=(s+1)(s^2+D+s)+s^2$. Write $u_0=2s+2f+Z$ for a single
local map. The terminal map, corrected loop and coordinate changes
have bounds
\[
 u_1=s+f+(s+u_0)x,\qquad
 u_2=2s+u_0+2(s+u_0)x,\qquad
 u_3=2s+C'_s(R)+R .
\]
Counting both directions gives $h=2(u_1+u_2+u_3)$.
Projecting the lifted coordinates between idempotents costs
$u_4=5s+2b+2a+h+\ell$. One layer of the inverse series costs
$3u_4+4s+2a+b+2$. Bounding the number of layers by $s+1$
gives $q=u_4+(s+1)(3u_4+4s+2a+b+2)$.

The graph record has $s^2(s+1)$ slots of at most $Z+2$ bits.
The path estimate combines this record twice with the $K+x$
bits for the finite action. Clearing the denominators uses
one record, the allowance $Z$ and the lifting exponents. For
the precision, an inverse tail at bound $p_0$ costs
$D'(p_0)=p_0+(2s+p_0+a+1)(s+1)$ by the finite series.
First apply this to the spanning vectors of the kernel. Include
the size of the action and the two endpoint projections, then
use the same estimate for the resulting vertices. This gives
\[
 z=D'\bigl((s+1)+s+(x+K)+5s+2(a+b)+D'(m)\bigr).
\]

\paragraph{Delays.}
For the two applications of
Lemma~\ref{lem:realbound} the bound on the number of delay
bits is affine in the remaining input bit bound. Apply it first to the approximation,
then to the individual lifted maps. The two delay bounds are
$S,F$.
\begin{align*}
U&=256x^8+256x^7+1280x^6+2880x^5+4104x^4+2764x^3+1096x^2+246x+27,\\
V&=8x^2+14x+5,\\
A&=(80x^2+26x)U+96x^5+256x^4+144x^3+172x^2+80x,\\
H&=(80x^2+26x)V+2x,\\
S&=A+H(b+r+z+1), \qquad F=A+H(q+r).
\end{align*}
Here are details for checking the dependence on the remaining
logarithmic bound $\xi$, which is $b+r+z+1$ or $q+r$. The powered matrix
and input vector have bounds
\[
 \alpha=(\delta+\mu)\delta,\qquad
 \beta=\delta+\alpha+s+\xi .
\]
Write $M_\delta(t,c)=t^2+(\delta+c)t$ for the determinant bound and
$R_\delta(c)=(\delta+1)(\delta+c+1)$ for the bound from the roots and
the conjugate products. With these conventions the bounds for
the entries tested in a phase, the scalar tests and the spectral
separation estimate in Section~\ref{sec:fixed} are
\begin{align*}
 b_0&=4\delta+4\delta(\delta+\alpha+1)
     +2(\delta+M_\delta(\delta,2\alpha+2))+2\delta(2\delta+\alpha+1)+\beta+2,\\
 b_1&=4+R_\delta(b_0)+R_\delta(2b_0+1)+R_\delta(M_\delta(\delta+1,2b_0+1)),\\
 b_2&=2+(\delta^4+4\alpha+2)\delta^4+2(\delta+\alpha+1).
\end{align*}
In the last line the dimension bound is $\delta^4$ for the
matrix comparing products of conjugates. The combined parameter
$u_*=b_1+b_2+(\delta+\alpha+1)+2$ is $U+V\xi$.
Adding the waiting times for the interval, block and recovery
estimates gives the bound $(10\delta+6)u_*+16\delta+13$.
Substitution in the rank induction, with at most $\delta$
stages, yields
\[
 \delta\bigl((20\delta+13)u_*+40\delta+40+
  6\delta(\delta+\alpha)+\alpha+\beta\bigr)=A+H\xi .
\]

Adding over the path and including both deletion lags gives
\[
 J=F+S+t+2,\qquad E=9x^2+2J+2T+5x+13.
\]
For the last expression, the period term is $(x+1)^2+x+1$,
the two directions together cost $2(s+T+J+4)+1$, and deletion
adds $2x+2$. As checks on the arithmetic, the rules give
\[
 \begin{aligned}
  g&=(14\,997\,318\,127,19),&
  q&=(1\,751\,207\,019\,674\,783,30),\\
  F&=(5\,015\,456\,904\,352\,751\,470,34),&
  E&=(10\,030\,921\,056\,644\,911\,421,34).
 \end{aligned}
\]
The final coefficient is less than $2^{64}$. Since $u+1\le N$,
this proves the displayed bound. In the namespace \textsf{ShortLag},
\textsf{Numerics.display} bounds the original exponent by the
collected expression $E$ over the natural numbers, and
\textsf{Numerics.display\_bound} bounds it using the pairs.
The theorem \textsf{Numerics.covers} also checks the final pair
by propagating bounds directly through the original expressions.
The theorem \textsf{binary\_lag} uses the length of the input
tape. In each case the bound concerns the shift-equivalence lag
in the four equations \eqref{eq:word}.

\paragraph{Three finite searches.}

Here is a version that bypasses the stationary group calculation
after bounding the lag. Take an integer $D_0\ge1$ at least as
large as the lag bound. Write $E$ for the
all-ones rectangle of shape $\#A$ by $\#B$. In both assertions
of Theorem~\ref{th:shortlag} the reverse product can be delayed to make the lag
exactly $D_0$. For any resulting pair $U,V$, use
\[
 V\le V E V,\qquad
 X=A^{D_0}U=UVU\le A^{D_0} E B^{D_0},\qquad
 Y=B^{D_0}V\le B^{D_0} E^\top A^{D_0}.
\]
In fact $(VEV)_{ji}\ge V_{ji}^2\ge V_{ji}$, even when zero rows
or columns are present. Then $X,Y$ have lag $3D_0$, and
realizability of $U$ up to delay implies the same for $X$ by
prolonging the word. Enumerate both boxes, retaining pairs at lag
$3D_0$. This alone suffices for shift equivalence. For strong shift
equivalence, also test each retained forward map for realizability
by the primitive calls of Section~\ref{sec:components}. Alternatively
enumerate only the first box and apply Theorem~\ref{th:fixed}.
Both searches can cost much more than the decision in
Theorem~\ref{th:space}.

The three finite tests in this paragraph are formalized as
\textsf{ShortLag.shift}, \textsf{ShortLag.strong} and
\textsf{ShortLag.single}. They use the explicit lag bound and
the latter two use the proved primitive decision procedure.

\clearpage
\section{An SSE-based zero-knowledge identification}\label{sec:id}
\running{Zero-knowledge identification}

In this section both endpoints are public and the prover knows a
short word. Anyone can predict the answer to the unrestricted
decision question on every honestly generated key. What the verifier
wants to establish is knowledge of factors of specified sizes. The
security statement will be conditional on a distributional search
hypothesis. Nothing in the preceding sections proves that hypothesis.

The protocol uses the method of simulating a multiparty computation
locally \cite{IKOS,GMO}. We give the equations, distributions and
reductions for our version. This allows the identification argument
to be read using just the elementary move in Section~\ref{sec:intro}.
Throughout this section all bit widths are fixed, and indices of vectors start at zero.

\subsection{The relation and the security experiment}\label{sec:idrel}

Let the security parameter $\lambda$ be a positive integer and put
\[
 d=2\lambda+2,\qquad \ell=2\lambda,\qquad b=7\lambda+3 .
\]
A public instance $p=(1^\lambda,A,B)$ contains two $d$ by $d$
matrices of unsigned $b$-bit entries. A witness
$z=((R_1,S_1),\ldots,(R_\ell,S_\ell))$ consists of pairs of matrices
of the same size and width. The predicate $\calR_\lambda(p,z)$
checks the formats and the following equalities over $\N$.
\begin{equation}\label{eq:idrel}
 R_1S_1=A,\qquad S_jR_j=R_{j+1}S_{j+1}\quad(1\le j<\ell),
 \qquad S_\ell R_\ell=B .
\end{equation}
The width constraint applies to factors and endpoints. Intermediate
products may be wider. Reading the products in order shows that an
accepted witness gives a positive word in the sense of
Theorem~\ref{th:main}. There is no requirement that the word have
minimum length or that it coincide with the enrollment word.

More precisely, for the fixed-width encodings, form the list of
$\ell$ triples consisting of $d$ and the row-major entries of the
two factors at each step. It passes the checker of
Section~\ref{sec:intro} if and only if \eqref{eq:idrel} holds.
Indeed the running matrix starts at $A$, must equal $R_jS_j$
at step $j$, and is then replaced by $S_jR_j$. Its final value
must be $B$. The equivalence on bit strings is
\texttt{SSEID.Circuit.Encoding.checked\_bits}.

A negligible function of $\lambda$ is one whose absolute value is
eventually less than $\lambda^{-c}$ for every positive integer $c$.
We use classical randomized Boolean circuits of polynomial size,
allowing nonuniform advice. A gate applies a Boolean function to
two previously available bits. Input bits, constants and copies of
existing bits are free. A party starts with polynomially many
independent uniform bits. Its operations on each message are
circuits on its inputs and a polynomial-length retained state.
The state can include the whole random tape and the entire transcript.
We use a presence bit for an optional message. Thus absence of a
reply and a reply consisting of zeroes are distinguishable.

A test distinguishes two ensembles with
advantage equal to the absolute difference of its two acceptance
probabilities. Computational indistinguishability means that this
advantage is negligible for every such test. Uniform coins in separate
draws are independent unless explicitly coupled.

\paragraph{Distributional assumption $\HSSE$.}
For the sampler $\KeyGen$ below, assume that for every such circuit
family $C$ the function
\begin{equation}\label{eq:idassume}
 \Pr_{(p,z)\gets\KeyGen(1^\lambda),\,C}
       [\,\calR_\lambda(p,C(p))=1\,]
\end{equation}
is negligible. The event includes every valid output for the given
endpoints, regardless of which coins produced the key.

\paragraph{Active identification.}
One key is sampled. On input $p$, an adversary conducts at most
$s=s(\lambda)$ learning sessions as verifier with the honest prover
holding $z$, for any polynomial $s$. It may adapt its messages,
abort and keep state. Each session ends before the next starts.
After learning, it must authenticate alone to an independent honest
verifier for $p$. It wins if the verifier accepts. In the
zero-knowledge experiment the input may be \emph{any} true instance
with any witness. For every verifier and every polynomial session
bound we require a simulator of polynomial circuit size, given $p$ and
the verifier's auxiliary input, whose output is indistinguishable
from the verifier's view. The view includes the random tape, the
retained transcript and the final state. The guarantee is uniform
over choices of true inputs, witnesses and polynomial-length
auxiliary data in the sense of nonuniform tests.

\begin{theorem}[Conditional identification]\label{th:id}
Under $\HSSE$ there is a plain-model identification protocol for
\eqref{eq:idrel} with perfect completeness, computational
auxiliary-input zero knowledge in sequential sessions and negligible
impersonation probability after active learning as above.
For $\tau=\lambda+1$ and $r=3\tau$, the error in extracting a
witness from an accepting prover in a fresh session is bounded in
the additive sense of \eqref{eq:idextract} by
\[
                 2^{-\tau}+(3/4)^r < 2^{-\lambda}.
\]
\end{theorem}

We prove the theorem in stages. The error displayed here measures
the gap between acceptance and extraction. It is only one part of
the impersonation bound.

\subsection{Sampling the public endpoints}\label{sec:idsample}

Set
\[
 M=2^{3\lambda},\quad
 g=\lambda+\lceil\log_2(2d(d-1))\rceil,\quad
 m=\lambda(d^2+2d)+2\lambda g .
\]
Parse a uniform $m$-bit string into successive fields, least
significant bit first in each field. Read $d$ fields of $\lambda$
bits for a column $u$, then $d$ for a column $v$. In each vector
replace the first field $a$ by $2a+1$ and every subsequent field $a$
by $2a+2$. Read another $d^2$ fields of $\lambda$ bits for a matrix
$E$ in row-major order. Form
\[
                        C=Muv^\top+E .
\]
Start two walks at this same triple $(C,u,v)$. Each uses
$\lambda$ of the remaining $g$-bit fields, the left walk first.
The walks are independent conditional on the starting triple.

For distinct $i,j$ write $e_{ij}$ for the matrix unit and put
$H=I+e_{ij}$ and $J=I-e_{ij}$. In the following table all
operations are over $\Z$. Each row gives a possible move at $(i,j)$.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{ccccc}
\hline
Sign & Test & $(R,S)$ & $C'$ & $(u',v')$\\
\hline
$+$ & $u_i>u_j$ & $(H,JC)$ & $JCH$ & $(Ju,H^\top v)$\\
$-$ & $v_j>v_i$ & $(CJ,H)$ & $HCJ$ & $(Hu,J^\top v)$\\
\hline
\end{tabular}
\end{center}
At each step list the moves satisfying their tests. Omit the
inverse of the immediately preceding move of this walk, if present.
It has the same ordered indices and the opposite sign. Order the
list by sign ($+$ first), then by increasing $i$ and $j$. For a
list of length $N$ choose the entry of index $a\bmod N$, starting
at zero, where $a$ is the next field. This convention includes any
bias from modular reduction. Record the factors and update the
triple simultaneously.

Let $A$ and $B$ be the final matrices of the left and right walks.
Reverse the order of the left list and exchange its two factors
at each step. Append the right list without change. This gives
$z$. Return $(p,z)$, keeping only $z$ private. All seeds are used,
including those for which $A=B$.

\begin{lemma}[Enrollment]\label{lem:idenroll}
Every seed defines a pair of strictly positive endpoints and a
witness satisfying \eqref{eq:idrel}. The sampler uses polynomially
many Boolean gates in $\lambda$.
\end{lemma}
\begin{proof}
We have $HJ=JH=I$ since $e_{ij}^2=0$. The tests preserve strict
positivity of $u,v$, and both updates preserve $u^\top v$.
Initially this dot product is odd. If both vectors were constant,
it would be divisible by the even integer $d$. For a nonconstant
vector take a nonempty proper level set of size $a$. Each of the
$a(d-a)\ge d-1$ pairs across this set has an eligible orientation.
After the exclusion at least $d-2>0$ choices remain. The list has
at most $2d(d-1)$ entries, so each index can occur.

Write $C_s=Mu_sv_s^\top+E_s$ after $s$ steps. The two updates on
$E_s$ are $J E_s H$ and $H E_s J$. One row or column addition or
subtraction at most doubles the maximum absolute entry. Each
positive vector undergoes just one such coordinate operation.
Induction gives, for $0\le s\le\lambda$,
\begin{equation}\label{eq:idbounds}
 \max_{i,j}|(E_s)_{ij}|<2^{\lambda+2s}\le M,\qquad
 \max_i\{(u_s)_i,(v_s)_i\}\le 2^{\lambda+1+s}.
\end{equation}
The same upper bounds with $s+1$ apply to the one-sided product
$JC_s$ or $C_sJ$ before the second multiplication, and both vectors
in its rank-one part are positive. Every entry of these products
and of each $C_s$ is therefore strictly positive and less than
\[
                   M\,2^{2+4\lambda}+M < 2^{7\lambda+3}.
\]
The small factor $H$ has entries in $\{0,1\}$. In both rows
$RS=C$ and $SR=C'$. Exchanging the factors reverses a step, so
the two lists join at their common initial matrix. They have
combined length $2\lambda$.

Here are details of the cost of selection. Form a bit for each of
the $2d(d-1)$ candidates, setting it to one exactly for a permitted
move. Their sum is the list length $N$. The sum of the bits strictly
before a candidate is its rank if it is permitted. To compute
$a\bmod N$, read the field from the high end, starting with
remainder zero. On reading a bit $b'$ replace the current remainder
$y$ by $2y+b'$, subtracting $N$ once if needed. The intermediate
quantity is below $2N\le 2^{g+1}$. Select the unique permitted move
with the resulting rank. These counts, comparisons and updates use
polynomially many Boolean gates. For the matrix arithmetic one may
reduce after each addition and multiplication modulo $2^b$.
Inequality~\eqref{eq:idbounds} guarantees that the positive vector
coordinates compared at the next step are recovered exactly. The
same holds for the nonnegative output entries by the bounds just
proved. Signed noise entries need only be retained as residues.
Binary addition uses one carry per place, and multiplication uses a
sum of shifted partial products. Repeating the operations for both
walks and storing the factors gives the claimed cost.
\end{proof}

\subsection{From the assumption to pseudorandom pads}\label{sec:idprg}

We explain why the generator used below needs no further hardness
hypothesis. Put $u_0(\lambda)=2bd^2$ and
$a(\lambda)=m(\lambda)+u_0(\lambda)+1$. At input length $N$ choose
the largest positive $\lambda$ with $a(\lambda)\le N$. If none
exists, use the identity map. Otherwise apply enrollment to the
first $m(\lambda)$ bits and output
\[
              f_N(x)=\enc(A,B)\,\Vert\,0^{N-u_0(\lambda)} .
\]
Here $\Vert$ denotes concatenation, and the endpoints use the
fixed widths in row-major order. The threshold is strictly
increasing and of order $\lambda^3$. Thus $f$ is a length-preserving
function of polynomial circuit size on all binary strings.

Suppose a polynomial-size circuit family inverts $f_N$ on a
uniform input with inverse-polynomial success for infinitely many
$N$. For each associated $\lambda$ choose one such $N$ as advice.
There are infinitely many distinct parameters, and
$N<a(\lambda+1)$ is polynomially bounded in $\lambda$. The public
endpoints with this zero padding have exactly the distribution of
$f_N$ on uniform input. Any preimage supplies an enrollment seed
for these endpoints. By Lemma~\ref{lem:idenroll} its word is
accepted. The resulting circuit family contradicts
\eqref{eq:idassume}. This proves one-wayness in the required sense.

We give the circuit version of the implication we need from the
one-way function theorem of H{\aa}stad, Impagliazzo, Levin and Luby
\cite{HILL}. We use the inner product method of Goldreich and Levin
\cite{GL} and the idea of accumulating uncertainty one block at a
time \cite{HRV}. The proof below includes the passage between
lengths. All choices of advice are made before the input is drawn.

\begin{lemma}[One bit of stretch]\label{lem:idonebit}
Let $f_n:\bits^n\to\bits^n$ be computed by polynomial-size circuits.
Suppose every randomized polynomial-size circuit family, given
$f_n(X)$ for uniform $X$, has negligible probability of returning
any preimage. Then there are deterministic polynomial-size circuits
$g_t:\bits^t\to\bits^{t+1}$ whose output on a uniform seed is
computationally indistinguishable from uniform.
\end{lemma}

\begin{proof}
All vectors in the proof are binary and all inner products are over
$\mathbb F_2$. Fix $n$ and write $f=f_n$. We first record two
estimates with their losses.

\paragraph{Public linear compression.}
For an $a$-bit input use a $b$ by $a$ Toeplitz matrix $T_D$ with
entry $D_{i+a-1-j}$ in position $(i,j)$, using a uniform diagonal
string of length $\max(0,a+b-1)$. For nonzero $v$, let $j_0$ be
its first nonzero position. The last bit used in output row $i$
is $D_{i+a-1-j_0}$, which has coefficient one. Exposing the bits
in order proves that $T_Dv$ is uniform. Thus distinct inputs
collide with probability $2^{-b}$.

Let $V$ be independent of $D$. Suppose that, except on an event of
probability $\beta$, the point $V$ drawn has probability at most
$2^{-b-2s}$ in the original distribution. Then the advantage of
any test between $(D,T_DV)$ and $(D,U_b)$ is at most
$\beta+2\cdot2^{-s}$, where $U_b$ is independent and uniform.
Indeed, retain the good outcomes with their original probabilities
$p_v$ and write $p=\sum_v p_v$. For $h_D(y)=\sum_{T_Dv=y}p_v$,
expanding the square and using the collision probability gives
\[
 \mathbb E_D\sum_y (h_D(y)-p2^{-b})^2
      =(1-2^{-b})\sum_v p_v^2\le 2^{-b-2s}.
\]
Applying $|z|\le 2^{b+s}z^2+2^{-b-s}$ to each deviation bounds
the expected sum of their absolute values by $2\cdot2^{-s}$.
The omitted mass changes the difference of expectations by at most
$\beta$. A zero-width output costs nothing.

\paragraph{One more bit given earlier answers.}
Write $M(y)=|f^{-1}(y)|$. Let $X,R$ be independent uniform
$n$-bit strings and let $H(X)$ be any $i$-bit string determined
by $X$. A Boolean test sees
\[
             f(X),\quad H(X),\quad R,\quad \langle X,R\rangle .
\]
Compare this to replacing the last bit by a fresh fair bit precisely
on the event $E=\{2^i\le 2M(f(X))\}$. For $\epsilon>0$ and
$Q=2^q$ with $Q\epsilon^2\ge 2n$, the absolute change $\Delta$
of its mean satisfies
\begin{equation}\label{eq:idconditionalbit}
                 \Delta\le \epsilon+8Q\delta ,
\end{equation}
where $\delta$ is the inversion probability for a circuit of size
polynomial in $n,i,Q$ and the test size. In particular the circuit
requires no procedure for deciding $E$.

To prove this, orient the test by complementing if necessary to
make the real mean at least the modified mean. On the first three
inputs, try a uniform bit $b$ as the last input and predict $b$ on
acceptance and $1-b$ otherwise. For a fixed correct bit the excess
over $1/2$ equals the test value there minus its average on the two
bits. By averaging we may fix $b$ so that, with $p_x$ the fraction
of $R$ on which this prediction is correct for $x$,
\[
           \Delta\le\mathbb E_x[1_E(p_x-1/2)].
\]
Consequently the probability of $E$ and $p_x\ge1/2+\epsilon$
is at least $\Delta-\epsilon$.

Fix $x$ with those properties. Take $Q$ rows
$R_z=u+T_Dz$ indexed by $z\in\bits^q$, with fresh independent
uniform $u,D$. They are uniform in pairs since for $z\ne z'$ the
difference $T_D(z-z')$ is uniform, and the translation $u$ makes
the first row uniform even conditional on $D$. Suppose for a
moment we know the $q+1$ coefficients of the affine function
$z\mapsto\langle x,R_z\rangle$. For position $j$ take the majority
of the predictions at $R_z+e_j$ with the corresponding affine
value added back. Each vote is correct with probability $p_x$.
Pairwise independence bounds the expected squared error of the
fraction correct about $p_x$ by $1/Q$. Summing over $j$, the
probability of even one fraction at most $1/2$ is at most
$n/(Q\epsilon^2)\le 1/2$. Guessing all coefficients uniformly
therefore gives $x$ with probability at least $1/(4Q)$.
Averaging fixes the table and the coefficients so that a circuit
$B(y,v)$ satisfies
\[
  \Pr[E,\ B(f(X),H(X))=X]\ge(\Delta-\epsilon)/(4Q).
\]
There is no need to produce $H(X)$ from $f(X)$. Conditional on
$y=f(X)$ the input is uniform on its fibre. For each $v$, at most
one member of the fibre can equal $B(y,v)$. For an eligible $y$,
the fraction recovered with the correct $H$ is thus at most
\[
 \frac{|\{v:f(B(y,v))=y\}|}{M(y)}
     \ \le\ 2\Pr_{v\gets U_i}[f(B(y,v))=y].
\]
Averaging and fixing $v$ proves \eqref{eq:idconditionalbit}.
All $nQ$ evaluations, the sums and the majority checks have
polynomial size in the indicated parameters.

\paragraph{Choice of block widths.}
Put $s=n+3$, $T=128s^5$ and $K(x)=\lfloor\log_2 M(f(x))\rfloor$.
Use $s$ integer weights
\[
 w_*(x)=\max(0,n-K(x)-1),\qquad
 w_i(x)=1_{\{2^i\le2M(f(x))\}}\quad (0\le i<n+2).
\]
Exactly $i=0,\ldots,K(x)+1$ contribute to the latter sum, so the
total weight is at least $n+1$. Assign to each weight $w$ the width
\[
        b(w)=\max(0,\lfloor T\mathbb E w(X)\rfloor-64s^4).
\]
The sum of the widths is at least
$T(n+1)-s(1+64s^4)\ge nT+1$. These polynomially bounded integers
are advice depending only on $n$ and $f$. The generator never
evaluates $K$ on its input.

We need a tail estimate for independent uniform $X_1,\ldots,X_T$.
With $\mu=\mathbb E w(X)$,
\[
        \Pr\!\left[\sum_j w(X_j)<T\mu-32s^4\right]\le 2^{-s}.
\]
Indeed put $Z_j=(\mu-w(X_j))/(16s^3)$ and $c=1/(16s^2)$.
Then $|Z_j|\le c$ and $\mathbb E\prod_j(1+Z_j)=1$. For
$|z|\le c\le1/2$ one has
$1+z\ge\exp(z-2c^2)$, since $(1+z)(1-z+2c^2)\ge1$ and
$1-z+2c^2\le \exp(-z+2c^2)$. On the displayed event,
$\sum_j Z_j>2s$ and $2Tc^2=s$. Hence the product is at least
$\exp(s)\ge 2^s$, which proves the estimate. Off this event, if
$b(w)>0$ then $\sum_j w(X_j)\ge b(w)+2s$.

\paragraph{The generator.}
In addition to the $X_j$ draw independent uniform $n$-bit rows
$R_{ij}$ for $0\le i<n+2$ and $1\le j\le T$. Form the blocks
\[
 V_*=(f(X_j))_{j=1}^T,\qquad
 V_i=(\langle X_j,R_{ij}\rangle)_{j=1}^T .
\]
Compress each block by a separate Toeplitz matrix of the indicated
output width, with fresh independent uniform diagonal bits.
The input consists of the $X_j$, rows and diagonals. The output
copies the rows and diagonals and appends the compressed blocks.
Thus the output has at least one more bit than the input.
Computing inner products, evaluating $f$ and summing the products
in each row of the compression matrices all take polynomial size.

\paragraph{Replacing the blocks.}
Consider any polynomial-size test. Replace the compressed blocks
by independent uniform strings, starting at $i=n+1$ and working
back to $i=0$, then finishing with $*$. At stage $i$ first replace
the bits of $V_i$ one at a time by fresh fair bits on the events
$w_i(X_j)=1$. Leave $X_j$, $R_{ij}$ and the fresh comparison bit
at this position random. Average over the other coins and fix them
to preserve at least the absolute change of the mean. The earlier
blocks require from this position only
\[
 f(X_j)\quad\hbox{and}\quad
 H(X_j)=(\langle X_j,R_{hj}\rangle)_{0\le h<i}.
\]
Later compressed blocks are already uniform. Thus the test,
including all the compressions, has exactly the form used in
\eqref{eq:idconditionalbit}. Eligibility at other positions can be
fixed as advice. The test receives the proposed bit at this
position and does not compute its eligibility.

After these $T$ replacements, condition on all $X_j$ and all rows.
The new block has maximum point probability
$2^{-\sum_j w_i(X_j)}$. Earlier blocks use no fresh bits of this
block. Keeping its diagonal seed independent, the tail estimate and
public compression bound show that replacing its compressed value
by uniform costs at most $3\cdot2^{-s}$. For the final block $*$,
all later blocks are already uniform. Now average over the $X_j$.
An outcome of $V_*$ has probability
\[
          \prod_j \bigl(M(f(X_j))2^{-n}\bigr)\le 2^{-\sum_j w_*(X_j)}.
\]
The same estimates apply with this weight. This order of replacements
is important since the other original blocks also depended on $X_j$.

By summing absolute changes, the entire advantage is at most
\begin{equation}\label{eq:idblockloss}
 (n+2)\bigl[T(\epsilon+8Q\delta)+3\cdot 2^{-s}\bigr]
                           +3\cdot2^{-s},
\end{equation}
with one advised choice of the position and circuit giving the
largest required change in \eqref{eq:idconditionalbit}. For any
fixed positive integer $d$ take $\epsilon=(n+1)^{-d}$ and the
least power of two $Q\ge 2(n+1)^{2d+1}$. The circuit in that
estimate has polynomial size, so $\delta$ is negligible. For
any desired inverse power of $n$, first take $d$ large enough
for $(n+2)T\epsilon$ and then apply negligibility for that fixed
$d$ to the other terms in \eqref{eq:idblockloss}. This proves
indistinguishability of the whole output.

\paragraph{All seed lengths.}
Both input and output lengths are bounded above by
$B(n)=4096(n+3)^7$. Indeed there are $(n+2)nT$ row bits,
at most $2nT+2(n+2)T$ diagonal bits, and at most
$nT+(n+2)T$ compressed bits. The input uses $nT$ bits in place of
the compressed bits. For $t\ge 2+B(0)$ choose the unique $n$ with
$B(n)\le t-2<B(n+1)$. Use the required prefix as the input at $n$,
append the unused independent suffix to the output, and take its
first $t+1$ bits. For the finitely many smaller lengths choose the
zero output. A uniform block output followed by a uniform suffix
projects to uniform bits. A test for the projected output gives
a test on the block output by fixing the suffix and its own coins
by averaging. For each $n$ choose a $t$ giving the largest
advantage in its interval. Both $t$ and the resulting test size
are polynomially bounded in $n$, so this maximum is negligible
in $n$. Since $n$ tends to infinity and $t\le B(n+1)+1$, the
advantage is negligible in $t$ as well.
\end{proof}

Apply Lemma~\ref{lem:idonebit} to the padded enrollment function.
For seeds of
length $\tau=\lambda+1$, iterate the one-bit generator to obtain
the polynomial output length $k$ specified below. At each step
retain $\tau$ bits and emit the extra bit. Append the final seed.
To see the exact loss, compare two consecutive experiments in which
the first $j$ or $j+1$ expansions have been replaced by independent
uniform outputs. In the first experiment the seed for step $j+1$
is uniform and independent of the $j$ bits already emitted. In both
experiments the suffix after step $j+1$ is computed honestly.
A test for one expansion can therefore fix the prefix, use its
input in step $j+1$ and compute the suffix. Averaging over prefixes
cannot exceed the greatest absolute gap for a fixed prefix.
The last experiment outputs a uniform string. Telescoping gives
an upper bound of $k-\tau$ times the largest single-step advantage.
The position and prefix use polynomially many advice bits.
Fix the resulting public generator $G_\tau:\bits^\tau\to\bits^k$
before enrollment. Its input in the protocol is always a fresh seed.

\subsection{A quadratic system for the word}\label{sec:ideq}

Put
\[
 w=2b+\lceil\log_2 d\rceil,\qquad
 \ZR=\Z/2^w\Z,\qquad
 n=2\ell d^2 b,\qquad q=n+(\ell+1)d^2 .
\]
Write the witness bits in step order, $R$ before $S$, row by row,
with the low bit first in each entry. Interpret a candidate vector
$x\in\ZR^n$ by decoding each block as $\sum_{a=0}^{b-1}2^a x_a$
with the index local to the block. Denote the resulting matrices
over $\ZR$ by $R_j(x),S_j(x)$. Define $F=F_p:\ZR^n\to\ZR^q$ by
listing, in order, the residuals
\begin{equation}\label{eq:idF}
\begin{aligned}
 &x_a^2-x_a &&(0\le a<n),\\
 &R_1(x)S_1(x)-A,\\
 &S_j(x)R_j(x)-R_{j+1}(x)S_{j+1}(x) &&(1\le j<\ell),\\
 &S_\ell(x)R_\ell(x)-B .
\end{aligned}
\end{equation}
Matrix entries in this list are ordered by row and then column.

\begin{lemma}[Exact decoding and sharing]\label{lem:idexact}
For well-formed $p$, the zeros of $F$ are precisely the bit
encodings of the witnesses in \eqref{eq:idrel}. With indices taken
modulo three, let $c_0=F(0)$ and $c_1=c_2=0$. For any three
$x_i\in\ZR^n$ and three $\rho_i\in\ZR^q$, put
\begin{equation}\label{eq:idlocal}
 Y_i=F(x_i+x_{i+1})-F(x_{i+1})+c_i+\rho_i-\rho_{i+1}.
\end{equation}
Then $Y_0+Y_1+Y_2=F(x_0+x_1+x_2)$.
\end{lemma}
\begin{proof}
If $2^w$ divides $a(a-1)$, one of the consecutive integers is
odd, so the other is divisible by $2^w$. Thus every digit of a zero
is $0$ or $1$ in $\ZR$. Decoded entries belong to $[0,2^b)$.
An entry of a natural product is strictly less than
$d\,2^{2b}\le2^w$. The endpoints are also in this range, so
the modular equalities give the exact natural equalities.
Conversely a valid encoding makes all four groups vanish.

In the sum of \eqref{eq:idlocal} the masks cancel. Each coordinate
of $F$ is a sum of a constant, linear forms and products of linear
forms. The constants are restored by $c_0$, and every linear form
contributes once on each share. In a product the terms on a single
share occur twice and are subtracted once, while every ordered
cross term occurs once. This proves the identity over $\ZR$
without division by two.
\end{proof}

\subsection{Committing to the three views}\label{sec:idcom}

A view $V=(x_i,\rho_i)$ belongs to $\ZR^n\times\ZR^q$. Encode
the share followed by the mask in the above coordinate orders,
using $w$ low-bit-first digits of the canonical representative of
each residue. This identifies the view space with $\bits^L$, where
\[
              L=w(n+q),\qquad k=L+3\tau .
\]
Once per session the honest verifier sends a uniform
$D\in\bits^{k+L-1}$. Let $T_D$ be the $k$ by $L$ matrix over
$\mathbb F_2$ whose $(a,j)$ entry is $D_{a+L-1-j}$.
With a fresh uniform seed $\sigma\in\bits^\tau$, send
\begin{equation}\label{eq:idcom}
      \Com_D(V,\sigma)=G_\tau(\sigma)\oplus T_D\enc(V).
\end{equation}
The symbol $\oplus$ means addition over $\mathbb F_2$.
An opening gives $V,\sigma$ and is checked by recomputation,
including the widths. This is a many-bit version of the
pseudorandom-pad commitment of Naor \cite{Naor}.

\begin{lemma}[One verifier string per session]\label{lem:idbinding}
Except on a set of verifier strings of probability at most
$2^{-\tau}$, every string in $\bits^k$ opens to at most one view.
For any fixed well-formed $D$, changing the view in an unopened
commitment costs at most two generator distinguishing advantages
in any efficient test that does not receive its seed.
\end{lemma}
\begin{proof}
For a fixed nonzero $\Delta\in\bits^L$, let $j_0$ be the least
position with a one. In row $a$, the highest indexed bit contributing
to $T_D\Delta$ is $D_{a+L-1-j_0}$. It is uniform given the lower
bits, which determine all earlier rows. Thus the $k$-bit output
is uniform. A collision of distinct views forces
\[
                  T_D\Delta=G_\tau(\sigma)\oplus G_\tau(\sigma')
\]
for some nonzero difference and two seeds. Calling this event
$\Bad(D)$, a union bound gives
\begin{equation}\label{eq:idbad}
       \Pr_D[\Bad(D)]\le(2^L-1)2^{2\tau-k}<2^{-\tau}.
\end{equation}
Outside the event, binding holds for all commitments simultaneously,
even when chosen after seeing $D$. Uniqueness concerns the view.
There may be several seeds.

For hiding, replace the unopened pad by a uniform $k$-bit string.
Adding a fixed vector permutes the uniform strings. Change the
message and switch the pad back. Each switch is a generator test,
since the rest of the experiment can be run given the pad alone.
The seed must be independent and used only for this commitment.
The argument allows $D$ and the two candidate views to depend on
earlier state and on coins independent of that seed. It also allows
a later decision based on the commitment itself.
\end{proof}

\subsection{The exchange}\label{sec:idexchange}

After the verifier sends $D$, run $r=3\tau$ rounds in sequence,
with fresh independent coins in each round. For a true input write
$x$ for the witness encoding.
\begin{enumerate}
\item The prover draws $x_0,x_1$ independently uniformly in $\ZR^n$
and sets $x_2=x-x_0-x_1$. It draws three independent uniform masks
$\rho_i\in\ZR^q$ and three independent uniform $\tau$-bit seeds
$\sigma_i$. Form $V_i=(x_i,\rho_i)$, $C_i=\Com_D(V_i,\sigma_i)$
and \eqref{eq:idlocal}. Send $(C_0,C_1,C_2,Y_0,Y_1,Y_2)$.
\item The verifier checks the format and $Y_0+Y_1+Y_2=0$.
It sends a fresh uniform two-bit challenge $e$ regarded as an
integer in $\{0,1,2,3\}$. Put $i=e\bmod3$. Both $0$ and $3$
select index zero.
\item The prover sends $(V_i,\sigma_i,V_{i+1},\sigma_{i+1})$.
The verifier checks both openings and the full vector equality
\eqref{eq:idlocal} for index $i$. It rejects on any failure and
accepts only after all rounds pass.
\end{enumerate}
Messages have the indicated fixed widths. The prover ends the
session on a malformed verifier message, an additional challenge
for a previously answered round or an out-of-order message. A
missing message ends the interaction. It discards each round's
private state after one response or an abort. There is no final
secret-dependent message.

For honest parties every local equality and every opening is
correct by construction. The sum is $F(x)=0$ by
Lemma~\ref{lem:idexact}. This proves perfect completeness for every
choice of coins.

\subsection{Simulation of two adjacent views}\label{sec:idpair}

\begin{lemma}[Exact marginal]\label{lem:idpair}
Fix a witness, $D$ and an index $i$ before any challenge is chosen.
One can sample, from $p,D,i$ alone, the exact joint distribution of
the two selected openings, their commitments and all three public
vectors in an honest first message. The missing commitment is
excluded from this assertion.
\end{lemma}
\begin{proof}
Let $j=i+1$ and $h=i+2$ cyclically. Sample the two shares, masks
and seeds at $i,j$ independently uniformly. Compute their two
commitments and $Y_i$. Draw $Y_j$ independently uniformly in
$\ZR^q$, and set $Y_h=-Y_i-Y_j$. Return the entries in their
original positions.

In an honest sharing any two shares determine the third. The
change from $(x_0,x_1)$ to $(x_i,x_j)$ is a bijection, so each
selected pair is uniform on the product space. Conditional on the
selected views and the witness, $x_h$ is fixed. Hence
\[
       Y_j=\bigl(F(x_j+x_h)-F(x_h)+c_j+\rho_j\bigr)-\rho_h
\]
is uniform because translation followed by negation is a bijection
on the hidden mask. The sum identity forces the remaining vector.
The two opened seeds have the required independent laws.
\end{proof}

\subsection{Sequential zero knowledge}\label{sec:idsim}

A verifier may choose its challenge after seeing all six entries.
We guess the raw two-bit challenge to account for this dependence.
Run the verifier internally with its sampled random tape and retain
its state across sessions. Handle a malformed $D$ by honest abort.
At the start of a round save the verifier state. Make at most $r$
trials from this state, with the same verifier tape and fresh
simulation coins each time.
\begin{enumerate}
\item Guess a uniform $g\in\{0,1,2,3\}$, use
Lemma~\ref{lem:idpair} for $i=g\bmod3$ and complete the first
message with a fresh commitment to the all-zero missing view.
\item Run the verifier to its challenge or termination. For the
comparison alone, assign an abort or malformed message the label
zero. On a mismatch with $g$, restore the state and retry.
\item On a match keep the actual state and transcript. For a
valid challenge supply the two openings. For an abort or malformed
message end this session with no opening, as in the real protocol.
\end{enumerate}
If all trials fail, return a failure symbol. Other protocol violations
use the same rules as in the real interaction. This algorithm uses
at most $sr^2$ trials with a fixed polynomial bound on circuit size.

To bound the error, first analyze a process with the witness that
uses full honest rounds in its trials. Its guess is independent of
the entire first message and verifier response. For every outcome,
including abort, exactly one of the four guesses matches. The retained
view on a match has its original law. Conditional on every prefix
the chance of exhausting the trials is $(3/4)^r$. Coupling round by
round therefore costs at most $sr(3/4)^r$.

Change the missing commitment to a commitment to zero one trial
at a time, with unused trial positions doing nothing. The initial
guess fixes the missing index. On a mismatch no opening is sent,
and a match never reveals the missing seed. Thus the two switches
of Lemma~\ref{lem:idbinding} apply to each position, even when the
trial is discarded. After all changes the distribution is exactly
that of the simulator by Lemma~\ref{lem:idpair}. If $\epsilon_G$
bounds the generator advantages of the resulting tests, the total
gap is at most
\begin{equation}\label{eq:idsim}
                    sr(3/4)^r+2sr^2\epsilon_G .
\end{equation}
Here one may take a maximum over a finite list of tests. Specify a
verifier state at the start of a round, the numbers of rounds and
trials remaining, the guess and the direction of the pad switch.
Given a candidate pad, compute that trial using the specified switch.
On a mismatch sample the remaining trials of this round. On a match
continue from the retained state. In both cases simulate subsequent
rounds, then apply the final test, including its prescribed value at
failure. All these operations have polynomial cost. States also
include the verifier tape and the transcript so far. A state, the
trial indices, the true instance and its witness can all be supplied
as polynomial-length advice. With no trials take the gap to be zero.
A nonnegligible maximum would thus contradict generator security.

To see the quantifiers on the inputs, fix the verifier and the
session bound, and build the circuit just described with wires for
the endpoints, the auxiliary string and all the coins. Neither the
witness nor the final test enters this circuit. Now fix a test,
allowing it to read the public input and auxiliary string too. At
each length there are only finitely many true inputs, bounded words
and auxiliary strings of the specified size. Choose a triple giving
the largest absolute gap. Such triples exist by
Lemma~\ref{lem:idenroll}. They need not be computable. Applying the
argument to this sequence is legitimate because the triples have
polynomial bit length and the reduction permits nonuniform advice.
It gives a single negligible bound for all triples at that length.
This proves the auxiliary-input assertion.

\subsection{Extraction and active identification}\label{sec:idknowledge}

Fix the prover's initial state and random tape. Start a fresh
session with an independent honest verifier string $D$. A
knowledge extractor runs the main interaction with honest verifier
coins. At each well-formed first message passing the sum check, it
saves the prover state and tests all four raw challenges on separate
copies through the immediate response. The main interaction follows
its independently chosen challenge. Copied states never affect it.

For $D$ outside $\Bad$, suppose accepting responses at a prefix
cover all three indices. Choose one response for each index.
By binding, overlapping openings refer to the same views. We then
have a single triple of shares and masks satisfying all three
equalities in \eqref{eq:idlocal} for the original public vectors.
Consequently
\[
             F(x_0+x_1+x_2)=Y_0+Y_1+Y_2=0 .
\]
Decode the sum by Lemma~\ref{lem:idexact} and check the word
against \eqref{eq:idrel}. This produces a witness using only the
immediate responses. If the covered prefix never occurs, the
extractor may fail.

At a prefix without coverage at most three of the four raw
challenges pass. With $j$ rounds left, at most $3^j$ of the $4^j$
possible challenge strings lead to acceptance without encountering
coverage. Indeed the count for $j=0$ is one. With a covered first
node the count is zero, and otherwise at most three subtrees each
contribute at most $3^{j-1}$. This argument permits a different
strategy at every prefix. Average over the tapes and $D$, using
\eqref{eq:idbad}, to obtain
\begin{equation}\label{eq:idextract}
 \Pr[\text{extractor returns a valid word}]
 \ \ge\ \Pr[\text{accept}]-2^{-\tau}-(3/4)^r .
\end{equation}
The extractor makes at most four additional copies per round.
The error bound in Theorem~\ref{th:id} follows from
$(3/4)^3=27/64<1/2$ and $\tau=\lambda+1$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:id}]
Given only the public instance from enrollment, simulate the learning
adversary as in Section~\ref{sec:idsim}. If simulation fails, report
failure. Otherwise use its final state in the impersonation stage
and run the extractor internally. This is a polynomial-size
randomized procedure. Final honest acceptance is an efficient test
on the trained state, with failure counted as rejection. Thus
replacing training by simulation costs at most \eqref{eq:idsim}.
Let $p_{\rm id}$ be real impersonation success and $p_{\rm word}$
the probability that this procedure returns any valid word. By
\eqref{eq:idextract},
\begin{equation}\label{eq:idactive}
 p_{\rm id}\ \le\ p_{\rm word}+2^{-\tau}
              +(1+sr)(3/4)^r+2sr^2\epsilon_G .
\end{equation}
The first term is negligible by $\HSSE$. The generator term is
negligible by Section~\ref{sec:idprg}, and the remaining terms
decay exponentially up to polynomial factors. Perfect completeness
and the sequential simulation were proved in
Sections~\ref{sec:idexchange} and~\ref{sec:idsim}.
\end{proof}

\subsection{Communication and scope}\label{sec:idcost}

The endpoints use $2bd^2$ bits in addition to the unary parameter.
The word uses $n$ bits. In each round the prover uses
$w(2n+3q)+3\tau$ independent random bits. The verifier uses
$k+L-1$ bits for its initial message and two per round.
Excluding framing and the public key, the total number of bits
sent in a successful session is
\begin{equation}\label{eq:idcost}
                   k+L-1+r\bigl(3k+3qw+2+2(L+\tau)\bigr).
\end{equation}
For $\lambda\ge1$, the inequalities $d\le4\lambda$,
$b\le10\lambda$ and $\lceil\log_2 d\rceil\le2\lambda$ give
\[
 \lambda^4\le n\le640\lambda^4,\qquad n\le q\le688\lambda^4,\qquad
 \lambda^5\le L\le29216\lambda^5 .
\]
For the logarithm use $2\lambda+2\le4^\lambda$ by induction.
Thus $k\le29222\lambda^5$ and the parenthesis in
\eqref{eq:idcost} is at most $191\,512\lambda^5$. Since
$\lambda\le r\le6\lambda$, the session length lies between
$\lambda^6$ and $1\,207\,510\lambda^6$ bits.
For example, $\lambda=1$ gives $m=36$, $n=640$, $L=29216$ and
$1\,207\,509$ transmitted bits. This example checks the length formula.

\paragraph{Message boundaries.}
A round number names a slot in the sequential exchange and belongs
to the framing. In each slot the prover retains the three openings
only between its first message and the challenge. Its response leads
to a state containing just the header and the next slot, or to the
end of the session. An unexpected message closes the session.
Induction on later messages shows that no earlier slot can receive
a second reply.

For comparison with the circuit experiment, reserve $r$ slots per
learning session, leaving the remaining slots silent after an
abort. On a malformed header there is no prover message. With a valid
header, parse a challenge only if it belongs to the current slot
and consists of two bits. A failed parse gives no opening and
gets label zero in the simulation. The verifier can keep the
malformed string in its state. Thus on every fixed tape the parsed
and framed interactions give the same retained state, by induction
on the slots. The same argument applies to the simulator, by
induction first on the number of retries. In the fresh session,
a failure of the sum test makes every continuation reject, so
checking it before sampling the challenge preserves acceptance.

In \texttt{SSEID.Protocol.Wire.Framed}, the proofs
\texttt{once}, \texttt{run\_eq}, \texttt{simulate\_eq} and \texttt{fresh\_eq}
give these facts. The proofs \texttt{review\_image} and
\texttt{accepted\_size} give unique decoding and
\eqref{eq:idcost} for every accepted stream. The circuit bounds can be imposed directly on the
operations of a party at its end of the channel, as we now show.

\clearpage
\paragraph{From messages to circuits.}
Consider a receiver expecting $d'$ bits. Its parser observes the
length test and the first $d'$ bits, padding with zeroes when
necessary. For a string $v$ write these wires as
\[
  \left(\mathbf 1_{\{|v|=d'\}},
         \bigl(v_i\ \text{if }i<|v|,\;0\ \text{otherwise}\bigr)_{0\le i<d'}\right).
\]
A separate presence bit records whether anything was sent. If the
length test fails, the payload is ignored. If it succeeds, the
inverse field encoding reads the payload in the prescribed order.
For a query with address $j$ use the $r$ tests $[j=i]$ for
$0\le i<r$. An out-of-range address sets all of them to zero.
These wires are internal to the circuit and add nothing to
\eqref{eq:idcost}. An implementation with a binary length and a
binary address obtains them by equality tests. In the other
direction, a circuit receiving a message from an honest party
needs gates only on inputs of the prescribed width.

Let $a$ be the verifier's retained state, including its tape.
The verifier supplies circuits to issue a header, to update $a$
after a rejected header, to issue an addressed challenge on seeing
the first message and to update $a$ after the optional reply.
In the last two operations it also knows the current slot. The
compiled state is $(a,i,D)$ with an optional header $D$. At slot
zero, parse a new header. At later slots use the retained one.
In the absence of a valid header the slot is silent. Otherwise
the circuit delivers the first message to the verifier and checks
the address and the length of its query. The verifier sees the
opening precisely on a valid query. Retain the header only when
there is an opening. Advance the slot, clearing the header at
wraparound. A one-hot slot register makes the address test a
disjunction of $r$ conjunctions and advancement a cyclic shift.
All register lengths and all these gate counts are polynomial.

In the fresh attempt the claimant supplies three circuits. They
read the header and initialize the state for the attempt, send
a first message, and answer a two-bit challenge with an opening
and updated state. Apply the same parsing rule to each output.
The key, state, coins and incoming fields can be given on separate
input wires. Substitution of circuits for these inputs gives the
wiring property used in the reductions. Conversely, apply that
property to the projections on the full product of the input
spaces to recover the individual circuits.

In \texttt{SSEID.Circuit.Transitions}, the equivalences
\texttt{verifier\_iff} and \texttt{active\_iff} prove the assertion
about wiring. In \texttt{SSEID.Circuit.Messages}, the proofs
\texttt{PeerGates.compile} and \texttt{ClaimantGates.compile}
implement the two compilations. The theorems \texttt{sequential}
and \texttt{identification} apply the privacy and impersonation
bounds to these parties.

The observer may inspect the full view even if the verifier
forgets messages. Copy the original tape and keep one record per
slot, newest first. Each record stores the preceding state and
either a silent marker or the header, first message and optional
challenge--reply pair. Shift the previous records by one place
when inserting a record. After $sr$ slots all records fit, and
a failed guess leaves no record. Reading the incoming messages
in chronological order from the initial state reproduces every
record and the final state. This follows by induction since the
verifier is deterministic on its fixed tape. In
\texttt{SSEID.Circuit.History}, the proofs \texttt{framed\_real}
and \texttt{framed\_sim} give this replay on each tape.
Theorem \texttt{framed\_view} gives privacy for the enlarged view
under the original gate bounds.

The verifier must have an authentic public key. Prover randomness
is fresh and each first message receives at most one response.
The result concerns sequential learning followed by a separate
authentication attempt. It makes no assertion about concurrent
sessions, live relays, resets, leakage or quantum security. The
specific average-case premise remains unproved. We give no
deployment parameters.

\clearpage
\subsection{Formal statements and verification}\label{sec:idformal}
\running{Formal statements and verification}

\paragraph{The identification theorem.}
We count binary gates for enrollment, the padded map, transcript
operations, simulation, extraction and the tests in the reductions.
If initialization costs $a$ gates and each step costs at most $c$
given the preceding state, we need at most $a+jc$ gates for $j$
steps. Later gates can read all earlier wires. To get a uniform
bound over slots and prefixes, choose at each parameter the case
of largest minimum circuit size. There are only finitely many
choices. A polynomial bound for this sequence works for every
choice. All coins can be drawn at the outset, including any
left unused after an early abort.

There are two equivalent ways to state the assumption. One can use
the matrices and a bounded word, or present the circuit with a string
of $2bd^2$ bits and read its output as $2\ell d^2 b$ bits. On each
side the latter encoding is a bijection. Within each fixed parameter,
encoding or decoding selects the same wires in the specified order.
Parsing the $m$ enrollment bits is a bijection onto the product of
the five field arrays. It therefore preserves their uniform law.
An optional missing word can be replaced by the zero word without
decreasing success. Thus the structured version includes algorithms
that sometimes report failure.

In the namespace \texttt{SSEID.Circuit}, the theorem
\texttt{Encoding.bit\_iff} identifies the two experiments.
The theorem \texttt{HardSSE.oneWay} derives one-wayness from
\eqref{eq:idassume}. Lemma~\ref{lem:idonebit} is proved as
\texttt{SSEID.Hill.one\_bit}. At index $j\ge0$ the security parameter
is $j+1$ and the seed length is $j+2$. The two excluded seed lengths
use the zero-output convention of Section~\ref{sec:idprg}.

The theorem \texttt{Privacy.public\_simulator} supplies the circuit
with variable input wires. The theorem
\texttt{Privacy.simultaneous} gives its error bound for each test
over all the true inputs of a given length.
For binary keys and words, \texttt{Encoding.result} proves
Theorem~\ref{th:id} under \eqref{eq:idassume}.
The variant \texttt{OneProtocol.checked\_identification}
uses the matrix checker of Section~\ref{sec:intro} and one generator
family for the full view, active learning and \eqref{eq:idextract}.
Each valid answer has a unique encoding, even if other words join
the endpoints. The two success probabilities agree at every
parameter, as proved in \texttt{OneProtocol.same\_probability}.

\paragraph{The four main statements.}
The declaration \texttt{WilliamsSSE.Paper.main\_results} puts
the following four conclusions in a single statement. In the
middle two rows we omit the prefix \texttt{WilliamsSSE.Paper}.
\begin{center}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}ll@{}}
\hline
Result & Lean declaration\\
\hline
Theorem~\ref{th:main} & \texttt{WilliamsSSE.strongShiftEquivalence\_decidable}\\
Theorem~\ref{th:space} & \texttt{Machine.Bit.Tapes.Language.encoded}\\
Theorem~\ref{th:shortlag} & \texttt{ShortLag.binary\_lag}\\
Theorem~\ref{th:id} & \texttt{SSEID.Circuit.Encoding.result}\\
\hline
\end{tabular}
\end{center}
Only the last row uses the assumption \eqref{eq:idassume}. The second row uses one
machine for all pairs. The third bounds the lag in \eqref{eq:word}.

The project pins Lean 4.33.1 and the Mathlib revision.
Its concordance links the proofs to the text, and
\verb|Statements.lean| lists them in paper order. To inspect
the combined statement and its dependencies, use
\begin{quote}
\small\ttfamily
import Paper\\
\#check WilliamsSSE.Paper.main\_results\\
\#print axioms WilliamsSSE.Paper.main\_results
\end{quote}

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\running{References}

\noindent\begin{minipage}{\textwidth}
\small
\textsc{School of Mathematical Sciences and School of Pre-university,}\\
\textsc{Dalian Minzu University}\\[0.4em]
\textit{Email address:}\enspace
\href{mailto:wangruijun@dlnu.edu.cn}{\texttt{wangruijun@dlnu.edu.cn}}
\end{minipage}
\end{document}